\documentclass[11pt,twoside,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{textonly}{encoding={T1}}
\UseMicrotypeSet[expansion]{textonly}
\usepackage{geometry,enumitem,booktabs,xcolor,array}
\IfFileExists{needspace.sty}{\usepackage{needspace}}{}
  \providecommand{\Needspace}[1]{%
    \par\begingroup
    \skip0=\lastskip\relax
    \vskip-\skip0\penalty-100
    \ifdim\dimexpr\pagegoal-\pagetotal-\skip0\relax<#1\relax
      \ifdim\pagetotal<\pagegoal \vfil\fi
      \penalty-10000
    \else
      \vskip\skip0
    \fi
    \endgroup}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{RGB}{21,73,92}
\definecolor{wash}{RGB}{226,237,240}
\tikzset{paper/.style={font=\small,>=Stealth,line cap=round,line join=round},
         trace/.style={draw=ink,very thick}}
\tikzset{waypoint/.style={font=\small,align=center,inner xsep=4pt,inner ysep=5pt},
  result/.style={waypoint,fill=wash}, route/.style={->,draw=ink,line width=.65pt}}
\newcommand{\maphead}[1]{\textcolor{ink}{\textsc{#1}}}

\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries\@title\end{center}}
\renewcommand{\@setauthors}{%
  \par\begingroup\centering\normalsize\scshape
  \author@andify\authors\authors\par\endgroup}
\makeatother
\newcommand{\contentsgroup}[1]{\par\addvspace{.22\baselineskip}\noindent
  {\color{ink}\textsc{#1}}\par\nobreak}
\newcommand{\topic}[1]{\addtocontents{toc}{\protect\contentsgroup{#1}}}
\newcommand{\running}[1]{\markboth{Z. YE, Z. CHEN, AND X. ZHAO\qquad PART II. RATIONAL MAPS}{#1}}

\definecolor{links}{RGB}{13,72,97}
\usepackage[unicode,hypertexnames=false,bookmarksnumbered=true,colorlinks=true,allcolors=links,pdfdisplaydoctitle=true]{hyperref}
\IfFileExists{bookmark.sty}{\usepackage{bookmark}\bookmarksetup{depth=2}}%
  {\hypersetup{bookmarksdepth=2}}
\hypersetup{pdfauthor={Zihao Ye, Zhangchi Chen, and Xuanxuan Zhao},pdftitle={No Invariant Line Fields. Part II. Rational Maps},pdfsubject={Rigidity and density of hyperbolicity for rational maps}}
\setlist{leftmargin=*,topsep=4pt,itemsep=3pt,parsep=1pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\T}{\mathbb T}
\newcommand{\CC}{\mathcal C}
\newcommand{\U}{\mathcal U}
\newcommand{\G}{\mathcal G}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Area}{\operatorname{area}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dd}{\,d}
\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\wlim}{\lim_{\U}}
\newcommand{\sub}[1]{\par\addvspace{.7\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}

\newcommand{\sph}{\widehat{\mathbb C}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\dbar}{\bar\partial}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Rat}{\operatorname{Rat}}

\colorlet{linkblue}{ink}
\definecolor{accent}{RGB}{155,65,28}
\title[No Invariant Line Fields. Part II. Rational Maps]{No Invariant Line Fields\\[3pt]
{\large\color{ink}Part II. Rational Maps}}
\author{Zihao Ye}
\author{Zhangchi Chen}
\author{Xuanxuan Zhao}
\address[Zihao Ye and Zhangchi Chen]{School of Mathematical Sciences, East China Normal University}
\email[Zihao Ye]{\href{mailto:yezihao983@gmail.com}{yezihao983@gmail.com}}
\email[Zhangchi Chen]{\href{mailto:zcchen@math.ecnu.edu.cn}{zcchen@math.ecnu.edu.cn}}
\address[Xuanxuan Zhao]{School of Mathematical Sciences, Fudan University,\newline 220 Handan Road, Shanghai 200433, China}
\email[Xuanxuan Zhao]{\href{mailto:xuanxuanzhao455@gmail.com}{xuanxuanzhao455@gmail.com}}
\date{}

\begin{document}
\begin{abstract}
We present a proof that a rational map of degree at least two admits
an invariant line field on its Julia set if and only if it is a
flexible Lattès map. We deduce density of hyperbolicity in each
degree, answering Fatou's conjecture in the affirmative. We exclude local
identity limits in regular charts by estimating the error over a full
return of a flow. An energy estimate and two first-entry tests
then yield regularity on an open set.
\end{abstract}
\maketitle
\topic{Rigidity and the geometry of pullbacks}
\section{Introduction}\label{en:intro}
\running{INTRODUCTION}
\enlargethispage{16pt}
Parallel lines on a flat torus descend to a line field on the sphere.
Can a rational map preserve a measurable line field on its Julia set
in any other way?

Let $J(f)$ be the Julia set of a rational map $f$ of degree $d\ge2$
on the Riemann sphere $\sph$. Represent a measurable line field
on a set of positive spherical area by $\mu=\exp(2i\theta)$, where
$\theta$ is the angle modulo $\pi$ in a conformal coordinate.
Extend $\mu$ by zero elsewhere. Invariance means
\begin{equation}\label{main:equation}
                  f^*\mu=(\mu\circ f)\frac{\ov{f'}}{f'}=\mu
                          \qquad\text{almost everywhere}.
\end{equation}
We consider bounded measurable Beltrami differentials satisfying
\eqref{main:equation} and vanishing off $J(f)$, up to equality
almost everywhere for spherical area.

A \emph{flexible Lattès map} is induced by a torus map
\begin{equation}\label{main:torus}
                f(\pi u)=\pi(mu+\beta),
          \qquad u\in\C/\Lambda,\quad m\in\Z,\quad m\ge2,\quad 2\beta=0 ,
\end{equation}
where $\Lambda$ is a lattice, $\beta\in\C/\Lambda$ and $\pi$
is the quotient by $u\mapsto-u$. Thus $\deg\pi=2$ and $d=m^2$.

\begin{theorem}[Measurable rigidity]\label{main:rigidity}
For every rational map of degree at least two the space of
invariant Beltrami differentials supported on the Julia set is
zero unless the map is flexible Lattès. In that case the Julia
set is the entire sphere and the space consists exactly of the
descents of the constant differentials on the flat torus.
It has complex dimension one.
\end{theorem}

Let $\Rat_d$ denote the space of rational maps of degree $d$ with
the topology of uniform convergence in the spherical metric. A
map is \emph{hyperbolic} if every critical point tends to an
attracting cycle, allowing superattracting cycles.

\begin{theorem}[Density of hyperbolicity]\label{en:main}
For every $d\ge2$ the hyperbolic maps form an open dense subset
of $\Rat_d$.
\end{theorem}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,paper,scale=.89]
\foreach \x in {0,7}{
 \filldraw[fill=wash!58,draw=ink!45] (\x,0) circle (1.29);
}
\foreach \i in {-2,...,2}{
 \foreach \j in {-2,...,2}{
  \pgfmathtruncatemacro{\k}{\i*\i+\j*\j}
  \ifnum\k<8
   \draw[ink,line width=.82pt] (.45*\i-.14,.45*\j)--(.45*\i+.14,.45*\j);
  \fi
 }
}
\foreach \r/\n/\len in {.37/8/.11,.70/9/.135,1.09/18/.14}{
 \foreach \j in {1,...,\n}{
  \pgfmathsetmacro{\a}{360*\j/\n}
  \begin{scope}[shift={(7,0)}]
  \draw[ink,line width=.82pt] ($(\a:\r)-(\a/2:\len)$)--($(\a:\r)+(\a/2:\len)$);
  \end{scope}
 }
}
\foreach \phi in {40,220}{
 \fill[accent] (\phi:.95) circle (1.65pt);
 \draw[accent,line width=1.15pt] ($(\phi:.95)+(-.18,0)$)--($(\phi:.95)+(.18,0)$);
}
\fill[accent] (7,0) circle (1.55pt);
\begin{scope}[shift={(7,0)}]
\fill[accent] (80:.70) circle (1.65pt);
\draw[accent,line width=1.5pt] ($(80:.70)-(40:.18)$)--($(80:.70)+(40:.18)$);
\draw[accent,->] (8:1.44) arc (8:96:1.44);
\end{scope}
\draw[ink,->,thick] (1.85,0)--node[above] {$w=z^2$} node[below=3pt] {$z,\,-z\mapsto w$} (5.15,0);
\node[ink,left] at (-1.39,0) {$\mu=1$};
\node[ink,right] at (8.55,0) {$\mu=w/|w|$};
\end{tikzpicture}
\caption{Under squaring, the line turns by $\pi$ and its coefficient winds once.}\label{fig:fold}
\end{figure}

\clearpage
\tableofcontents
\par\bigskip
\noindent\maphead{Two uses of the same fold}\par\smallskip
Look at the two marked points in Figure~\ref{fig:fold}.
Their horizontal lines have the same image under squaring.
As $w$ goes once around zero, the image line turns through half a turn,
so its coefficient turns through a full one. At a critical value
this winding prevents a regular limit from extending across the center
of a disk. Once we find an open set of regularity, the same calculation
counts exactly four singularities on the sphere. The double cover
branched over them recovers the torus in \eqref{main:torus}.

\par\medskip\noindent\maphead{What density requires}\par\smallskip
The count of four suffices for Theorem~\ref{en:main}.
An open set without hyperbolic maps would give a nonzero invariant differential
at a map with no critical orbit relations (Theorem~\ref{en:reduction}).
Yet every critical value must lie in the forward invariant set
of four singularities. This already forces a repetition.

Hyperbolic maps expand uniformly on their Julia sets
(Proposition~\ref{en:expansion}). Density passes to Möbius conjugacy
classes by the quotient topology. Density in a prescribed subfamily
requires a separate argument.
\clearpage
\subsection{From a Lebesgue point to an open set}

For every map with nonempty Fatou set, in particular for every
polynomial, the conclusion rules out even a single line field on a
set of positive Julia area. We impose no hypotheses on the
multiplicity, recurrence or mutual accumulation of the critical
orbits. The proof deforms the given map using the invariant field itself. It requires no stability assumption in a parameter space.

Normalize the field to have modulus one on its nonzero set.
A normalized field is \emph{regular} on an open set if it is locally the
pullback of a unit constant by a conformal chart. We seek a nonempty open set on the sphere where the field is regular. Starting at a Lebesgue point gives something
weaker. In shrinking coordinates it gives a constant limit in
$L^1$ on every compact set of the plane. We must transport this
information through long orbit segments, possibly with large
distortion and with critical points arbitrarily close to the orbit.

In Part~I the exponential map
has a single finite singular value. We retain the use of squared Green
functions, rescaled returns and first entries~\cite[\S\S9--10, 18, 23 and 25]{Exp}. Here even the Julia set
may fill the sphere, and one orbit can approach several critical points
at quite different speeds. This raises two questions. How can we use a
return that takes arbitrarily long? How do we choose a scale at one
critical point without losing control of the others?

\sub{An obstruction to recurrence in a chart}
Theorem~\ref{term:noidentity} limits how the orbit can return.
Suppose $P_n$ are univalent charts on a disk, $P_n^*\mu$ tends
in local $L^1$ to a regular field there, and $h_n$ are positive integers. We exclude
\begin{equation}\label{intro:local}
                P_n^{-1}f^{h_n}P_n \longrightarrow \id
\end{equation}
locally uniformly on the same disk. Choose a point good at all
smaller scales, and compare the displacements there through time
$h_n$. For a nonperiodic point the least displacement is positive. In
Section~\ref{term:section} we show that a change of scale at this
point must produce one of two configurations of positive iterates,
two independent limiting translations or two small translations
of opposite signs. Obtaining the second sign by a positive iterate
is the main issue.

\sub{Reversing a displacement}
Work in shrinking affine charts whose centers stay bounded, with
a regular field limit near zero. Choose a critical point as the
point at infinity. Suppose a positive iterate acts by
$z\mapsto z+\eta v+o(\eta)$ on plane compacta, where $|v|=1$ and
$\eta\to0^+$. Denote its time by $h$. If the earlier iterates
move the center out of every bounded set in these charts,
uniformly for $0<j<h$, then, after selection,
Proposition~\ref{term:reverse} gives positive iterates tending to
$z\mapsto z-v$ on a fixed disk of any prescribed radius.
To see where such a return could come from, enlarge the scale to
the radius of univalence of the step. If the limiting map is
the identity, Lemma~\ref{lat:nearest} produces an earlier return
to the enlarged disk. We straighten that return to translation
by one. The original displacement becomes a periodic function
$\Delta$ on a cylinder. To obtain estimates uniform in height,
Section~\ref{cyl:section} uses the extension of isolated identity
limits proved in Section~\ref{en:continuation}. For a nonidentity limit at
the radius of univalence we work directly on a disk.

Section~\ref{flow:section} constructs a meromorphic time
differential $\omega$ in either domain. The small boundary
integral of $|\omega|$ and the nonnegative real parts of its
residues control the imaginary periods. They leave an interval of
a transversal on which the real flow returns with a common time
$T$ and a change of height tending to zero. In the time coordinate $w$ one discrete step has the form
$w\mapsto w+\eta+e(w)$, with $e$ the one-step error.
The time $T$ can be arbitrarily large. Writing $\Delta$ for the displacement, we correct $\eta\,dz/\Delta$ so that on a rectangle $\mathcal R$ containing
the entire return we have
\[
                 \iint_{\mathcal R}|e(w)|\,dA(w)=o(\eta^3)
\]
by \eqref{flow:area}, where $dA$ denotes plane area. Disks of fixed radius at successive steps
have multiplicity $O(1/\eta)$, so the accumulated error is
$o(\eta^2)$. Stopping a little before the return realizes the
opposite displacement by a positive iterate.

\sub{Two restrictions on translations}
Section~\ref{lat:translations} treats independent translations.
After straightening, short translations are integer combinations
of two vectors. The times obey exactly the same integer relations.
When the vectors have comparable lengths, we deform by the
invariant coefficient to make one step small and transverse to
the other. Each deformation is held fixed in the first of two
successive limits. The imaginary period of $\omega$ rules out
the resulting pair by Corollary~\ref{cyl:integral}. When one
length is much smaller, either the period argument applies
directly or the reverse translation would have negative time.

For opposite signs we minimize a displacement among powers
admitting an exact translation coordinate on a rectangle.
There are finitely many eligible times, since arbitrarily long
univalent iterates on a fixed open disk force normality there.
Balancing the two steps produces a short return. The mean
displacement of the earliest such return can be much smaller
than the initial error bound. Sections~\ref{gen:section}
and~\ref{op:sec} control the oscillation relative to this mean
by testing the field at two heights. The resulting translation
coordinate gives a strict improvement of the minimum.

\subsection{Energy and the choice of critical scales}

Take a compact invariant set $H$ of zero length (one-dimensional Hausdorff measure) and use the inverse images of $\sph\setminus H$ as
successive levels. Section~\ref{en:geometry} constructs levels
of uniform hyperbolic geometry, including when $J(f)=\sph$.
For a backward history $f x_i=x_{i-1}$ let $\rho_i$ denote the
derivative norm at zero of a universal cover from the unit disk
onto the component of its level containing $x_i$, with zero sent
to $x_i$. Use Euclidean length in the source and spherical length
in the target. Write $g^\#$ for the spherical derivative of $g$. The quantities
\[
                    w_i=\rho_i |(f^i)^\#(x_i)|
\]
are nonincreasing. Under suitable avoidance hypotheses an actual
inverse from $x_0$ to $x_i$ exists on a disk of radius comparable
to $w_i$ about $x_0$. A large drop in width can prevent this disk
from containing a nearby critical point.

A cutoff time for each critical point $c$ separates two ways to
keep the history clear of branching. Before that time we test the
distance from $f^i c$ to $x_0$. Afterwards we test the distance
from $x_i$ to $c$ in a unit chosen for $c$ alone
(see \eqref{rb:clear}). A drop in width entails a lower bound on a sum $S$ of squares
of Green functions with poles at the orbit points and evaluated
at a single critical point. What happens if all individual
contributions are small? Lemma~\ref{rb:energy} gives
\[
                   S\le C\gamma(1+P).
\]
Here $C$ is independent of the length of the history, $\gamma$ bounds the Green functions in an ambient domain,
and $P$ counts distinct time differences at which two marked
pullbacks meet as in \eqref{rb:contact}. Hence a large loss built
from small terms forces many time differences. A second application
with a shifted endpoint handles changes of scale. At each fixed
accuracy all but boundedly many complete dyadic bands give
repeated inverse branches on a fixed fraction of the scale.

Section~\ref{tr:section} uses these repetitions to test the
boundary of a rescaled source domain. Since the limiting field is
constant there, local changes of inverse sheet are real-affine.
A drop to a smaller order of width would give a positive iterate
approaching the identity in a regular chart.
At positive relative width the same boundary test gives an inner
function over the target disk. An omitted value would make this
function a covering of the punctured disk. In
Section~\ref{tr:continue} we follow finitely many sheets of such
a covering in the original dynamics. Too many mergers would
force a critical point of the Julia set into a trapping disk.
Surjectivity follows. Appending one more iterate forces the
preimages of the center to be regular, yielding an inverse
defined on a disk about the critical point itself.

\sub{One orbit and two choices of radii}
Consider shrinking disks about a Julia critical point with
inverse branches as in Definition~\ref{tr:def-witness}. The
distance from the image of the center under each branch to
a chosen Lebesgue point is bounded by a fixed multiple of the
image radius. In the rescaled disks the field has a regular
limit at the critical point. The critical point must have local
degree two, and at its image the limiting field has winding
number one.
Section~\ref{ind:section} uses this distinction at all scales.
Starting from a common integer level, we assign to each critical
point its own physical radius and its own stopping time.

We seek these branches at all critical points accumulated by the
orbit of the Lebesgue point. If some are missing, first visits
select a critical orbit segment landing in a test disk. An
interior landing would supply a missing branch or give an angular
singularity where the limiting field is regular. For boundary landings, vary the test radii more times than
there are possible starting critical points. Two tests must pick
the same starting point. Keep the landing from the smaller test
and the exclusions from the larger one. A disk between the two
radii now contains that landing with room to spare
(Figure~\ref{fig:radii}).
This gives regular limits at every small scale at each of the
critical points in question. The angular field at a critical value
must then reach one of these scales, a contradiction unless a
regular open set already exists.
Section~\ref{cl:sec} classifies the field and the map by passing
to the double cover branched over its four singularities.

\sub{Passage to parameter space}
Section~\ref{en:parameter} proves the density assertion. If
density fails, we first maximize the number of attracted critical
points in a nonhyperbolic open set. Where the attracting basin
data have locally maximal rank, we choose a map without critical
relations. Keeping these data fixed leaves room for a deformation
transverse to Möbius conjugacy. A holomorphic motion
gives an infinitesimal conjugacy whose Beltrami differential
is supported on the Julia set and is nonzero. To contradict
this, only the open set of regularity and the winding calculation
\eqref{cl:index} are needed. Together they force every critical
value to have finite orbit.

\subsection{Related work}\label{intro:related}
\sub{Density and stability}
Fatou~\cite[p.~73]{Fatou} observed in 1920 that expansion of an
iterate persists under small changes of the coefficients and
asked how generally it occurs. Density leaves room for a large
exceptional set. Rees~\cite[Corollary~1.4]{Rees} found a set of
positive measure in $\Rat_d$ whose maps are ergodic for spherical
area and admit an invariant probability equivalent to area.

For the link between the two conjectures see McMullen~\cite{McF}.
The stability theorems of Mañé, Sad and Sullivan~\cite{MSS} and
Lyubich~\cite{Ly83} give local holomorphic motions of Julia sets on
an open dense subset of $\Rat_d$. McMullen and Sullivan~\cite[\S9]{MS}
deduced density from the line field conjecture by counting the
contributions of Fatou components and Julia set line fields to the
deformation space. The analytic foundation is the work of Ahlfors
and Bers~\cite{AB} on the Beltrami equation. Sullivan~\cite{Sul}
used quasiconformal deformations to rule out wandering domains.

\sub{Critical relations and approximation}
Away from the flexible Lattès locus, Levin, Shen and van
Strien~\cite[Theorem~3.2]{LSvS} obtain a full-rank unfolding of
a suitable choice of critical relations in a stratum of fixed
critical multiplicities. In Section~\ref{en:parameter} we choose
a parameter without critical relations and keep the attracting
basin data fixed.

The examples in \eqref{main:torus} belong to the class introduced by
Lattès~\cite{Lat}. Milnor~\cite{MilL} describes how the lattice and
its symmetries determine the map. Buff and Gauthier~\cite[Corollary~3]{BG}
approximate every flexible Lattès map of degree $d$ by hyperbolic
maps with $2d-2$ distinct attracting cycles. Aspenberg~\cite{Asp}
proved that Misiurewicz maps with Julia set strictly smaller than the
sphere are Lebesgue density points of the hyperbolic locus.

\sub{Line fields in special families}
Positive area already occurs for quadratic Julia sets, by Buff
and Chéritat~\cite{BC}, and for Feigenbaum Julia sets, by Avila
and Lyubich~\cite{AL}. Shen~\cite{Shen} proved the line field
conjecture for real rational maps with all critical points real and
of even local degree. For Cantor Julia sets, Yin and Zhai~\cite{YZ}
excluded invariant line fields, and Peng, Yin and Zhai~\cite{PYZ}
obtained hyperbolic approximation preserving the degree and the
Cantor property.

For polynomial Newton maps, Drach and Schleicher~\cite[Theorem~B]{DS}
gave a criterion for quasiconformal rigidity near the Julia set
that accounts for renormalizations. Roesch, Yin and Zeng~\cite{RYZ}
excluded line fields for non-renormalizable Newton maps. Lim~\cite{Lim}
excluded them for $J$-rotational rational maps of bounded type.

\sub{Returns and rigidity}
Douady and Hubbard~\cite{DH} developed the theory of polynomial-like
maps. McMullen~\cite[Theorem~1.7]{McM} excluded invariant line fields
for robust infinitely renormalizable quadratic polynomials. Kahn and
Lyubich~\cite{KL} estimated moduli under branched pullback.
Avila, Kahn, Lyubich and Shen~\cite{AKLS} proved combinatorial
rigidity for at most finitely renormalizable unicritical polynomials
with all periodic points repelling. Kozlovski and van Strien~\cite{KvS}
proved quasiconformal rigidity for non-renormalizable polynomials.
Kozlovski, Shen and van Strien~\cite{KSSr,KSS} used rigidity to obtain
density of hyperbolicity for real polynomial dynamics on the real line.

\sub{From a measurable field to an open set}
McMullen~\cite[\S\S3.5, 5.6]{McM} used univalent inverse branches
at a point of approximate continuity to obtain a regular limiting
field. Mayer and Rempe~\cite{MR} study rigidity on the conical Julia
set. For a non-renormalizable, dynamically natural complex box
mapping, Clark, Drach, Kozlovski and van Strien~\cite[Theorem~6.1(2)]{CDKvS}
show that an invariant line field on a forward invariant subset
of positive area in the filled Julia set is tangent almost everywhere
on some puzzle piece to a smooth foliation.

McMullen~\cite[Lemma~3.16]{McM} showed that a Julia line field
holomorphic on a nonempty open set forces the torus exception.
Wang~\cite{Wang} classifies rational maps admitting a global
meromorphic invariant line field. Our main task in
Section~\ref{ind:section} is to obtain an open set on the original
sphere without a recurrence assumption. Section~\ref{cl:sec}
derives the torus description from continuity there. For general
background on rational dynamics see Milnor~\cite{Milnor}.

We use classical one-variable complex analysis, including
uniformization of plane domains, the distortion theorems for
univalent functions and Schwarz--Pick. We also use covering space theory, elementary holomorphic
flows and basic real analysis, including the differentiation
theorem and the $L^2$ theory of Fourier transforms and weak
derivatives. Section~\ref{base:sec} supplies the dynamical
preliminaries. Appendix~\ref{app:qc} proves the Beltrami
integration result stated in Section~\ref{qc:section}. No
rigidity theorem for a special family enters the argument.

\section{Dynamics, fields and changes of scale}\label{base:sec}
\running{DYNAMICS AND CHANGES OF SCALE}
\subsection{Conventions}
Let $\Rat_d$ be the space of degree $d\ge2$ rational maps on $\sph$,
with coordinates given by a pair of relatively prime homogeneous
forms of degree $d$ up to common scalar multiplication. Write
$F=F(f)$ for the open set of normality of the iterates,
$J=J(f)=\sph\setminus F$, and $\CC=\Crit(f)$. Denote the local degree
at $z$ by $e_z$. The spherical length element is
$ds_\#=|dz|/(1+|z|^2)$. We denote distance and area in this metric
by $d_\#$ and $dA_\#$, and the norm of a derivative between
spherical charts by $|f^\#|$. A derivative from a plane domain
to the sphere uses Euclidean length in the source. Write $dA$
for plane area and $[z,w]=\sin d_\#(z,w)$ for chordal distance.
A set is null if it has area zero in every local chart.
We write $\D$ for the open unit disk and $\T$ for its boundary.
A line of angle $\theta$ modulo $\pi$ in a conformal coordinate
is represented by $\exp(2i\theta)$. Under a holomorphic change
of coordinate $w=g(z)$ this number is multiplied by
$g'(z)/\ov{g'(z)}$. This is the transformation law for the
coefficient of a Beltrami differential.

For a vector field $X$ and a Beltrami differential $\mu$, the pullbacks
in local coordinates at regular points are
\[
 f^*X=\frac{X\circ f}{f'},\qquad
 f^*\mu=(\mu\circ f)\frac{\ov{f'}}{f'}.
\]
The coefficient of $\dbar X$, where
$\dbar=(\partial_x+i\partial_y)/2$ for $z=x+iy$, transforms as a
Beltrami differential. We call $\mu$ invariant if $f^*\mu=\mu$ almost
everywhere. Holomorphic maps nonconstant on each component take
null sets to null sets and pull them back to null sets, so these
identities can be iterated. Off the discrete critical set one
can use countably many relatively compact coordinate disks
of univalence.

Write $D(z,t)$ for a Euclidean disk, $D_\#(z,t)$ for a spherical
disk, and
\[
             A(x,r)Z=E_x(rZ)
\]
where $E_x$ is a spherical rotation taking $0$ to $x$. We fix its
phase locally near any given limiting center. In these coordinates
$d_\#(x,A(x,r)Z)=\arctan(r|Z|)$. We use either such charts or
similarities in a fixed M\"obius coordinate at a limiting center.
A shrinking physical chart has scale tending to zero in these units.
For the same physical center and matching first derivatives,
the transition between the two choices tends to the identity
with all derivatives on plane compacta.

Constants in $\lesssim$ and $\asymp$ may depend on the
fixed map and the stated uniformity data. We indicate further
dependences when needed. In asymptotic comparisons we write
$u\ll v$ for $u=o(v)$ and $u\gg v$ for $v=o(u)$ with positive units.
A statement on plane compacta means a statement on every fixed
compact subset of $\C$. Throughout, convergence of holomorphic
maps is locally uniform unless otherwise specified. For varying
domains, each fixed compact subset of the stated limit domain
must eventually lie in the domain of definition. In particular,
an inverse chart is used only on the image of that chart.

We shall sometimes compare many sequences of times, centers and
scales in a single argument. For this purpose we may fix a free
ultrafilter $\U$ on the positive integers and take limits along it.
In that convention \emph{eventually} means on a member of $\U$,
and indices such as $0<j\le N$ may vary. Compact selections,
including those phrased as passage to a subsequence, are taken
in this same limit. For example, in a relatively compact family
of holomorphic maps we take its compact-open ultralimit. If an
ordinary assertion fails, we first take a sequence witnessing
failure and then choose the ultrafilter. A claim uniform over a finite
but varying set of choices follows by testing an arbitrary sequence
of choices, since one could otherwise select a violating sequence.
Countably many tests can be imposed to increasing finite depth by
letting the depth at index $n$ be the largest $k\le n$ for which
the first $k$ tests pass, or zero if there is none. We shall not
intersect infinitely many members of the ultrafilter.
The argument involving two successive limits is specified
separately. The conclusions about the original fixed map have
ordinary quantifiers.

\subsection{Basic facts about the dynamics}\label{param:basics}

The sets $F$ and $J$ are completely invariant. For the forward
invariance of $F$, use local coordinates in which $f$ is a power map.
Uniform Cauchy convergence in the spherical metric after composition
with this map gives uniform Cauchy convergence on the image of each
smaller closed disk. The other direction follows by composition.
The set $J$ is nonempty. Otherwise some subsequence of the iterates
would converge uniformly on the sphere. Two sufficiently late maps of
that subsequence would be homotopic by short spherical arcs, contrary
to their different degrees. A nonempty finite completely invariant set
is permuted by $f$, and all its points have local degree $d$. Such
points belong to superattracting cycles. Thus $J$ is infinite. Its
set of accumulation points is nonempty and completely invariant, by
openness and the finiteness of local degree. It too is infinite.
A neighborhood of an isolated point of $J$ disjoint from this latter
set would have all its images disjoint from the set. Montel's theorem
rules this out.

In particular every neighborhood of a Julia point has a forward
iterate meeting any prescribed nonempty open set. The same holds for
$f^m$, since $J(f^m)=J(f)$ by splitting the iterates into residue
classes. The full backward orbit of any point of $J$ is infinite,
since a finite backward orbit would be permuted and totally ramified.
It is dense in $J$, again by Montel's theorem. A repelling periodic
point belongs to $J$, as is seen from the derivatives of the return
iterates at the point. If $F$ is nonempty it is dense, since an open
disk in $J$ would omit $F$ under all iterates.

The restriction of $f$ to a component of $F$ is proper onto the next
component. Indeed the boundary lies in $J$, so compact subsets of the
next component have compact inverse images in the first. The image
is then open and closed in the next component. Each component has the
disk as universal cover, by uniformization. A component containing an
attracting periodic point tends to its cycle, by convergence near the
point and normality on the component. Every attracting cycle has a
critical point in its cycle of immediate basin components. Otherwise
the return map of a component would be an unbranched covering and
therefore a local isometry for the hyperbolic metric, impossible at the
attracting fixed point. In particular there are only finitely many
attracting cycles.

The total critical multiplicity $\sum_{c\in\CC}(e_c-1)$ is
$2d-2$. For instance, use a regular source infinity and a regular
target infinity different from its image. If $f=P/Q$, the
denominator has $d$ simple roots and $P'Q-PQ'$ has degree
$2d-2$ by regularity at infinity. In particular there are at
least two distinct critical points, since $e_c\le d$.

\begin{lemma}
Every open set meeting $J$ meets infinitely many distinct repelling
cycles.\label{base:repelling} These cycles can be chosen to avoid the forward orbits of
any prescribed finite list of points.
\end{lemma}
\begin{proof}
Choose $a$ in the given open set on $J$, avoiding the countable
set of preperiodic points and forward images of critical points.
In a plane coordinate,
take disks about $a$ of radii $r_n\downarrow0$. There are iterates
$T_n$ for which the maximum of
\[
             (r_n-|z-a|)\,|T_n^\#(z)|
\]
in the disk tends to infinity, using Euclidean source length.
Indeed the spherical derivatives are unbounded even on each
concentric half disk by nonnormality. Let $z_n$ be a maximizer
and $t_n=1/|T_n^\#(z_n)|$. On every fixed disk the rescaled maps
$T_n(z_n+t_n Z)$ eventually have spherical derivatives bounded by
two and equal to one at zero. A subsequence converges to a
nonconstant meromorphic map $g$ of the plane to the sphere.

The image of $g$ meets $J$. Otherwise its dilates about a regular
point would omit three fixed points and be normal despite their
unbounded derivatives at the center. As $J$ is perfect and the
critical values of $g$ are countable, some disk of definition of
a regular local inverse of $g$ meets $J$. This disk contains a
point of $f^{-k}(a)$ for some $k\ge0$. The corresponding solution
of $f^kg(Z)=a$ is simple, since $a$ is a regular value of $f^k$. The
equations
\[
                  f^kT_n(z_n+t_nZ)=z_n+t_nZ
\]
have solutions tending to that solution. The multipliers tend
to infinity in modulus, by convergence of derivatives and
$t_n\to0$. These repelling periodic points tend to the nonperiodic
point $a$ and thus lie on infinitely many cycles. A single forward
orbit can meet at most one cycle.
\end{proof}

We call a cycle parabolic if its multiplier is a root of unity.
An iterate fixing one of its points then has derivative one there
and cannot be the identity near that point, by degree.

\begin{lemma}\label{base:periodic}
There are only finitely many attracting or parabolic cycles.
Every parabolic cycle attracts an open set.
\end{lemma}
\begin{proof}
The attracting case was proved above. Take a tangent return at a
parabolic point placed at $0$,
\[
           T(z)=z+a z^{l+1}+O(z^{l+2}),\qquad a\ne0,\quad l\ge1.
\]
On each branch over a far right half-plane in
$w=-1/(la z^l)$, the map has the form
$w\mapsto w+1+O(|w|^{-1/l})$ with derivative
$1+O(|w|^{-1-1/l})$. The branch is preserved, since
$T(z)/z\to1$. Take the component $U$ through this petal of the
union of its iterated inverse images under $T$. The union is
completely invariant and $T:U\to U$ is proper and onto, by
relative closedness of the component and openness of $T$.
The domain is hyperbolic since it omits other periodic cycles.
In the absence of critical points of $T$ in $U$ the map would
be locally isometric for the hyperbolic metric of $U$. Along a
petal orbit the derivatives of the iterates in $w$ coordinates
are bounded by a convergent product, since $\re w$ grows by at
least $1/2$ per step. The density in this coordinate is bounded
above by that of the half-plane, which tends to zero along the
orbit. This contradicts local isometry. A critical orbit of $f$
therefore converges to the cycle. Distinct cycles require distinct
critical orbits.

The local right half-planes exhibited above are open sets of
convergence to the parabolic cycle.
\end{proof}

\subsection{Local limits of an invariant coefficient}

A \emph{Julia field} will mean an invariant Beltrami differential
vanishing almost everywhere on $F$. We allow the zero coefficient.
Dividing a nonzero coefficient by its modulus wherever it is
nonzero preserves invariance, so throughout the proof of rigidity
we may and do take $|\mu|\in\{0,1\}$ almost everywhere.
A field on an open set of the plane or sphere is \emph{regular}
if it is locally the pullback of a unit constant by a conformal
coordinate. We identify fields agreeing almost everywhere.
For a sequence of univalent charts $P_n$ a \emph{regular patch}
means a fixed open disk on which $P_n^*\mu$ converges strongly in
$L^1_{\rm loc}$ to a regular field. The disk may always be
reduced to have one such coordinate.

\begin{lemma}[Transport]\label{base:transport}
Let holomorphic maps $g_n$ converge to a locally univalent
holomorphic map $g$ on an open set $D$, with $g(D)\subset W$.
Suppose $\nu_n$ are
uniformly bounded fields on $W$ converging in $L^1_{\rm loc}$ to
$\nu$. Then $g_n^*\nu_n\to g^*\nu$ in $L^1_{\rm loc}(D)$, with
the pullbacks taken where defined. The assertion persists if $g$
is holomorphic and nonconstant on each component of $D$. The values
assigned at its isolated critical points do not matter.
\end{lemma}
\begin{proof}
Work on a small closed disk of univalence with a margin.
The inverse Jacobians are bounded and the derivative direction
factors converge uniformly. The $L^1$ error from replacing
$\nu_n$ by $\nu$ is therefore small by change of variables.
Approximation of $\nu$ in $L^1$ on a common compact neighborhood
of the images by continuous functions proves the assertion for
the moving arguments. Cover compact sets by finitely many such
disks and remove arbitrarily small neighborhoods of critical
points, using the common bound.
\end{proof}

It follows that a locally univalent limit between charts with
strong limits of the field pulls the target limit back to the
source limit whenever the actual maps in the charts have this
property. This applies to positive iterates and to their inverse
branches, with no restriction on their times. In particular a
holomorphic map preserving a nonzero constant field has real
derivative, and is real-affine on a connected domain. Here and
below this means $z\mapsto az+b$, $a\in\R\setminus\{0\}$,
$b\in\C$, for a nonconstant holomorphic map.

\begin{lemma}[Centers good at every smaller scale]\label{base:good}
Let $P_n$ be univalent charts on a bounded disk or rectangle $D$.
Suppose $P_n^*\mu\to\omega$ in $L^1(D)$, where $|\omega|=1$
and $\omega$ is continuous.
There are numbers
$\epsilon_n\to0$ and sets $B_n\subset D$ with $|B_n|\to0$
such that for $z\in D\setminus B_n$,
\[
 P_n(z)\in J\ \text{is nonperiodic},\qquad
 \frac{1}{\pi r^2}\int_{D(z,r)\cap D}|P_n^*\mu-\omega|\,dA
                             \le\epsilon_n\quad(r>0).
\]
Here $|B_n|$ is Euclidean area. Given $\delta>0$, outside a
further set of area $o(1)$ one has
$|D(z,r)\cap B_n|\le\delta\pi r^2$ for every $r>0$.
\end{lemma}
\begin{proof}
For a nonnegative integrable function on the plane, the set
where some centered disk has average greater than $t$ has
area at most $25\|u\|_1/t$. To see this, cover a compact part
of the set by finitely many such disks, take disjoint disks
greedily in order of decreasing radius and enlarge them fivefold.
Apply the estimate to $|P_n^*\mu-\omega|$ extended by zero, with
$t=\epsilon_n$ tending to zero sufficiently slowly. Points over
$F$ are excluded by sufficiently small disks and periodic
points can be removed as a countable set. Apply the same
estimate to the indicator of the exceptional set.
\end{proof}

We shall also use an elementary approximation by iterates.
Suppose $L_n$ are holomorphic on a domain and satisfy
$L_n=\id+\epsilon_n V+o(\epsilon_n)$ locally uniformly, where
$V$ is holomorphic and $\epsilon_n\to0^+$. Then
$L_n^{\lfloor t/\epsilon_n\rfloor}$ converges to the real
time-$t$ map of $\dot z=V(z)$ for $t\ge0$ on every compact set
whose trajectories stay in the domain through that time. In fact
one step differs from the flow by $o(\epsilon_n)$ on a compact
neighborhood of the trajectories. The Lipschitz bound for one
flow step there is $1+O(\epsilon_n)$ for nearby points, so summing
the errors on a bounded time interval gives $o(1)$ and keeps all
steps in the neighborhood. Cauchy's estimate gives $L_n'=1+O(\epsilon_n)$
there. On smaller disks the local inverses close to the identity
exist by Rouch\'e's theorem and equal $\id-\epsilon_n V+o(\epsilon_n)$.
They give the corresponding negative times.

\subsection{Changing the complex structure}\label{qc:section}
Two constructions will use the Beltrami equation. We straighten a
translation coordinate, and later deform a rational map by a
multiple of its invariant field. We recall the required facts from
Beltrami theory \cite{AB}. A normalization prescribes the images of
an ordered triple of distinct points, with the three images distinct.
Here $W^{1,2}_{\rm loc}$ means local square integrability of a
function and its first distributional derivatives.

\begin{proposition}\label{qc:integration}
A measurable Beltrami coefficient $\beta$ on the sphere with
$\|\beta\|_\infty\le k<1$ admits a unique normalized
orientation-preserving homeomorphic solution $H$ of
\[
                H_{\bar z}=\beta H_z
\]
in $W^{1,2}_{\rm loc}$ in conformal charts.
If $g$ is continuous, of class $W^{1,2}_{\rm loc}$ and satisfies
the same equation in an open set, then $gH^{-1}$ is holomorphic
on the corresponding image.
Fix the normalization and a common bound $k<1$. The normalized
solutions and their inverses form relatively compact families
for uniform convergence on the sphere, with every limit a
homeomorphism. If $\|\beta_j\|_\infty\le k$ and
$\beta_j\to\beta_0$ in spherical measure, then the solutions
with this normalization and their inverses converge uniformly
to the solution for $\beta_0$ and its inverse, respectively.
\end{proposition}

For smooth data the equation reduces to a contraction in $L^2$
via the Cauchy transform. A uniform Dirichlet integral for both
the solution and its inverse gives compactness. Smooth approximation
also proves the assertion about $gH^{-1}$, by bounding the
$\dbar$ derivative after a smooth change of variable.
See Appendix~\ref{app:integration} for the proof.

Two maps with the same coefficient are understood to satisfy
the same equation almost everywhere, without division by a
weak derivative. For a holomorphic local coordinate $Y$,
the map $H Y$ solves the equation with coefficient $Y^*\beta$
by smooth change of variables.

In particular, if $\beta$ is $f$-invariant, $HfH^{-1}$ is rational
of the same degree. Apply the transition assertion to $Hf$ away
from the critical points and then use removability. If $\beta$ is
periodic in the plane and $H$ fixes infinity, translation by
any nonzero period is conjugated to a translation, since the conjugate is
conformal and has no finite fixed point.

\section{Geometry and Green functions of the pullbacks}\label{en:geometry}
\running{PULLBACK GEOMETRY}

We will use a decreasing family of open sets obtained by taking
full inverse images. This gives exact maps between successive
levels even when the Julia set is the whole sphere. We will need
geometric estimates both on these open sets and on components of
pullbacks of small spherical disks.

\subsection{Uniform geometry}
In the charts $A(z,r)$ of Section~\ref{base:sec} the length
element is $r|dZ|/(1+r^2|Z|^2)$. We keep the same rotation when
comparing charts at the same point.

\begin{lemma}[Distortion in spherical coordinates]\label{geom:distortion}
Consider univalent maps $\phi$ from a disk into the sphere, each
omitting a pair with a uniform positive separation. For every
compact subdisk $K$, the ratios $|\phi^\#(z)|/|\phi^\#(w)|$,
$z,w\in K$, are uniformly bounded and tend uniformly to one as
$|z-w|\to0$. For $z\in K$ and every sufficiently small $r>0$,
\[
 D_\#(\phi z,c r|\phi^\#(z)|)
 \ \subset\ \phi D(z,r)\
 \subset\ D_\#(\phi z,C r|\phi^\#(z)|)
\]
with constants independent of the map and $z$.
\end{lemma}
\begin{proof}
It suffices to work on disks compactly contained in the source.
Move the omitted point farther from the image of the center to
infinity by a spherical rotation. The value at the center and the
other omitted value are bounded. The quarter theorem bounds the
derivative at the center from above, so ordinary distortion gives
normality. Undo the rotations, taking a convergent subsequence. A nonconstant limit is univalent by
Hurwitz's theorem, so the assertions follow in finite charts on a
slightly larger compact subdisk by ordinary distortion and the
quarter theorem. If the limit is constant the images of the larger
subdisk eventually lie in a single bounded chart, where the same
argument applies. The uniform ratio assertion follows also in the
constant case by normalizing the values and first derivatives in
this chart and using compactness of normalized univalent maps.
\end{proof}

\subsection{The covering radius}

On a hyperbolic open set $U\subset\sph$ we use the complete conformal
metric of curvature $-1$, component by component. Denote its density
relative to $ds_\#$ by $\lambda_U$ and its distance by $D_U$, with
distance $+\infty$ between components. Put
\[
 \delta_U(x)=d_\#(x,U^c),\qquad
 R_U(x)=2/\lambda_U(x)=|\pi^\#(0)|,
\]
where $\pi:\D\to U$ is a universal covering of the component of $x$
with $\pi(0)=x$. We set $R_U=0$ off $U$. In a plane coordinate a
density used with the Euclidean Laplacian is relative to Euclidean
length. In particular, $R_U(x)$ is the supremum of the derivative
norms at zero of holomorphic maps $\D\to U$ taking zero to $x$,
by lifting to the universal cover and applying Schwarz's lemma.
For a holomorphic map $p:U\to V$ this gives
\begin{equation}\label{geom:SP}
       |p^\#(x)| R_U(x)\le R_V(px).
\end{equation}
Equality holds for a covering map. This formula explains the
normalization of the radius.

A family of open sets will be called \emph{uniformly thick} if their
complements contain triples of points with a common positive lower
bound on pairwise distances and
\begin{equation}\label{en:thickness}
             \delta_U(x)\asymp R_U(x),\qquad x\in U,
\end{equation}
with uniform constants. A family of compact sets $E$ is
\emph{uniformly perfect} if there are constants $\theta>0$ and
$r_0>0$ such that for $a\in E$, $0<r<r_0$, some $b\in E$ satisfies
$\theta r\le d_\#(a,b)\le r$.

\begin{lemma}\label{en:thick}
Under the condition on triples, \eqref{en:thickness} is equivalent to
uniform perfectness of the complements. It is preserved under taking
components and finite intersections, with constants independent of
the number of sets. In a uniformly thick family the following
estimates hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $x,y$ in the same component,
\[
 D_U(x,y)\gtrsim
 \log\left(1+\frac{d_\#(x,y)}
                    {\min(\delta_U(x),\delta_U(y))}\right).
\]
In particular, $R_U$ is comparable at points a bounded hyperbolic
distance apart.
\item A ball $D_\#(x,\kappa R_U(x))$ has hyperbolic diameter
$O(\kappa)$ for sufficiently small $\kappa$. Every normalized cover
$\pi$ is univalent on a fixed disk about zero. For a sufficiently
small fixed hyperbolic radius, balls of that radius have a common
positive lower bound on their hyperbolic areas.
\end{enumerate}
\end{lemma}

\par\noindent\textit{Proof outline.}\enspace At the scale of the nearest boundary point, uniform perfectness
supplies a separated triple outside the domain. Montel's theorem then
bounds the covering radius in these units. In the reverse direction,
a long round annulus would violate the bound at its middle circle.
Integration of the metric gives the distance estimates. See Appendix~\ref{extra:en:thick} for the details.\par

\subsection{Filling small continua}

For a compact connected set $E$ of spherical diameter less than
$\pi/10$, let $\widehat E$ be its union with the small complementary
components. More precisely, the omitted component is the unique
one of diameter at least $\pi/3$. Indeed $E$ lies in a ball
of radius $\pi/10$, whose exterior lies in one complementary
component. All others are contained in the ball.
The set $\widehat E$ is compact and connected,
$\partial\widehat E\subset E$, and
$\diam_\#\widehat E\le2\diam_\# E$, by taking balls about points
of $E$. It lies in every Jordan disk containing $E$ whose
complement has diameter at least $\pi/3$. Each component of
$\operatorname{int}\widehat E$ is simply connected by the
connected complement criterion. In fact the complement of this
interior is the closure of the omitted component, and each
other interior component has boundary in that closure.

\begin{lemma}\label{en:fill}
For each fixed $f$ there is a $\nu_f>0$ such that
\[
           f(\widehat E)\subset\widehat{f(E)}
                         \qquad(\diam_\# E<\nu_f).
\]
Thus for a finite segment on which the images of $E$ have
diameter below $\nu_f$ the inclusion holds at every time, with
the same threshold regardless of the length.
\end{lemma}
\begin{proof}
Choose $\nu_f$ so small that $f(\widehat E)$ has diameter less
than $\pi/10$. Since $f$ is open,
$\partial f(\widehat E)\subset f(\partial\widehat E)\subset f(E)$.
The intersection of $f(\widehat E)$ with the large component of
$\sph\setminus f(E)$ is relatively open and closed, and cannot
be the whole component by diameter. It is empty.
\end{proof}

\begin{lemma}\label{en:pullthick}
Let $V$ be a member of a uniformly thick family or a simply
connected domain, and $W$ a component of $f^{-k}V$, $k\ge0$.
Suppose that every $f^j W$, $0\le j\le k$, omits three uniformly
separated points. In the simply connected case assume this for the
target component as well. Then all such $W$ are uniformly thick,
with constants independent of $k$ and $V$.
\end{lemma}

\begin{proof}
Each map $f^j$ takes $W$ properly onto a component of
$f^{-(k-j)}V$. Indeed, components are relatively closed, inverse
images of compact sets in the full preimage are compact, and the
image of a proper nonconstant holomorphic map is open and closed
in the target. A simply connected target omitting a separated
triple is uniformly thick. To see this, take its Riemann map with
center at a given point. By normality a fixed smaller disk has
image in a small spherical coordinate ball about that point.
Koebe's quarter theorem there gives \eqref{en:thickness}.

Let $\pi:\D\to W$ be a universal covering with $\pi(0)=x$.
Choose $0<2\nu<\nu_f$ as in Lemma~\ref{en:fill}. For a uniform
$r>0$ each $f^j\pi(\ov{r\D})$ lies in $D_\#(f^jx,\nu)$ by
normality. Decrease $r$ so that the last image also lies in
$D_\#(f^kx,\delta_V(f^kx)/2)$ by Schwarz--Pick and
Lemma~\ref{en:thick}.

Put $E=\pi(\ov{r\D})$. Then $f^k(\widehat E)$ lies in this last
disk by Lemma~\ref{en:fill}. Thus $\widehat E\subset W$ by
connectedness. Every loop in $\pi(r\D)$ lies in a simply connected
component of $\operatorname{int}\widehat E$, so contracts in $W$.
Lifting a path between any two putative preimages in $r\D$
proves univalence there.
Apply the quarter theorem once more to obtain $R_W(x)\lesssim
\delta_W(x)$.
\end{proof}

\subsection{A single system of levels}

The complement chosen below need not contain any critical value.
We will use two disjoint choices in order to compare successive
integer levels even on orbits that approach one of the complements.

\begin{lemma}\label{en:repellers}
Let $K\subsetneq J$ be a possibly empty compact set with $fK\subset K$,
and let $E\subset\sph$ be finite. There is a nonempty uniformly
perfect compact set $H\subsetneq J$ of zero length such that $fH=H$,
$H\cap K=\varnothing$ and $H$ misses every forward orbit starting
in $E$, including the initial point.
\end{lemma}
\par\noindent\textit{Proof outline.}\enspace Take two disjoint inverse branches of a common iterate near a repelling
cycle. Both contractions can be made smaller than $1/4$, so the
sum of diameters at depth $j$ is $O(2^{-j})$. Distortion keeps the
child-to-parent diameter ratios bounded below. Take the finite union
of forward images of the resulting Cantor set. To exclude an entire
forward orbit, it suffices to miss one limit of a subsequence at times tending to infinity. See Appendix~\ref{extra:en:repellers} for the details.\par

\begin{proposition}\label{en:layers}
For a nonempty $H$ as above and $n\ge0$ put
\begin{equation}\label{en:level-def}
          V_n=V_n^H=\sph\setminus f^{-n}H,\qquad r_n(z)=R_{V_n}(z).
\end{equation}
These open sets are uniformly thick, have full spherical area
and satisfy $V_{n+1}=f^{-1}V_n\subset V_n$. The functions $r_n$
are nonincreasing and tend to zero uniformly on $J$.
For some $a_*>0$ and every $z\in V_n$, the closed coordinate disk
$A(z,r_n(z))\ov D(0,4a_*)$ lies in $V_n$, with $r_n$ comparable
to its value at $z$ throughout the disk.
For $p\in\CC\cap J$ of local degree $e$ whose forward orbit
misses $H$,
\begin{equation}\label{en:level-critical}
                      r_{n+1}(p)^e\asymp r_n(fp).
\end{equation}
\end{proposition}

\begin{proof}
The relations between open sets follow from forward invariance.
Lemma~\ref{en:thick} applies at level zero and
Lemma~\ref{en:pullthick} at all levels, since all intermediate images
omit $H$. The preimages of $H$ have area zero by local inversion.
Their increasing union is dense in $J$, by Montel's theorem.
Compactness then gives uniform decay of the boundary distances
and hence of $r_n$ on $J$. The disk assertion follows from
\eqref{en:thickness} and the Lipschitz bound for the distance
to the complement.

The distance from $p$ to $f^{-(n+1)}H$, raised to the power $e$,
is comparable to the distance from $fp$ to $f^{-n}H$. For large
$n$ this follows by taking the forward image of a nearest point
and, in the other direction, lifting a nearest point by the local
power map. The distances are positive, so finitely many initial
levels only change the constants. Apply \eqref{en:thickness} to
finish the proof.
\end{proof}

For a target at level $b$ we will use $U_i=V_{b+i}$.
A bound using $r_{b+m_c}(c)$ from time $m_c$ onwards
remains valid after shifting the base level by $j$, with remaining
time $(m_c-j)_+$. The reason is the elementary identity
\[
        b+j+(m_c-j)_+=b+\max\{j,m_c\}.
\]
When $j>m_c$ the original unit is at least the covering radius
at the new base level. We will keep that original unit.

\subsection{Green functions}

When it exists, $G_U(x,\cdot)$ denotes the minimal positive Green
function of a hyperbolic domain $U$, with logarithmic part
$-\log|z|$ in a local coordinate $z$ vanishing at $x$. We use
$-\Delta_\# G_U(x,\cdot)=2\pi\delta_x$ in $U$, with
$\Delta=\partial_x^2+\partial_y^2$ in plane coordinates.
Write $\pi:\D\to U$ for a universal covering and put
\[
 g(a,v)=\log\left|\frac{1-\ov a v}{v-a}\right|,\qquad
 G_U(x,\pi v)=\sum_{a\in\pi^{-1}(x)}g(a,v).
\]
Suppose there is a nonnegative harmonic function on $U\setminus
\{x\}$ with the prescribed logarithmic part. Its lift dominates
every finite subsum. Indeed the difference has removable
singularities at the selected lifts and positive poles at the other
lifts. Each finite subsum tends uniformly to zero at the unit
circle, so comparison on disks of radius tending to one proves the
assertion. Thus the positive series converges locally uniformly
off the lifts by Harnack's inequality. Near one lift first subtract
its own term and apply the same argument to the remainder.
The sum descends by invariance under deck transformations.
Writing the lifts as an orbit of the deck group and replacing each
group element by its inverse gives symmetry. The comparison also
proves minimality and monotonicity under inclusion. This construction
applies in particular to any domain contained in a spherical disk
of radius less than $\pi/2$, by comparison with the disk kernel.
For an increasing exhaustion the kernels converge to the kernel
of the union whenever the latter exists. Indeed, by monotonicity
and Harnack's theorem the limit is a positive harmonic function
away from the pole with the same logarithmic part, so minimality
gives equality. We set the kernel equal to zero between components
and off the open set.

\begin{lemma}\label{en:green}
The following estimates hold uniformly in a uniformly thick family.
Write $r=\delta_U(x)$. For some $a>0$ and for each $\tau>0$,
\begin{align}
 \log\frac{cr}{d_\#(x,y)}\le G_U(x,y)
       &\le\log\frac{Cr}{d_\#(x,y)}
           &&(0<d_\#(x,y)<ar),\label{en:green-local}\\
 G_U(x,y)&\le C_\tau
           &&(d_\#(x,y)\ge\tau r).\label{en:green-far}
\end{align}
The Green function has zero limit at each boundary point. For
each $\chi>0$ there exists $C_\chi$ such that
\begin{equation}\label{en:green-decay}
              G_U(x,y)>\chi\quad\Longrightarrow\quad
             d_\#(x,y)\le C_\chi\min\{\delta_U(x),\delta_U(y)\}.
\end{equation}
\end{lemma}

For the upper bound in \eqref{en:green-local}, distribute a unit
mass on the complement at scale $r$ near $x$. Uniform perfectness
gives a power bound for its mass on smaller disks. Subtracting its
logarithmic potential from the potential with pole $x$ gives,
after a bounded additive correction, a positive majorant of the
Green function. The same construction at each small boundary scale
gives a fixed factor of decay on passing from a ball to the ball
of one twelfth its radius, provided the larger ball misses the
pole. See Appendix~\ref{app:potential} for the estimates.

\subsection{Rescaling the domains}

\begin{lemma}[Pointed limits]\label{en:kernel}
Let $U_n$ be uniformly thick, $x_n\in U_n$ and
$s_n\asymp R_{U_n}(x_n)$ with $s_n\to0$.
Set $A_n=A(x_n,s_n)$. Pass to a subsequence on which the closed
sets $A_n^{-1}(U_n^c)$ converge in the spherical Hausdorff metric.
Let $O$ be the component containing zero of the complement of
the limit set in $\C$. Then $O$ is a hyperbolic plane domain.
On compact subsets of $O$,
\[
   \frac{\delta_{U_n}(A_n z)}{s_n}\to\dist(z,\partial O),\qquad
   \frac{R_{U_n}(A_n z)}{s_n}\to R_O(z),
\]
where the limiting quantities use Euclidean length. In particular
$R_O\asymp\dist(\cdot,\partial O)$ with uniform constants.
\end{lemma}

\begin{proof}
The scaled complements stay away from zero and contain a bounded
separated triple by Lemma~\ref{en:thick} and its proof. Their
limit contains infinity, since the original complements contain
uniformly separated points. The distance convergence follows from
Hausdorff convergence and the convergence of the rescaled metric
on bounded sets. Nearest complementary points to points in a fixed
bounded set can be sought in a common bounded set.

Every normalized cover of $O$ restricted to $r\D$, $r<1$, has its
image eventually inside $A_n^{-1}U_n$. Schwarz--Pick followed by
$r\uparrow1$ gives the lower bound for the limiting covering
radius. Conversely, take covers of the scaled domains at points
$z_n\to z\in O$. They form a normal family by the omitted triples,
and their values on compact subdisks remain bounded by
Lemma~\ref{en:thick}(i). The lower bound on the derivative from
inscribed disks gives a nonconstant limit. By Hurwitz's theorem
it omits the limiting complement, and hence maps into $O$.
Schwarz--Pick gives the upper bound. The lower bound for moving
centers follows by translating the restricted cover by $z_n-z$.

\end{proof}

\section{Extension through a disk of bounded total branching}
\running{EXTENSION AND BRANCHING}
\label{en:continuation}

For a proper map the loss of hyperbolic derivative at a regular
point can be estimated by the Green functions of the critical
points. We need both a quadratic bound for small losses and a
linear bound that controls the image of a limiting disk map.
The constants below are independent of connectivity.

\subsection{Weighted ramification}
Let $p:V\to W$ be proper and holomorphic between domains in
$\sph$ whose boundaries are nonempty finite unions of pairwise
disjoint analytic Jordan curves. We take $p$ holomorphic across
the boundary with no critical points there. Set
\[
 B(p,x)=\sum_{z\in V}(\deg_z p-1)G_V(x,z).
\]
This and all similar sums are over the critical points only.
Each domain here is thick by Lemma~\ref{en:thick}, since its
complement is uniformly perfect at small scales along the
finitely many analytic boundary curves and in the exterior.
In particular the Green functions tend to zero at
the boundary by Lemma~\ref{en:green}. If $q:W\to Y$ has the
same properties, then
\begin{equation}\label{en:addbranch}
 B(qp,x)=B(p,x)+B(q,px).
\end{equation}
Indeed $G_W(p\,\cdot\,,a)$ is the sum of the Green functions of the
points in $p^{-1}(a)$ with their local multiplicities. This follows by
comparison of boundary values and logarithmic singularities. Now use
$\deg_z(qp)-1=(\deg_z p-1)+\deg_z p(\deg_{pz}q-1)$.

The hyperbolic derivative gives two useful estimates. We use
\[
       H_p(z)=-\log\frac{|p^\#(z)|R_V(z)}{R_W(pz)},\qquad
       n_a=\deg_a p-1 .
\]

\begin{lemma}\label{loss:one}
For the proper maps just described one has
\begin{equation}\label{loss:basic}
  0\le H_p(z)\le\log\cosh B(p,z)
      \le\min\left\{B(p,z),\frac{k}{2}
                     \sum_{a\in V}n_a G_V(z,a)^2\right\},
              \qquad k=\sum_{a\in V} n_a .
\end{equation}
\end{lemma}

\begin{proof}
Use local Euclidean coordinates for the densities and write
$\Phi(t)=1-\exp(-2t)$. By Schwarz--Pick $H_p\ge0$.
Its boundary limit is zero. Indeed $pz$ leaves compact subsets
of $W$ by properness. For a fixed $r<1$, a universal cover of
$W$ centered at $pz$ maps $r\D$ off all critical values of $p$
eventually. Otherwise $pz$ would stay at bounded hyperbolic
distance from their finite set. Such a neighborhood is relatively
compact by lifting paths from the finitely many values. The
restricted cover thus lifts through $z$ by the covering property
off the critical values. Comparing derivatives at zero gives
$rR_W(pz)\le |p^\#(z)|R_V(z)$. Let $r\uparrow1$.
In a regular chart $H_p=\log\lambda_V-\log(\lambda_W\circ p)
-\log |p'|$. Applying $\Delta\log\lambda=\lambda^2$ gives
\begin{equation}\label{loss:curvature}
                      \Delta H_p=\lambda_V^2\Phi(H_p).
\end{equation}

Put $B=B(p,\cdot)$. If $k>0$ we have
$|\nabla B|\le\lambda_V\sinh B$ off the poles. In fact lift
$B$ to the disk by a universal covering, obtaining $u$. For a
local harmonic conjugate $\widetilde u$, the function
$\exp(-u-i\widetilde u)$ is a single-valued holomorphic disk map.
The lifted poles give zeros of integer orders $n_a$ and the
periods of the conjugate are multiples of $2\pi$. Schwarz--Pick
for this disk map $g$ reads
\[
      \frac{2|g'|}{1-|g|^2}
      =\frac{|\nabla u|}{\sinh u}\le\lambda_{\D}.
\]
Descending by the covering isometry gives the asserted inequality,
which is automatic for $B=0$.
Hence $L=\log\cosh B$ satisfies
\[
             \Delta L=\frac{|\nabla B|^2}{\cosh^2 B}
            \le\lambda_V^2\tanh^2 B=\lambda_V^2\Phi(L).
\]
The difference $H_p-L$ extends smoothly across each critical
point $a$. Both terms have singular part $-n_a\log|z-a|$,
as seen for $L$ from $L=B-\log 2+\log(1+e^{-2B})$.
On the set where the difference is positive it is subharmonic
by \eqref{loss:curvature} and monotonicity of $\Phi$. Its boundary
limit is zero, so it is nonpositive. Finally use
$\log\cosh t\le\min(t,t^2/2)$ for $t\ge0$ and Cauchy--Schwarz.
\end{proof}

\begin{lemma}\label{en:diskarea}
Suppose $p:V\to\D$ is as above, $p(x)=0$ and $B(p,x)\le M$.
Let $\pi:\D\to V$ be a universal covering with $\pi(0)=x$ and put
$L=p\pi$. Then
\begin{equation}\label{en:diskweight}
  \frac1{2\pi}\int_0^{2\pi}
    \log\frac{1-|L(r e^{it})|^2}{1-r^2}\,dt\le M
                   \qquad (0<r<1).
\end{equation}
If a sequence of such $L$ converges locally uniformly to a
univalent map $L_0$, then $L_0$ is a rotation.
\end{lemma}
\begin{proof}
By Schwarz's lemma, the covering isometry and
Lemma~\ref{loss:one},
\[
       0\le\log\frac{1-|L(z)|^2}{1-|z|^2}
                \le\log|L'(z)|+B(p,\pi z).
\]
Indeed the middle expression equals $\log|L'|+H_p\circ\pi$
away from the critical points. The right side is harmonic on the
disk. Its logarithmic
singularities cancel, and its value at zero is at most $M$.
Averaging gives \eqref{en:diskweight}, which passes to the limit
on every circle. In particular, for each $0<a<1$ the fraction of a
circle $|z|=r$ on which $|L_0|\le a$ is bounded for $r>a$ by
\[
                 M\left(\log\frac{1-a^2}{1-r^2}\right)^{-1}
                 \longrightarrow 0\qquad(r\uparrow1).
\]

Thus the mean of $|L_0|^2$ tends to one. If $L_0(z)=
\sum_{k\ge1}a_k z^k$ is univalent, integration on circles and
the area formula give
\[
               1=\sum_{k\ge1}|a_k|^2
                 \le\sum_{k\ge1}k|a_k|^2
                 =\Area(L_0(\D))/\pi\le1.
\]
Consequently $|a_1|=1$ and all higher coefficients vanish.
\end{proof}

\subsection{A sum of Green functions with one pole}

\begin{lemma}\label{en:flux}
Let $V_i$ be a finite family of domains containing a common point
$c$, and $y_i\in V_i$. Suppose there are locally univalent holomorphic maps
$\varphi_i:\D\to\sph\setminus\{c\}$ of total multiplicity at most
$M$, meaning $\sum_i\#\varphi_i^{-1}(z)\le M$ for every $z$,
and constants $0<\rho,r<1$ such that
\[
      y_i\in\varphi_i(r\D),\qquad
      \varphi_i(\rho\D)\cap\bigcup_j V_j=\varnothing .
\]
Then
\[
                       \sum_i G_{V_i}(c,y_i)\le C_{r,\rho}M .
\]
\end{lemma}

\par\noindent\textit{Proof outline.}\enspace Exhaust the union by domains containing $c$. Each Green function in
this exhaustion has a boundary charge of mass one. After pullback,
Jensen's formula bounds each contribution by the pulled-back mass,
since the inner disk misses the union. The total mass is at most $M$. See Appendix~\ref{extra:en:flux} for the details.\par

\subsection{Extension of an isolated identity return}
\label{en:isolated-return}
Call a disk \emph{isolated up to time $h$} if its images of
orders $0,\ldots,h-1$ are pairwise disjoint.

\begin{lemma}\label{en:isolated}
Let $f$ be fixed. In shrinking charts $A=A(y,s)$ suppose
$M_h=A^{-1}f^h A\to\id$ on a fixed neighborhood of zero, where
$h\ge1$ may depend on the index. Suppose also that $A(\Delta)$
is isolated up to time $h$ for a fixed disk $\Delta$ about
zero. Then $M_h\to\id$ on plane compacta.
\end{lemma}

For the exclusion of independent translations we need this assertion
in two successive limits. More precisely, fix free ultrafilters
on two copies of the positive integers. The inner index is $n$,
the outer index is $l$. A property holds \emph{jointly} if for a
large set of $l$ it holds on a large set of $n$ for that $l$.
Here large means membership in the corresponding ultrafilter.
An inner limit of zero for a large set of $l$ is stronger than
a joint limit of zero. The distinction will matter in the proof.

\begin{lemma}\label{base:joint}
In Lemma~\ref{en:isolated} allow the map to be $f_l$, fixed in
the inner limit, of bounded degree at least two, with two critical
points a uniformly positive spherical distance apart. Assume
$h\to\infty$ in the inner limit for a large set of $l$. The
disjointness and convergence to the identity need hold only
jointly. Then the conclusion holds jointly. It is enough to
start with a univalent physical chart $P$ on a fixed disk, with
\[
              f_l^h P=P M,\qquad M\longrightarrow\id
\]
there and the stated disjointness on a subdisk about zero.
The conclusion holds in $A(P(0),|P^\#(0)|)$, and the scales
tend to zero in the inner limit for a large set of outer
indices. In particular, if the starting
charts are similarities $P(z)=p+s_0z$ in an affine coordinate
with one of the two critical points at infinity, the plane
conclusion holds also in those charts.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{en:isolated} and~\ref{base:joint}]
In the proof write $f$ for the current map. For the fixed-map
assertion use the ordinary single limit. If $h$ stays bounded
in that assertion then all prefix images of any fixed compact set
shrink by boundedness of the derivatives of bounded iterates.
In fact the conclusion in this case follows immediately by Taylor
expansion. We can assume the indicated divergence of $h$.
All compact selections in the two-index argument, except those
explicitly described as inner, are joint. In particular every
fixed open condition obtained by compact convergence holds
for a large set of inner indices at each outer index in a
large set. We use no arbitrary diagonal sequence.

\sub{Physical size of the images}
Reduce the original disk to $D(0,r)$ so that the disjointness
holds, $M$ is univalent on $D(0,3r/4)$ and $|M(z)-z|<r/16$
there. Set $H_i=f^iP$. The maps $H_i$, $0\le i<h$, are
univalent on that smaller disk and omit all the critical points
of $f$, since $f^h P$ is univalent. Thus we have the uniform
distortion of Lemma~\ref{geom:distortion}.

We claim that
\[
             \max_{0\le i<h}\diam_\# H_i D(0,r/2)\to0
             \quad\text{in the inner limit}.
\]
Indeed, fix an outer index for which the three tests above
hold simultaneously at large inner indices. Put $W_i=H_iD(0,r/2)$.
Then $W_i$ misses
$f^j W_i$ for $0<j<h$, by reducing the time $i+j$ modulo $h$
and using $M D(0,r/2)\subset D(0,r)$. If the claim fails,
some $H_i$ have a nonconstant univalent inner limit $H$ on
$D(0,3r/4)$ by the two omitted critical points. The fixed open
set $W=H D(0,r/4)$ lies in $W_i$ eventually and contains both
$H_i(0)$ and $H_i M(0)$, by local inversion and the error bound.
Thus $f^h W$ meets $W$. Fix one such inner index and its time
$h_0$. At a later index with $h>h_0$ this contradicts
$W\subset W_i$ and $W_i\cap f^{h_0}W_i=\varnothing$.

In particular $s=|P^\#(0)|$ tends to zero in the inner limit.
Pass to $A=A(y,s)$ with $y=P(0)$. By distortion the maps
$A^{-1}P$ have a nondegenerate limit on a fixed smaller disk.
In the $A$ coordinates the identity and isolation hypotheses
therefore hold after another fixed restriction, as does the
inner shrinkage of the prefix images. From now on put
$H_i=f^i A$ and $M_i=A^{-1}H_i$.

\sub{Changing the initial point}
Choose $0\le t<h$ minimizing
$\beta_i=|H_i^\#(0)|$, the derivative from the Euclidean coordinate
to the sphere. Thus $\beta_t\le s$. Let
$A'=A(f^t y,\beta_t)$ and $B=(A')^{-1}H_t$.
Passing to a subsequence, $B$ has a univalent limit on a small
fixed disk, fixing zero with derivative of modulus one. This follows
from $\beta_t\to0$ and the preceding distortion bounds.
On a fixed smaller disk,
\[
                (A')^{-1}f^h A'=B M_h B^{-1}\to\id .
\]
Choose the disk small enough that both $B^{-1}$ and $M_h B^{-1}$
map it into the common disjointness disk. There the new prefixes are
\[
 f^i A'=\begin{cases}
 H_{t+i}B^{-1},&t+i<h,\\
 H_{t+i-h} M_h B^{-1},&t+i\ge h.
 \end{cases}
\]
Their images are pairwise disjoint for $0\le i<h$. Their derivatives
at zero have modulus at least $(1-o(1))\beta_t$, uniformly in $i$,
by minimality and the derivative ratio observation at $0,M_h(0)$.

If the new identity extends to the plane, so does the old one.
For $t>0$ the map $C=A^{-1}f^{h-t} A'$ is $M_h B^{-1}$ near zero.
Under the asserted extension all proper prefixes $f^i A'$ are
eventually univalent on each compact disk and omit the two
separated critical points. Thus $C$ has a nondegenerate
affine limit on the plane, after passage to a subsequence.
Indeed $C(0)=O(1)$ and $|C'(0)|\to1$ by the local formula.
The spherical derivative of $f^{h-t}A'$ at zero is therefore
$s|C'(0)|/(1+s^2|C(0)|^2)=O(s)$. On every fixed disk,
Lemma~\ref{geom:distortion} on a larger disk places the entire
image in an $O(s)$ spherical neighborhood of $y$. Hence $C$ is
eventually finite and bounded there. Its limit is entire,
univalent and thus affine. Local inversion in
$M_h C=C((A')^{-1}f^h A')$ gives the assertion. For $t=0$ the
change of charts has the same conclusion directly.
Hence we may work in the new chart, dropping primes, and assume
\begin{equation}\label{iso:min-scale}
       |H_i^\#(0)|\ge s/2,\qquad
    H_i(\Delta)\ \text{pairwise disjoint}\quad(0\le i<h),
\end{equation}
where $\Delta$ is a fixed disk about zero. We take its closure
inside the disk of convergence of $M_h$ to the identity, so
$f^h A$ is univalent there eventually. The images $H_i(\Delta)$
still shrink in the inner limit.

\sub{One small disk of obstacles}
Fix $w\in\C$. We show convergence to the identity in a neighborhood
of the segment $[0,w]$. For a compact subdisk $\Delta_1\Subset\Delta$
about zero, consider the indices $j<h$ for which
$M_j(\overline{\Delta_1})$ meets the closed unit neighborhood of
this segment. There are only boundedly many such indices.
Indeed each $H_j(\Delta)$ then contains a spherical ball of radius
at least $c_1s$ centered at distance at most $C_ws$ from $y$,
by \eqref{iso:min-scale} and distortion. These balls are disjoint.
Moreover $|H_j^\#(0)|\le C'_w s$ for these indices. If $j>0$,
the larger ball furnished by distortion with radius
$c_2|H_j^\#(0)|$ has to omit $y\in H_0(\Delta)$, and $j=0$ is
immediate.

We may label these finitely many indices and take a subsequence on
which their number is fixed and their maps $M_j$ converge to
nondegenerate univalent functions on $\Delta_1$.
Select a small closed round disk $B_0$ in $\Delta_1$ away from zero
and disjoint from the inverse images of $[0,w]$ under this finite
list of limits. This is possible since each inverse image is closed
relative to $\Delta_1$ and has empty interior. A slightly larger
closed disk has the same property. Since $M_h\to\id$ on $\Delta_1$,
there is a fixed neighborhood of the segment that misses
$M_j(B_0)$ and $M_j M_h(B_0)$ simultaneously for all $j<h$.
Choose there an analytic Jordan disk $D$ containing $[0,w]$
such that $\partial A(D)$ avoids all the critical values of
$f^i$, $1\le i\le h$. We can keep $D$ fixed on the subsequence.
Take the image of a concentric subdisk under a Riemann map
onto a thin open convex neighborhood of the segment,
choosing the radius close to one outside a countable exceptional set.
Write $D_*=A(D)$. For each fixed outer index choose a finite
union $S$ of periodic orbits containing at least three points
and disjoint from the inner limit of $y$, by
Lemma~\ref{base:repelling}. Thus $D_*$ misses $S$ in the inner
limit.

Set $K_j=H_j(B_0)$, $0\le j<h$. These disjoint closed disks satisfy
\begin{equation}\label{iso:obstacles}
               f^i K_j\cap D_*=\varnothing
                           \qquad(0\le i\le h,\ 0\le j<h).
\end{equation}
Indeed upon crossing time $h$ one inserts just one $M_h$
in the parameter. This is the reason for retaining the two
families in the preceding choice of $D$.

\sub{Summing the branching over one period}
Let $x_i=f^{h-i}y$ and let $V_i$ be the component of $f^{-i}D_*$
through $x_i$, for $0\le i\le h$. They exist since $M_h(0)\to0\in D$,
and all omit $S$ by forward invariance. Each $V_i$ has boundary a
finite union of disjoint analytic Jordan curves, since the full
preimage of $\partial D_*$ is an unbranched finite cover of it.
The maps $f\colon V_i\to V_{i-1}$ are proper and unramified at the
boundary. Take a fixed conformal map
$\psi:\D\to\Delta$ sending zero to the center of $B_0$. With
$0<\rho,r<1$ fixed we may arrange $\psi(\rho\D)\subset B_0$ and
$0\in\psi(r\D)$. Use
\[
                \varphi_i=H_{h-i}\psi,\qquad 1\le i\le h .
\]
The images of these maps are disjoint and omit $\CC$ by
univalence of $H_h$ on $\Delta$. We need no multiplicity bound
on the domains $V_i$ themselves. By \eqref{iso:obstacles},
$\varphi_i(\rho\D)$ misses all $V_j$. For each $c\in\CC$ apply
Lemma~\ref{en:flux} to those $i$ with $c\in V_i$. By symmetry
and \eqref{en:addbranch},
\[
 B(f^h:V_h\to D_*,y)
   =\sum_{c\in\CC}(e_c-1)
      \sum_{\substack{1\le i\le h\\ c\in V_i}}G_{V_i}(x_i,c)
    \le (2\deg f-2) C_{r,\rho}.
\]

\sub{Filling the holes in a covering image}
Take a universal cover $\pi:\D\to V_h$ with $\pi(0)=y$. For each
fixed $r<1$ we have in the inner limit
\[
             \max_{0\le i\le h}\diam_\# f^i\pi(\ov{r\D})\to0 .
\]
Indeed, fix an outer index where the preceding conditions hold
in the inner limit. All the maps $f^i\pi$ omit the same set $S$.
For $i<h$ they also omit $H_i(b)$ for a fixed $b\in B_0$,
by \eqref{iso:obstacles} with time $h-i$. But
$d_\#(H_i(b),f^i\pi(0))\to0$ uniformly by the shrinkage of
the prefix images. A violating choice of $i$ would give a
nonconstant limit by Montel's theorem, impossible by Hurwitz's
theorem at zero. For $i=h$ use the shrinking disk $D_*$.

Apply Lemma~\ref{en:fill} to $E=\pi(\ov{r\D})$. Its threshold is
allowed to depend on the fixed map at the outer index. Since
$f^h E$ lies in the shrinking Jordan disk $D_*$, the same is true
of $f^h(\widehat E)$. Thus $\widehat E\subset V_h$. Every loop in
$\pi(r\D)$ contracts in $V_h$ as in Lemma~\ref{en:pullthick}, and
path lifting gives injectivity of $\pi$ on $r\D$. This holds
jointly for each fixed $r<1$.

\sub{The limit of the disk maps}
Choose $\chi_n:D\to\D$ conformal, with $\chi_n(M_h(0))=0$
and positive derivative there. By the choice of $D$ as the
image of a strictly smaller disk, its Riemann map extends
univalently past the boundary. The $\chi_n$ differ from its
inverse only by disk automorphisms and tend to the similarly
normalized $\chi$ at zero. Write
\[
             Z_n=A^{-1}\pi,\qquad
             L_n=\chi_n A^{-1} f^h\pi .
\]
The derivative $|Z_n'(0)|$ is bounded above and away from zero.
Indeed $A^{-1}V_h$ contains a fixed disk about zero by the
identity germ, giving the lower bound by lifting. For the upper
bound use Schwarz's lemma on $L_n$, since
$L_n'(0)=\chi_n'(M_h(0))M_h'(0)Z_n'(0)$.

For each $r<1$ the maps $Z_n$ are eventually finite and
univalent on $r\D$ by the preceding argument. Thus by distortion
we may take a univalent joint limit $Z$ on $\D$, together with
the limit $L$ of the disk maps $L_n$. The identity germ gives
$Z=\chi^{-1} L$ near zero and hence everywhere. In particular
$L$ is univalent. The proper map $\chi_n A^{-1}f^h:V_h\to\D$
extends holomorphically past the boundary and is unramified there
by the choice of $D$. Its branch weight is unchanged by the
conformal change of target. Lemma~\ref{en:diskarea} now makes $L$
a rotation, so $Z(\D)=D$. Every compact subset of $D$
is eventually covered by $Z_n$ on some $r\D$ by local inversion.
On it $M_h=\chi_n^{-1}L_n Z_n^{-1}$ tends to $\id$. This
includes a neighborhood of $w$. If convergence failed on a
compact set, the limit of a sequence of points witnessing the
failure could be used as $w$. This proves the assertion after
the change of initial point and hence also before that change.

Finally let $P(z)=p+s_0z$ with a critical point at infinity.
The transition $U=A^{-1}P$ to $A=A(P(0),|P^\#(0)|)$ fixes zero
and has derivative of modulus one there. Thus
$U(z)=\lambda z/(1+\gamma z)$ with $|\lambda|=1$.
If $\gamma\ne0$, the point $U(\infty)=\lambda/\gamma$ is
critical for $A^{-1}f^hA$. Univalence on every fixed disk
eventually implies $\gamma\to0$. So $U$ and its inverse
are locally uniformly close to rotations on the plane,
proving the affine version.
\end{proof}

\topic{Positive iterates and the obstruction to identity returns}
\section{The closest earlier return}\label{lat:lattice}
\running{THE CLOSEST EARLIER RETURN}

For a positive iterate $F$ converging locally to the identity
we look for a nontrivial translation limit among its earlier
iterates. The relevant unit is the smallest displacement of
the center by those iterates. In this section the map $f$ is fixed.

Choose a critical point as the affine infinity. For $F=f^h$ let
$\rho(z)$ be the supremum of the radii of disks centered at $z$
on which $F$ is holomorphic with finite values and univalent. We set
it to zero at critical points and poles. This function is
$1$-Lipschitz and $\rho(z)\le |z-c|$ for any finite critical point
$c$ of $f$. There is such a point by the ramification formula.
Every $f^a$ with $0\le a<h$ is univalent with finite values on
each of the above disks. In particular, reaching infinity at a
proper intermediate time would violate local univalence of $F$.

\begin{lemma}\label{lat:nearest}
Suppose $h\to\infty$, $R=\rho(p)>0$, and in the chart $p+Rz$
the maps $F=f^h$ converge to the identity on a fixed neighborhood
of zero. Assume
\begin{equation}\label{lat:closest}
     d_{\min}=\min_{0<a<h}|f^a(p)-p|>0,\qquad
                 |F(p)-p|=o(d_{\min}).
\end{equation}
In particular $F(p)=p$ is allowed.
Choose a minimizing time $k$ in this formula and put
$G=f^k$, $d_0=G(p)-p$. Then $|d_0|=o(R)$,
$q=h/\gcd(h,k)\to\infty$, and in the chart $p+d_0z$,
\[
             F\longrightarrow\id,\qquad G\longrightarrow z+1
\]
locally uniformly on $\C$.
\end{lemma}

\begin{proof}
Use $M_a$ for the powers in the $R$-chart. Choose a disk
$D(0,r)$, $0<r<1$, with closure in the neighborhood of convergence,
so small that
\[
     1+|p+Rz|\asymp 1+|p|\qquad (|z|\le r).
\]
This is possible because $R\le |p-c|\le C(1+|p|)$. On its closure
the spherical derivative of $F$ in the physical coordinates tends
uniformly to one. Indeed $M_h'\to1$, and the change of the physical
point under $F$ is $o(1+|p|)$ there. For large indices the physical
disk thus contains no point of an attracting cycle of $f$. At all
such points $(f^h)^\#$ tends uniformly to zero by finiteness of
the attracting cycles in Lemma~\ref{base:periodic} and the chain rule.
Consequently no positive power can map a closed disk in this
neighborhood strictly into its interior. Such a power would have an
attracting fixed point, by the fixed point theorem for holomorphic
maps with relatively compact image in a disk.

If $0<a<h$, $v\to0$ and $w=M_a(v)\to0$, then
\[
                M_{h-a}'(w)M_a'(v)=M_h'(v)\to1 .
\]
Neither derivative can tend to zero. Indeed both maps are univalent
on the unit disk, and the respective images of $v,w$ are $w,M_h(v)$,
both tending to zero. A derivative tending to zero would give a
strictly invariant closed subdisk about zero by distortion. Thus
the derivatives are bounded above and away from zero, and
$M_a(0)\to0$.

Fix $\gamma>0$. There is a disk about zero of fixed positive
radius whose first $t$ images, starting at time zero, are
pairwise disjoint whenever
\[
           1\le t\le h,\qquad |M_a(0)|\ge\gamma\quad(0<a<t)
\]
at sufficiently late indices. Otherwise take failing radii
tending to zero. For some $0\le b<b'<t$ and $v,w\to0$ we would
have $M_b(v)=M_{b'}(w)$. Applying $M_{h-b}$ on the sphere gives
$M_h(v)=M_{b'-b}(M_h(w))$. The preceding observation implies
$M_{b'-b}(0)\to0$, a contradiction.

For $t=h$ such disjointness is impossible, even on a fixed
off-center disk compactly contained in $D(0,r)$. Indeed
Lemma~\ref{base:joint} applied at the center of this disk with
scale $R$ extends the identity convergence to the plane. Since
the change back to the original $R$-chart is a bounded translation,
the convergence holds on every compact disk in that chart too. By Cauchy's estimate on a slightly larger disk, $F$ would
then be holomorphic and univalent on $D(p,2R)$, contrary to the
choice of $R$. Applying this to the centered disk proves
$|d_0|=o(R)$.

In the $d_0$-chart, $F\to\id$ on compact subsets of $\C$ by
\eqref{lat:closest} and the convergence of $M_h'$ near zero.
All proper prefixes $f^a$, $0<a<h$, are univalent on disks exhausting
the plane in this chart. If a prefix takes a bounded point to a bounded
point, its derivative there is bounded above and away from zero.
Indeed the complementary prefix returns the output to a bounded
point, and the derivative product tends to one. A derivative
tending to zero would contract a fixed large disk containing all
three points into itself with strict margin, by distortion. Each
such disk lies eventually in the preceding $r$-neighborhood in
$R$-units. By distortion on expanding disks, the limiting maps
are affine. The complementary power tends to the inverse affine
map, by inverting on compact disks and using convergence of $F$.
If the slope of the affine map had modulus different from one, one
of the two maps would send a sufficiently large fixed closed disk
strictly inside itself, again impossible. We have therefore obtained
Euclidean isometries.

Write $N_a$ for the powers in the $d_0$-chart. We rule out
a nontrivial rotation by keeping track of a finite set of times
at each index. Suppose that
$N_k\to 1+\kappa z$ with $\kappa\ne1$. Whenever $N_a(0)$ is
bounded, the limiting isometry $z\mapsto\alpha z+\nu$ commutes
with $z\mapsto\kappa z+1$, so
\[
                   (1-\kappa)\nu=1-\alpha .
\]
This includes $a=0,h$. Fix $C>2/|1-\kappa|$ and at each index put
\[
             T=\{0\le a\le h:|N_a(0)|\le C\}.
\]
Every sequence $0\le a\le h$ with bounded $N_a(0)$ therefore
belongs to $T$ eventually. In particular $0,k,h\in T$.

If $a<b$ belong to $T$, then $N_{b-a}$ takes $N_a(0)$ to
$N_b(0)$. By the preceding argument for bounded inputs and outputs,
$N_{b-a}(0)$ is bounded. Hence $b-a\in T$ eventually, uniformly
over such pairs by testing a violating pair. Also, for $b<h$,
\[
   |N_b(0)-N_a(0)|
       =|N_a(N_{b-a}(0))-N_a(0)|\ge 1-o(1)
\]
by minimality and the isometry limit of $N_a$. Thus $T$ has
bounded cardinality by packing. Let $t$ be its least positive
element. Repeated subtraction of $t$ from $h$ and from every
member of $T$ gives $T=\{0,t,\ldots,st=h\}$. We may take $s>1$
fixed. If $\lambda$ is the limiting slope of $N_t$, then
the slopes $\lambda^b$ for $0\le b<s$ are distinct, by the
separation of the values at zero and the displayed commutation
relation. Also $\lambda^s=1$ since $N_t^s=N_h$.

In the $R$-chart put $X_j=M_j(0)$, so $X_k=d_0/R$. If $0<a<t$
and $X_a\to0$, the derivative bounds for small returns give
\[
 X_k+(\kappa+o(1))X_a=M_k(X_a)=M_a(X_k)=X_a+O(|X_k|).
\]
Since $\kappa\ne1$, this gives $X_a=O(|d_0|/R)$, so $N_a(0)$
is bounded and $a\in T$ eventually, a contradiction.
Thus the first $t$ images, starting at time zero, of a fixed small
disk about zero are disjoint. The finitely many maps
$M_{bt}$, $0\le b<s$, have local univalent limits fixing zero
with distinct derivatives $\lambda^b$. A point sufficiently close
to zero and different from zero has all these limiting images
distinct and in the small disk. Taking a fixed little disk about
that point, the $s$ images under $M_{bt}$ are disjoint and lie
inside the disk with the first $t$ images disjoint. Applying now
$M_a$, $0\le a<t$, using univalence, gives $h$ disjoint images of
the off-center disk. This contradicts Lemma~\ref{base:joint} as above.
Thus $G$ has a translation limit in the $d_0$-chart.
Its value at zero is one by definition of $d_0$. Finally
$G^q=F^{k/\gcd(h,k)}$ and $k/\gcd(h,k)<q$ imply $q\to\infty$,
since a bounded subsequence would equate a nonzero translation
with the identity.
\end{proof}

\section{A cylinder for two return times}\label{cyl:section}
\running{A CYLINDER FOR TWO RETURNS}

Suppose that in a local coordinate one iterate tends to the identity
and an earlier iterate tends to translation by one. We make the
second step exact and continue the coordinate transversely. The
displacement of the first iterate then descends to a cylinder of
circumference one. We will stop it where this displacement is large
compared with a prescribed small parameter. If the cylinder has
an infinite end we will determine the sign of a residue there.

We use either a fixed map with $h\to\infty$, or the two
successive limits of Lemma~\ref{base:joint} with uniformly bounded
degree. In the latter case
the map \(f_l\) is fixed in the inner limit indexed by \(n\), and
\(h\to\infty\) in this limit for a large set of outer indices \(l\).
All other limit hypotheses are joint unless specified.
For one fixed map the inner and joint conclusions refer to the
same limit. We write \(f\) for the map being used at a given index. We work
in an affine coordinate in which infinity is critical and a second
critical point \(c\) satisfies \(|c|\le C\) uniformly. Thus the two
points are spherically separated. One may take a spherical rotation
to put a selected critical point at infinity, after normalizing a
pair of critical points to have a uniform separation. The choice
of coordinate for a given map is fixed in its inner limit. We do
not require the centers of our affine charts to stay bounded.

\subsection{The two iterates}

We recall the particular form of Lemma~\ref{base:joint} that we
will use. If \(B(z)=w+dz\), \(d\ne0\), and \(B^{-1} f^h B\to\id\)
near zero, isolation of \(BD(0,r_0)\) up to time \(h\) for some
fixed \(r_0>0\) implies the same convergence on plane compacta.
The fixed-map version follows by repeating the same sequence at
every outer index. In particular, in these units the radius of
holomorphic univalence of \(f^h\) at \(w\) tends to infinity,
by Cauchy's estimate on each fixed disk.

Let \(F=f^h\) and \(G=f^k\), where \(0<k<h\).
Put
\[
   r=\gcd(h,k),\quad q=h/r,\quad m=k/r,\quad
       d_0=G(p)-p\ne0,\quad A(u)=p+d_0u .
\]
Suppose in the joint limit that
\begin{equation}\label{cyl:input}
    A^{-1}FA\longrightarrow\id,\qquad
    A^{-1}GA\longrightarrow u+1
                   \quad\text{locally on }\C .
\end{equation}
If the second convergence is given with a different initial scale,
the scale \(d_0\) has ratio tending to one to that scale.
We assume a lower bound on the earlier displacements of the
center,
\begin{equation}\label{cyl:primitive-input}
       \min_{0<a<h}|f^a(p)-p|\ge |d_0|/2 .
\end{equation}
Since \(G^q=F^m\) and \(m<q\), we have \(q\to\infty\) jointly.
Otherwise a bounded subsequence would contradict \eqref{cyl:input}.
For \(j\in\Z\) put
\[
      e_j=\lfloor jk/h\rfloor,\qquad
      a_j=jk-e_jh,\qquad b_j=e_{j+1}-e_j\in\{0,1\}.
\]
The lists \(a_j,b_j\) are \(q\)-periodic and
\(a_j+k=a_{j+1}+b_j h\). Fix a smooth function
\(0\le\chi\le1\) on \(\R\) which vanishes for \(x\le1/4\)
and equals one for \(x\ge3/4\).

\begin{proposition}\label{cyl:primitive}
Assume \eqref{cyl:input} and \eqref{cyl:primitive-input}.
For any prescribed \(\theta>0\) tending to zero jointly there
are \(\tau\to0^+\), an interval \(I=(y_-,y_+)\) with
\(y_\pm\to\pm\infty\), and a smooth graph
\[
       \xi(y)=x_0(y)+iy,\qquad
                     x_0(0)=0,\quad x_0'=o(1)
\]
on this interval. Either endpoint may be infinite, and at least
one is finite at each sufficiently late index. Estimates on the
graph include any finite endpoint. All the estimates below are
uniform over the stated ranges of the parameters.

\smallskip
\noindent\textup{(i)}
There is a holomorphic \(W\) on a neighborhood of the union of the
closed disks of radius eight about the points \(\xi(y)\), univalent
on each of them. With
\[
     w_y=W(\xi(y)),\qquad w_0=p,\qquad
        d_y=G(w_y)-w_y\ne0,\qquad A_y(u)=w_y+d_y u
\]
one has, for \(|u|\le 8\),
\begin{equation}\label{cyl:windows}
   A_y^{-1} W(\xi(y)+u)=u+o(1),\qquad
                    W'(\xi(y)+u)/d_y=1+o(1).
\end{equation}
In all \(A_y\) the convergences \eqref{cyl:input} hold on plane
compacta. There is a fixed \(\delta_0>0\) such that
\begin{equation}\label{cyl:margin}
        |f^a(w_y)-w_y|\ge\delta_0 |d_y|
                         \qquad(0<a<h).
\end{equation}
There is an increasing change of variable \(y=y(t)\) with
\(y(0)=0\) and \(dy/dt=1+o(1)\) for which
\[
       \frac{d}{dt} w_{y(t)}=i d_{y(t)},\qquad
       |F(w_y)-w_y|\le\tau|d_y|.
\]
There is a holomorphic \(L(z)=z+\Delta(z)\) on the straight strip
\(y_- - 4<\im z<y_+ +4\) with \(\Delta\) of period one and
\(|\Delta|\le 2\tau\). Its derivative \(\Delta'\) is \(O(\tau)\)
on the strip with extra margins of width three. The equations
\begin{equation}\label{cyl:equations}
 \begin{split}
      GW(z)&=W(z+1),\qquad FW(z)=W(Lz),\\
           f^{h-k} W(z)&=W(Lz-1)
 \end{split}
\end{equation}
hold for \(|z-\xi(y)|<4\). At bounded heights \(A^{-1}W\to\id\)
with derivatives within the graph disks.

\smallskip
\noindent\textup{(ii)}
At each finite end one can choose a height \(y_\pm^*\) between
one and two units inward from that end, called the cap height,
such that
\begin{equation}\label{cyl:caps}
     \min_{x\in\R}|\Delta(x+iy_\pm^*)|\ge m_*(\tau)>0,\qquad
                   \theta=o(m_*(\tau)).
\end{equation}
The function \(m_*\) may be chosen universally. At each sufficiently late index with an infinite end, \(w_y\)
tends to a finite common fixed point \(p_*\) of \(F,G\) as \(y\)
tends to that end with the index fixed. At every zero \(z\) of
\(\Delta\) with
height in \(I\) we have \(L'(z)\ne1\) and \(|L'(z)|\ge1\).
Indeed the representative of \(z\) near the graph corresponds by
\(W\) to a point of exact period \(h\) for \(f\).
\end{proposition}

\begin{proof}
We first construct the graph and \(W,L\) with fixed small errors.
A uniform comparison of all small returns along the graph then
gives isolation. Applying Lemma~\ref{base:joint} in the individual
charts will make the errors tend to zero. We will also need a
choice of \(\tau\) independent of how far one must go to reach a
finite end.

\sub{The slow parameter}
For \(0<\tau<1/100\) consider triples of holomorphic functions
\(M,U,B\) satisfying
\begin{equation}\label{cyl:modulus}
 \begin{split}
  &M\text{ univalent on }D(0,200),\qquad
                  \max_{|u|\le100}|M(u)-u|=\tau,\\
  &U(0)=0,\quad |U'-1|\le1/4\quad\text{on }D(0,6),\\
  &|B|\le2\tau,\qquad
              M(U(u))=U(u+B(u))\quad\text{on }D(0,3).
 \end{split}
\end{equation}
For fixed \(\tau\) these triples form a compact family in the
topology of local uniform convergence on the indicated disks.
In fact \(|M(0)|\le\tau\) and \(|M'(0)-1|\le\tau/100\), so
distortion bounds \(M\) on compact sets, and its limits are
univalent. The other two functions are bounded, and all the
conditions pass to limits. No triple has \(B\equiv0\), since
this would force \(M=\id\). For either sign, the continuous
functional
\[
              \max_{1\le t\le2}\min_{0\le x\le1}|B(x\pm it)|
\]
is strictly positive, by isolatedness of the zeros on these
compact rectangles. Let \(m_*(\tau)>0\) be a common lower bound
for the two functionals, taking \(m_*(\tau)=1\) if the family
is empty.

We now choose \(\tau\to0\) sufficiently slowly that
\begin{equation}\label{cyl:slow}
     \theta=o(m_*(\tau)),\qquad
      \max_{|u|\le R}|A^{-1}FA(u)-u|=o(\tau)
                       \quad\text{for each fixed }R.
\end{equation}
Indeed, at each fixed member of a sequence of decreasing positive
values of \(\tau\), these estimates with any fixed finite list
of radii and any fixed positive error tolerance eventually hold.
Use increasing finite lists and decreasing tolerances, by diagonal
selection in the joint limit. In particular the selection does
not require any prescribed rate of convergence at the inner limit.

\sub{The displacement of the proper iterate}
Let \(\rho(w)\) be the maximal radius of a disk centered at \(w\)
on which \(F\) is holomorphic and univalent, with value zero
at poles or critical points. This finite function is 1-Lipschitz,
and \(\rho(w)\le |w-c|\). Every proper prefix \(f^a\), \(0<a<h\),
is holomorphic univalent on that disk. A pole of the prefix would
give a critical point of \(F\), because infinity is critical.

Put \(\mathcal D=G-\id\) in the physical plane. To distinguish the initial
real time \(t\) from the later height \(y\), write \(w(t),d(t)\)
until the graph is constructed. Solve
\[
       \dot w(t)=i\mathcal D(w(t)),\qquad w(0)=p,\qquad d(t)=\mathcal D(w(t)).
\]
Fix a sufficiently small absolute \(\alpha>0\), independently of
\(\tau\). Take the maximal open time interval about zero on which
\(d(t)\ne0\) and
\begin{equation}\label{cyl:stop}
 \begin{split}
   &|d(t)|<\alpha\rho(w(t)),\qquad |\mathcal D'(w(t))|<\alpha,\\
   &\max_{|u|\le100}
       |F(w(t)+d(t)u)-w(t)-d(t)u|<\tau |d(t)|.
 \end{split}
\end{equation}
The interval exists by \eqref{cyl:input} and \eqref{cyl:slow}.
Include any finite endpoints in the estimates with non-strict
inequalities. Indeed \(|\dot d(t)|\le\alpha|d(t)|\), so on a
bounded time interval for this index the speed is bounded above
and away from zero. At a finite endpoint \(w(t)\) has a finite
limit with \(\rho\) positive, and equality holds in at least
one of \eqref{cyl:stop}. The interval contains every fixed compact
time interval eventually. In \(A\) the equation has velocity
tending locally to \(i\), so this follows from continuous
dependence, \eqref{cyl:slow}, and univalence of the normalized
\(F\) on each fixed disk.

The holomorphic complex-time solution \(\Psi\) of \(\Psi'=\mathcal D(\Psi)\)
with \(\Psi(it)=w(t)\) is defined on the union of disks of radius
\(60\) about this imaginary interval. On them,
\begin{equation}\label{cyl:psi}
 \frac{\Psi(it+v)-w(t)}{d(t)}=v+O(\alpha),\qquad
            \frac{\Psi'(it+v)}{d(t)}=1+O(\alpha)
                                  \quad(|v|\le60).
\end{equation}
To see this, \(G\) in the units \(w(t)+d(t)u\) is univalent on
\(D(0,1/\alpha)\) and has value one and derivative \(1+O(\alpha)\)
at zero. By distortion, for \(|u|\le100\),
\[
       \frac{\mathcal D(w(t)+d(t)u)}{d(t)}=1+O(\alpha),
                  \qquad \mathcal D'(w(t)+d(t)u)=O(\alpha).
\]
In these units
a primitive of the reciprocal normalized velocity, vanishing at
zero, has derivative \(1+O(\alpha)\) on that disk. It is univalent
and its image contains the closed disk of radius \(60\). Its
inverse gives \eqref{cyl:psi}. The disks agree by uniqueness
along the imaginary interval and the identity theorem. The
constants in these estimates are absolute. Below they may also
depend on the fixed cutoff function.

\sub{Making one step exact}
In this paragraph \(o_\alpha(1)\) denotes bounds tending to zero
with \(\alpha\), uniformly in the length of the interval. For
\(\zeta=x+it\), \(0\le x\le1\), put
\[
       J(\zeta)=\Psi(\zeta)+\chi(x)
                          (G\Psi(\zeta-1)-\Psi(\zeta)).
\]
Allow \(t\) to extend \(16\) units past either finite endpoint.
Extend \(J\) over \(-16<x<17\) by \(J(\zeta+1)=GJ(\zeta)\).
For negative steps take the inverse of \(G\) near the translation
by \(-1\) in the units of the nearest point of the original
imaginary interval. At each fixed height there are at most
\(16\) such steps in either direction, so all arguments are in
the disk of radius \(60\) in those units. Each inverse is
unique there near the expected point by distortion and the
argument principle. This choice varies smoothly with height.
Indeed the center and scale used to select the branch vary
continuously, and local uniqueness selects the same inverse in
a neighborhood. Near each edge the formulas agree because of
the constant values of \(\chi\). For \(|v|\le14\) project
\(t+\im v\) to the closed time interval, obtaining \(t'\).
By \eqref{cyl:psi},
\[
 \frac{w(t')-w(t)}{d(t)}=i(t'-t)+O(\alpha),\qquad
                       \frac{d(t')}{d(t)}=1+O(\alpha).
\]
All the intermediate points lie in the radius-sixty disks in
both sets of units, so the inverses used at \(t'\) agree with
those in the chart at \(t\).
It follows from \eqref{cyl:psi} and the estimates for \(G\) that
\[
  \frac{J(it+v)-w(t)}{d(t)}
                 =v+O(\alpha)\quad\text{in }C^1,\quad |v|\le14
\]
for each \(t\) in the original interval, including finite
endpoints. In the extension beyond a finite endpoint the
estimates used for each step are those of its endpoint disk.
In particular the differential of \(J\) is nonsingular, with
complex dilatation of modulus \(O(\alpha)\) throughout the
rectangle. The latter statement follows on the unit strip
directly from the interpolation formula, and elsewhere by
holomorphic postcomposition.

The complex dilatation of \(J\) extends with real period one
to all these heights. Use zero at the remaining heights.
Let \(H\) solve the Beltrami equation on the sphere for this
coefficient with normalization \(0,1,\infty\), by
Proposition~\ref{qc:integration}. Then
\(H(\zeta+1)=H(\zeta)+1\). Indeed the conjugate of the unit
translation is affine, fixes no finite point and sends zero to
one. By compactness of normalized quasiconformal maps, uniformly
in \(\zeta\) and for \(|u|\le13\),
\[
 \begin{aligned}
 H(\zeta+u)-H(\zeta)&=u+o_\alpha(1),\\
 H^{-1}(H(\zeta)+u)-\zeta&=u+o_\alpha(1).
 \end{aligned}
\]
Indeed the two left sides give a map and its inverse. The map
fixes \(0,1,\infty\) by the exact period, and its coefficient
obeys the same norm bound at every center. If either estimate
failed, we could choose \(\alpha\to0\) and offending centers.
Proposition~\ref{qc:integration} gives convergence to the identity
for both normalized maps on the fixed disk, a contradiction.
This controls increments even when \(H(\zeta)-\zeta\) is large. The coefficient vanishes on a fixed-width neighborhood
of the imaginary axis, by the cutoff formula and the extension
rule. Consequently \(H'(it)=1+o_\alpha(1)\) by Cauchy estimates.
The change of real variable \(y=\im H(it)\) has derivative
\(1+o_\alpha(1)\) and maps the open time interval to an open
interval \(I=(y_-,y_+)\), preserving finiteness or infinitude of
each end. Put
\[
             \xi(y)=H(it),\qquad
             w_y=w(t),\qquad d_y=d(t).
\]
Then \(\xi(y)=x_0(y)+iy\) with \(x_0'=o_\alpha(1)\) and
\(\xi(0)=0\).

The map \(W=JH^{-1}\) is holomorphic on the image of the
rectangle, since the complex dilatations agree. This image
contains all \(D(\xi(y),12)\). On disks of radius ten about
these centers, \(W\) satisfies \eqref{cyl:windows} with errors
\(o_\alpha(1)\), by the preceding estimates and Cauchy's formula.
In particular it is univalent on each such disk. The relation
\(GW(z)=W(z+1)\) holds for \(|z-\xi(y)|<9\), by the two
translation identities just obtained. No univalence of \(W\)
between distant disks is being assumed.

For \(|z-\xi(y)|<7\), there is a unique lift
\[
                    FW(z)=W(z+\Delta(z)),
                      \qquad |\Delta(z)|\le2\tau .
\]
On \(|v-z|=2\tau\) the derivative estimate on the radius-ten
disk gives \(|W(v)-W(z)|\ge(1-o_\alpha(1))2\tau |d_y|\),
whereas \(|FW(z)-W(z)|\le\tau|d_y|\) by \eqref{cyl:stop}.
Thus the lift exists by the argument principle. It is holomorphic
and unique on overlaps since both candidate arguments lie in the
same radius-ten disk. Commuting \(F\) with \(G\) gives
\(\Delta(z+1)=\Delta(z)\) whenever \(z,z+1\) both lie in one
of these radius-seven disks, by univalence on the enlarged disk.
To extend periodically to the straight strip in the statement,
at a given height choose a real representative within one unit
of \(x_0\) at that height, using the endpoint value of \(x_0\)
for heights past a finite end. For the four extra units in
height all these representatives are still in the corresponding
disk. Nearby choices agree by the preceding periodicity. This
rule agrees with the original lift on the part of
\(|z-\xi(y)|<5\) inside the strip. In fact, for
\(|x_0'|<1/10\) the chosen representative has distance at most
\(\sqrt{25+(1+5/10)^2}<7\) from \(\xi(y)\). Every intermediate
unit translate stays in that disk by convexity. Thus the extension
is holomorphic, and Cauchy's estimate gives the derivative bound.
For \(|z-\xi(y)|<4\) the agreement also holds at \(z-1\).
Apply \(f^{h-k}\) to \(W(z)=GW(z-1)\) to get the last
equation in \eqref{cyl:equations}.

\sub{Propagation of short returns}
There is a fixed \(\delta>0\) such that no proper time \(a\)
joins two points in \(A_y D(0,\delta)\) at any of these heights.
We first record the mechanism of propagation for the map
\(P=f^a\). If \(v,Pv\) both belong to \(A_y D(0,4)\), commutation
gives
\begin{equation}\label{cyl:secant}
       \frac{P(Gv)-P(v)}{Gv-v}
                =\frac{\mathcal D(Pv)}{\mathcal D(v)}=1+O(\alpha).
\end{equation}
The denominator is nonzero by the estimates preceding
\eqref{cyl:psi}. The map \(P\) is holomorphic univalent on
\(A_yD(0,1/\alpha)\). Distortion compares the secant to its
derivative, giving \(P'=1+O(\alpha)\) on \(A_yD(0,10)\).

Put \(c_y=(P(w_y)-w_y)/d_y\). On any connected interval where
\(|c_y|<1/10\), we can write
\[
 \begin{aligned}
       PW(z)&=W(z+B_P(z))\qquad (|z-\xi(y)|<2),\\
       B_P(z)&=c_y+o_\alpha(1),\qquad B_P'(z)=o_\alpha(1).
 \end{aligned}
\]
Indeed apply \eqref{cyl:secant} with \(v=w_y\) and invert on
the radius-eight disk in the \(W\) parameter. The lifts on
sufficiently close disks agree by the same univalence. For
the comparison near \(\xi(y)\) and \(\xi(y)+1\), commutation
with \(G\) gives \(B_P(z+1)=B_P(z)\) on this overlap. Thus
\begin{equation}\label{cyl:mean}
                  \int_0^1 B_P(\xi(y)+x)\,dx
\end{equation}
is constant on the interval. Its derivative is
\(\xi'(y)(B_P(\xi(y)+1)-B_P(\xi(y)))=0\). In particular
any two \(c_y\) there differ by \(o_\alpha(1)\),
independently of the length of the interval.

If there were a pair in \(A_yD(0,\delta)\) joined by \(P\),
\eqref{cyl:secant} and integration would give
\(|c_y|<1/40\) for sufficiently small fixed \(\delta\).
Choose \(\alpha\) sufficiently small for the mean comparison to
give \(|c_y|<1/15\) throughout the component on which it applies.
The component therefore reaches height zero, by continuity.
The same reasoning from a finite endpoint applies on the adjacent
open interval. This contradicts \eqref{cyl:primitive-input} at
\(p\). The assertion holds uniformly for all proper times and
heights, since any violating choices can be made in the joint
limit.

It follows that the first \(h\) images, starting at time zero,
of \(A_y D(0,\delta/3)\) are pairwise disjoint. Indeed a coincidence
at times \(a<b<h\), after application of \(f^{h-a}\), gives a
return of time \(b-a\) between the two \(F\)-images of the inputs.
By \eqref{cyl:stop} these images are in \(A_yD(0,\delta)\).

\sub{Improvement in every moving disk}
At any sequence of heights, including any finite endpoint,
Lemma~\ref{base:joint} applied to \(A_y\) gives
\[
          A_y^{-1}FA_y\longrightarrow\id
                 \quad\text{locally on }\C,\qquad
          |d_y|/\rho(w_y)\longrightarrow0 .
\]
The required local identity follows from \eqref{cyl:stop}.
For any fixed radius and tolerance, a failure of uniformity
would allow us to choose a violating height at the offending
indices and height zero elsewhere. These choices change only the
affine charts. In particular, they preserve the map and the
divergence of \(h\) in each relevant inner limit. This proves
uniformity over heights without any Julia set hypothesis at \(w_y\).

Next \(A_y^{-1}GA_y\) is univalent on expanding disks, with
value one at zero and derivative within \(\alpha\) of one.
Every limit is affine by distortion. If its slope \(\lambda\)
differs from one, there is a simple fixed point of the limit.
In a small disk about this point the normalized \(G\) has a unique
fixed point eventually. Its image by the normalized \(F\) is also
fixed by the normalized \(G\) and lies in that disk, so the point
is fixed by both. The multipliers there satisfy
\((G')^q=(F')^m\). Since \(m<q\) and \(F'\to1\), taking absolute
values gives \(|\lambda|=1\). The resulting nontrivial rotation
has a fixed positive power, say the \(j\)-th, moving zero a distance
less than \(\delta/2\). For this \(j\), \(0<a_j<h\) eventually
since \(q\to\infty\). As \(0\le e_j<j\), both \(F^{e_j}(w_y)\)
and \(G^j(w_y)\) lie in \(A_yD(0,\delta)\) eventually. But
\[
                   f^{a_j}(F^{e_j}(w_y))=G^j(w_y),
\]
contrary to the exclusion of proper returns between two points
of this disk. We conclude that
\[
       A_y^{-1}GA_y\longrightarrow u+1
                    \quad\text{locally on }\C,\qquad
                    \mathcal D'(w_y)=o(1)
\]
uniformly. In \eqref{cyl:psi} and in the construction of \(J,H,W\)
the error estimates apply with the actual suprema of
\(|d_y|/\rho(w_y)\) and \(|\mathcal D'(w_y)|\) in place of \(\alpha\).
Indeed the same fixed-size disks and the same branches are used.
Both suprema tend to zero over the full height interval.
Thus the increment estimates, now with errors \(o(1)\), give
\eqref{cyl:windows}, \(x_0'=o(1)\) and \(dy/dt=1+o(1)\). On bounded height
intervals \(w_y=p+d_0(iy+o(1))\) and \(d_y/d_0\to1\) by the
initial differential equation. This gives the assertion for
\(A^{-1} W\).

The disk of radius \(\delta\) in the propagation argument gives
\eqref{cyl:margin} with \(\delta_0=\delta\).

\sub{Finite stops and the cap heights}
At a finite endpoint equality in \eqref{cyl:stop} must now
hold in the last test, since the other two quantities are
uniformly small. The functions
\[
        M=A_y^{-1} F A_y,\qquad U(u)=A_y^{-1} W(\xi(y)+u),
             \qquad B(u)=\Delta(\xi(y)+u)
\]
satisfy \eqref{cyl:modulus} there, by the plane identity, the
last test and \eqref{cyl:windows}. At an upper endpoint take
the minus sign in the definition of \(m_*\), and at a lower
endpoint the plus sign. Periodicity gives
\(\min_x|\Delta(x+iy_\pm^*)|\ge m_*(\tau)\) on the whole
corresponding horizontal line. The comparison with \(\theta\)
is precisely \eqref{cyl:slow}.

\sub{Zeros of the displacement}
Choose a representative of each zero \(z\) with
\(0\le\re z-x_0(\im z)<1\), and put \(y=\im z\). Then
\(W(z)\) is fixed by \(F\). If a proper power \(P=f^a\),
\(0<a<h\), fixed this point, \eqref{cyl:secant} and distortion
on expanding disks would give \(P'\to1\) uniformly on
\(A_yD(0,3)\). Here the secant at the fixed point is exactly one,
and \(W(z)\in A_yD(0,2)\) by \eqref{cyl:windows}. Integration
to \(w_y\) would contradict \eqref{cyl:margin}. Thus the period
is \(h\). At each fixed map the periods of attracting and parabolic
cycles belong to a finite list by Lemma~\ref{base:periodic}.
The inner divergence of \(h\) gives
\(|F'(W(z))|\ge1\) and \(F'(W(z))\ne1\) eventually for all such
zeros at once. By local conjugacy this multiplier equals \(L'(z)\).

\sub{An infinite end}
Work now at one sufficiently late actual index. On the entire graph
the points \(w_y\) are bounded. In fact
\[
   |F(w_y)-w_y|\le\tau|d_y|\le\tau\alpha|w_y-c|,
\]
where \(c\) is the finite critical point in our normalization.
Along an unbounded sequence this would keep \(|F(w_y)/w_y|\)
bounded above and away from zero, impossible since infinity is
critical for \(F\). Thus \(d_y\) is bounded as well.

Let \(K\) be the closure of the union of the sets
\(W(\ov D(\xi(y),4))\). By \eqref{cyl:windows} they are
contained in \(A_y D(0,5)\), so \(K\) is compact in the plane.
On these disks \(F\) is bounded with \(|F'-1|<1/2\)
by \eqref{cyl:stop} and Cauchy's estimate. Thus \(F\) is
finite and locally univalent throughout \(K\). All the finitely
many \(f^a\), \(0\le a<h\), are bounded there, since any pole
would give a critical point of \(F\). These bounds may depend
on the index.

We claim that the following situation is impossible. On a region
\[
              |\re z-X(\im z)|<3,\qquad \im z\in\R ,
\]
where \(X\) is real and Lipschitz with constant at most \(1/10\),
there is a nonconstant holomorphic map \(V\) into \(K\) satisfying
\begin{equation}\label{cyl:constant}
       GV(z)=V(z+1),\qquad FV(z)=V(z+A_*),
                       \qquad |A_*|\le 2\tau
\end{equation}
for \(|\re z-X(\im z)|<3/2\).
To prove the claim, use all integers \(j\) with the \(e_j,a_j,b_j\)
defined above. Put \(t_j=j-e_j A_*\) and prescribe
\begin{equation}\label{cyl:gluing}
       \widetilde V(z+t_j)=f^{a_j}V(z)
                     \qquad\bigl(|\re z-X(\im z)|<3/4\bigr).
\end{equation}
At height \(y\) the \(j\)-th translated interval has center
\(C_j(y)=\re t_j+X(y-\im t_j)\). Since \(t_{j+1}-t_j=1-b_j A_*\),
\[
 |C_{j+1}(y)-C_j(y)-1|\le |\re A_*|+\tfrac1{10}|\im A_*|<1/10.
\]
\par
At each fixed height the strips of half-width $3/4$ cover the line,
and only neighbors overlap. The horizontal distances at that height
determine the overlaps even when the translations have imaginary parts.
For \(u\) in the central strip of half-width \(3/4\),
the point \(u-b_jA_*\) has horizontal distance from the graph
less than \(3/4+1/10<3/2\). Thus both uses of \eqref{cyl:constant}
below lie within their domain.
On an overlap let \(z+t_j=u+t_{j+1}\). Then
\[
 \begin{aligned}
    f^{a_j}V(z)
       &=f^{a_j}V(u+1-b_j A_*)\\
       &=f^{a_j+k}V(u-b_j A_*)=f^{a_{j+1}}V(u),
 \end{aligned}
\]
by \eqref{cyl:constant} and \(a_j+k=a_{j+1}+b_j h\).
The formulas therefore define a bounded entire function. Its
restriction with \(j=0\) is \(V\), contradicting Liouville's theorem.

If both ends were infinite, \(\Delta\) would be a bounded entire
function, hence a constant \(A_*\). The claim applies directly
to \(X=x_0\) and \(V=W\), excluding this case.

Suppose one end is infinite. The bounded periodic function
\(\Delta\) tends to a constant \(A_*\) there, by removability in
the exponential coordinate. If \(d_y\) did not tend to zero,
we could take \(y_l\) approaching this end with \(|d_{y_l}|\)
bounded below. The functions \(x_0(y_l+t)-x_0(y_l)\) have a
subsequence converging on compact intervals to a Lipschitz
function \(X(t)\). On every compact subset of the region in
the claim the translates \(W(\xi(y_l)+z)\) are eventually defined
and take values in \(K\). A subsequential limit \(V\) is nonconstant
by the derivative estimate at zero in \eqref{cyl:windows}.
It satisfies \eqref{cyl:constant} by \eqref{cyl:equations} and
the convergence of \(\Delta\) at the end. This is the same
contradiction. Hence \(d_y\to0\). The limit set of \(w_y\)
is a nonempty connected compact set, as the intersection of the
closures of connected tails. It consists of common fixed points
of \(F,G\), a finite set. This proves convergence to one such
point and finishes the proof.
\end{proof}

\subsection{The multipliers at an infinite end}

For an upper infinite end put \(s=1\), and for a lower infinite
end \(s=-1\). Take the limit along the end at each actual index
before taking any limit of the maps. The bounded periodic
function \(\Delta\) has a removable value \(A_*\) there, by
using \(\exp(s\,2\pi i z)\) as local coordinate at zero.

\begin{proposition}\label{cyl:end}
Under the assumptions of Proposition~\ref{cyl:primitive}, if
there is an infinite end then, eventually,
\[
                    A_*\ne0,\qquad s\,\im A_*\le0 .
\]
\end{proposition}

\begin{proof}
Set \(\gamma=G'(p_*)-1\), \(\lambda=F'(p_*)\).
By the uniform estimates on \(G,F\) at \(w_y\) and continuity
at the actual end,
\[
              \gamma=o(1),\qquad
                       |\lambda-1|\le\tau|\gamma|.
\]
For the second inequality divide \(|F(w_y)-w_y|\le\tau |d_y|\)
by \(|w_y-p_*|\) and take the limit.

If \(\gamma=0\), both returns are tangent to the identity.
They are then powers of the least tangent return at \(p_*\),
since its time is the period times the order of the cycle
multiplier. The leading nonlinear coefficient is multiplied
by the exponent under iteration. The displacement ratio
\((F(w_y)-w_y)/d_y\) would therefore tend to \(h/k>1\),
which is impossible. Thus \(\gamma\ne0\).

The graph before straightening was an orbit of
\(\dot w=i(G(w)-w)\), approaching \(p_*\) as \(t\to s\infty\).
In the coordinate \(\zeta=u\exp g(u)\), where \(u=w-p_*\) and
\[
         g'(u)=\frac{\gamma}{G(p_*+u)-p_*-u}-\frac1u
\]
is holomorphic at zero, the equation is
\(\dot\zeta=i\gamma\zeta\). A nonconstant solution can approach
zero in the stated direction only if \(s\,\im\gamma>0\).

For each fixed outer map take a threshold larger than all its
least tangent return times on parabolic cycles. By
Lemma~\ref{base:periodic} one may also require all returns above
this threshold on attracting cycles to have multiplier of modulus
less than \(1/2\). In the inner limit \(h\) exceeds this
map-dependent threshold, and jointly \(|\lambda-1|<1/2\)
eventually. Thus \(|\lambda|\ge1\) eventually. If \(\lambda=1\)
then \(p_*\) is parabolic with least tangent return time
\(t_*<h\). But at such an index
\[
           \frac{|f^{t_*}(w_y)-w_y|}{|d_y|}\longrightarrow0
\]
along the end, since \(d_y/(w_y-p_*)\to\gamma\ne0\).
This contradicts \eqref{cyl:margin}.

Fix one sufficiently late index and work along its infinite end.
On \(D(0,5)\) set
\[
 B_y(u)=\log\frac{W(\xi(y)+u)-p_*}{w_y-p_*},\qquad B_y(0)=0 .
\]
The ratio differs from one by at most
\(6(|\gamma|+o_y(1))\), by \eqref{cyl:windows}.
Thus these are small logarithms, with uniformly bounded derivatives
on \(D(0,4)\). Put \(c_1=\log(1+\gamma)\) and
\(\sigma=\log\lambda\), taking the small branches.
For \(|u|\le 2\) put \(Z=W(\xi(y)+u)\). As \(Z\to p_*\)
uniformly, the quotients
\((G(Z)-p_*)/(Z-p_*)\) and \((F(Z)-p_*)/(Z-p_*)\)
tend uniformly to \(1+\gamma\) and \(\lambda\).
Taking small logarithms in \eqref{cyl:equations} gives
\[
 B_y(u+1)-B_y(u)=c_1+o_y(1),\qquad
 B_y(u+A_*)-B_y(u)=\sigma+o_y(1).
\]
In the second equality we used the derivative bound and the
uniform convergence of \(\Delta(\xi(y)+u)\) to \(A_*\).
Smallness excludes any nonzero multiple of \(2\pi i\) in these identities.
A primitive of \(B_y\) on the disk gives
\[
 \int_0^1 (B_y(u+A_*)-B_y(u))\,du
 =\int_0^{A_*}(B_y(u+1)-B_y(u))\,du .
\]
Passing to the end at this index gives \(\sigma=A_*c_1\).
In particular \(A_*\ne0\).
Now \(G^q=F^m\) gives
\[
 2\pi i N=q c_1-m\sigma=(q-mA_*)c_1,\qquad N\in\Z .
\]
Since \(q-m\re A_*>0\) and \(s\im c_1>0\),
the formula \(c_1=2\pi i N/(q-mA_*)\) gives \(sN>0\).
It follows that
\[
 -s\im A_*=|A_*|^2 s\im(1/A_*)
   = |A_*|^2\frac{2\pi|N|}{q}
                  \frac{\log|\lambda|}{|\sigma|^2}\ge0 .
\]
\end{proof}

\section{Reversing a small translation by a positive iterate}\label{flow:section}
\running{THE TIME DIFFERENTIAL AND THE RETURN}

Consider a positive iterate with a small displacement of nearly
constant direction on a disk. On a smaller scale the real flow of
a suitable holomorphic vector field follows the same direction.
We will use a first return of this flow to obtain translations
in \emph{both} directions by positive iterates of the original map.
The return time can be arbitrarily large. The key estimate
\eqref{flow:area} controls the accumulated error by an area integral
independent of the return time.

\subsection{A displacement on a disk or cylinder}

We use the notation of Section~\ref{cyl:section}. The complex
number $\sigma$ below locates the scale of observation inside the
domain of the displacement. The positive number $\eta$ measures
one step in units of that scale.

\begin{lemma}\label{flow:local}
Let $F=f^h$ for positive integer times $h$ and let $\eta\to0^+$.
Consider either of the following constructions with $L=\id+\Delta$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W$ is holomorphic univalent on $D(0,2)$, $L=W^{-1}F W$ is holomorphic on
$D(0,3/2)$, and
\[
   \sup_{|z|<3/2}|\Delta(z)|=o(1),\qquad
   \eta=o\left(\min_{|z|=1}|\Delta(z)|\right).
\]
At every zero $z$ of $\Delta$ in $\D$ the multiplier
$\lambda=L'(z)$ satisfies
\begin{equation}\label{flow:mult}
                      \lambda\ne1,\qquad |\lambda|\ge1 .
\end{equation}
\item $W,L$ are obtained from Proposition~\ref{cyl:primitive},
with the prescribed $\theta=\eta$.
\end{enumerate}
Suppose there are affine charts $B$, complex numbers
$0<|\sigma|\to0$ and a unit vector $v_*$ such that on plane compacta
\begin{equation}\label{flow:micro}
    B^{-1}W(\sigma u)\longrightarrow u,\qquad
           \frac{\Delta(\sigma u)}{\sigma\eta}\longrightarrow v_* .
\end{equation}
Then for every $R_1>0$, after selection there is a fixed disk
$D_1$ of radius $R_1$ in $\C$ with the following property.
There are positive integers $j_s$, depending on the index and on
the real parameter $s$, such that
\begin{equation}\label{flow:reverse}
   \sup_{\substack{|s|<2\\ u\in\ov{D_1}}}
   |B^{-1} f^{j_s} B(u)-u-s v_*|\longrightarrow0 .
\end{equation}
The disk need not contain zero.
\end{lemma}

Up to and including Corollary~\ref{cyl:integral} we use only
the disk or cylinder hypotheses \textup{(i)} or \textup{(ii)},
without \eqref{flow:micro}. Our domain $\Omega$ is the unit disk
in \textup{(i)} and a region of
the cylinder $\C/\Z$ in (ii). We use the flat metric, with $z=x+iy$
as coordinate or as a lift. We call the finite boundary circles of
$\Omega$ the caps. In either case we shall have
\begin{equation}\label{flow:cap}
            \int_C \frac{\eta}{|\Delta|}\,|dz|=o(1)
                      \qquad\text{for each cap } C .
\end{equation}
In the disk this follows from the minimum on the unit circle in
hypothesis (i).

In the cylinder we recall the precise properties furnished by
Proposition~\ref{cyl:primitive}. The lift $L$ has $1$-periodic
displacement $\Delta$ on a straight strip with a fixed collar, and
$|\Delta|\le 2\tau$ for some $\tau\to0$. The chart $W$ is defined
along a graph $\xi(y)=x_0(y)+iy$ with $x_0(0)=0$ and $x_0'=o(1)$
uniformly. It is univalent in each disk $D(\xi(y),8)$. With
$G=f^k$ and $0<k<h$ as in that proposition,
\begin{equation}\label{flow:windows}
 \begin{split}
 W(z+1)&=G W(z),\qquad F W(z)=W(Lz),\\
 f^{h-k}W(z)&=W(Lz-1)
 \end{split}
\end{equation}
for $|z-\xi(y)|<4$. We will only use these identities within the
indicated windows.

Take as $\Omega$ the cylinder truncated at the cap heights of
\eqref{cyl:caps}, keeping any infinite end in full. Thus in the lift
$a_-<y<a_+$, with $a_\pm=y_\pm^*$ at a finite end and
$a_\pm=\pm\infty$ at an infinite one. We have $a_-\to-\infty$ and
$a_+\to+\infty$ as the data vary. On each cap
$|\Delta|\ge m_*(\tau)$ with $\eta/m_*(\tau)\to0$, giving
\eqref{flow:cap} since a horizontal circle has length one.
At least one cap is finite. Write $\epsilon=1$
at an upper infinite end and $-1$ at a lower infinite end.
By Proposition~\ref{cyl:end},
\begin{equation}\label{flow:end}
     \Delta(z)\longrightarrow A_*\ne0,\qquad \epsilon\im A_*\le0 .
\end{equation}
These are limits at the ends for each sufficiently late actual
index. The extension across the puncture in the coordinate
$u=\exp(\epsilon 2\pi i z)$ is holomorphic. In particular no positive
lower bound for $|A_*|$ across the sequence is required.

Every zero of $\Delta$ in the cylinder has a representative within
one horizontal unit of the graph. Its $W$ image has exact period $h$
by Proposition~\ref{cyl:primitive}, which gives \eqref{flow:mult}
also in this case. The number of zeros in $\Omega$ is finite at
each actual index, by the collars and \eqref{flow:end}.

\sub{Bounds for the derivatives}
In the disk put $D_*=1$ and $\tau=\sup_{|z|<3/2}|\Delta(z)|$.
In the cylinder let $d(z)$ be the vertical distance to the
nearest finite cap and put $D_*(z)=(1+d(z))^{-2}$. On $\Omega$
and a collar of fixed smaller width we have
\begin{equation}\label{flow:der}
 \begin{split}
   |\Delta|+|\Delta'|&\le C\tau,\qquad
    |\Delta''|+|\Delta'''|\le C\tau D_* ,\\
   &\tau\to0,\qquad \iint_\Omega D_*\,dA\le C .
 \end{split}
\end{equation}
Here $dA$ is flat area. In the disk use Cauchy's estimates
with a fixed radius. In the cylinder apply them in the plane
lift on disks of radii $c(1+d(z))$ with a fixed small $c>0$.
These disks fit in the strip with its original collar, and the
area bound follows from $\int_0^\infty(1+t)^{-2}\,dt=1$ at
each finite end. In both domains $D_*$ is bounded above and
comparable at points a bounded distance apart in the domain
and its collar.

\subsection{A differential adapted to one iterate}

For $u$ near zero define
\begin{equation}\label{flow:coeff}
 \begin{split}
 \phi(u)&=\frac{u}{\log(1+u)},\\
 \psi(u)&=-\int_0^1
        \left(\frac{t\phi'(u)}{1+tu}
              -\frac{t^2\phi(u)}{2(1+tu)^2}\right)dt .
 \end{split}
\end{equation}
We take the small branch of the logarithm and $\phi(0)=1$.
Use the meromorphic differential and reciprocal vector field
\begin{equation}\label{flow:omega}
 \omega=\eta\left(
       \frac{\phi(\Delta')}{\Delta}+\psi(\Delta')\Delta''
                 \right)dz,\qquad X=\frac1{\omega/dz}.
\end{equation}
The real flow of $X$ has unit positive velocity in every local
primitive of $\omega$ away from its poles. The factor $\phi$ gives
exact time $\eta$ for an affine step. The term with $\psi$ will
cancel the first error from the second derivative.
If $\Psi'=\psi$ near zero, the second term of
\eqref{flow:omega} is $\eta\,d(\Psi(\Delta'))$, even on the
cylinder, so it leaves residues and periods unchanged.

Write $\widehat\Omega$ for the compact surface obtained by
adjoining the caps and filling any infinite end by the point
$u=0$ in the coordinate following \eqref{flow:end}. It is a
closed disk or annulus. The symbol $|\omega|^2$ denotes the
area form $|\omega/dz|^2\,dA(z)$, independent of the chart.

\begin{lemma}\label{flow:periods}
On $\widehat\Omega$ the form $\omega$ has no zeros. Its poles
are simple, at the zeros of $\Delta$ and at the added point of
any infinite end. The vector field $X$ is holomorphic and in
the original coordinates $X=(1+O(\tau))\Delta/\eta$. We have
\begin{equation}\label{flow:periodbound}
       E=\int_{\partial\widehat\Omega}|\omega|=o(1),\qquad
       2\pi\sum_{z\in\widehat\Omega}
                    \re\operatorname{Res}_z\omega\le E ,
\end{equation}
each summand being nonnegative. For every piecewise smooth
Jordan curve $\gamma$ in $\widehat\Omega$ avoiding the poles,
\begin{equation}\label{flow:smallperiod}
                   \left|\im\int_\gamma\omega\right|\le E .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{flow:der}, the factor in $\omega$ after extracting
$\eta\,dz/\Delta$ differs from one by $O(\tau)$. This proves the
claims about zeros and $X$, and gives the cap bound by
\eqref{flow:cap}. At a zero $z$ of $\Delta$ put
$\lambda=1+\Delta'(z)$. By \eqref{flow:mult}, $\Delta'(z)\ne0$ and
\[
 \operatorname{Res}_z\omega=\frac{\eta}{\log\lambda},\qquad
 \re\operatorname{Res}_z\omega
       =\frac{\eta\log|\lambda|}{|\log\lambda|^2}\ge0 .
\]
At a filled end we have $dz=du/(\epsilon 2\pi i u)$.
The coefficient of $dz$ in $\omega$ extends in $u$ with value
$\eta/A_*\ne0$ since the derivatives of $\Delta$ tend to zero.
The pole is simple and its residue $r$ satisfies
\[
 r=\frac{\eta}{\epsilon 2\pi i A_*},\qquad
 \re r=-\frac{\eta\epsilon\im A_*}{2\pi |A_*|^2}\ge0
\]
by \eqref{flow:end}. In the filled coordinate the velocity
is therefore $u/r+O(u^2)$.

Orient the boundary circles $C$ as boundaries of
$\widehat\Omega$ and put $b_C=\im\int_C\omega$. By the
residue theorem $2\pi$ times the sum of the real parts equals
$\sum_C b_C\le E$. An interior Jordan curve $\gamma$ separates
the disk or annulus into two sides. Applying the residue theorem
on both sides and using nonnegativity gives
\[
     -\sum_{C\ {\rm left}} b_C
           \le\im\int_\gamma\omega\le\sum_{C\ {\rm right}} b_C .
\]
Both bounds have modulus at most $E$. If $\gamma$ meets the
boundary, move the circles slightly outward through pole-free
collars. This preserves the $b_C$.
\end{proof}

\begin{corollary}[Direction of a small step]\label{cyl:integral}
Work in the affine coordinate and with either limit convention of
Section~\ref{cyl:section}. In particular, in the two-index case
$h\to\infty$ in the inner limit for a large set of outer indices.
Assume \eqref{cyl:input} and \eqref{cyl:primitive-input}. Suppose
that $\eta\to0^+$ and
\[
             A^{-1}FA(z)=z+\eta v+o(\eta)
                      \quad\text{on plane compacta},\qquad v\ne0 .
\]
Then
\begin{equation}\label{cyl:generator}
                         \im(1/v)=0 .
\end{equation}
\end{corollary}
\begin{proof}
Use Proposition~\ref{cyl:primitive} with $\theta=\eta$. On
$[0,1]$ the maps $A^{-1}W$ tend to the identity with derivatives.
By \eqref{cyl:equations},
\[
          A^{-1}W(z+\Delta(z))-A^{-1}W(z)=\eta v+o(\eta).
\]
The secants of $A^{-1}W$ tend uniformly to one, so
$\Delta/\eta\to v$ on this segment. The integral of $\omega$
over the corresponding horizontal circle tends to $1/v$ by
\eqref{flow:omega} and \eqref{flow:der}. Its imaginary part
tends to zero by \eqref{flow:smallperiod}.
\end{proof}

\begin{lemma}\label{flow:step}
Define the error for a single step, away from the poles of $\omega$, by
\[
                    \Lambda(z)=\int_z^{Lz}\omega-\eta ,
\]
where the integral uses the short straight segment, in the lift in the
cylinder case. Then $\Lambda$ extends holomorphically across the poles,
is periodic in the cylinder case, and satisfies
\begin{equation}\label{flow:steperror}
             |\Lambda(z)|\le C\eta\tau D_*(z)|\Delta(z)|^2
                              \qquad (z\in\Omega).
\end{equation}
\end{lemma}

\begin{proof}
Write $b=\Delta(z)\ne0$, $u=\Delta'(z)$, $v=\Delta''(z)$ and substitute
$z+tb$, $0\le t\le1$. The segment lies within the available collar by
\eqref{flow:der}. With $D_*=D_*(z)$, the same estimates give
\[
 \begin{split}
 \frac{\Delta(z+tb)}{b}
       &=1+tu+\tfrac12t^2 b v+O(\tau D_*|b|^2),\\
 \Delta'(z+tb)&=u+t b v+O(\tau D_*|b|^2),\\
 \Delta''(z+tb)&=v+O(\tau D_*|b|).
 \end{split}
\]
In particular the first expression stays away from zero, uniformly
even for arbitrarily small $|b|$. The integral divided by $\eta$ is
the integral from 0 to 1 of
\[
 \frac{\phi(u)}{1+tu}
 + b v\left(\frac{t\phi'(u)}{1+tu}
       -\frac{t^2\phi(u)}{2(1+tu)^2}+\psi(u)\right)
 + O(\tau D_*|b|^2).
\]
Here products involving $|v|^2$ use $|v|^2\le C\tau D_*$.
The first term integrates to $\phi(u)\log(1+u)/u=1$ with its value
at zero understood. The coefficient of $b v$ integrates to zero by
\eqref{flow:coeff}. This gives \eqref{flow:steperror} and removability.
Holomorphy off the poles follows from the segment parameterization.
In the cylinder, periodicity follows from the formula. At any
filled end the periodic error is bounded by \eqref{flow:steperror}
and therefore also has a removable singularity in the $u$ coordinate.
\end{proof}

\subsection{First return of the real flow}

Pull the differential back by $z=\sigma u$. By \eqref{flow:micro},
\eqref{flow:der} and \eqref{flow:omega} the pullback is holomorphic
on every fixed disk about zero eventually, and
\[
              \frac{\sigma\eta}{\Delta(\sigma u)}
                   (1+O(\tau))\,du\longrightarrow du/v_* .
\]
Fix $M>10^4(1+R_1)$ and use a primitive vanishing at zero on
$D(0,4M)$. By convergence with derivatives it is univalent on
$D(0,3M)$ and its image contains the closed square
$|\re w|,|\im w|\le M$, by the argument principle. Write
$\widehat\Phi_0$ for its inverse on a neighborhood of this square.
Then $\widehat\Phi_0(w)\to v_*w$ with derivatives there. In the
original $z$ coordinate the inverse is
\begin{equation}\label{flow:initial}
       \Phi_0(w)=\sigma\widehat\Phi_0(w),\qquad
                         \Phi_0'=X(\Phi_0).
\end{equation}
Since $\sigma\to0$, its image lies in a shrinking disk about
zero. Thus $\Phi_0$ is univalent into $\Omega$, and in the
cylinder the lift satisfies
\begin{equation}\label{flow:graphoffset}
      |\re\Phi_0(w)-x_0(\im\Phi_0(w))|<1/3
\end{equation}
by $x_0(0)=0$ and $x_0'=o(1)$.

Take the transversal $\Sigma(t)=\Phi_0(it)$, $|t|\le d_1=M/2$.
The first positive return to $\Sigma$ and the first contact
with any cap take time at least $t_0=M/2$, since the velocity
in the initial square is $+1$.

\begin{lemma}\label{flow:interval}
After selection there is a fixed open interval $I$ of length
$M/10$ with closure in $(-d_1,d_1)$ such that all positive
trajectories from $\Sigma(t)$, $t\in I$, return to $\Sigma$
before meeting any cap. They have a common first return time
$T\ge t_0$ and returning height $t+\delta$, with a common real
$\delta=o(1)$. Both $T$ and $\delta$ may depend on the index.
\end{lemma}

\begin{proof}
For each cap $C$ let $H_C$ consist of the heights for which
the trajectory meets $C$ in finite positive time before meeting
any other cap or returning to $\Sigma$. We have $\diam H_C\le2E$.
Indeed for two distinct such heights the trajectories up to first contact are simple
and disjoint. A repetition would give a periodic trajectory by
uniqueness, and an intersection would give a meeting with $\Sigma$
before contact, by following back through the shorter elapsed
time. Close the two arcs by the intervening part of $\Sigma$
and an arc of $C$. This is a piecewise smooth Jordan curve,
even when first contact is tangential. Each trajectory integral
is real. The integral over the cap arc has modulus at most $E$,
and the imaginary integral over the closed curve has modulus
at most $E$ by \eqref{flow:smallperiod}. Their imaginary parts
differ, up to sign, by the difference of the initial heights.

Similarly, when a first return to $\Sigma$ precedes cap contact,
the height change has modulus at most $E$. If the endpoints
differ, close the first return arc by a subsegment of $\Sigma$
and apply \eqref{flow:smallperiod}. The arc is simple by the
first return condition and uniqueness of the flow. Indeed,
a coincidence at times $0\le t_1<t_2$ would give a return at
$t_2-t_1$. Thus only the two endpoints can coincide, in which
case the trajectory itself is a Jordan curve.

Take three disjoint closed intervals of length $M/10$ in
$(-d_1,d_1)$. Since $E\to0$ and there are at most two caps,
after selection one of these intervals $I_0$ contains no
height reaching a cap first. We show that there is a first
return from $I_0$ at some finite time, working now at one
actual index.

At each pole of $\omega$, with residue $r\ne0$, there is a
local coordinate $\zeta$ centered at the pole in which
$\omega=r\,d\zeta/\zeta$. Indeed in a centered coordinate $u$
write $\omega=r\,du/u+dg$ and take $\zeta=u\exp(g/r)$.
The real flow is $\zeta(t)=e^{t/r}\zeta(0)$, with
$\re(1/r)\ge0$. Thus a trajectory from $\Sigma$ cannot enter
a sufficiently small open coordinate disk about this pole.
Removing such disks, disjoint from $\Sigma$, leaves a compact
set $K$ of finite area $\int_K|\omega|^2$. This area need
not be bounded as the data vary.

In a plane coordinate on the disk or annulus, using the exponential
coordinate on a cylinder, extend the real vector field smoothly
with compact support by a cutoff equal to one on a neighborhood
of $\widehat\Omega$. This is possible by the collars and the
holomorphic extension at a filled end. Write $\varphi^t$ for
this complete real flow. Set
\[
 T=\inf\{t\ge t_0:\ \varphi^t(\Sigma(I_0))\cap\Sigma\ne\varnothing\},
\]
with $T=\infty$ for the empty set. The set of times is closed
by compactness of $I_0$ and $\Sigma$. There is no cap contact up
to and including $T$ at any finite time. A first contact
at such a time would precede every return, since the caps miss
$\Sigma$, contrary to the choice of $I_0$. Thus the flow uses the
original holomorphic vector field and stays in $K$.

On $0\le t<T$, $v\in I_0$, the map
$P(t,v)=\varphi^t(\Sigma(v))$ is injective. Flowing backwards
from a coincidence would give either equal initial points at
equal times or an earlier return. In local holomorphic coordinates
both $\partial_v P$ and $iX(P)$ solve
$\dot V=X'(P)V$ with the same initial value. Hence
$P^*\omega=dt+i\,dv$. For any $0<L<T$, change of variables gives
\[
                    L|I_0|\le\int_K|\omega|^2<\infty .
\]
Thus $T<\infty$ and the infimum is attained at some $v_0\in I_0$.
Write the returning height as $v_0+\delta$, where
$|\delta|\le E$. The maps
\[
           v\longmapsto\varphi^T(\Sigma(v)),\qquad
           v\longmapsto\Sigma(v+\delta)
\]
agree at $v_0$ and both solve the equation with velocity $iX$,
since $\partial_v P=iX(P)$ extends to $t=T$ by continuity.
The second is defined on all of $I_0$ by its fixed margin.
Hence they coincide there. Taking $I$ to be the interior of
$I_0$ proves the lemma.
\end{proof}

\subsection{Approximation through an entire return}

Use the parameterization from the proof of Lemma~\ref{flow:interval},
\begin{equation}\label{flow:rectangle}
       \Phi(t+iv)=\varphi^t(\Sigma(v)),\qquad
                  0\le t\le T,\quad v\in I .
\end{equation}
It is holomorphic in the interior and one-to-one on
$0\le t<T$, in the cylinder case with values in the cylinder
itself.

Replace $I$ by its concentric half. By the initial square,
the equation for the returning height and $\delta=o(1)$,
the map extends holomorphically to
\[
            \mathcal R=\{t+iv:-d_2<t<T+d_2,\ v\in I\}
\]
with $d_2=M/16$, so $4d_2<t_0$. On $|\re w|<d_2$ the map
agrees with $\Phi_0(w)$ in $\Omega$. On $|\re w-T|<d_2$ it agrees
with $\Phi_0(w-T+i\delta)$ there. Indeed each of these formulas
solves the same differential equation with the prescribed values
on the corresponding vertical segment. The fixed margins in the
initial chart allow one choice of $d_2$ throughout.
The added pieces $t<0$ and $t\ge T$ have disjoint images. In
the initial square their real coordinates are respectively
negative and nonnegative. Their union and the original half-open
rectangle are each mapped injectively to $\Omega$, so the total
multiplicity is at most two. In the cylinder take the holomorphic
lift to the plane on the simply connected rectangle,
choosing the initial representative on the left. We denote it again
by $\Phi$. There is one integer $J_0$ such that
\begin{equation}\label{flow:ends}
       \Phi(w)=\Phi_0(w-T+i\delta)+J_0
                 \qquad (|\re w-T|<d_2,\ \im w\in I).
\end{equation}
The integer is constant by continuity. In fact $|J_0|\le1$,
since closing the first return arc along $\Sigma$ gives a simple
closed curve whose winding around the cylinder is $J_0$.
In the disk we use $J_0=0$.

\begin{lemma}\label{flow:shadow}
Let $\mathcal B$ be the open square of half side $M/200$ centered
at the midpoint of $iI$. For $w\in\mathcal B$ and real $|s|<2$
put $m_s=\lfloor(T+s)/\eta\rfloor$. Then
\begin{equation}\label{flow:approx}
       L^{m_s}\Phi(w)=\Phi\bigl(w+m_s\eta+e_s(w)\bigr),
                \qquad \sup_{|s|<2}\sup_{\mathcal B}|e_s|=o(\eta^2).
\end{equation}
This is an identity in the plane lift. The error is holomorphic, all
intermediate iterates are defined, and the final time parameter lies
in the right edge neighborhood in \eqref{flow:ends}.
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \fill[linkblue!9] (-1.15,-1.06) rectangle (1.15,1.06)
                       (7.85,-1.06) rectangle (10.15,1.06);
  \draw[linkblue] (-1.15,-1.06) rectangle (10.15,1.06);
  \draw[linkblue,densely dashed] (1.15,-1.06)--(1.15,1.06)
                                  (7.85,-1.06)--(7.85,1.06);
  \draw[linkblue,thick] (0,-1.06)--(0,1.06) (9,-1.06)--(9,1.06);
  \node[above,linkblue] at (0,1.09) {$\Phi_0(w)$};
  \node[above,linkblue] at (8.85,1.09) {$\Phi_0(w-T+i\delta)+J_0$};
  \node at (4.5,.68) {$\mathcal R$};
  \filldraw[fill=accent!15,draw=accent] (-.21,-.21) rectangle (.21,.21);
  \node[accent] at (-.57,.49) {$\mathcal B$};
  \draw[black!50,densely dotted] (.02,.02) -- (9.55,.02);
  \draw[accent,thick,->] (.02,.02) -- (1.3,.055) -- (2.57,.08)
     -- (3.81,.065) -- (5.07,.012) -- (6.34,-.018) -- (7.61,.009) -- (8.87,.049);
  \foreach \x/\y in {.02/.02,1.3/.055,2.57/.08,3.81/.065,5.07/.012,6.34/-.018,7.61/.009,8.87/.049}{
    \fill[accent] (\x,\y) circle (1.65pt);}
  \node[below,accent] at (.40,-.26) {$w_0$};
  \node[below,accent] at (8.49,-.23) {$w_{m_s}$};
  \draw[<->,black!65] (-1.40,-1.06)--node[left] {$I$} (-1.40,1.06);
  \foreach \x/\lab in {-1.15/{-d_2},0/0,9/T,10.15/{T+d_2}}{
     \node[below] at (\x,-1.10) {$\lab$};}
\end{tikzpicture}
\caption{One return in the time plane, with the middle interval compressed.}\label{fig:time}
\end{figure}

\begin{proof}
Figure~\ref{fig:time} shows the two regions where the chart has
an explicit formula. The number of discrete steps between them
can be arbitrarily large. We estimate the sum of the errors over
all the steps by a single integral.
Write $\lambda_*(w)=\Lambda(\Phi(w))$. By
Lemma~\ref{flow:periods} and $\Phi'=X(\Phi)$,
$|\Delta(\Phi)|\le C\eta|\Phi'|$. Lemma~\ref{flow:step}, the area
formula with multiplicity, and \eqref{flow:der} give
\begin{equation}\label{flow:area}
 \begin{split}
   \iint_{\mathcal R} |\lambda_*|\,dA
     &\le C\eta^3\tau
       \iint_{\mathcal R}D_*(\Phi(w))|\Phi'(w)|^2\,dA(w)\\
     &\le 2C\eta^3\tau\iint_\Omega D_*\,dA
      =O(\eta^3\tau)=o(\eta^3).
 \end{split}
\end{equation}
In the cylinder this change of variables uses the projection of $\Phi$
to $\Omega$. The integrand is well defined there by periodicity.
The bound is independent of the duration $T$ and of $J_0$.

Whenever $w$ has fixed positive distance from the boundary of
$\mathcal R$, there is an exact one-step identity
\begin{equation}\label{flow:onestep}
         L\Phi(w)=\Phi\bigl(w+\eta+\lambda_*(w)\bigr).
\end{equation}
Let $z=\Phi(w)$ and $b=\Delta(z)$. All values of the rectangle
are regular points of the flow, so $b\ne0$. In the plane lift put
\[
             \gamma(t)=w+\int_z^{z+tb}\omega,\qquad 0\le t\le1 .
\]
The segment is in the domain with its collar, and
$\Delta(z+tb)/b=1+O(\tau)$ by \eqref{flow:der}. Thus
$\gamma'(t)=\eta(1+O(\tau))$ and $\gamma$ stays in
$D(w,2\eta)\subset\mathcal R$. Both $\Phi(\gamma(t))$ and
$z+tb$ solve the real parameter equation
$Z'(t)=\gamma'(t)X(Z(t))$ with $Z(0)=z$ in the lifted domain
with its collar. By uniqueness they agree for $0\le t\le1$.
At $t=1$ this is \eqref{flow:onestep}.

For $w\in\mathcal B$ we have $|\re w|<d_2/4$ and $\im w$ a
fixed positive distance from the endpoints of $I$. Since $2<d_2/4$,
the segments from
$w$ to $w+m_s\eta$ have a common positive margin in $\mathcal R$ for
all sufficiently late indices. Starting at $w_0=w$, form
\[
                 w_{j+1}=w_j+\eta+\lambda_*(w_j).
\]
The real increments are at least $\eta/2$ by
\eqref{flow:steperror} and the uniform upper bounds on $D_*$ and
$|\Delta|$. For any initial part staying within half the margin of
the ideal points $w+j\eta$, take disks about its points of a fixed
radius $r$ less than a quarter of that margin. They are contained
in $\mathcal R$ and have multiplicity at most $1+4r/\eta$ by the
separation in real part. The submean inequality gives, for every
such initial part through $w_{l-1}$,
\[
 \sum_{j=0}^{l-1}|\lambda_*(w_j)|
   \le\frac{1+4r/\eta}{\pi r^2}
           \iint_{\mathcal R}|\lambda_*|\,dA
   =O_r(\eta^2\tau)=o(\eta^2)
\]
by \eqref{flow:area}. In particular $w_l$ stays within half the
margin as well. Induction proves this bound throughout the iteration,
so \eqref{flow:onestep} applies at every step. The resulting
$e_s(w)=w_{m_s}-w-m_s\eta$ is holomorphic by composition. The
bounds on $\mathcal B$ and $|s|$ place the final point in the
neighborhood of \eqref{flow:ends}.
\end{proof}

\subsection{Realization by positive iterates}

\begin{proof}[Completion of the proof of Lemma~\ref{flow:local}]
Put $\Pi=W\Phi_0$ on the initial square. This chart is univalent
since the image of $\Phi_0$ lies in the univalence disk of $W$ at
zero. For $|s|<2$ put
\[
                 w_{\rm end}=w+m_s\eta+e_s(w)-T+i\delta .
\]
By \eqref{flow:ends} and \eqref{flow:approx},
\begin{equation}\label{flow:last}
     L^{m_s}\Phi_0(w)=\Phi_0(w_{\rm end})+J_0,\qquad
                  w_{\rm end}=w+s+o(1)
\end{equation}
on $\mathcal B$, since $\Phi$ and $\Phi_0$ agree in the left
edge neighborhood. Both $w$ and $w_{\rm end}$ lie in the
initial square with a fixed margin. In the disk we obtain
$f^{m_s h}\Pi(w)=\Pi(w_{\rm end})$ directly from the definition
of $L$. Here $m_s>0$ since $T\ge t_0>2$.

In the cylinder we track the changes of integer representative
along the moving reference graph. Put
$z_l=L^l\Phi_0(w)$ for $0\le l\le m_s$ at a point $w\in\mathcal B$.
By the proof of Lemma~\ref{flow:shadow} all $z_l$ lie at heights in
the retained strip. Choose an integer $j_l$ nearest to
$\re z_l-x_0(\im z_l)$. Then
\[
    j_0=0,\qquad j_{m_s}=J_0,\qquad |j_{l+1}-j_l|\le1 .
\]
The endpoint assertions follow from \eqref{flow:graphoffset} and
\eqref{flow:last}. For the increment bound use
$|z_{l+1}-z_l|\le C\tau$ and $x_0'=o(1)$. Each $z_l-j_l$ is within
half a unit of the corresponding graph point. Periodicity of $\Delta$
and \eqref{flow:windows} give the identities
\begin{equation}\label{flow:realize}
   f^{h-(j_{l+1}-j_l)k} W(z_l-j_l)=W(z_{l+1}-j_{l+1}).
\end{equation}
Indeed with no change of integer use $F$, with an increase by one
use $f^{h-k}$, and with a decrease by one use $G F$. The arguments
needed for each of these formulas lie in the windows with a fixed
margin. All three times are positive.

Multiplying these identities pointwise gives
\[
                f^{m_s h-J_0 k}\Pi(w)=\Pi(w_{\rm end})
                      \qquad(w\in\mathcal B).
\]
The integers at intermediate steps may depend on $w$. Their
increments sum to $J_0$, so the same time
$m_s h-J_0 k\ge m_s(h-k)>0$ works throughout the square,
including at ties in the rounding rule.

Set $U=B^{-1}\Pi$. By \eqref{flow:micro} and
\eqref{flow:initial}, $U(w)\to v_*w$ with derivatives on compact
subsets of the initial square. Let $D_1$ have radius $R_1$ and
the same center as $v_*\mathcal B$, so
$\ov{D_1}\subset v_*\mathcal B$. By the argument principle,
$w=U^{-1}(u)$ lies in $\mathcal B$ for all $u\in\ov{D_1}$
eventually. Both $w$ and $w_{\rm end}$ lie in a fixed smaller
concentric square. On this convex square put
$\kappa=\sup |U'-v_*|=o(1)$. With the positive time $j_s$
just obtained, integration along the joining segment gives
\[
 \begin{aligned}
 |B^{-1}f^{j_s}B(u)-u-sv_*|
    &=|U(w_{\rm end})-U(w)-sv_*|\\
    &\le \kappa |s|+(1+\kappa)(\eta+E+o(\eta^2)).
 \end{aligned}
\]
The bound is uniform in $u\in\ov{D_1}$ and $|s|<2$ by
\eqref{flow:last} and the uniform partial sum estimate in
Lemma~\ref{flow:shadow}. This proves \eqref{flow:reverse}.
\end{proof}

\section{The scale of the first small return}\label{rev:section}
\running{THE FIRST SMALL RETURN}

We now find the disk or cylinder needed in Lemma~\ref{flow:local}.
We work with a fixed rational map $f$ and an invariant Julia field
$\mu$ of modulus zero or one. The only use of the field in this
section is to control the size of disks meeting a parabolic orbit.

\subsection{Transverse size at a parabolic point}

We first give a quantitative form of the restriction on a regular
patch near a parabolic point. The scale in this estimate is the size
of one tangent displacement.

\begin{lemma}\label{term:petal}
In a finite affine coordinate let $a$ be a parabolic periodic point.
Write $S=f^l$ for the least positive return with multiplier one at $a$,
and suppose
\[
             S(a+z)-a=z+c z^{m+1}+O(z^{m+2}),
                 \qquad c\ne0,\quad m\ge1 .
\]
Let $B(u)=x+\ell u$ with $x\to a$ and $0<|\ell|\to0$. If $B^*\mu$
has a regular patch at the origin, then
\begin{equation}\label{term:petalscale}
                        |\ell|=O(|x-a|^{m+1}).
\end{equation}
\end{lemma}

\begin{proof}
Translate $a$ to zero and put $E=|\ell|$. Suppose
$|x|^{m+1}=o(E)$. Apply Lemma~\ref{base:good} on a disk
compactly contained in the regular patch. At each index choose
a good point $u_0$ in the concentric disk of half the radius.
Then $y=B(u_0)$ is a nonperiodic Julia point. Any disk about
$y$ of radius $o(E)$ pulls back inside the disk of application
eventually. Its Fatou area fraction tends to zero since the
limiting field has modulus one and the original field vanishes
almost everywhere on $F$. Also $|y|^{m+1}=o(E)$ since $u_0$
stays bounded.

As in Lemma~\ref{base:periodic}, put $w(z)=-1/(mc z^m)$.
The map $S$ in this coordinate, on any local branch near infinity,
has the form
\[
               w\longmapsto w+1+O(|w|^{-1/m}),\qquad
                    \text{derivative }1+O(|w|^{-1-1/m}).
\]
Fix $M$ large. Follow $w_j=w(S^j y)$ until the first $n$ with
$|w_n|\le M$. Until then the real parts increase by at least
$1/2$. The exit must occur, since otherwise the orbit would
enter a right half-plane in the parabolic basin. We have
$M-2\le |w_n|\le M$ and
\[
                  \sum_{j<n}|w_j|^{-1-1/m}=O(M^{-1/m}).
\]
For the sum, use the spacing of the real parts, bounding the
terms with $|\re w_j|\le M$ by $M^{-1-1/m}$.

Let $Z$ be the inverse branch of $w$ at $w_0$ taking $w_0$ to
$y$. Each coordinate step is defined on $D(w_j,2)$, using the
branch at $S^j y$. The derivative estimate and the sum show that
the composition through each time $j\le n$ maps $D(w_0,1)$ into
$D(w_j,2)$ with derivative $1+O(M^{-1/m})$. Indeed the product
stays this close to one, and integration on radial segments
preserves the margin by induction. The consecutive inverse
coordinates agree by continuation from their values at the centers.
Put $P(u)=S^n Z(w_0+u)$ on $\D$. Each step in the $w$ coordinate
is univalent by its derivative bound. The last inverse coordinate
has derivative bounded above and away from zero at $w_n$, since
$M-2\le|w_n|\le M$. Thus $P$ is univalent with $|P'(0)|\asymp_M 1$,
and $P(D(0,1/2))$ contains a disk of fixed radius about $P(0)$.

As $P(0)$ stays in a compact annulus and $F(f)$ is open and dense
by the existence of a parabolic basin, each of these image disks
contains a Fatou disk of uniformly positive radius. Indeed a
smaller Fatou disk chosen for any one center works on a neighborhood
of it, and a finite cover suffices. Distortion bounds $|P'|$ on
$D(0,1/2)$, so the preimage there of the Fatou disk has area bounded
below. Its image under $u\mapsto Z(w_0+u)$ lies in $F(f)$ by complete
invariance. Since $|Z'|\asymp |y|^{m+1}$ on $D(w_0,1)$, we obtain
\[
 \Area\bigl(F(f)\cap D(y,C|y|^{m+1})\bigr)\ge c_0|y|^{2m+2}
\]
for fixed $c_0,C>0$. The radius is $o(E)$, a contradiction.
\end{proof}

\subsection{The largest disk of univalence}

Choose a fixed affine coordinate with a critical point of $f$ at
infinity. The centers used below stay in a bounded set of this
coordinate.

\begin{proposition}[Translations of both signs]\label{term:reverse}
Let $B(u)=x+\ell u$ with $|x|=O(1)$ and $E=|\ell|\to0$, $E>0$.
Suppose $B^*\mu$ has a regular patch at zero and, for positive
integer times $h$, $F=f^h$ satisfies
\begin{equation}\label{term:shift}
     B^{-1} F B(u)=u+\eta v+o(\eta),\qquad
               \eta\to0^+,\quad |v|=1
\end{equation}
on plane compacta. Suppose that
\begin{equation}\label{term:proper}
              \min_{0<j<h}|f^j(x)-x|/E\longrightarrow\infty ,
\end{equation}
with the empty minimum equal to $+\infty$. Then for any prescribed
$R_1>0$ there is, after selection, a fixed disk $D_1$ of radius
$R_1$ and a choice of positive integer times $j_s$ depending on the
index and on $s\in(-2,2)$ such that
\[
 \sup_{\substack{|s|<2\\u\in\ov{D_1}}}
                |B^{-1}f^{j_s} B(u)-u-sv|\longrightarrow0 .
\]
\end{proposition}

\begin{proof}
Let $R=\rho(x)$ be the supremum of the radii of the disks at $x$ on
which $F$ is holomorphic with finite values and univalent, as in
Lemma~\ref{lat:nearest}. We have $R/E\to\infty$, since on any fixed
closed disk in $B$ coordinates the derivative in \eqref{term:shift}
tends uniformly to one. Also $R\le |x-c_*|=O(1)$ for any finite
critical point $c_*$ of $f$. Put
\[
                   H(z)=\frac{F(x+Rz)-x}{R}.
\]
This map is univalent on $\D$, $H(0)\to0$, and $H'(0)\to1$.
By distortion take a limit $H_*$ on compact subsets of $\D$.

\sub{A nonidentity limit}
Suppose $H_*$ differs from the identity. For some $m\ge2$ and
$c\ne0$ we have
\[
                    H_*(z)=z+c z^m+O(z^{m+1}).
\]
Choose $\alpha\to0^+$ so slowly that
\[
      E/R=o(\alpha),\qquad
      \eta=o(\alpha^{m-1}),\qquad
      \max_{|z|\le1/2}|H(z)-H_*(z)|=o(\alpha^m).
\]
These are three vanishing quantities to be compared with fixed powers
of $\alpha$. In the chart $W(z)=x+\alpha R z$ put
$L=W^{-1}F W=\id+\Delta$. Then
\begin{equation}\label{term:circle}
       \Delta(z)=\frac{H(\alpha z)-\alpha z}{\alpha}
              =\alpha^{m-1}\bigl(c z^m+o(1)\bigr)
                      \qquad (|z|\le2),
\end{equation}
uniformly. In particular $\eta=o(\min_{|z|=1}|\Delta(z)|)$.
At zeros of $\Delta$ in $\D$ the multipliers $L'$ tend uniformly
to one. They are nonattracting eventually by finiteness of the
attracting cycles at this fixed map.

We check that none of these multipliers can equal one at late
indices. Otherwise there is a physical parabolic point $a$ with
$|x-a|\le\alpha R$. By Lemma~\ref{base:periodic} we can take $a$ fixed
after selection. Write $S=f^l$ for its least tangent return, so
$h=bl$ with $b$ a positive integer. Indeed the exact period divides
$h$, and the order of the cycle multiplier divides the number of
repetitions. Write
\[
      S(a+z)-a=z+c_1 z^{e+1}+O(z^{e+2}),
                         \qquad e\ge1,\quad c_1\ne0 .
\]
The coefficient of degree $e+1$ of $F=S^b$ at $a$ is $bc_1$ by
composition. The coefficient at $(a-x)/R$ for $H$ is therefore
$bc_1 R^e$. It is bounded by Cauchy's estimates since
$|(a-x)/R|\le\alpha$ and $H$ converges on compact sets. Thus with
$r=|x-a|$ we have $b r^e=O(\alpha^e)=o(1)$.

We have $r>0$ eventually by \eqref{term:shift}. For $0\le j\le b$
the points $S^j(x)$ are within $O(jr^{e+1})$ of $x$, by summing
the step bounds as long as $|S^j(x)-a|\le2r$. The estimate
$b r^e=o(1)$ ensures this last condition throughout by induction.
It follows that each step is
$c_1(x-a)^{e+1}(1+o(1))$ uniformly, whence
\[
          F(x)-x=bc_1(x-a)^{e+1}(1+o(1)).
\]
By \eqref{term:shift}, $|F(x)-x|=o(E)$, giving $r^{e+1}=o(E)$.
This contradicts Lemma~\ref{term:petal}. The argument includes
bounded $h$.

We may now apply Lemma~\ref{flow:local}(i) with
$\sigma=\ell/(\alpha R)$. Indeed $|\sigma|\to0$,
$W(\sigma u)=B(u)$ and
\[
   \frac{\Delta(\sigma u)}{\sigma\eta}
             =\frac{B^{-1}F B(u)-u}{\eta}\longrightarrow v .
\]
Together with \eqref{term:circle} and \eqref{flow:mult}
this gives the conclusion.

\sub{The identity limit}
It remains to consider $H_*=\id$. In this case $h\to\infty$.
Indeed on a subsequence with fixed $h$ and $x\to x_*$ we would have
$F(x_*)=x_*$ and $F'(x_*)=1$ by \eqref{term:shift}. Local univalence
of the fixed map $F$ would keep $R$ bounded below. A further limit
with $R$ tending to a positive number would give $F=\id$ on an
open disk, impossible by the degree.

Take a time $0<k<h$ of least displacement at $x$ among all proper
positive times. Write $G=f^k$, $d_0=G(x)-x$. By \eqref{term:proper}
we have $|d_0|/E\to\infty$. In particular
\[
                     0<|F(x)-x|=o(|d_0|).
\]
The choice of the largest radius $R$ and the identity convergence of
$H$ now verify all hypotheses of Lemma~\ref{lat:nearest}. It gives
$|d_0|=o(R)$ and \eqref{cyl:input} in the chart $A(z)=x+d_0z$.
Minimality gives \eqref{cyl:primitive-input}.
Apply Proposition~\ref{cyl:primitive} with
$\theta=\eta$, retaining its notation $W,L=\id+\Delta$.

Set $\sigma=\ell/d_0$, so $|\sigma|\to0$. At the graph point $0$,
$W(0)=x$ and $A^{-1}W\to\id$ with derivatives on a fixed disk by
\eqref{cyl:windows}. Hence
\[
         U(u)=B^{-1}W(\sigma u)
               =\frac{A^{-1}W(\sigma u)}{\sigma}
                    \longrightarrow u
\]
with derivatives on compact subsets of $\C$. To estimate the
displacement itself, write $Q=A^{-1}W$ and $z=\sigma u$. Since
$B(u)=A(\sigma u)$, equation \eqref{cyl:equations} gives
\begin{equation}\label{term:conjugate}
 \frac{\Delta(z)}{\sigma}\int_0^1 Q'(z+t\Delta(z))\,dt
       = (B^{-1}F B)(U(u))-U(u)=\eta(v+o(1)).
\end{equation}
The segment in the integral stays in a fixed disk about zero
by $|\Delta|\le 2\tau$. The integral tends to one uniformly for
$u$ on compact sets, so $\Delta(\sigma u)/(\sigma\eta)\to v$.
Together with $U(u)\to u$ this is \eqref{flow:micro}.
Apply Lemma~\ref{flow:local} in the cylinder to conclude.
\end{proof}

\section{Two independent limiting translations}\label{lat:translations}
\running{INDEPENDENT TRANSLATIONS}

The two return arguments now impose a restriction on the directions
of translations seen in a single sequence of charts. In this
section $f$ is fixed and $\mu$ is an invariant Julia field with
$|\mu|\in\{0,1\}$ almost everywhere.

\begin{proposition}\label{lat:independent}
Let $f,\mu$ be as above.
Suppose $Y_n$ are univalent charts into $\sph$ on disks exhausting
$\C$, and for positive times $p=p_n$, $u=u_n$ we have
\begin{equation}\label{lat:twolimits}
 \begin{aligned}
   Y_n^{-1} f^p Y_n&\longrightarrow z+A,\\
   Y_n^{-1} f^u Y_n&\longrightarrow z+B,\\
   Y_n^*\mu&\longrightarrow\nu\ne0 .
 \end{aligned}
\end{equation}
The first two maps are assumed defined on each compact disk
eventually, with locally uniform convergence, and the third limit
is a constant in $L^1_{\rm loc}$. Then $A,B$ are linearly
dependent over $\R$.
\end{proposition}

We first make the two translations exact. In the new coordinates
all bounded translations by iterates are described by two vectors
with integer coefficients. We must take the two shortest independent
vectors in this description, since the original times may miss
shorter returns. The argument will use only local identities on
disks, with a bound on the size of each intermediate translation.

\subsection{Straightening the two translations}

\begin{lemma}\label{lat:straighten}
Suppose \eqref{lat:twolimits} holds with independent $A,B$.
There are univalent holomorphic changes of parameter $C_n$
tending to the identity locally on $\C$ and vectors
$A_n\to A$, $B_n\to B$ such that for $Y=Y_n C_n$,
\begin{equation}\label{lat:straight}
          f^pY(z)=Y(z+A_n),\qquad f^uY(z)=Y(z+B_n)
\end{equation}
on disks exhausting $\C$. In these charts $Y^*\mu\to\nu$.
\end{lemma}

\begin{proof}
Write $M_1,M_2$ for the maps on the first two lines of
\eqref{lat:twolimits} and set $\lambda(m)=m_1 A+m_2 B$
for $m=(m_1,m_2)\in\Z^2$. On any fixed disk, for any fixed
finite list of indices $m$, we have the commuting compositions
\[
                  M_m=M_1^{m_1} M_2^{m_2}
                            \longrightarrow z+\lambda(m).
\]
Here negative exponents use the inverse branches close to the
inverse translations. They exist on each required compact disk
by local uniform convergence and the argument principle, since
the maps are univalent on each larger fixed disk eventually by
Cauchy's estimates. To verify commutation we take a large enough
disk to contain, with margin, all intermediate images for the
finitely many words being compared. Positive steps commute there
by the equality of the actual iterates. The identities with
inverse steps follow by applying these positive identities to
the selected preimages and using uniqueness of the inverses on
the enlarged disks.

Choose a smooth nonnegative compactly supported function $\rho$
on $\C$ positive on a closed disk about zero of radius greater
than the covering radius of $\lambda(\Z^2)$. For $|z|\le R$ set
\begin{equation}\label{lat:average}
       \Theta(z)=
       \frac{\displaystyle\sum_m
          \rho(M_m(z))\big(M_m(z)-\lambda(m)\big)}
            {\displaystyle\sum_m\rho(M_m(z))}.
\end{equation}
In both sums take the finite set with $|\lambda(m)|\le R+C$,
where $C$ exceeds a support radius of $\rho$ by more than
$2|A|+2|B|+10$. For fixed $R$ the denominator is uniformly bounded
below for large indices by the covering property of the limiting
translations. We have $\Theta\to\id$ in $C^1$ by finite
convergence, including derivatives. Reindexing the sums gives
\begin{equation}\label{lat:reindex}
                  \Theta M_1=\Theta+A,\qquad
                  \Theta M_2=\Theta+B
\end{equation}
on $|z|\le R/2$ for all sufficiently large fixed $R$ and then
large indices. Indeed a change of index by either basis step
contributes exactly the corresponding constant in the numerator
times the denominator. The terms lost or gained at the edge of
the finite list vanish by the strict margin on the support,
using the finite convergence also for the shifted list.

Let $R\to\infty$ sufficiently slowly that \eqref{lat:reindex}
holds and $\|\Theta-\id\|_{C^1(\ov{D(0,R)})}\to0$. Thus
$\Theta$ is a diffeomorphism onto its image there, with inverse
defined on expanding disks. By \eqref{lat:reindex} the Beltrami
coefficient of $\Theta^{-1}$ is periodic with periods $A,B$ in
the interior, since a shift in the source corresponds to
postcomposition with a holomorphic map. Extend this coefficient
from a fixed fundamental parallelogram by periodicity to the
plane. The extension agrees with the original coefficient on
smaller expanding disks. Indeed for a point in such a disk
subtract the two basis vectors one at a time with integer
multiplicities until it lies in the parallelogram. All intermediate
points have modulus at most a fixed multiple of one plus the
initial modulus, since $A,B$ form a fixed real basis. This allows
the whole comparison inside the region of validity of
\eqref{lat:reindex}.

The extended coefficient has norm tending to zero. Integrate it
by $H$ fixing $0,1,\infty$. Then $H\to\id$ with its inverse
locally on $\C$. It conjugates each of the translations by $A,B$
to a conformal automorphism of the plane by periodicity of the
coefficient. An affine automorphism without a fixed point in
the plane is a translation, so the new translation vectors are
$A_n=H(A)$ and $B_n=H(B)$. Now $C_n=\Theta^{-1}H^{-1}$ is
holomorphic and univalent on expanding disks and converges to
the identity there. Equations \eqref{lat:reindex} give
\eqref{lat:straight}. The field convergence follows by
Lemma~\ref{base:transport}, or directly by convergence of the
derivatives and change of variables.
\end{proof}

\subsection{Short translations and their times}

The next lemma reduces a coincidence at any earlier time to an
integer relation. The adjustment to $0<k<h$ will be essential
when we estimate all those coincidences in a deformed chart.

\begin{lemma}\label{lat:time}
Suppose that \eqref{lat:twolimits} holds with independent $A,B$.
After multiplication of $\mu$ by a unit constant there are
univalent charts $\mathcal Y$ on disks exhausting $\C$, omitting
the critical points, with $\mathcal Y^*\mu\to1$ in local $L^1$.
There are positive integers $k<h$, $h\to\infty$, lengths
$0<\delta\le D=O(1)$ and vectors $b,c$ with
\[
  |b|\asymp\delta,\qquad |c|\asymp D,\qquad
             |\det_{\R}(b,c)|\asymp \delta D ,
\]
such that on each compact disk eventually
\[
       f^h\mathcal Y(z)=\mathcal Y(z+b/D),\qquad
       f^k\mathcal Y(z)=\mathcal Y(z+c/D).
\]
For each fixed $K<\infty$, eventually every coincidence
$f^j\mathcal Y(0)=\mathcal Y(w/D)$ with $0<j<h$, $|w|\le K D$,
satisfies
\[
              w=a b+m c,\qquad j=a h+m k
                    \qquad(a,m\in\Z).
\]
\end{lemma}
\begin{proof}
The nonzero limit $\nu$ has
modulus one since the coefficients have modulus zero or one.
Apply Lemma~\ref{lat:straighten} and write $A,B$ for the exact
vectors from now on. They remain
bounded with real determinant bounded away from zero. Take a
disk $D(0,R)$ on which the chart $Y$ is univalent, $R\to\infty$,
and on which the two translation formulas hold whenever both
arguments are in the disk. We can do this by the identity theorem.
In particular the image of the concentric half disk omits the
critical points and meets $J$ for all sufficiently late indices,
by univalence of $f^pY$ and the convergence of the field.

\sub{Addition of times}
Work at a fixed late index. For $t\ge0$ and $|w|\le\sqrt R$
record the pair $(t,w)$ if
\begin{equation}\label{lat:pair}
                f^tY(z)=Y(z+w)
\end{equation}
on a nonempty open set with both arguments in $D(0,R)$.
Here and below times are integers. The formula extends to the
whole intersection of the two argument disks by the identity
theorem. Also record the negatives of all such pairs. A negative
time in this notation designates the reversed relation.

Whenever the sum of two recorded vectors is still of length
at most $\sqrt R$, the sum of the pairs is recorded. For two
nonnegative times use composition on the concentric half disk.
For a difference with $t_1\ge t_2\ge0$ use
\[
            f^{t_1-t_2}Y(z+w_2)=Y(z+w_1)
\]
on that disk. Negation covers the remaining cases. Each addition
therefore gives a new identity on its full intersection, however
many additions have already been made. The only zero-time vector
is zero, by univalence, and the only time for the zero vector is
zero, by degree. In particular a vector determines its time.

There are just finitely many pairs at this index. Otherwise the
positive times would be unbounded, since evaluation at zero
determines the vector for any given positive time. Every iterate
on the image of the half disk would then be univalent and omit
the critical points, being a strict prefix of a univalent iterate.
This gives normality by Lemma~\ref{geom:distortion}, impossible
since the disk image meets $J$.

\sub{Two shortest independent vectors}
Choose a shortest nonzero vector $b$ and a shortest vector $c$
independent of $b$. Write $h,t$ for their times, choosing their
signs so that $h,t>0$, and put
\[
                         \delta=|b|,\qquad D=|c|.
\]
Both lengths are bounded since $A,B$ occur. The projection of
$c$ on $b$ has length at most $\delta/2$, since otherwise
$c+b$ or $c-b$ would be shorter and independent of $b$. Hence
\begin{equation}\label{lat:covolume}
          |\det_{\R}(b,c)|\ge(\sqrt3/2)\delta D .
\end{equation}
For every recorded pair $(j,w)$ of bounded vector length,
\begin{equation}\label{lat:decompose}
               w=a b+m c,\qquad j=a h+m t,\qquad a,m\in\Z .
\end{equation}
Indeed subtract an integral multiple of $c$ to reduce the component
perpendicular to $b$ to at most half the corresponding length for
$c$. Then subtract an integral multiple of $b$ to reduce the parallel
component to at most $\delta/2$. The remaining vector has length
at most $\sqrt{D^2+\delta^2}/2<D$, hence is parallel to $b$. Its
length is at most $\delta/2$, so it is zero and its time is zero.
Both subtractions may be done one step at a time by the addition
rule. The first multiple has length $O(|w|+D)$ by
\eqref{lat:covolume}, and so does the second. All intermediate
vectors are therefore bounded even if the integers are unbounded.
This proves \eqref{lat:decompose} uniformly on any fixed bounded
set for all sufficiently late indices.

\sub{A coincidence forces a translation}
We will need \eqref{lat:decompose} even when we know only that
a proper time $0<j<h$ satisfies $f^jY(z)=Y(z')$ at a pair of
bounded points. We show that $(j,z'-z)$ is recorded. The argument
works with any bounded recorded vector of positive time $h$
in place of $b$.

The charts $f^jY(z+\cdot)$ and $Y(z'+\cdot)$ are univalent
on disks exhausting $\C$, since $f^hY$ is univalent there.
They omit a common critical point which we take as infinity.
Order the charts as $Y_1,Y_2$ so that $|Y_1'(0)|\le|Y_2'(0)|$.
The transition $T=Y_2^{-1}Y_1$ fixes zero and is defined on
expanding disks. Indeed on a common disk of radius $r$ the
growth theorem at radius $r/16$ for $Y_1$ and the quarter theorem
for $Y_2$ give this containment. Moreover $|T(\zeta)|\le
2|\zeta|$ on $|\zeta|\le r/64$ by distortion. The two charts
satisfy the same equations for the exact steps $A,B$ by
commutation of positive powers. Hence
\[
         T(\zeta+A)=T(\zeta)+A,\qquad T(\zeta+B)=T(\zeta)+B
\]
on each fixed disk eventually, by injectivity of $Y_2$.
To see the gluing explicitly, take a neighborhood
\[
             \{uA+vB:-\epsilon<u,v<1+\epsilon\}
\]
of the closed period parallelogram inside such a disk, with
$0<\epsilon<1/4$. Equivalent points there differ by at most
one step in each coordinate. Changing one coordinate at a time
keeps the intermediate points in the neighborhood. Thus $T-\id$
agrees on all overlaps and defines a holomorphic function on
$\C/(\Z A+\Z B)$. It is constant by compactness and vanishes at
zero. This proves the local identity in either ordering.

\sub{Ordering the times}

If $\delta\asymp D$, interchange the two chosen pairs if necessary
to arrange $h>t$. Their times are distinct by univalence. In this
case $\delta,D$ still denote the original two lengths. When
$\delta=o(D)$ keep the original order. Thus in either case
$|b|\asymp\delta$, $|c|\asymp D$, and \eqref{lat:covolume}
and \eqref{lat:decompose} hold.

Choose a bounded point $z_0$ so that in the charts
\[
                         \mathcal Y(z)=Y(z_0+Dz)
\]
the field tends locally in $L^1$ on $\C$ to the same unit constant.
If $D$ stays bounded below take $z_0=0$. If $D\to0$, take
a center in the unit disk good at all smaller scales in
$D(0,2)$ by Lemma~\ref{base:good}. For any fixed $R_0$ the
disk $D(z_0,DR_0)$ is eventually contained in $D(0,2)$, so the
average bound there suffices. Multiply $\mu$ by the constant
$\ov\nu$ to make its limit one in these charts, preserving the
invariance equation. The charts
omit all critical points on disks exhausting $\C$.

Write $l_0=\lfloor t/h\rfloor$. There are two possibilities for
the length of the multiple $l_0 b$.

\sub{An unbounded multiple in units of $D$}
Suppose that $l_0|b|/D\to\infty$, so necessarily $\delta=o(D)$.
There is no recorded pair with $0<j<h$ and $|w|=O(D)$.
Indeed in \eqref{lat:decompose} we would have $|m|=O(1)$ by
the transverse component and $m\ne0$ by the time inequality.
Then $|a|\ge t/h-1$, whereas $|ab|\le |w|+|mc|=O(D)$.

Take a critical point distinct from the limit of $\mathcal Y(0)$
as infinity. In this coordinate put
\[
 x=\mathcal Y(0),\qquad \ell=\mathcal Y'(0),\qquad P(z)=x+\ell z .
\]
The centers are bounded, and $\ell\to0$ by the quarter theorem
using a second omitted critical point. By univalent distortion,
$U=P^{-1}\mathcal Y\to\id$ with derivatives and with its inverse
on compact sets of the plane. In particular $P^*\mu\to1$ by
Lemma~\ref{base:transport}. Put $\eta=\delta/D$ and
$v=\lim b/\delta$. The exact shift by $b/D$ for $f^h$ in
$\mathcal Y$ and the secants of $U$ give
\[
               P^{-1}f^h P(z)=z+\eta v+o(\eta).
\]
Also \eqref{term:proper} holds in this chart. Otherwise some
proper time would take $\mathcal Y(0)$ to $\mathcal Y(z)$ with
$z$ bounded. The coincidence argument would record the vector
$Dz$, contrary to the preceding paragraph.

By Proposition~\ref{term:reverse} with $s=-1$, some positive
iterates have expressions $M(z)\to z-v$ in the chart $\mathcal Y$
on a fixed disk of radius $20$. Here we first take radius $40$
in $P$ coordinates and use $U,U^{-1}\to\id$. Call the positive
time $j$. It can exceed $h$. The two positive powers of times
$h,t$ act by the exact shifts $b/D,c/D$ on all fixed compact sets.
Commutation with $f^j$ gives these two periods for $M-\id$
on the concentric disk of radius $10$, since the shifted arguments
and images stay in the chart. The disk center $\xi$ is fixed
and may differ from zero. Since both periods have length at
most one, the parallelogram with vertex $\xi$ and sides
$b/D,c/D$ fits with room to spare in $D(\xi,10)$. Thus $M-\id$
descends to a holomorphic function on a compact torus at each
index, even when the shorter side tends to zero. It is constant.
Consequently
\[
          M(z)=z+w/D,\qquad w/D\to-v,\qquad (j,w)
                 \text{ is recorded}.
\]
Now $b/\delta\to v$, so
$|\det_{\R}(b,w)|=o(\delta D)$. By \eqref{lat:covolume} and
\eqref{lat:decompose}, $m=0$. Hence $w=a b$ with $a<0$ and
$j=a h<0$, a contradiction.

\sub{A bounded multiple in units of $D$}
We are left with $l_0|b|=O(D)$. Replace $(t,c)$ by
$(k,c-l_0 b)$, where $k=t-l_0h$, and write $c$ for the new
vector. The repeated subtractions are valid since they stay
bounded. Independence gives $k\ne0$. We have obtained
\begin{equation}\label{lat:reduced}
 \begin{gathered}
        0<k<h,\qquad |b|\asymp\delta,\qquad |c|\asymp D,\qquad
                 |\det_{\R}(b,c)|\asymp\delta D,\\
        w=a b+m c,\qquad j=a h+m k
                  \quad\text{for every bounded recorded vector }w .
 \end{gathered}
\end{equation}
The length of the new $c$ is bounded below by its component
perpendicular to $b$. Moreover $h\to\infty$. Otherwise the
bounded number of additions forming $k b-h c$ would give a
nonzero vector of time zero. In the charts $\mathcal Y$ the new
steps are $b/D,c/D$. A coincidence as in the lemma gives a
recorded pair $(j,w)$ by the argument above, since $z_0$ and
$w$ are bounded. Formula \eqref{lat:reduced} now applies.
\end{proof}

\subsection{A transverse step}

\begin{proof}[Proof of Proposition~\ref{lat:independent}]
Suppose $A,B$ are independent and keep the normalization
$\mathcal Y^*\mu\to1$ of Lemma~\ref{lat:time}. We use its data
to contradict \eqref{cyl:generator}. Put
\[
        B_n=b/|b|,\quad C_n=c/D,\quad
        B_*=\lim B_n,\qquad C_*=\lim C_n .
\]
The two limits are
independent. In the chart $\mathcal Y$ the exact steps are
$b/D$ and $C_n$. We want the second step to tend to one, and the
first to tend to zero in a direction transverse to the real axis.
If $\delta=o(D)$ a similarity suffices. If $\delta\asymp D$ we
use the invariant field to change the complex structure.

Use the two successive limits of Lemma~\ref{base:joint}. In the
inner limit $n\to\infty$ we hold the deformation indexed by $l$
fixed. In particular $h\to\infty$ for that one rational map,
as required to exclude attracting and parabolic cycles of exact
period $h$ in Proposition~\ref{cyl:primitive}. Only afterwards do
we let $l\to\infty$. When $\delta=o(D)$ use the same similarity
$L_l(z)=z/C_*$ for every $l$. When $\delta\asymp D$ use the
orientation-preserving real-linear map
\[
                  L_l(B_*)=\epsilon i/l,\qquad L_l(C_*)=1,
\]
where $\epsilon=-\operatorname{sign}\det_{\R}(B_*,C_*)$
since $\det_{\R}(\epsilon i/l,1)=-\epsilon/l$.
In either case put $t_l=(L_l)_{\bar z}/(L_l)_z$.
Then $|t_l|<1$. Integrate $t_l\mu$ on the sphere by
Proposition~\ref{qc:integration}, fixing two distinct critical
points of $f$ and a third point. Denote the solution by $H_l$.
The conjugate $f_l=H_l f H_l^{-1}$ is rational. Indeed, off the
branch points the maps $H_l f$ and $H_l$ have the same coefficient
by invariance. The conjugate is conformal there and has removable
singularities at the branch points in local charts. The degree
and the two marked critical points are preserved. For $t_l=0$
we have $H_l=\id$.

\sub{Coordinates at a fixed deformation}
Choose growing disks $U_n$ on which $\mathcal Y$ is univalent and
omits all critical points, as in Lemma~\ref{lat:time}. Integrate
the coefficient $t_l\mathcal Y^*\mu$, extended by zero outside the
disk, by a map $J_{l,n}$ fixing zero and infinity and taking
$C_*$ to one. For each fixed $l$, on plane compacta,
\begin{equation}\label{lat:qc}
     J_{l,n}\longrightarrow L_l,\qquad J_{l,n}^{-1}\longrightarrow L_l^{-1}.
\end{equation}
Indeed the coefficients converge in measure on the sphere to
the constant coefficient $t_l$ in the plane coordinate, by local
$L^1$ convergence and the small spherical area of the tails.
Apply Proposition~\ref{qc:integration}. The normalized solution
$L_l(z)=a z+b'\bar z$ is also a weak solution in the chart at infinity.
Its reciprocal expression
$\zeta\bar\zeta/(a\bar\zeta+b'\zeta)$ is homogeneous of degree
one and smooth on the unit circle, hence Lipschitz at zero.

For fixed $l$,
$V_{l,n}=J_{l,n}(U_n)$ eventually contains every fixed closed
disk about zero by the inverse convergence in \eqref{lat:qc}.
On this image $Z=H_l\mathcal Y J_{l,n}^{-1}$ is holomorphic and
univalent, by equality of the coefficients on $U_n$. Use an
affine coordinate with the marked critical points at infinity
and zero, fixed for all $l$. Both are omitted by $Z$.
Put $P(z)=Z(0)+Z'(0)z$ and $Q=P^{-1}Z$. Distortion gives
$Q\to\id$ with derivatives on plane compacta. For each fixed
$R>0$, the argument principle on $|z|=2R$ gives
$\ov D(0,R)\subset Q(V_{l,n})$ eventually and
$Q^{-1}\to\id$ there. Consequently
\begin{equation}\label{lat:linear}
 S=P^{-1}H_l\mathcal Y=QJ_{l,n}\longrightarrow L_l,\qquad
 S^{-1}=J_{l,n}^{-1}Q^{-1}\longrightarrow L_l^{-1}
                 \qquad(n\to\infty,\ l\text{ fixed}).
\end{equation}
For fixed $R\ge2$ and an eventual bound $C_0$ on
$|b|/D+|C_n|$, take $K_l=3+C_0+(R+1)\|L_l^{-1}\|$.
For fixed $l$, the set $S^{-1}(\ov D(0,R))$ and its translates
by either step then lie in $D(0,K_l)\subset U_n$ eventually.

\sub{Separation from all earlier times}
Let $F=f_l^h$, $G=f_l^k$ and write
$\widehat F=P^{-1}FP$, $\widehat G=P^{-1}GP$. On each fixed
disk in the inner limit we have the exact formulas
\[
    \widehat F(z)=S(S^{-1}(z)+b/D),\qquad
    \widehat G(z)=S(S^{-1}(z)+C_n).
\]
In the joint limit these give
\begin{equation}\label{lat:joint}
           \widehat F(z)=z+\eta v+o(\eta),\qquad
           \widehat G(z)=z+1+o(1),\qquad
                          \im v\ne0 .
\end{equation}
For $\delta=o(D)$ take $\eta=|b|/D$, $v=B_*/C_*$. In this
case $S$ is holomorphic, so the first estimate follows from
convergence of its derivatives. For $\delta\asymp D$ take
$\eta=|b|/(lD)$ and $v=\epsilon i$.
Write $E_{l,n}=\sup_{D(0,K_l)}|S-L_l|$ for the disk chosen above
to treat $|z|\le R$. In the comparable-length case
\[
 \left|\frac{\widehat F(z)-z}{\eta}-\epsilon i\right|
 \le \frac{2E_{l,n}}{\eta}
       +l\,|L_l(B_n)-L_l(B_*)|.
\]
Since $\eta\ge c_0/l$ for a fixed $c_0>0$ and $E_{l,n}\to0$ at this fixed $l$, the
right side tends to zero in the inner limit. This suffices for
the joint limit even if $\|L_l^{-1}\|$ tends to infinity.

Since $S(0)=0$, the candidate $k$ gives
$|P^{-1} f_l^k P(0)|\le2$ eventually in the joint limit.
Choose $0<j<h$ minimizing $|z'|$, where $z'=P^{-1}f_l^jP(0)$.
Fix any $l$ for which the bound by two holds in the inner limit.
Then $w=D S^{-1}(z')$ satisfies $|w/D|<K_l$ in this limit by
\eqref{lat:linear}, and $f^j\mathcal Y(0)=\mathcal Y(w/D)$.
At the fixed radius $K_l$, Lemma~\ref{lat:time} applies to every
$0<j<h$, hence to any minimizing $j=j(l,n)$. It gives integers
$a,m$ with
\[
             w=a b+m c,\qquad j=a h+m k .
\]
We have $m\ne0$ and $0<a+mk/h<1$. For $m>0$ this gives
$-m<a<1$, and for $m<0$ it gives $0<a<1+|m|$. Integrality
therefore implies $|a|\le |m|$. Hence
\[
 |z'|\ge |m|\bigl(|L_l(C_n)|-|L_l(b/D)|\bigr)
            -\sup_{D(0,K_l)} |S-L_l|.
\]
The error is evaluated once at the full argument $w/D$ and
tends to zero for fixed $l$. The expression in parentheses
tends to one jointly and is eventually positive. We may
therefore use $|m|\ge1$ to obtain $|z'|\ge1-o(1)$ jointly.

Finally $d_0=G(P(0))-P(0)$ satisfies $d_0/P'(0)\to1$ jointly.
Replacing $P'(0)$ by $d_0$ preserves \eqref{lat:joint}, including
the relative error of the first displacement. The last lower
bound proves \eqref{cyl:primitive-input}, and $h\to\infty$ at
every fixed $l$. Hence \eqref{cyl:generator} gives
$\im(1/v)=0$, contrary to \eqref{lat:joint}.
\end{proof}

\section{Generators of small returns}\label{gen:section}
\running{GENERATORS OF SMALL RETURNS}

We establish a compactness assertion for displacements of positive
iterates on the plane. A rescaling at a point of rapid growth would
give the vector field $v\exp z$, $|v|=1$. We first exclude this
rescaling by counting forward images of critical points.

Fix a rational map $f$ of degree $d\ge2$. Unless otherwise specified,
use a M\"obius coordinate in which one critical point is at infinity.
For a sequence of affine charts $A(z)=y+s z$, $s\ne0$, write
\[
               M_i=A^{-1}f^i A,\qquad M=M_p ,
\]
where $p\ge1$ is an integer depending on the index. All assertions
on compact subsets of $\C$ allow restriction to sufficiently late
indices for each compact set. A \emph{proper time} means an integer
$i$ with $0<i<p$. We say it joins $u$ to $v$ if $M_i(u)=v$.

\begin{lemma}\label{gen:exp}
Suppose that for each $R<\infty$ eventually no proper time joins
two points of $\ov{D(0,R)}$. Then it is impossible to have
\begin{equation}\label{gen:expcase}
         M(z)=z+\eps v\exp z+o(\eps),\qquad
               \eps\to0^+,\qquad |v|=1 ,
\end{equation}
locally uniformly on $\C$.
\end{lemma}

\begin{proof}
For $j\in\Z$ set
\[
    a_j=\mathrm i\big((2j+1)\pi-\arg v\big),\qquad D_j=D(a_j,1/10).
\]
We show that each fixed $A(D_j)$ eventually contains some $f^t(c)$
with $c\in\Crit f$ and
\begin{equation}\label{gen:horizon}
                1\le t\le p\lfloor 2/\eps\rfloor .
\end{equation}

Suppose this fails on a subsequence and put $a=a_j$, $D=D_j$.
The values of $M^\ell$ on its critical set all lie outside $D$ for
$1\le\ell\le\lfloor2/\eps\rfloor$, by the chain rule. Every inverse
germ of $M^\ell$ at $a$ extends over $D$ as a univalent branch,
by the covering property over a disk without critical values.
These branches omit infinity, since infinity is critical for each
positive iterate in the affine charts.

Use the branch $S$ of $M^{-1}$ near the identity, available on a
neighborhood of $\ov D$ by \eqref{gen:expcase} and local inversion.
It satisfies $S(a)=a+O(\eps)$ and $S'(a)=1+O(\eps)$.
Starting with $K_0=\id$, extend the germ $K_\ell S$ at $a$ over
$D$ as $K_{\ell+1}$ for $\ell+1\le\lfloor2/\eps\rfloor$.
This is legitimate since $S(a)\in D$ and the germ is an inverse
of $M^{\ell+1}$. Koebe distortion on $D$ gives
\[
 \begin{split}
 |K_{\ell+1}'(a)|&\le(1+C\eps)|K_\ell'(a)|,\\
 |K_{\ell+1}(a)-K_\ell(a)|&\le C\eps|K_\ell'(a)|.
 \end{split}
\]
Consequently $|K_\ell(a)-a|$ stays bounded throughout this range.

The points $z_\ell=K_\ell(a)$ form a backward orbit. In fact
$M K_{\ell+1}=K_\ell$ on $D$. This holds for $\ell=0$, and
inductively near $a$ we have
$M K_{\ell+1}=M K_\ell S=K_{\ell-1}S=K_\ell$,
so the identity theorem applies. On the common bounded set
containing the orbit we have uniformly
\[
                 e^{-M(z)}=e^{-z}-\eps v+o(\eps).
\]
Summing through $L=\lfloor1/\eps\rfloor$ gives
\[
              e^{-z_L}=e^{-a}+L\eps v+o(1)
                       =-v+L\eps v+o(1)\to0 ,
\]
contrary to boundedness. This proves the claim about critical images.

Now fix any finite list of distinct $j$'s. There is an absolute
$c_0>0$, independent of the list, such that for all sufficiently
late indices every point of $D_j$ stays in $D(a_j,1)$ under the
first $\lfloor c_0/\eps\rfloor$ iterates of $M$. This follows from
\eqref{gen:expcase} and $|\exp z|\le e$ on these unit disks.
A critical orbit meeting $A(D_j)$ cannot meet $A(D_{j'})$ for a
different listed $j'$ within the next $p\lfloor c_0/\eps\rfloor$
steps. Indeed divide the time difference by $p$. A zero remainder
is excluded by separation of the disks. A positive remainder would
join points of a fixed bounded set at a proper time.
Thus within \eqref{gen:horizon} each critical point can account
for at most $2+4/c_0$ distinct listed targets. Taking a list longer
than $(2d-2)(2+4/c_0)$ gives a contradiction.
\end{proof}

The separation we shall need is only near the diagonal. For
every compact $K\subset\C$ require a $\delta_K>0$ such that eventually
\begin{equation}\label{gen:separation}
       u\in K,\quad 0<j<p
             \quad\Longrightarrow\quad |M_j(u)-u|\ge\delta_K ,
\end{equation}
with the inequality taken to hold for an infinite image.

\begin{lemma}[Compactness of normalized displacements]\label{gen:compact}
Suppose $M\to\id$ locally uniformly on $\C$ and
\eqref{gen:separation} holds. Let $\theta>0$ tend to zero.
If $(M-\id)/\theta$ is locally bounded on one nonempty open disk,
it is locally bounded on $\C$. In particular, with $\theta$ equal
to the maximum displacement on a fixed closed disk of positive
radius, a subsequential limit is a nonzero entire function.

The same assertions hold in moving univalent charts on expanding
disks omitting a critical point taken as infinity. More generally,
one may pass to any charts whose transition to the above affine
charts tends to the identity with derivatives on compact subsets
of $\C$. In a local chart the separation test concerns exactly
those pairs of points in the chart joined by a proper time.
\end{lemma}

\begin{proof}
First use affine charts. Put $g=M-\id$, which is holomorphic on
each fixed disk eventually and is not identically zero by degree.
If the conclusion fails, choose $R>0$ with both a subdisk of
the test disk and a compact set witnessing failure in $D(0,R)$.
On this disk consider the weighted maximum
\[
          H=\max_{|z|<R}|g(z)|\exp\left(-\frac1{R-|z|}\right).
\]
It is attained since $g$ is holomorphic across the boundary
eventually. We may assume $H/\theta\to\infty$ by the compact
witness. Now $g/H$ is locally bounded in the disk and tends to
zero on the test subdisk. Thus it tends to zero throughout the
disk by normality and the identity theorem. Consequently a
maximizing point $z_n$ satisfies $|z_n|\to R$.

Put $\rho_n=R-|z_n|$ and $b_n=\rho_n^2 z_n/|z_n|$. Uniformly
for $u$ in a fixed compact set we have
\[
   \frac1{R-|z_n+b_nu|}-\frac1{\rho_n}
                       =\re u+O(\rho_n).
\]
It follows that $g(z_n+b_nu)/g(z_n)$ has modulus at most
$\exp(\re u+o(1))$. Every subsequential limit divided by
$\exp u$ is bounded by one and equals one at zero. Thus
\begin{equation}\label{gen:exprescale}
                \frac{g(z_n+b_nu)}{g(z_n)}\longrightarrow\exp u
\end{equation}
on plane compacta. Differentiation at zero gives
\[
            b_n g'(z_n)/g(z_n)\longrightarrow 1,\qquad
                    \eps=|g(z_n)/b_n|\longrightarrow0 ,
\]
the second limit following from $M'\to1$ on compacta.
In the affine charts $A(z_n+b_n z)$ this gives
\eqref{gen:expcase} after taking a limit of the phases.
Every fixed bounded set in the new coordinates corresponds to sets
of vanishing diameter in a fixed compact subset of the previous
coordinates. Thus \eqref{gen:separation} gives the
hypothesis of Lemma~\ref{gen:exp}, a contradiction.
The normalization assertion follows by normal families and uniform
convergence on the fixed closed disk.

For a univalent chart $Y$ omitting infinity on expanding disks,
take $A(z)=Y(0)+Y'(0)z$. The transition $C=A^{-1}Y$ tends to the
identity with its derivatives by distortion, and the same holds for
its inverse on compact subsets of $\C$. In general such transitions
preserve \eqref{gen:separation}, since a close pair on a compact
set gives a close pair in the other coordinates. They preserve
bounds on the displacement relative to $\theta$ as well. Indeed
for bounded $u,v$ we have $C(u)-C(v)=(u-v)(1+o(1))$ by integrating
$C'$, and likewise for $C^{-1}$. This proves the assertions about
charts, restricting the original test disk if necessary.
\end{proof}

\section{Translations in opposite directions}\label{op:sec}
\running{OPPOSITE TRANSLATIONS}

Fix a rational map $f$ of degree at least two and an invariant
Julia field $\mu$ with $|\mu|\in\{0,1\}$ almost everywhere.

Two real steps of opposite signs can be combined by positive
iterates to produce a smaller step. We will minimize the displacement
at a marked point in a chart and then improve the minimum.
The horizontal mean of a new displacement can be much smaller
than the error in the original approximation. We bound the error
\emph{relative} to this mean at two carefully chosen heights.

\begin{proposition}\label{op:opposite}
Let $f$ be fixed and let $\mu$ be a Julia field of modulus zero
or one. In univalent charts $P_n$ on a disk, suppose the fields
$P_n^*\mu$ converge in $L^1_{\rm loc}$ to a unit constant. Then
two positive powers of $f$ cannot have the following expressions
in these charts on compact subsets of the disk,
\begin{equation}\label{op:pair}
        z-a+o(a),\qquad z+b+o(b),\qquad
                       a,b>0,\quad a,b\longrightarrow0 .
\end{equation}
There is no requirement on the ratio $a/b$.
\end{proposition}

\subsection{An exact coordinate for a short step}

We first prove a quantitative straightening result on rectangles.
Write $R_s=\{|\re z|<X-s,\ |\im z|<Y-s\}$ with $X,Y$ staying
in a compact subinterval of $(0,\infty)$. Translates and rotations
of the rectangles are allowed, with all vectors transformed
accordingly.

\begin{lemma}\label{op:straight}
Let $r>0$ be sufficiently small, $0<|d|\le r^2$, $d\in\R$,
and $0\le\epsilon\le r^5$. Suppose $P$ is holomorphic on $R_0$
with
\[
                 |P(z)-z-d|\le\epsilon|d| .
\]
There is a univalent holomorphic $\Psi$ on $R_{4r}$ with
$\Psi(R_{4r})\supset R_{5r}$ such that
\begin{align}
  \Psi(Pz)&=\Psi(z)+d\quad(z\in R_{5r}),\label{op:straightid}\\
  |\Psi-\id|&\le C\epsilon/r^2,\qquad
            |\Psi'-1|\le C\epsilon/r^3\quad\text{on }R_{4r}.
            \label{op:straightbound}
\end{align}
The constants are independent of how small $|d|$ is relative to $r$.
\end{lemma}

We indicate why the constant is independent of the period.
Average the local translates $P^m z-md$ with a smooth cutoff
in $\re P^m z$. The sum of the errors up to a horizontal
distance of order one is $O(\epsilon)$, and reindexing
conjugates $P$ to the step $d$ exactly. The inverse coordinate
has a Beltrami coefficient of size $O(\epsilon/r)$, periodic
in the horizontal direction. Extend it to a rectangular torus
of fixed height and circumference $|d|$. Fourier inversion of
$\dbar$ on functions of mean zero has bounded $L^2$ norm there,
since the shortest nonzero dual frequency is bounded away from
zero. This yields a holomorphic coordinate with $L^2$ error
$O(\epsilon/r)$ on the original scale. Interior estimates give
\eqref{op:straightbound}. The details, including the choice of
inverse branches for negative $m$, are in Appendix~\ref{app:straight}.

\subsection{The directions of two small steps}

\begin{lemma}\label{op:direction}
In univalent charts $P$ suppose two positive powers act on a
disk of fixed radius about a possibly moving point $z_*$ as
\[
       U(z)=z+d+O(e|d|),\qquad V(z)=z+t+O(e|t|),
\]
with uniform errors, $d\ne0$, $t\in\R\setminus\{0\}$,
$t\re d\le0$, $e\to0^+$ and $L=\max(|d|,|t|)\to0$.
If the fields in the charts $P(z_*+Lz)$ tend strongly on
plane compacta to a nonzero constant, then
\[
                          |\im d|/|d|=O(e).
\]
\end{lemma}

\begin{proof}
Otherwise take $\lambda=|\im d|/|d|$ with $e/\lambda\to0$.
Writing $[x]=\lfloor x+1/2\rfloor$ for $x\ge0$, put
\[
       m=[L/|\im d|],\qquad N_j=[j|\re d|/|t|]\quad(0\le j\le m).
\]
After the $j$-th use of $U$ append $N_j-N_{j-1}\ge0$ copies of
$V$. With the ideal steps $d,t$ the horizontal displacement after
each correction has modulus at most $|t|/2$, and at intermediate
times at most $|t|/2+|d|$. Also
\[
         L/2\le m|\im d|\le3L/2,\qquad
                  m|d|+N_m|t|\le4L/\lambda .
\]
The errors in all initial segments are bounded by
$Ce(m|d|+N_m|t|)=o(L)$, by adding the errors in the
displacements at the actual inputs. Thus on each fixed disk in
$L$ units about $z_*$ the entire composition stays in the chart
eventually. After selection we have a limiting translation with
imaginary part of modulus at least $1/2$. On the same scale
$\lceil L/|t|\rceil$ copies of $V$ alone give a horizontal limit
of length between one and two, contrary to
Proposition~\ref{lat:independent}.
\end{proof}

\subsection{A least displacement}

\begin{proof}[Proof of Proposition~\ref{op:opposite}]
By an initial fixed similarity take the hypotheses on a
neighborhood of the closed square of half side $8$.

Let $a_0$ be the smaller step length and $\sigma$ its sign.
Use eight copies of the other step to give an opposite step of
length $b_0\ge8a_0$. Both lengths tend to zero.
By Lemma~\ref{op:straight} with a fixed small trimming unit
the first power can be made exactly $z\mapsto z+\sigma a_0$
on the closed square of half side $5$ with a margin.
The coordinate change tends to the identity in $C^1$, so the
other displacement is still $-\sigma b_0+o(b_0)$ by integration
over short segments. Denote the new physical chart by $P^0$.
Its field tends to a unit constant $\nu$ by
Lemma~\ref{base:transport}. Choose $\eta\to0$ with $\eta\ge a_0$
bounding the relative error of the opposite step on the closed
square of half side four.

Apply Lemma~\ref{base:good} in the square of half side five.
Call points outside the first exceptional set good. Choose a
good point $c_*\in D(0,1/100)$, and good points
$c_\pm\in D(\pm i,1/100)$ at which every disk contains an
exceptional fraction at most $10^{-6}$. We use $c_\pm$ to
locate the upper and lower edges of our rectangles.

At each index consider all the following choices. Let
\[
      0<a\le a_0,\quad 8a\le b\le b_0,\quad r=\sqrt a,\qquad
                           H=3/2+24r .
\]
Take a univalent holomorphic change $C$ with $C(z_\pm)=c_\pm$
and form the rectangle
\begin{equation}\label{op:box}
   R=\{|\re z|<H,\quad \im z_- -20r<\im z<\im z_+ +20r\}.
\end{equation}
Require $z_\pm\in R$ and $C$ defined on $R$ enlarged on each
side by $8b+5r$, with
\begin{equation}\label{op:budget}
              \max\{|C(z)-z|,|C'(z)-1|\}\le a_0-a .
\end{equation}
In $P=P^0 C$ two positive powers must act on $R$ enlarged by
$6b+4r$ as
\[
      Tz=z+\sigma a,\qquad |Bz-z+\sigma b|\le\eta b,
                         \qquad \sigma\in\{1,-1\}.
\]
The initial data with $C=\id$ qualify. Conversely these bounds
keep every such rectangle in the initial chart. Also $C(R)$
contains $D(0,1/4)$ with a fixed margin, by comparison with the
identity on $D(0,1/2)$.

At a fixed index only finitely many times $j$ are possible for
the exact step $T$. Indeed $f^j$ is univalent on
$P^0(D(0,1/4))$. Unbounded times would make every iterate
univalent there and omit the critical points, as a strict prefix.
This gives normality by Lemma~\ref{geom:distortion}, contrary to
$P^0(c_*)\in J$. Among all the choices we can therefore minimize
\begin{equation}\label{op:min}
                 |(P^0)^{-1}f^jP^0(c_*)-c_*|.
\end{equation}
By integration of $C'$ over the exact step through $C^{-1}(c_*)$
this lies between $a/2$ and $2a$. Make a minimizing choice at
each index.

Whenever $C(z)$ is good, the field in $P(z+s\,\cdot)$ tends to
$\nu$ on plane compacta for $s\to0^+$ small compared with
the margin of $z$. Indeed $C$ maps the test disks into disks
of at most twice the radius about $C(z)$, and both the Jacobian
and $\ov{C'}/C'$ tend uniformly to one.

\sub{A balancing step}
Work first on $R$ enlarged by $4b+3r$ on each side. The
translation $T$ is available also at the images by $B$ there.
Trimming a rectangle by $s$ removes a strip of width $s$
from each edge.

Commutation gives horizontal periodicity of $B-\id$ with
period $a$ wherever both inputs are in the rectangle. More
precisely, $BT=TB$ there in the chart since these are actual
powers and the intermediate points lie in the chart. Its horizontal
mean over one period is a constant $d_B$, by holomorphy and
periodicity. On trimming vertically by $\sqrt a$ we have
\begin{equation}\label{op:fourier}
       Bz-z=d_B+O\big(b\exp(-c/\sqrt a)\big),\qquad
                                    d_B=-\sigma b+o(b)
\end{equation}
for an absolute $c>0$. Indeed, extend from one full interior
period horizontally. On a line with margin $s$ the nonzero
Fourier coefficients are bounded by $O(b)$ times
$\exp(-2\pi |j|s/a)$ for index $j\ne0$, by integration on
parallel lines closer to the edges. Summation proves the estimate.

Apply Lemma~\ref{op:direction} with $U=B$, $d=d_B$,
$V=T$ and $t=\sigma a$ about the central good point in the
current coordinates. We can use $e=\exp(-c/\sqrt a)$ by
\eqref{op:fourier}. Thus $|\im d_B|=O(b\exp(-c/\sqrt a))\le a^6$
eventually, with no bound needed on $b/a$.

Set $n_B=\lfloor|\re d_B|/a\rfloor-1$ and
$b_1=|\re d_B|-n_B a$. Start in $R$ enlarged by $b+r$.
This leaves a margin $3b+2r$ in the rectangle enlarged by $4b+3r$.
After $B$ append $n_B$ exact steps. Every prefix moves the input
by at most $2(1+\eta)b<3b$. Thus throughout the starting rectangle
we have $S=T^{n_B}B$ with
\begin{equation}\label{op:balanced}
          Sz=z-\sigma b_1+O(a^6),\qquad a\le b_1\le2a.
\end{equation}
This bound has a fixed uniform constant, for instance two at
sufficiently small $a$. In this operation the number of exact
translation steps is unrestricted.

\sub{The earliest small return}
We have $T,S$ on $R$ with a margin. Fix $\gamma=10^{-8}$.
By the elementary pigeonhole approximation on $\R/\Z$ take
an integer $m$ with
\[
       1\le m\le 4/\gamma+1,\qquad
            \dist(mb_1/a,\Z)\le\gamma/4 .
\]
Use $m$ copies of $S$ and the nearest integer to $mb_1/a$ copies
of $T$. Their total number is bounded in terms of $\gamma$. Since each step is $O(a)$, the resulting map acts on the
rectangle trimmed by $r$, and differs from the identity by at
most $\gamma a/2$ there, using \eqref{op:balanced}. It represents
a positive time $q$. Cauchy's estimate after a further trim by
$r$ gives univalence by convexity. Thus all $f^l P$, $0\le l\le q$,
are univalent there, and for $l<q$ their images omit the
critical points of $f$.

Choose the least time among \emph{all} positive times through $q$
meeting the following condition,
\begin{equation}\label{op:least}
       p=\min\{1\le l\le q:
                   f^lP(0)\in P(\ov{D(0,\gamma a)})\}.
\end{equation}
For $1\le l\le q$ write $D_l=P^{-1}f^l P-\id$ where it is
defined. We claim the following propagation property on the
rectangle \eqref{op:box} trimmed by $4r$. If $|D_l|\le2\gamma a$
at any one point, then $D_l$ is defined throughout that rectangle,
is horizontally periodic of period $a$ and satisfies
\begin{equation}\label{op:propagate}
         D_l(z)=d_l+O(a^2/r),\qquad |d_l|\le3\gamma a,
\end{equation}
where $d_l$ is its period mean.

For $l<q$ take any critical point as physical infinity. Both
$P$ and $f^lP$ omit it on the rectangle trimmed by $2r$.
If $|D_l(z)|\le4\gamma a$,
commutation gives the exact equality of secants
\[
 f^lP(z+\sigma a)-f^lP(z)
        =P(z+D_l(z)+\sigma a)-P(z+D_l(z)).
\]
By univalent distortion on disks of radius $r$ the corresponding
derivatives $(f^lP)'(z)$ and $P'(z+D_l(z))$ have ratio
$1+O(a/r)$. On $D(z,4a)$ the quarter theorem and distortion
give a well-defined $P^{-1}f^lP$ with
$D_l(w)=D_l(z)+O(a^2/r)$. Indeed the image of that disk lies
in a disk of radius $O(a)|P'(z+D_l(z))|$ about $f^lP(z)$,
on which the local inverse of $P$ has this distortion bound
relative to its derivative at the center. For $l=q$ the same
variation bound follows from Cauchy's estimate for its displacement.

On $D(z,2a)$ the identity $D_l(w+\sigma a)=D_l(w)$ follows
by commutation. Thus the mean $a^{-1}\int_0^a D_l(w+t)\dd t$
has derivative $(D_l(w+a)-D_l(w))/a=0$ near $z$, even at the
edge of the trimmed rectangle. Its value differs from
$D_l(z)$ by $O(a^2/r)$. In the rectangle trimmed
by $4r$ take the component of $\{|D_l|<4\gamma a\}$ containing
the test point. The mean is constant on this component, so
$|D_l|\le 2\gamma a+O(a^2/r)<3\gamma a$ there. At a relative
boundary point the arguments $z+D_l(z)$ would stay in a compact
subset of the chart. All their limit points would have the same
image under $P$. By injectivity the limit is unique, the transition
continues through the point and the strict bound persists. Thus
the component is relatively closed, proving \eqref{op:propagate}.

In particular \eqref{op:propagate} applies to $p$. For $0<l<p$
and any $z$ in the rectangle trimmed by $4r$ where $D_l$ is
defined, we have $|D_l(z)|>\gamma a/2$. Otherwise
\eqref{op:propagate} would give
$|D_l(0)|\le\gamma a/2+O(a^2/r)<\gamma a$, contrary to
\eqref{op:least}. This excludes returns of displacement $o(a)$
by shorter times on every bounded disk in $a$ units about any
center in the rectangle trimmed by $5r$.

\sub{Relative control at two heights}
Choose $u_\pm$ within $r/2$ of $z_\pm\pm12ir$ so that
$C(u_\pm)$ are good. Indeed the image of each test disk contains
a disk of radius $r/4$ inside the disk of radius $14r$ about the
corresponding point $c_\pm$. The relative area bound there gives the
claim. Put $d=d_p$, so $|d|\le2\gamma a$ eventually.
We have, uniformly for $0\le t\le1$,
\begin{equation}\label{op:relative}
       d\ne0,\qquad D_p(u_\pm+ta)/d=1+o(1).
\end{equation}
If $|d|/a$ stays bounded below this is \eqref{op:propagate}.
Otherwise suppose that $d/a\to0$. Fix either sign and put
\[
   Y(u)=P(u_\pm+a u),\qquad
   W(u)=D_p(u_\pm+a u)/a,\qquad
   \theta=\max_{|u|\le1}|W(u)|.
\]
The centers have margin at least $7r$ in $R$, and $r/a\to\infty$.
Thus $Y$ is univalent on expanding disks and omits a critical
point taken as infinity. On plane compacta its field tends to
$\nu$, and the displacement $W$ of time $p$ has period one and
tends to zero by \eqref{op:propagate}. We have $\theta>0$
by degree. The absence of shorter close returns gives
\eqref{gen:separation}. By Lemma~\ref{gen:compact}, after
selection $W/\theta\to V$ on plane compacta for some nonzero
entire function $V$.

For each small fixed $t>0$, the powers of time
$p\lfloor t/\theta\rfloor$ in $Y$ coordinates converge on
small disks to the time-$t$ map of $V$, by the iteration estimate
of Section~\ref{base:sec}. Each such flow map preserves the
constant field by Lemma~\ref{base:transport}. Its derivative
is real. Differentiating at $t=0$ gives $V'\in\R$, so $V$ is
affine. Periodicity forces $V'=0$. In particular
\[
   \frac{d}{a\theta}=\int_0^1\frac{W(t)}{\theta}\,dt
                                      \longrightarrow V(0)\ne0 .
\]
Division proves \eqref{op:relative}. Since the normalization
gives $\max_{|u|\le1}|V(u)|=1$, we actually have
$\theta\sim |d|/a$ at each height. The argument needs no
prior comparison of the two maxima.

The periodic function $E_p=D_p/d-1$ has mean zero. By
\eqref{op:relative} and the maximum principle on the strip
modulo its period, $|E_p|\le1$ between the two horizontal
lines for all late indices. Applying the Fourier estimate
\eqref{op:fourier} to $E_p$ gives on \eqref{op:box} trimmed by $10r$
\begin{equation}\label{op:tiny}
                D_p(z)=d+O\big(|d|\exp(-c/r)\big).
\end{equation}
Here the margin to the two horizontal lines exceeds $r$.

\sub{Improving the minimum}
Apply Lemma~\ref{op:direction} at $C^{-1}(c_*)$ to
$P^{-1}f^pP$ and whichever of $T,S$ has ideal real step
$t$ with $t\re d\le0$. By \eqref{op:tiny} and
\eqref{op:balanced} both relative errors are $O(a^5)$.
Thus $|\im d|/|d|=O(a^5)$. Write
\[
       \re d=\sigma'a',\qquad 0<a'\le2\gamma a,\qquad
                    r'=\sqrt{a'}<r/1000 .
\]
On $R$ trimmed by $10r$ the displacement differs from
$\sigma'a'$ by at most $a^4 a'$ eventually. Apply
Lemma~\ref{op:straight} with trimming unit $r/4$. This is
permitted since $a'\le(r/4)^2$ and $a^4\le(r/4)^5$.
The change of coordinates and its inverse differ from the
identity in $C^1$ by $O(a^{5/2})$. We obtain an exact
translation by $\sigma'a'$ on $R$ trimmed by $14r$, with
a chart on $R$ trimmed by $13r$. Write $\Xi$ for the change
from the new to the old parameter.

Retain whichever of $T,S$ has sign opposite to $\sigma'$.
In the new parameter its displacement is
$-\sigma'b'+O(a^2 b')$ with $a\le b'\le2a$, by integrating
the derivative of the coordinate change along the displacement
segment. It is defined on $R$ trimmed by $15r$. We have
$8a'\le b'\le b_0$ and the relative error is at most $\eta$
eventually, since $a\le a_0\le\eta$.

The new chart change $C\Xi$ satisfies \eqref{op:budget}
with $a'$ in place of $a$, since its two errors are bounded by
$a_0-a+O(a^{5/2})\le a_0-a'$. Also $\Xi^{-1}(z_\pm)$ exist
and differ by $O(a^{5/2})$ from $z_\pm$ by the margin.
The new rectangle \eqref{op:box}, even when enlarged by
$8b'+5r'$, fits in the old one trimmed by $15r$. Indeed
\[
          8b'+5r'\le16a+5r/1000<r ,
\]
the half-width decreases by $24(r-r')$, and at either selected
height the new margin required is at most $20r'+r+O(a^{5/2})<5r$.
These data qualify. But the new displacement in \eqref{op:min}
is at most $2a'\le4\gamma a<a/2$. This contradicts minimality
and proves the proposition.
\end{proof}

\section{Excluding local identity returns in regular charts}\label{term:section}
\running{EXCLUDING LOCAL IDENTITY RETURNS}

We finish the local part of the proof. At a point where the
field is well approximated on every smaller scale we choose
a positive time of minimum displacement. There are two cases.
A nearby earlier return would give two translations in opposite
directions by comparing that return with the remaining part of
the orbit. In its absence Proposition~\ref{term:reverse} supplies
both directions.

\begin{theorem}\label{term:noidentity}
Let $f$ be a fixed rational map of degree at least two and $\mu$
a Julia field of modulus zero or one. Suppose the pullbacks
$Y^*\mu$ by a sequence of univalent charts converge in local
$L^1$ on a disk to a regular field $\nu$. No sequence of
positive times $h$ satisfies
\[
                         H=Y^{-1}f^h Y\longrightarrow\id
\]
locally uniformly on that disk.
\end{theorem}

\begin{proof}
Suppose there is such a sequence. Fix a smaller closed disk
$D$ in the given disk. Convergence with derivatives makes $H$
univalent on a neighborhood of $D$ eventually. The charts
$f^jY$, $0\le j<h$, are then univalent there and their images
omit the critical points. By Lemma~\ref{base:good} choose $z_0$
in the concentric half disk good at every smaller scale, with
$x=Y(z_0)\in J$ nonperiodic. Take limits of $z_0$ and $x$,
and use a fixed affine coordinate with a critical point distinct
from the limit of $x$ at infinity. Thus $x$ stays bounded and
$|Y'(z_0)|$ is bounded by the quarter theorem using a second
omitted critical point. In the charts $Y(z_0+r\,\cdot)$, for
any $r\to0^+$, the field tends to the unit constant
$\lim\nu(z_0)$ on plane compacta. This follows from the averages
in Lemma~\ref{base:good} and continuity of $\nu$.

Put
\[
 D_h=H(z_0)-z_0,\qquad
 \epsilon=\max\bigl(\sqrt{|D_h|},\,\sup_D|H'-1|\bigr).
\]
Write $M_j=Y^{-1}f^jY$ wherever defined. Choose $p$ minimizing
$|M_j(z_0)-z_0|$ over $\{1\le j\le h:f^jY(z_0)\in Y(D)\}$.
This set contains $h$. Define
\[
       d=M_p(z_0)-z_0,\qquad \rho=\frac{|d|}{\sqrt\epsilon}.
\]
We have $0<|d|\le|D_h|\le\epsilon^2$ and
$\rho\le\epsilon^{3/2}\to0$.

\sub{Derivatives of short returns}
Suppose $0<j<h$, $M_j(a)=b$ and
$|a-z_0|+|b-z_0|=O(\rho)$. For $Q=f^jY$ we have
\[
                 Q(H(a))-Q(a)=Y(H(b))-Y(b)
\]
by commutation. All four arguments are in the interior of $D$
with a uniform margin. Both increments $H(a)-a$ and $H(b)-b$
equal $D_h+O(\epsilon\rho)$, where
$\epsilon\rho=\sqrt\epsilon\,|d|\le\sqrt\epsilon\,|D_h|$.
Distortion for the two univalent maps $Q,Y$ compares the
secants with the derivatives, giving
\begin{equation}\label{term:secant}
 M_j'(a)=\frac{Q'(a)}{Y'(b)}
     =\frac{H(b)-b}{H(a)-a}\bigl(1+O(|D_h|)\bigr)
     =1+O(\sqrt\epsilon).
\end{equation}
It follows that $M_j$ is defined with a uniformly bounded second
derivative on a disk of fixed radius about $a$. Indeed take
$R_0>0$ fixed so that the disks of radius $R_0$ about $a$ and $b$
lie in $D$. Since $|Q'(a)|\le2|Y'(b)|$, growth and the quarter
theorem give
\[
 Q(D(a,R_0/64))\subset D(Y(b),R_0|Y'(b)|/4)\subset Y(D(b,R_0)).
\]
Cauchy's estimate for $Y^{-1}Q$ on the concentric disk of half
the radius is therefore independent of $|Y'(b)|$.

If $p<h$, take $a=z_0$, $b=z_0+d$. Since $|H'-1|\le\epsilon$,
\[
 \frac{H(b)-b}{H(a)-a}=1+O(\epsilon |d|/|D_h|).
\]
With the secant error in \eqref{term:secant} this gives
\[
 M_p'(z_0)=1+O(\epsilon |d|/|D_h|+|D_h|)=1+O(\epsilon).
\]
For $p=h$ the derivative estimate holds by definition and the
second derivative bound follows from convergence. Taylor's formula
now yields
\begin{equation}\label{term:zoomstep}
 \frac{M_p(z_0+\rho u)-z_0}{\rho}
             =u+\sqrt\epsilon\, v+o(\sqrt\epsilon),\qquad
                       v=\lim d/|d|,
\end{equation}
on plane compacta, since $\epsilon+\rho=o(\sqrt\epsilon)$.

\sub{An earlier return}
Suppose a time $0<k<p$ gives $M_k(z_0)=z_0+w$ with
$|w|=O(\rho)$. We have $M_{p-k}(z_0+w)=z_0+d$.
Apply \eqref{term:secant} to both times. In units
$r=|w|$ about $z_0$ these maps tend on the plane to
translations by
\[
              u_1=\lim w/r,\qquad u_2=\lim(d-w)/r ,
\]
respectively. Indeed $|d|\le r$ by minimality, and expansion
at $z_0+w$ on a disk of fixed radius gives
\[
 M_{p-k}(z_0)-z_0=d-w+O(\sqrt{\epsilon}\,r+r^2).
\]
This puts $M_{p-k}(z_0)$ in $D$ eventually. Minimality now gives
\[
             |u_1|=1,\qquad |u_1+u_2|\le\min(1,|u_2|).
\]
The field in these units has a unit constant limit.
Proposition~\ref{lat:independent} gives $u_2=\lambda u_1$ with
$\lambda\in\R$. The two inequalities force $-2\le\lambda\le-1/2$.

Enlarge the unit to $r'=\epsilon^{-1/8}r$. The same Taylor
estimates give displacements
$\epsilon^{1/8}u_i+o(\epsilon^{1/8})$ on fixed disks in these
units, since $\sqrt\epsilon+r'=o(\epsilon^{1/8})$. Goodness
still gives a unit constant limit for the field. A fixed rotation
now contradicts Proposition~\ref{op:opposite}.

\sub{No earlier return}
In the remaining case use $B(u)=x+\ell u$ with
$\ell=\rho Y'(z_0)$. We have $0<|\ell|\to0$ and
\[
                 U(u)=B^{-1}Y(z_0+\rho u)\longrightarrow u
\]
on plane compacta with derivatives and with local inverses, by
distortion. Hence $B^*\mu$ has a unit constant limit by
Lemma~\ref{base:transport}. Conjugating \eqref{term:zoomstep}
by $U$ gives \eqref{term:shift} for time $p$ and
$\eta=\sqrt\epsilon$, by integrating $U'$ on each displacement
segment. Condition \eqref{term:proper} holds as well, since a
bounded value of $B^{-1}f^k(x)$ for $0<k<p$ would give the
earlier return just excluded by inversion of $U$.

By Proposition~\ref{term:reverse}, on a common fixed disk the
errors in realizing $z\mapsto z+sv$ by positive iterates are
bounded by some $\alpha_n\to0^+$ uniformly for $|s|<2$.
Taking $s=\pm\sqrt{\alpha_n}$ gives errors $o(|s|)$.
The field tends to a unit constant on this disk, so a fixed
rotation gives \eqref{op:pair}, contrary to
Proposition~\ref{op:opposite}.
\end{proof}

\topic{Energy, inverse branches and the critical orbits}
\section{The energy estimate and repeated inverse branches}\label{rb:section}
\running{ENERGY AND REPEATED INVERSE BRANCHES}

\subsection{Histories and local estimates}

Write $B(x,r)=D_\#(x,r)$ throughout this section. We work with a
decreasing sequence of open sets $U_i=f^{-i}U_0$, $i\ge0$, belonging
to a uniformly thick family as in \eqref{en:thickness}. In the
application $U_i=V_{b+i}$, with $V_b=V_b^H$ given by
\eqref{en:level-def} and $r_b=R_{V_b}$. Put $R_i=R_{U_i}$.
Take a history $x_0,\ldots,x_N$, with $x_i\in U_i$ and
$f x_i=x_{i-1}$ for $1\le i\le N$. The subscript denotes time
measured backwards from the terminal mark $x_0$. Write
\[
   \rho_i=R_i(x_i),\qquad w_i=\rho_i |(f^i)^\#(x_i)|,\qquad
              \ell_i=\rho_i/w_i,\qquad d_i=d_\#(x_i,x_0)
\]
when the derivatives do not vanish. Thus $w_0=\rho_0$.
We call $w_i$ the width at time $i$.

Fix $\eta,\eps>0$. For each $c\in\Crit f$ take a cutoff
$m_c\in\{0,1,\ldots\}\cup\{\infty\}$ and a positive unit $s_c$.
For every $1\le i\le N$ we require
\begin{equation}\label{rb:clear}
\begin{aligned}
 i<m_c\quad&\Longrightarrow\quad
                      d_\#(f^i c,x_0)\ge\eta\rho_0,\\
 i\ge m_c\quad&\Longrightarrow\quad
             d_\#(x_i,c)\ge\eps s_c,\qquad R_i(c)\le s_c .
\end{aligned}
\end{equation}
We call $c$ early or late at $i$ according as the first or the
second line applies. The parameters $m_c,s_c$ can vary with the
history, and the estimates will be independent of their ratios.
We take $x_0\in J$, hence $x_i\in J$ for every $i$. No
positive iterate can send a proper closed spherical ball about
any $x_i$ strictly inside itself, by normality in a trapped disk.

Constants below may depend on $f$, the uniform geometry and
$\eta,\eps$. Further dependence on a fixed accuracy or a fixed
threshold will be indicated. In particular the levels and the
lengths of histories need no relation to one another.

\begin{lemma}\label{rb:local}
There are $\beta,\kappa\in(0,1)$ such that every history satisfying
\eqref{rb:clear} has
\begin{equation}\label{rb:ratios}
   d_\#(x_i,\Crit f)\gtrsim\rho_i,\qquad
           \beta\le w_i/w_{i-1}\le1\qquad (1\le i\le N).
\end{equation}
For $0\le j\le i\le N$, the iterate $f^{i-j}$ is univalent on
$B(x_i,\kappa\rho_i)$, and its inverse through $x_i$ is defined on
\[
           B\bigl(x_j,\kappa\rho_i |(f^{i-j})^\#(x_i)|\bigr).
\]
Both estimates include bounded distortion, and the disks lie in the
respective levels, with the inverse mapping into $U_i$. In particular
the actual inverse $I_i$ of $f^i$ sending $x_0$ to $x_i$ is defined
on $B(x_0,\kappa w_i)$, and
\begin{equation}\label{rb:actual}
     f^j I_i=I_{i-j}\quad (0\le j\le i),\qquad
             |I_i^\#(x_0)|=\ell_i,\qquad
             \rho_i\lesssim d_i+w_i .
\end{equation}
Here an actual inverse always denotes the germ selected by the
history and its specified univalent continuation.
\end{lemma}

\par\noindent\textit{Proof outline.}\enspace Proximity to $c$ in units of $\rho_i$ would violate the early
condition by Schwarz--Pick or the late condition by thickness.
The resulting derivative bound gives the lower width ratio.
Lift each step to a self-map of the unit disk fixing zero. All
lifts are univalent on the same small disk and preserve it, so the
compositions are univalent there as well. A failure of the last
inequality in \eqref{rb:actual} would give a trapping disk at $x_0$. See Appendix~\ref{extra:rb:local} for the details.\par

We will use that $R_i(z')/R_i(z)\to1$ whenever
$d_\#(z,z')=o(R_i(z))$. Indeed lift a short path joining the two
points to the normalized cover at $z$. Its hyperbolic length tends
to zero by Lemma~\ref{en:thick}. Now apply
Lemma~\ref{geom:distortion} on the fixed univalence disk of that
cover together with the formula for the disk metric.
Consequently if $d_Q=o(\rho_0)$, the shifted marks
$z_i=x_{i+Q}$, $0\le i\le N-Q$, taken in the \emph{original}
levels $U_i$, satisfy \eqref{rb:clear} with $\eta/2$ in place of
$\eta$. The early inequalities use $R_0(x_Q)/\rho_0\to1$, the late
distance bound at $i$ follows from that at $i+Q$, and the bound
on $R_i(c)$ is unchanged. Henceforth take the constants of
Lemma~\ref{rb:local} valid also with this reduced early threshold.

\subsection{Repetitions within a band}

\begin{proposition}\label{rb:bands}
Fix the uniform geometry and the thresholds in \eqref{rb:clear}.
There are $A>2$ and $\kappa_0>0$, uniform over all such histories
with $x_0\in J$ and all choices of cutoffs and units, with the
following property. On the dyadic grid
\[
             e_h=2^{-h}e_0,\qquad
             \rho_0/2\le e_0\le\rho_0,\qquad h\ge0 ,
\]
use those indices $h$ for which $w_N\le e_h/A$. For each of these
complete bands put
\begin{equation}\label{rb:banddef}
   a=\max\{i:w_i\ge e_h\},\qquad
   l=\min\{i>a:w_i\le e_h/A\}.
\end{equation}
For every fixed $\tau>0$ there are at most $B(\tau)$ exceptional
bands. In every other complete band there are integers $L,D$
with $a<L<L+D\le l$ such that on $B(x_0,\kappa_0 e_h)$ the
actual inverse branches satisfy
\begin{equation}\label{rb:repeat}
 \begin{aligned}
        I_{j+D}&=I_j I_D &&(0\le j\le L),\\
           d_\#(I_D z,z)+d_\#(f^D z,z)&\le\tau e_h .
 \end{aligned}
\end{equation}
Juxtaposition denotes composition. All domains in
\eqref{rb:repeat} can be taken inside the disks of
Lemma~\ref{rb:local} for the indicated inverse branches.
\end{proposition}

We prepare the Green function computations. In what follows the
domains include components of pullbacks of balls inside $U_0$, and
components of their intersections with levels. They are uniformly
thick by Lemmas~\ref{en:pullthick} and~\ref{en:thick}, since all
forward images up to the ball lie in the respective levels.
We use the results of Lemma~\ref{en:green}. In particular for a pole
$z$ in $X$ the regular part
\[
    b_X(z)=\lim_{y\to z}\bigl(G_X(z,y)+\log d_\#(z,y)\bigr)
                                  =\log R_X(z)+O(1)
\]
is uniformly estimated.

Use the Dirichlet pairing
$\langle u,v\rangle=(2\pi)^{-1}\int\nabla u\cdot\nabla v$
on the sphere, and $\|u\|^2=\langle u,u\rangle$. We extend Green
functions by zero off the component of the pole. Laplacians in
the charge formulas denote measures, given in conformal coordinates
by $\Delta u\,dA$ in the sense of distributions.

\begin{lemma}\label{rb:pair}
For $g=\min(M,G_X(z,\cdot))$, $M>0$, one has $\|g\|^2=M$ and
\begin{equation}\label{rb:charges}
     -\Delta g/(2\pi)=\omega_{\{G_X>M\},z}-\omega_{X,z}.
\end{equation}
Here $\omega$ denotes harmonic measure at the indicated point,
and the first domain uses $G_X(z,\cdot)$. For $z\in Y\subset X$
in these families the function $u=G_X(z,\cdot)-G_Y(z,\cdot)$,
filled in at the pole, is continuous, nonnegative and satisfies
\begin{equation}\label{rb:chargesdiff}
   -\Delta u/(2\pi)=\omega_{Y,z}-\omega_{X,z},
                  \qquad \|u\|^2=u(z)=b_X(z)-b_Y(z).
\end{equation}
The signed measures in these formulas can be paired with any
continuous function of finite Dirichlet energy.
\end{lemma}

\par\noindent\textit{Proof outline.}\enspace For a regular height $t$, the Green function on $\{G>t\}$ is
$(G-t)_+$, extended by zero. Pass to decreasing regular heights
to obtain harmonic measure as a weak limit and subtract the
charge identities. Averaging over rotations justifies testing against
continuous functions of finite energy. See Appendix~\ref{extra:rb:pair} for the details.\par

\subsection{A bound in terms of intersections}

We use the same estimate twice. In one application all pairs of
times are compared. In the other, subtraction of a second Green
function makes the pairings nonpositive at long time intervals.

\begin{lemma}\label{rb:energy}
Let $i$ range over a finite interval of integers. In an open
set $U$ take smoothly bounded domains $D_i\subset U$, open sets
$\mathcal V_i$ and marks $z_i\in D_i\cap \mathcal V_i$. Let $Y_i$ be the component
of this intersection at $z_i$. Suppose $U,D_i,Y_i$ belong to
uniformly thick families and
\[
     b r_i\le R_{Y_i}(z_i)\le b_0 r_i,\qquad r_i=R_{D_i}(z_i),
\]
where $b>0$ is fixed and $b_0>0$ is sufficiently small in terms
of the geometry alone. Put
$A_i=B(z_i,\alpha R_{Y_i}(z_i))\Subset Y_i$ for a fixed
sufficiently small $\alpha>0$. Assume that for some integer $q\ge1$,
\[
                     D_j\subset \mathcal V_i\qquad(j-i\ge q).
\]
Let $P$ count the distinct differences $0<k<q$ for which there
is a pair $j-i=k$ with
\begin{equation}\label{rb:contact}
             \partial A_i\cap D_j\ne\varnothing,\qquad
             \partial A_j\cap D_i\ne\varnothing .
\end{equation}
If $G_U(c,z_i)\le\gamma$ for all $i$, where $c\in U$ and
$0<\gamma\le1$, then
\begin{equation}\label{rb:energysum}
        S=\sum_i G_{D_i}(z_i,c)^2\le C\gamma(1+P),
\end{equation}
where $C$ depends only on the geometry, $b$ and $\alpha$.
\end{lemma}

\begin{proof}
Abbreviate $G_{X_i}(z_i,\cdot)$ to $G_{X_i}$. Put
\[
     v_i=G_{D_i}(c),\qquad p_i=G_{D_i}-G_{Y_i},\qquad
     g=\min(4\gamma,G_U(c,\cdot)).
\]
We first show
\begin{equation}\label{rb:lowerpair}
                        \langle p_i,g\rangle\ge v_i/2 .
\end{equation}
The pairing is nonnegative by \eqref{rb:charges}, since
$p_i\ge0$ and $p_i=0$ on $\partial U$. Suppose $v_i>0$.
By \eqref{en:green-local} and symmetry the pole $c$ is separated
from $z_i$ by at least a fixed multiple of $R_U(z_i)\ge r_i$.
Harnack's inequality gives $G_U(c,\cdot)\le2\gamma$ on the closed
ball of radius $\delta r_i$ about $z_i$ for a small fixed $\delta>0$.
On its boundary $G_{D_i}\ge1$ for $\delta$ small, whereas
$G_{Y_i}\le1/2$ for $b_0$ small by \eqref{en:green-decay}.
Comparison on $Y_i$ outside the ball gives
$p_i\ge G_{D_i}/2$ everywhere outside it. The closure of
$T=\{G_U(c,\cdot)>4\gamma\}$ misses the closed ball. The zero
extension of $G_{D_i}$ is continuous and subharmonic near $\ov T$,
so \eqref{rb:charges} gives
\[
 \langle p_i,g\rangle=\int p_i\,d\omega_{T,c}
        \ge\tfrac12\int G_{D_i}\,d\omega_{T,c}\ge v_i/2 .
\]
Only $p_i$ and $g$ enter the Dirichlet pairing. The choice of
$b_0$ above did not use the lower ratio $b$.

On $\mathcal V_i$ the function $p_i$ is subharmonic. It is
harmonic on each component of $D_i\cap\mathcal V_i$, since the
singularities cancel on $Y_i$. At the remaining points of
$\mathcal V_i$ the submean inequality follows from $p_i\ge0$
and $p_i=0$ there. Thus $-\Delta p_i$ is nonpositive on
$\mathcal V_i$. If $j-i\ge q$, the continuous function $p_j$
vanishes off $D_j\subset\mathcal V_i$, in particular on
$\partial\mathcal V_i$. Lemma~\ref{rb:pair} gives
\[
 \langle p_i,p_j\rangle
       =\frac1{2\pi}\int_{\mathcal V_i} p_j\,d(-\Delta p_i)\le0.
\]
Split the indices into consecutive blocks $J'$ of $q$ terms,
allowing a shorter last block. Nonadjacent blocks have nonpositive
pairing, and Cauchy--Schwarz on adjacent blocks gives
\[
         \left\|\sum_i v_i p_i\right\|^2
           \le3\sum_{J'}\left\|\sum_{i\in J'}v_i p_i\right\|^2 .
\]

For either $X=D$ or $X=Y$ set $h_i^X=G_{X_i}-G_{A_i}$.
These are nonnegative with uniformly bounded energy by
\eqref{rb:chargesdiff} and the regular part estimate. If
$\langle h_i^X,h_j^X\rangle>0$, testing the charges of each
function against the other gives both intersections in
\eqref{rb:contact}. Thus within a block each index has at most
$2P$ positive partners. By Cauchy--Schwarz and
$2v_i v_j\le v_i^2+v_j^2$,
\[
         \left\|\sum_{i\in J'}v_i h_i^X\right\|^2
                   \le C(1+P)\sum_{i\in J'}v_i^2 .
\]
Since $p_i=h_i^D-h_i^Y$, we have
\[
 \left\|\sum_{i\in J'}v_i p_i\right\|^2\le
       2\sum_{X\in\{D,Y\}}\left\|\sum_{i\in J'}v_i h_i^X\right\|^2 .
\]
This avoids any sign assumption on the mixed pairings. Combining
the block estimates with \eqref{rb:lowerpair}, we obtain
\[
 S^2/4\le\left\langle\sum_i v_i p_i,g\right\rangle^2
        \le4\gamma\left\|\sum_i v_i p_i\right\|^2
        \le C\gamma(1+P)S ,
\]
which proves \eqref{rb:energysum}.
\end{proof}

\subsection{Green functions on a band}

For a ball $D_0\subset U_0$ and a finite history through it, its
radius may be varied in any prescribed open interval to avoid the
critical values of all the iterates under consideration on its
boundary. The components $D_i$ of the successive pullbacks then
have analytic boundary and the proper arrows are unramified on
the boundary. For marks $y_i\in D_i$ with $f y_i=y_{i-1}$ put
$w_i^D=R_{D_i}(y_i)|(f^i)^\#(y_i)|$. Whenever $y_1,\ldots,y_i$
are regular points of $f$, both widths below are positive and
Lemma~\ref{loss:one} gives
\begin{equation}\label{rb:loss}
 0\le\log\frac{w_{i-1}^D}{w_i^D}
        \le C_d\sum_{c\in\Crit f\cap D_i}G_{D_i}(y_i,c)^2 .
\end{equation}
One may take $C_d=(d-1)^2$ by \eqref{loss:basic}, since $k\le2d-2$
and each multiplicity is at most $d-1$.

Put $E=w_a$ in a complete band. By \eqref{rb:ratios},
\begin{equation}\label{rb:range}
 e_h\le E\le e_h/\beta,\qquad
           c_* E\le w_l\le E/A,\qquad c_*=\beta^2/A .
\end{equation}
We will fix $A$ large, independently of $\tau$.
It will suffice to prove \eqref{rb:repeat} along every sequence of
complete bands with $a\ge1$, on which every label keeps its status
throughout $[a,l]$, and
\begin{equation}\label{rb:smallgreen}
  E/\rho_0\to0,\qquad
     \gamma=\max_{\substack{a<i\le l\\ c\ {\rm late}}}
                              G_{U_a}(c,x_i)\to0 .
\end{equation}
The empty maximum is zero.

Here is the reduction. The intervals $[a,l]$ split into boundedly
many classes disjoint within each class by \eqref{rb:range}.
Take grid indices modulo an integer $k$ with $2^{-k}<\beta^2/A$.
Indeed, if a later complete band in the same class exists,
then $w_N\le e_{h+k}/A<w_l$ since $w_l>\beta e_h/A$.
Thus $l<N$ and by \eqref{rb:ratios},
$w_{l+1}\ge\beta w_l>\beta^2 e_h/A>e_{h+k}$.
The later band starts at or after $l+1$. In particular only
boundedly many intervals contain zero or a change of status.

Fix $\chi>0$ and a critical point $c$. In one class consider
intervals where $c$ is late throughout and some $a<i\le l$ has
$G_{U_a}(c,x_i)>\chi$. Select one such mark per interval. We have
\begin{equation}\label{rb:large}
 \eps s_c\le d_\#(x_i,c)
   \le C_\chi\min\{\delta_{U_a}(c),\delta_{U_a}(x_i)\},
                        \qquad R_a(c)\le s_c
\end{equation}
by \eqref{en:green-decay} and \eqref{rb:clear}. All selected marks
therefore lie in a ball of radius $O_\chi(s_c)$, with
$\delta_{U_a}(x_i)\gtrsim_\chi s_c$ and
$\rho_i\lesssim_\chi s_c$. For the latter estimate use the
Lipschitz bound for $\delta_{U_a}$ and $U_i\subset U_a$.

Partition that ball into boundedly many sets of diameter at most
$\theta s_c$, for a small fixed $\theta>0$. Except for the last
selected mark in each set, we have $\rho_i\gtrsim_\chi s_c$ there
also. Indeed a later selected mark in the set has an inscribed
ball of that order at the initial level of its band, which lies
in $U_i$. The constants here are independent of sufficiently
small $\theta$. For two remaining marks $i<j$ in one set,
\[
        |(f^{j-i})^\#(x_j)|
                        =\frac{w_j\rho_i}{w_i\rho_j}
                        \lesssim_\chi w_j/w_i.
\]
The map has bounded distortion on a closed ball at $x_j$ of radius
$c_\chi s_c$ by Lemma~\ref{rb:local}. Take $c_\chi>0$ uniform,
small enough also that the ball is proper by \eqref{rb:large}.
Choose $\theta<c_\chi/8$ with the preceding smallness properties.
An arbitrarily small ratio $w_j/w_i$ would give strict trapping of
that ball, a contradiction. The number of selected bands in the
set is thus bounded by \eqref{rb:range} and dyadic spacing.

If the number of failures in Proposition~\ref{rb:bands} were
unbounded at a fixed $\tau$, choose failing bands omitting these
bounded exceptional lists for each successive $\chi\downarrow0$
and a growing initial segment of the grid. This gives
\eqref{rb:smallgreen}, as claimed.

\subsection{Multiplicity and shifting the terminal mark}

For each sequence satisfying \eqref{rb:smallgreen} and the status
condition we will find a point $y$, a scale $r>0$, and a growing
number of indices $j\in(a,l]$ with
\begin{equation}\label{rb:count}
                d_\#(x_j,y)\le2\xi r,\qquad \rho_j\asymp r
\end{equation}
for a small fixed $\xi>0$. In the first application of
Lemma~\ref{rb:energy} the center is $x_a$ and $r=\rho_a$.
A short return changing the radius substantially may obstruct
this comparison. We then shift the history to a new terminal
mark and apply the lemma with a cutoff on the differences of times.

For $1\le u\le N$ and $0\le i\le N-u$, move the endpoint to
$x_u$ while retaining the levels $U_i$. Measure the new width
in the units of the original endpoint by
\begin{equation}\label{rb:shift}
 \Lambda_i(u)
   =\frac{R_i(x_{i+u})}{\rho_{i+u}}w_{i+u}
   =\frac{R_i(x_{i+u})}{\ell_u}|(f^i)^\#(x_{i+u})| .
\end{equation}
For fixed $u$ these quantities are nonincreasing in $i$ by
Schwarz--Pick, with no condition on $d_u$. For a chosen shift
$Q$ write $z_i=x_{i+Q}$ and $W_i=\ell_Q\Lambda_i(Q)$.
If $d_Q=O(E)$, the shifted local estimates also give
$W_i/W_{i-1}\ge\beta$.

Take $\xi>0$ sufficiently small that $R_s$ is comparable to
$R_s(y)$ on $B(y,10\xi R_s(y))$, and that any segment in
Lemma~\ref{rb:local} starting at such a mark $y$ in level $U_s$
has bounded distortion there. This applies also to shifted histories.
We will use the following elementary comparison for $u\ge0$.
If $z\in B(y,\xi R_s(y))$ and
$d_\#(z,x_{s+u})\le C\alpha\rho_{s+u}$ for some fixed $C$, then
\begin{equation}\label{rb:compare}
  d_\#(y,x_{s+u})\le2\xi R_s(y),\qquad
                   R_s(x_{s+u})\asymp R_s(y)
\end{equation}
for all sufficiently small $\alpha>0$. Indeed
\[
    \rho_{s+u}\le R_s(x_{s+u})
                     \lesssim R_s(y)+d_\#(y,x_{s+u})
\]
by nesting and thickness. Apply this in the triangle inequality
and absorb the last distance term.

\subsection{The first pullback of a ball}

Fix $0<\sigma<1$ sufficiently small that for any
$\sigma/2<\sigma'<\sigma$ the inverse $I_a$ maps
$D_0=B(x_0,\sigma' E)$ into $B(x_a,\xi\rho_a)$.
Use a radius giving unramified boundaries as in \eqref{rb:loss},
and let $D_i$ denote the pullback components through $x_i$.
Then $D_a=I_a D_0$, since a full inverse section has open and
relatively closed image in the preimage. Put
\[
    b_*=\beta\sigma/8,\qquad
                m=\min\{i>a:w_i\le\sigma E/8\}.
\]
Take $A$ so that $1/A<b_*$, with one further restriction below.
It follows that $m<l$ and $w_m\ge b_* E$.
The width using the pullback components satisfies
\[
       w_a^D=R_{D_0}(x_0)\ge\sigma E/2,\qquad
                            w_m^D\le w_m\le\sigma E/8.
\]
Here the spherical disk of small radius $r$ has covering radius
$\tan r$ at its center.

Early critical points cannot belong to $D_i$ in this band, since
$f^i c\in D_0$ would violate \eqref{rb:clear} by
\eqref{rb:smallgreen}. Summing \eqref{rb:loss} from $a+1$ to $m$
therefore yields a late critical point $c$ with
\begin{equation}\label{rb:firstloss}
     v_i=G_{D_i}(x_i,c)\le\gamma,\qquad
                 S=\sum_{a<i\le m}v_i^2\ge c_0>0 .
\end{equation}
The upper bound uses $D_i\subset U_a$. In particular $\gamma>0$.

Fix $T\ge2$ sufficiently large as specified below. First suppose
\begin{equation}\label{rb:firstshift}
  \Lambda_a(Q)\le 2TE
      \qquad (1\le Q\le m-a,\ d_Q\le K_0 E),
\end{equation}
where $K_0\ge1$ uses only the local estimates.
Apply Lemma~\ref{rb:energy} on $(a,m]$ with $U=U_a$,
$q=m-a$, the marks $x_i$ and
$\mathcal V_i=B(x_i,\delta' R_{D_i}(x_i))$ for small fixed $\delta'>0$.
These balls are compactly contained in $D_i$ and uniformly thick
independently of small $\delta'$. Their covering radii are
comparable to $\delta'R_{D_i}(x_i)$, so both radius inequalities
hold, and there are no pairs with $j-i\ge q$.
By \eqref{rb:firstloss} and \eqref{rb:energysum} there are at
least $c_1/\gamma-1$ distinct differences $Q=j-i$ satisfying
\eqref{rb:contact}, for some fixed $c_1>0$.

For each such difference take $v\in\partial A_j\cap D_i$.
Then $f^{i-a}v\in D_a$ and this image lies within
$C\alpha\rho_{a+Q}$ of $x_{a+Q}$, by Schwarz--Pick from
$U_j$ to $U_{a+Q}$ and Lemma~\ref{en:thick}, since
$R_{Y_j}(x_j)\le\rho_j$. For small fixed $\alpha$ the
inclusion $D_a\subset B(x_a,\xi\rho_a)$ and
\eqref{rb:compare} give
\[
      d_\#(x_a,x_{a+Q})\le2\xi\rho_a,\qquad
                         R_a(x_{a+Q})\asymp\rho_a .
\]
Distortion of $f^a$ gives $d_Q\le K_0 E$ for a fixed $K_0$.
Consequently \eqref{rb:firstshift} yields
\[
  \frac{\rho_{a+Q}}{R_a(x_{a+Q})}
    =\frac{w_{a+Q}}{\Lambda_a(Q)}\ge\frac{b_*}{2T}.
\]
These distinct indices $a+Q$ give \eqref{rb:count}.

\subsection{A second pullback at a minimizing time}

Suppose \eqref{rb:firstshift} fails. Among the integers
$1\le Q\le m-a$ with $\Lambda_a(Q)>2TE$ minimize
\begin{equation}\label{rb:minshift}
                         d_Q+C_3\ell_Q E ,
\end{equation}
where $C_3\ge1$ is a large constant to be fixed below.
The minimum is $O(E)$. In fact the time violating
\eqref{rb:firstshift} has $d_Q\le K_0 E$ and
$w_Q\ge w_m\ge b_*E$, so $\ell_Q=O(1)$ by
\eqref{rb:actual}. In particular a minimizing time has $d_Q=O(E)$
and $\ell_Q=O(1)$. All these constants may depend on $C_3$.
The local distortion constants for the shifted history do not,
since any fixed multiple of $E$ is $o(\rho_0)$.

Use the shifted history \eqref{rb:shift} at this $Q$. We have
\[
W_a>2T\ell_Q E,\qquad W_{l-Q}\le C_0\ell_Q w_l
\]
with a local constant $C_0$. The first inequality follows from
the choice of $Q$. For the second take the shifted inverse of
$f^{l-Q}$ through $x_l$ on the disk about $x_Q$ of radius
$\kappa W_{l-Q}$. Put $v=\min(W_{l-Q},\rho_Q)$ and choose
$c>0$ using only $\kappa$ and thickness so that $B(x_Q,cv)\subset
U_Q$ and the shifted inverse is defined there. Its image lies
in $f^{-(l-Q)}U_Q=U_l$. Schwarz--Pick at the center gives
\[
      cv\le \tan(cv)\le\rho_l |(f^{l-Q})^\#(x_l)|=\ell_Q w_l .
\]
Thus we may take $C_0=1/c$, even if $\ell_Q$ tends to zero.
Fix $A>2C_0/b_*$ in addition to the earlier lower bounds.
Then $\rho_Q=\ell_Q w_Q\ge b_*\ell_Q E>C_0\ell_Q w_l$,
giving the second inequality. This choice of $A$ only uses
constants fixed independently of $A$.

Let $s$ be the first
$i\ge a$ with $W_i\le T\ell_Q E$, and let $t$ be the first
$i>s$ with $W_i\le\sigma W_s/8$. By the preceding bounds and
\eqref{rb:ratios},
\begin{equation}\label{rb:twowidth}
 \begin{gathered}
        a<s<t\le l-Q,\qquad \beta T\ell_Q E\le W_s\le T\ell_Q E,\\
                         b_* W_s\le W_t\le\sigma W_s/8 .
 \end{gathered}
\end{equation}
Indeed $W_a>2T\ell_Q E$ and $W_{l-Q}<b_*\ell_Q E/2$,
which is smaller than $\sigma W_s/8$ by the bound on $W_s$.

Repeat the first ball construction with $D'_0=B(x_Q,\sigma' W_s)$,
choosing $\sigma/2<\sigma'<\sigma$ afresh to avoid ramification
on the boundaries. Write $D'_i$ for the pullbacks through $z_i$.
We have $d_Q+\sigma W_s=O(E)=o(\rho_0)$ by \eqref{rb:minshift}.
Thus $D'_0\subset U_0$ and $D'_i$ contains no early critical point
in this band. The choice of $\sigma$ applies to the shifted
history as well. It gives
\begin{equation}\label{rb:smallsecond}
 \begin{gathered}
             D'_s\subset B(z_s,\xi R_s(z_s)),\\
        w_s^{D'}=R_{D'_0}(x_Q)\ge\sigma W_s/2,\qquad
                          w_t^{D'}\le W_t\le\sigma W_s/8 .
 \end{gathered}
\end{equation}
As in \eqref{rb:firstloss}, summing \eqref{rb:loss} gives one
late $c$ with
\begin{equation}\label{rb:secondloss}
     v_i=G_{D'_i}(z_i,c)\le\gamma,\qquad
                     S=\sum_{s<i\le t}v_i^2\ge c'_0>0 .
\end{equation}
Here $D'_i\subset U_a$ and $a<i+Q\le l$, so
\eqref{rb:smallgreen} applies at $z_i$.

Write $r'_i=R_{D'_i}(z_i)$ for $s<i\le t$. The shifted
inverse through $z_i$ on $B(x_Q,c W_i)$ takes values in $D'_i$
for a fixed $0<c<\min(\kappa,\sigma/2)$, since $W_i\le W_s$.
By Schwarz--Pick, $w_i^{D'}\ge c W_i$, using the covering
radius $\tan(cW_i)$ of the ball. Hence
\begin{equation}\label{rb:separationradii}
 c_5 T\le
     \frac{r'_i}{\rho_{i+Q}}=\frac{w_i^{D'}}{\ell_Q w_{i+Q}}
     \le\frac{W_i}{\ell_Q w_{i+Q}}\le T/c_* .
\end{equation}
Here $c_5=c b_*\beta$ is independent of $T$, since
$W_i\ge b_* W_s\ge b_*\beta T\ell_Q E$ and
$c_* E\le w_{i+Q}\le E$.

Apply Lemma~\ref{rb:energy} on $(s,t]$ with $U=U_a$, $q=Q$,
the domains $D'_i$, the marks $z_i$ and $\mathcal V_i=U_{i+Q}$.
Indeed $D'_j\subset U_j\subset U_{i+Q}$ for $j\ge i+Q$.
For the component $Y_i$ of $D'_i\cap U_{i+Q}$ at $z_i$,
inscribed balls and \eqref{rb:separationradii} give
\[
  R_{Y_i}(z_i)\gtrsim\min(r'_i,\rho_{i+Q})\gtrsim(c_*/T)r'_i,\qquad
  R_{Y_i}(z_i)\le\rho_{i+Q}\le r'_i/(c_5 T) .
\]
Choose $T$ sufficiently large for the required upper ratio.
The lower ratio is now fixed. By
\eqref{rb:secondloss} there are at least $c_2/\gamma-1$ distinct
differences $k=j-i$ satisfying \eqref{rb:contact}, for a fixed
$c_2>0$. For each one choose $y\in\partial A_i\cap D'_j$ and put
$u=Q-k$, so $1\le u<Q$. We have
\[
 \begin{gathered}
    f^{j-s}y\in D'_s,\qquad f^{j-s}z_i=x_{s+u},\\
    d_\#(f^{j-s}y,x_{s+u})\le C\alpha\rho_{s+u}.
 \end{gathered}
\]
Here we used Schwarz--Pick from the original level $U_{i+Q}$ into
$U_{s+u}$, since $y$ is on the small circle about $z_i=x_{i+Q}$.
By \eqref{rb:smallsecond} and \eqref{rb:compare},
\begin{equation}\label{rb:twomarks}
   d_\#(x_{s+u},z_s)\le2\xi R_s(z_s),\qquad
                          R_s(x_{s+u})\asymp R_s(z_s).
\end{equation}
\par
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \node (a) at (0,1.06) {$z_i=x_{i+Q}$};
  \node (b) at (0,0) {$y$};
  \node (c) at (0,-1.06) {$z_j=x_{j+Q}$};
  \node (d) at (5.26,1.06) {$x_{s+u}$};
  \node (e) at (5.26,0) {$f^{j-s}y$};
  \node (f) at (5.26,-1.06) {$z_s=x_{s+Q}$};
  \node (g) at (9.96,1.06) {$x_u$};
  \node (h) at (9.96,-1.06) {$x_Q$};
  \draw[linkblue,->] (a) -- node[above] {$f^{j-s}$} (d);
  \draw[linkblue,->] (b) -- (e);
  \draw[linkblue,->] (c) -- (f);
  \draw[linkblue,->] (d) -- node[above] {$f^s$} (g);
  \draw[linkblue,->] (f) -- (h);
  \draw[accent,densely dashed,thick] (a) -- (b)
           node[midway,left=1.5pt] {$\alpha R_{Y_i}(z_i)$};
  \draw[accent,densely dashed,thick] (d) -- (e)
           node[midway,right=1.5pt] {$O(\alpha\rho_{s+u})$};
  \draw[black!70] (-1.1,.24) -- (-1.25,.24) -- (-1.25,-1.32) -- (-1.10,-1.32);
  \node[left] at (-1.25,-.54) {$D'_j$};
  \draw[black!70,preaction={draw=white,line width=2.8pt}]
      (4.14,.24) -- (3.99,.24) -- (3.99,-1.32) -- (4.14,-1.32);
  \node[left] at (3.99,-.54) {$D'_s$};
  \draw[accent,densely dashed,thick] (g) -- (h)
          node[midway,left=2pt] {$O(T\ell_QE)$};
\end{tikzpicture}
\caption{The contact at lag $j-i$ reappears at $u=Q-(j-i)$.}\label{fig:shift}
\end{figure}
\noindent
The brackets in Figure~\ref{fig:shift} indicate membership in the
shifted domains. The dashed segments indicate distance estimates,
the first two in the original levels. The upper mark moves from
index $i+Q$ to $i+Q-(j-s)=s+u$, while the lower moves to $s+Q$.
Distortion for $f^s$ on the shifted sheet at $z_s$ gives
\begin{equation}\label{rb:twoder}
 \begin{aligned}
       d_\#(x_u,x_Q)&\le C_4 T\ell_Q E,\\
       \frac{\ell_u w_{s+u}}{\rho_{s+u}}
               &=|(f^s)^\#(x_{s+u})|\asymp W_s/R_s(z_s).
 \end{aligned}
\end{equation}
The constant $C_4$ uses only the local bounds fixed for the
threshold $\eta/2$.

We claim that $\Lambda_s(u)\lesssim TE$ for each of these
differences. If $\Lambda_a(u)\le2TE$, this follows immediately
by monotonicity. Otherwise $u$ was a competitor in
\eqref{rb:minshift}, since $1\le u<Q\le m-a$. Hence
\[
   C_3(\ell_Q-\ell_u)E\le d_u-d_Q\le C_4 T\ell_Q E .
\]
Choose $C_3>2C_4 T$. Then $\ell_u\ge\ell_Q/2$. By
\eqref{rb:twomarks} and \eqref{rb:twoder},
\[
 \ell_u\Lambda_s(u)
   =R_s(x_{s+u}) |(f^s)^\#(x_{s+u})|\asymp W_s\le T\ell_Q E ,
\]
which proves the claim also in this case. We conclude that
\[
  \rho_{s+u}=R_s(x_{s+u})\frac{w_{s+u}}{\Lambda_s(u)}
      \gtrsim \frac{c_*}{T} R_s(z_s).
\]

The reverse upper bound $\rho_{s+u}\lesssim R_s(z_s)$ always
holds by \eqref{rb:twomarks}. The indices $s+u$ lie in $(a,l]$.
Distinct $k$ give distinct $u$, so we obtain \eqref{rb:count}
with center $z_s$ and scale $R_s(z_s)$.

To summarize the order of choices, take the local constants,
$\xi,\sigma,b_*,C_0$ first, then $A,c_*,K_0$.
Next take $T$ large for the upper radius ratio in
Lemma~\ref{rb:energy}, and finally $C_3>2C_4T$
using the local constant of \eqref{rb:twoder}.
The small constant $\alpha$ in \eqref{rb:compare} need only
satisfy fixed bounds from the geometry. All choices precede
passage to the limits in \eqref{rb:smallgreen}.

\subsection{Extraction of actual branches}

\begin{proof}[Completion of the proof of Proposition~\ref{rb:bands}]
Choose $y,r$ and the growing set of times given by
\eqref{rb:count}. In both cases $r$ has a uniform upper bound,
and $\xi$ was taken small enough to keep the marks within a
bounded rotation chart. In $A(x_0,e_h)$ at the input and
$A(y,r)$ at the output the inverse
branches $I_j$ at these times are univalent on a common fixed
disk at zero, with bounded values at zero and derivative moduli
comparable to
\[
                       e_h\rho_j/(r w_j)\asymp1 .
\]
On a smaller common disk they are uniformly bounded by
Lemma~\ref{rb:local} and \eqref{rb:range}. Thus they form a
precompact family on a still smaller closed disk and all limits
are univalent on its interior. Choose two times $L<L+D$ whose
normalized maps have uniform distance tending to zero there.
Such a pair exists by finite coverings in the uniform metric.

For clarity, write $P_j=A(y,r)^{-1} I_j A(x_0,e_h)$ and choose
$R>0$ with $R<\kappa c_*/2$, $R e_h<\pi/8$, such that the above
bounds hold on $\ov D(0,R)$. Distortion gives $|P_j'|\ge m_0>0$
on $D(0,R/2)$ uniformly. Put $\delta=\min(R/32,\tau/4)$.
Eventually $|P_L-P_{L+D}|<m_0\delta/8$ on $\ov D(0,R/4)$.
For $|Z|\le R/4$ the quarter theorem on $D(Z,\delta)$ gives
$P_{L+D}(Z)\in P_L D(Z,\delta)$. Thus $\Phi=P_L^{-1}P_{L+D}$
is defined there and $|\Phi(Z)-Z|<\delta$.
In physical coordinates this composition is $f^L I_{L+D}=I_D$,
hence $I_{L+D}=I_L I_D$. Both $Z$ and $\Phi(Z)$ lie in $D(0,R/2)$.
Since $w_j\ge c_*e_h$ for every $j\le l$, we can apply $f^{L-j}$
to obtain the identities in \eqref{rb:repeat} within the indicated
domains. By Rouch\'e's theorem on $|Z|=3R/16$, $\Phi^{-1}$ is
defined on $D(0,R/8)$ and has displacement at most $\delta$ there.
It represents $f^D$. The spherical ball of radius $R e_h/32$ at
$x_0$ lies in this last coordinate disk, and the two spherical
displacements sum to at most $2\delta e_h$.
This fixes $\kappa_0=R/32$ independently of $\tau$ and proves
\eqref{rb:repeat} for all sufficiently late bands of the sequence.
The reduction to \eqref{rb:smallgreen} now proves the proposition.
\end{proof}

For a fixed tolerance the bound on the number of exceptional
bands passes to the ultralimit for fixed grid indices. Indeed
any violation is witnessed by a finite list of indices.
\begin{corollary}\label{rb:separated}
Take $U_0=V_0^H$ with $H$ fixed as in Proposition~\ref{en:layers}.
Suppose the histories lie in $J$, their marks at times $1,\ldots,N$
stay a fixed positive distance from $\Crit f$, and $x_0$ stays a
fixed positive distance from $H$. Let $s\to0$ and $w_N=O(s)$.
Then there are $0<D<N$ with $w_D\gtrsim s$ for which $I_D$ and
$f^D$ tend to the identity in the charts $A(x_0,s)$ on a fixed
disk about zero.
\end{corollary}
\begin{proof}
Take all cutoffs zero and the units equal to a common upper
bound for the radii, with $\eps$ small enough in \eqref{rb:clear}.
Choose a grid value between $Ks$ and $2Ks$ for $K$ fixed large
enough to give a complete band. This is possible since $\rho_0$
is bounded below. Then $a\to\infty$, by \eqref{rb:range} and
$w_a\ge\beta^a\rho_0$. All the heights in \eqref{rb:smallgreen}
tend to zero by \eqref{en:green-decay}, the fixed separation and
uniform shrinkage of $r_a$ on $J$ in Proposition~\ref{en:layers}.
The one-band proof gives \eqref{rb:repeat} on this particular
band for every fixed precision eventually. Let the precision tend
to zero sufficiently slowly. The disk is fixed in $s$ units and
$D<l\le N$, giving $w_D\ge w_l\gtrsim s$.
\end{proof}

\section{Rescaled histories and a boundary test}\label{tr:section}
\running{RESCALED HISTORIES}

Fix the rational map $f$ and the invariant coefficient $\mu$, supported
on $J$ and of modulus zero or one. Our aim in this section and the next is to
obtain an actual inverse of an iterate on a disk \emph{centered} at a
critical point, given a history ending near that point. Some of the
histories will pass through a critical point and will have a branched
limit at the source. We allow a different physical scale and a different
integer cutoff at each critical point. We first describe the local
consequences of such an inverse.

\subsection{Witnesses and singularities of the field}

Choose a Lebesgue point $x_*$ of $\mu$ at which $|\mu(x_*)|=1$.
Use the charts $A(z,t)$ of Section~\ref{base:sec}.
If $t\to0$ and $d_\#(x,x_*)=O(t)$ then $A(x,t)^*\mu$ tends to
a constant of modulus one in $L^1_{\rm loc}(\C)$, with the phase
determined by the coordinate choices. Indeed each bounded disk is
mapped into a disk of radius $O(t)$ at $x_*$, with area derivative
comparable to $t^2$ and asymptotically constant derivative direction
in a fixed chart. All limits and eventual assertions use the common
ultrafilter unless stated otherwise.

\begin{definition}\label{tr:def-witness}
A \emph{weak witness} at $p\in\CC\cap J$ at scale $s\to0$ consists
of a constant $B\ge 8$, a time $L\ge1$ and a univalent inverse $I$
of $f^L$ on $D_\#(p,s/B)$ such that
\begin{equation}\label{tr:witness-distance}
               d_\#(I(p),x_*)\le B s |I^\#(p)|.
\end{equation}
A \emph{strong witness} in units $s_c>0$, $c\in\CC$, also satisfies
\begin{equation}\label{tr:witness-clearance}
       d_\#(f^l I(p),c)\ge s_c/B
             \qquad(0\le l<L,\ c\in\CC).
\end{equation}
We use these conditions also for an individual scale. Increasing
$B$ preserves them by restriction. For a sequence the constant
must be fixed, while scales, times and inverses may vary. Equivalently,
the least admissible integer constants, taken as $+\infty$ when
there is no witness, must be bounded on a member of $\U$.
\end{definition}

\begin{lemma}\label{tr:witness}
A weak witness implies that $p$ has local degree two and on a disk
$D(0,\theta)$ of fixed radius one has
\begin{equation}\label{tr:regular}
 A(p,s)^*\mu\longrightarrow
       \omega\,\frac{\ov{G'}}{G'},\qquad
 |\omega|=1,\quad G(0)=0,\quad G'(0)=1 ,
\end{equation}
where $G$ is univalent. The radius may be chosen in terms of $B$
alone. Convergence here and below for fields is in $L^1_{\rm loc}$.
\end{lemma}
\begin{proof}
The maps $I A(p,s)$ are univalent on $D(0,1/B)$ and omit all
critical points. There are at least two distinct critical points
by the total ramification $2d-2$ and the bound $d-1$ at each point.
After a fixed M\"obius change sending two of them to zero and
infinity, the resulting functions $g$ satisfy
$|g'/g|\le 4/\dist(\,\cdot\,,\partial D(0,1/B))$ by the quarter
theorem. In particular the sphere-valued maps form a normal family.

Their images shrink on compact subdisks. Otherwise a nonconstant
limit would give a fixed open neighborhood of $\lim I(p)\in J$
covered by these maps eventually, by local mapping degree. Its
$f^L$-images would shrink to $p$. For bounded $L$ this contradicts
openness. If $L\to\infty$, choose a periodic orbit of at least
three points missing $p$, using Lemma~\ref{base:repelling} and
finiteness of the points of bounded period. By Montel's theorem
the neighborhood contains a point eventually on this orbit, also
a contradiction.

Put $\sigma=s|I^\#(p)|$. We have $\sigma\to0$ by the shrinkage.
With $A(I(p),\sigma)$ as output chart the inverse maps converge on
a smaller disk to a univalent function vanishing at zero with
derivative of modulus one. This follows from ordinary distortion
in the shrinking image chart. Normalize that derivative to one by
a rotation. The field at $I(p)$ in scale $\sigma$ has a unit constant
limit by \eqref{tr:witness-distance}. Invariance and the conformal
change of variables of Lemma~\ref{base:transport} give
\eqref{tr:regular}, absorbing the rotation in $\omega$.

Let $e_p$ be the local degree of $f$ at $p$. For each $\xi^{e_p}=1$
the local symmetry of $f$ given by multiplication by $\xi$ in
a power coordinate has limit $Z\mapsto\xi Z$ in the $A(p,s)$
chart. The symmetry preserves $\mu$ by $f^*\mu=\mu$. Thus on
a smaller disk the limit $\nu$ in \eqref{tr:regular} satisfies
\begin{equation}\label{tr:rotation}
                  \nu(\xi Z)=\xi^2\nu(Z).
\end{equation}
At zero it is continuous and nonzero. Hence all these roots have
square one and $e_p=2$.
\end{proof}

\begin{lemma}\label{tr:glue}
Suppose \eqref{tr:regular} holds on a common disk at every sequence
of scales in $[s_-,s_+]$, where $0<s_-\le s_+\to0$. Then at every
$s\in[s_-,s_+]$ with $s=o(s_+)$ the field in the $A(p,s)$ chart
has a unit constant limit on the whole plane.
\end{lemma}
\begin{proof}
For each fixed positive integer $k$, use the chart of scale $ks$,
which is eventually in the interval. In the $s$ chart the normalized
function is $kG_k(Z/k)$ on $D(0,k\theta)$. The field limits agree on overlaps, so their phases agree by
evaluation at zero. On each fixed compact set we have
$G_k'(Z/k)\to1$ as $k\to\infty$, by distortion on the common
disk and the normalization $G_k'(0)=1$. The common field is
therefore constant. The data limit was taken at each fixed
$k$ before letting $k$ increase.
\end{proof}

In a sequence of charts we say there is an \emph{angular singularity}
at $w$ if on a neighborhood of $w$ the field converges to one of
the form
\begin{equation}\label{tr:index}
        \frac{Z-w}{|Z-w|}\,\tau(Z),
\end{equation}
where $\tau$ is continuous and unimodular also at $w$, and the limit
is regular off $w$. No value at $w$ is prescribed for the limit.
In particular it has no continuous representative there.

\begin{lemma}\label{tr:angular}
Angular singularities pass through changes of coordinates and
through iterates represented in the charts by locally univalent
maps with locally univalent limits. In a given sequence of
charts their set is countable. In the chart $A(q,r)$ at a critical
point, $r\to0$, there cannot be an angular singularity at zero.
If $p$ is critical and has \eqref{tr:regular} at scale $s$, then at
$v=f(p)$ in any scale $t\asymp s^2$ there is an angular singularity
at zero.
\end{lemma}
\begin{proof}
For the first assertion factor the difference of the limiting
coordinate from its value at the singularity into a linear factor
and a nonvanishing holomorphic function. The latter and the derivative
contribute only continuous unimodular factors to \eqref{tr:index}.
Passage to the limit uses Lemma~\ref{base:transport}, also applied to
the local inverses. Two limit fields agree almost everywhere on
overlaps. Thus each angular singularity is isolated among all
angular singularities, which proves countability. At a critical point
of any degree, \eqref{tr:rotation} on a punctured disk would force
$\xi\tau(0)=\xi^2\tau(0)$ for a nontrivial local rotation, impossible.

The proof of Lemma~\ref{tr:witness} using \eqref{tr:rotation}
gives $e_p=2$ from \eqref{tr:regular} alone, and the limiting regular
field $\nu$ at $p$ is even. The maps $A(v,t)^{-1}f A(p,s)$ tend
to $Z\mapsto a Z^2$ with $a\ne0$. On a punctured disk in the image,
using the actual local inverses gives the limit at $W=a Z^2$
as
\[
          \nu(Z)\frac{aZ}{\ov{aZ}}
              =\nu(Z)\frac{a}{|a|}\frac{W}{|W|}.
\]
The factor $\nu(Z)$ descends continuously by evenness. This field
is regular away from zero by the inverse charts, and boundedness
of the coefficients gives the asserted convergence also on disks
containing zero.
\end{proof}

\subsection{Growth on compact parts of a pullback}

Use the notation of \eqref{en:level-def}, $U_i=V_{b+i}$,
$x_i=f^{N-i}x$ with $N\ge1$, $x=x_N\in J\cap U_N$, and
\[
       \rho_i=R_{U_i}(x_i),\qquad
       w_i=\rho_i |(f^i)^\#(x_i)|.
\]
Here and in Section~\ref{tr:continue} we assume $b\to\infty$.
Each system satisfies $U_{i+1}=f^{-1}U_i\subset U_i$ for all $i$.
If the system varies with the data, thickness and decay of the
radii on $J$ as in Proposition~\ref{en:layers} must be uniform.
All shifts within one history use the same system. Since $x_i\in J$
by complete invariance, $\max_i\rho_i\to0$.

\begin{lemma}[Growth at the final width]\label{tr:growth}
Assume \eqref{rb:clear}. For each fixed $D<\infty$ and every
$z$ with $D_{U_N}(z,x)\le D$ we have
\begin{align*}
     |(f^N)^\#(z)|&\le C_D |(f^N)^\#(x)|,\\
     d_\#(f^N z,x_0)&\le C_D w_N .
\end{align*}
The bounds are uniform in all the units and cutoffs of
\eqref{rb:clear}, for fixed constants in those inequalities.
\end{lemma}
\begin{proof}
Fix $D_1>D+3$. Call a step $i$, $1\le i\le N$, exceptional if
$D_{U_i}(x_i,c)\le D_1$ for some $c\in\CC\cap U_i$. By
Lemma~\ref{rb:local} the ratios $w_i/w_{i-1}$ lie in $[\beta,1]$
for fixed $\beta>0$. Each exceptional step has
\begin{equation}\label{tr:loss}
                     w_i/w_{i-1}\le 1-\epsilon_1(D_1)
\end{equation}
for some $\epsilon_1(D_1)>0$. In fact, lift the step to the disk
between the universal coverings based at the two marks. The lifted
map fixes zero with derivative of modulus $w_i/w_{i-1}$.
A lift of $c$ in a fixed compact subdisk, obtained by lifting a
short path, is a zero of its derivative. Convergence to a rotation
by equality in Schwarz's lemma would be impossible.

Separate the exceptional steps according to a witnessing label $c$
and the two alternatives of \eqref{rb:clear}. At an early step
$i<m_c$ one has $w_i\ge c_1\rho_0$ for some fixed $c_1>0$.
Otherwise the lifts of $f^i$ fixing zero have derivatives tending to
zero there. They are univalent on one common subdisk by the one-step
lift proof of Lemma~\ref{rb:local}. By normality, Hurwitz's theorem
and the identity theorem they tend to zero on compacta of the whole
disk. The lift of $c$ stays in a fixed compact subdisk, so
$d_\#(f^ic,x_0)=o(\rho_0)$ by Lemma~\ref{en:thick}, contrary to
the early inequality. Monotonicity and \eqref{tr:loss} now bound
the number of these steps.

For a late exceptional step $i\ge m_c$ one has
\[
      \eps s_c\le d_\#(x_i,c)\lesssim_{D_1}\rho_i
           \asymp_{D_1}R_{U_i}(c)\le s_c
\]
by the late inequalities and Lemma~\ref{en:thick}. For this label
cover the possible marks by boundedly many sets of diameter
$\gamma s_c$, for a small fixed $\gamma>0$. Within any one set,
if $i<j$ are two of these indices, the map $f^{j-i}$ sends $x_j$
to $x_i$. Since $\rho_j\asymp_{D_1}s_c$, Lemma~\ref{rb:local}
gives univalence with bounded distortion on $D_\#(x_j,\kappa s_c)$,
where $\kappa$ may be decreased in terms of $D_1$ before choosing
$\gamma$. The derivative norm at the center is
\[
                      \frac{w_j}{w_i}\frac{\rho_i}{\rho_j}.
\]
For $\gamma<\kappa/8$ a sufficiently small ratio $w_j/w_i$ would
map the closed disk of half this radius strictly inside itself.
That contradicts $x_j\in J$, since the multiples of the iterate
would be normal there and so would all iterates. The ratio is
therefore bounded below. Applying \eqref{tr:loss} between the
first and last indices in each set bounds their number. Summing
over the finitely many labels gives a uniform bound on all
exceptional steps.

Consider a block of consecutive nonexceptional steps, starting at
time $j$ in backward numbering. For every $u$ with
$D_{U_j}(u,x_j)\le D+1$ the entire block is univalent on
$D_\#(u,\kappa_D\rho_j)$, for a fixed $\kappa_D>0$. Indeed at
each step $i$ the transported point has hyperbolic distance at most
$D+1$ from $x_i$, by Schwarz--Pick, and covering radius comparable
to $\rho_i$. Its physical distance from every critical point is at
least a fixed multiple of $\rho_i$, by the gap to $D_1$ and the
small-ball estimate of Lemma~\ref{en:thick}. In a disk of a small
fixed fraction of this radius $f$ is univalent, by its local power
charts and compactness off the critical set. Choose $\kappa_D$ to
make the initial hyperbolic diameter small enough for these disks.
Schwarz--Pick keeps it that small at every step. This proves
univalence for the block. Its image lies in a shrinking chart by
the same distance estimates.

A path of hyperbolic length at most $D+1$ from $x$ to $z$ maps
at the start of this block to a path of length at most $D+1$.
It has spherical length $O_D(\rho_j)$ there by Lemma~\ref{en:thick}.
A bounded chain of the preceding disks and distortion therefore
bound the ratio of the derivative norm of the block at the two
ends. At each exceptional step the corresponding ratio is bounded
above by the local power formula, since the two inputs are
$O_D(\rho_i)$ apart and $d_\#(x_i,\CC)\gtrsim\rho_i$ by the proof
of Lemma~\ref{rb:local}. Multiplication over the bounded number
of blocks and exceptional steps proves the first estimate.
Integrate on the initial path of spherical length $O_D(\rho_N)$,
using the first estimate with $D+1$, to obtain the second.
\end{proof}

\subsection{Two statements for rescaled images}

Here are the conventions for both statements. For each label
$c\in\CC$ take a bounded positive physical unit $s_c$ and
a cutoff $m_c\in\{0,1,\ldots\}\cup\{\infty\}$ such that, for $m_c<\infty$,
\begin{equation}\label{tr:late}
                           R_{U_{m_c}}(c)\le s_c .
\end{equation}
The units and cutoffs may vary. For $m_c=\infty$ we impose no
condition in \eqref{tr:late} and regard every positive integer as
less than $m_c$. The time range of each early test will be
specified separately. Put
\[
 S=A(x,\rho),\qquad \rho=\rho_N,\qquad B=\ker_0 S^{-1}U_N.
\]
Here the pointed kernel is as in Lemma~\ref{en:kernel}. We assume
$S^*\mu\to\omega$ on plane compacta in $L^1$ with $\omega$
constant of modulus one. Let $q\in\CC\cap J$, $r\asymp R_{U_0}(q)>0$,
and take $\alpha_0>0$ fixed so that
\begin{equation}\label{tr:target}
 A(q,r)\ov D(0,4\alpha_0)\subset U_0,\qquad
              R_{U_0}\asymp r\quad\text{there}.
\end{equation}
For a target chart $\mathcal A$ specified below suppose
\begin{equation}\label{tr:source}
 \begin{gathered}
 F_{j,n}=\mathcal A^{-1} f^{N-j}S\quad(0\le j\le N),\\
 F_n=F_{0,n}\longrightarrow F\colon B\longrightarrow\C
         \quad\text{locally uniformly},\qquad F\text{ nonconstant}.
 \end{gathered}
\end{equation}
The letter $n$ denotes the index of the data. An index $j$ of
a prefix, also called its lag, may vary with $n$. We regard
$j=(j_n)$ and $i=(i_n)$ as equal if $j_n=i_n$ on a member
of $\U$. A limit $F_j$ always refers to the indicated sequence
of actual prefixes.
For some $Z_*\in B$ with $F'(Z_*)\ne0$ and some $\gamma>0$
we require
\begin{equation}\label{tr:past}
 d_\#(f^l S Z_*,c)\ge\gamma s_c
     \qquad(h_0\le l<N,\ c\in\CC).
\end{equation}
In particular the point of this test can be different from the
marked origin of the source.

\begin{proposition}[Positive scale]\label{tr:positive}
Let $\mathcal A=A(q,r)$, $h_0=0$, and suppose
\begin{equation}\label{tr:early-disk}
   f^ic\notin\mathcal A D(0,\alpha_0)
               \qquad(c\in\CC,\ 1\le i<m_c).
\end{equation}
Assume $|F(0)|<\alpha_0$. For any $|F(0)|<\alpha<\alpha_0$
let $C$ be the component of $F^{-1}D(0,\alpha)$ in $B$ containing zero. Then
$F(C)=D(0,\alpha)$, every zero of $F$ is regular, and $q$ has
local degree two. If $d_\#(x,x_*)=O(\rho)$, there is a strong
witness at $q$ at scale $r$, of length $N$, in the units $s_c$.
\end{proposition}

\begin{proposition}[Smaller terminal scale]\label{tr:small}
Let $\mathcal A=A(y,h)$ with $y\in A(q,r)\ov D(0,\alpha_0)$,
$0<h=o(r)$. Permit either $h_0=0$ or $h_0=1\le N$,
in the latter case with $x=p\in\CC\cap J$. Suppose
\begin{equation}\label{tr:early-point}
 d_\#(f^ic,y)\ge\eta r
       \qquad(c\in\CC,\ 1\le i\le N-h_0,\ i<m_c)
\end{equation}
for some fixed $\eta>0$. Then no such data exist.
\end{proposition}

The distinction in time ranges will enter the boundary test.
In \eqref{tr:early-disk} we also test every $N<i<m_c$, whereas
\eqref{tr:early-point} stops at $N-h_0$.
In the positive case the interior bound on $F_n(0)$ already gives
compact boundedness on $B$ by Schwarz--Pick and thickness, leaving
nonconstancy to check. In the smaller scale case the growth estimate
will give compact boundedness in the applications. We prove the
two propositions together, setting $C=B$ in the smaller scale case.

\subsection{The source domain and local relations}

For $K\Subset B$ the sets $S K$ are eventually in $U_N$, at
bounded hyperbolic distance from $x$. This follows by joining
points to zero in a compact connected neighborhood in $B$ and
using Lemma~\ref{en:kernel}. For every $0\le i\le N$ we have
\begin{equation}\label{tr:shrink}
     f^{N-i} S K\subset D_\#(x_i,C_K\rho_i)
\end{equation}
by Schwarz--Pick and Lemma~\ref{en:thick}. In particular all these
sets shrink uniformly. In the positive case $F(B)$ lies in the
pointed kernel of $\mathcal A^{-1}U_0$. Indeed a small disk at
any value of $F$ is covered eventually in $\mathcal A^{-1}U_0$
by local mapping degree. The image is connected and meets the
component through zero by \eqref{tr:target}.

The domain $C$ is simply connected. Take a Jordan curve in $C$.
By \eqref{tr:shrink} we may apply Lemma~\ref{en:fill} to its
physical image under $S$. The small filled side is the $S$-image
of the closed Jordan domain, since that domain is bounded and
$S$ shrinks. On the curve $F_n$ takes values in a compact subdisk
of $D(0,\alpha)$ in the positive case, and in a fixed bounded
disk in the smaller scale case. The corresponding physical disk
shrinks and lies inside $U_0$ by \eqref{tr:target} and, in the
second case, $h=o(r)$. The last filled image is contained in the
same disk. Thus the open interior lies in $S^{-1}U_N$ eventually,
by the exact
inverse image identity. Every compact subset of this interior stays
a positive distance from the complementary set. The interior lies
in $B$ by connectedness and then in $C$. This also proves the
following version of the filling argument. If the boundary of a
Jordan domain in the source lies in $B$ and its $F_n$-images lie
in a compact subdisk of a fixed disk $W$ with
$\mathcal A W\subset U_0$ eventually, the interior lies in $B$.

Write $B^\circ=B\setminus\{F'=0\}$. This is connected because the
deleted set is discrete. On small closed disks about points of
$B^\circ$ the functions $F_n$ are eventually univalent. So are all
their prefixes, and the strict physical prefixes omit every critical
point. Choose $M_c$ M\"obius with $M_c(c)=0$ and pole at another
critical point. On such a disk $D'$ and for $0\le l<N$,
\begin{equation}\label{tr:logder}
 b_{l,c}=\frac{M_c f^l S}{s_c},\qquad
       \left|\frac{b_{l,c}'}{b_{l,c}}\right|
                   \le\frac4{\dist(\,\cdot\,,\partial D')}.
\end{equation}
Integrating on finite disk chains in $B^\circ$ shows that
\eqref{tr:past} holds on each compact subset of $B^\circ$ with
a possibly smaller constant. Indeed
$\min(1,|M_c z|/s_c)$ and $\min(1,d_\#(z,c)/s_c)$ are uniformly
comparable since the $s_c$ are bounded.

A prefix $F_{j,n}$ having a finite holomorphic limit on an open patch
of $B$ has a finite holomorphic limit $F_j$ throughout $B$. To see
this start at a regular point of $F$ on that patch. The bound
\eqref{tr:shrink} shows that the physical images by this prefix of
any compact set, enlarged to include the starting point, avoid the
pole of $\mathcal A^{-1}$ eventually. On a compact path in $B^\circ$,
distortion for the prefix on a finite chain of regular disks
propagates a bound on the scaled derivative. Integration bounds
the values too. Use the maximum principle on disks enclosing the
isolated zeros of $F'$ to give local boundedness throughout $B$.
Analytic continuation gives uniqueness of the limit.

Suppose that for some positive lag we have $F_{j,n}\to F$ on a nonempty
open patch of $B$. This convergence holds throughout $B$ by the
preceding paragraph. It follows that
\begin{equation}\label{tr:identity}
             \mathcal A^{-1} f^j\mathcal A\to\id
                        \quad\text{locally on }F(B).
\end{equation}
Indeed a small closed disk about any $Z\in B$ has $F_{j,n}$-image
covering a fixed neighborhood of $F(Z)$ by local mapping degree.
The absolute displacement there is at most the supremum of $|F_n-F_{j,n}|$
on the closed disk. Inverting $F_n$ at a regular source point and
using Lemma~\ref{base:transport} gives a regular limiting field
on a small target disk, contradicting Theorem~\ref{term:noidentity}.

Thus for every closed disk $K\Subset B$ of positive radius,
\begin{equation}\label{tr:NR}
 \delta_K:=\wlim\min_{1\le j\le N}
                \sup_{Z\in K}[F_{j,n}(Z),F_n(Z)]>0 ,
\end{equation}
using chordal distance in the target coordinate. Otherwise a
minimizing lag at each index gives convergence to the finite
function $F$ on $K$. In particular every finite prefix limit
of positive lag satisfies $\sup_K[F_j,F]\ge\delta_K$.
In fact a nonconstant finite limit determines its lag. If two
lags $i<j$ had the same such limit, local inversion at a regular
point would give convergence to the identity for the positive
time $j-i$, since $\mathcal A^{-1}f^{j-i}\mathcal A F_{j,n}=F_{i,n}$.
Inverting $F_{j,n}$ there transports the source field as before.

A local relation will mean $F_j=F T$ on an open disk, with $T$
conformal from that disk into $B$ and $F$ regular at its image
points. We allow $j=0$, with $F_0=F$. Every local relation has
\begin{equation}\label{tr:affine}
                     T(Z)=aZ+b',\qquad a\in\R\setminus\{0\}.
\end{equation}
Indeed locally invert $F_n$ to get $T_n\to T$ satisfying the actual
identity $f^{N-j}S=f^NS T_n$. Invariance gives
$T_n^*S^*\mu=S^*\mu$. Passing to the limit on smaller disks gives
$T^*\omega=\omega$, so $T'$ is real and constant. At a point of
local degree $e$ a local power coordinate gives a symmetry with
derivative $\exp(2\pi i/e)$ at that point. Apply
\eqref{tr:affine} on a smaller regular patch and continue to the
center. It follows that $e\le2$, with a half-turn symmetry at a
branch point. In the positive case append one more iterate. In the
target chart $A(f(q),r^{e_q})$ the limit is
$Z\mapsto a_q F(Z)^{e_q}$ with $a_q\ne0$, by the power
expansion at $q$. The same symmetry argument gives
\begin{equation}\label{tr:extra}
           e_q\,\ord_Z F\le2\qquad\text{at every zero of }F .
\end{equation}

\subsection{Radial limits under a local separation condition}

We develop a boundary test for a simply connected domain
$O\subset B$ on which $F$ is univalent. We shall need the following
separation only for local relations whose source and image both lie
in $O$. For some $\sigma>0$ suppose that
\begin{equation}\label{tr:gap}
          |a-1|+|b'|\ge\sigma
            \qquad\text{for every such relation of lag }j>0 .
\end{equation}
We first record two elementary estimates for a conformal map
$g\colon\D\to\C$ onto its image.

\begin{lemma}\label{tr:radial-est}
The finite nontangential limits $g^*$ exist almost everywhere and
belong to the boundary of the image. If $y\notin g(\D)$, then
\begin{equation}\label{tr:mean}
       \int_0^{2\pi}\log|g^*(e^{i\theta})-y|\,
                         \frac{d\theta}{2\pi}=\log|g(0)-y|.
\end{equation}
Put $t_m=1-2^{-m}$, $\zeta_m=t_m e^{i\theta}$ and
$d_m=2^{-m}|g'(\zeta_m)|$. For almost every $\theta$,
$d_m=O_\theta(2^{-m/4})$ and infinitely many $m$ satisfy
\begin{equation}\label{tr:tail}
 \begin{split}
 \sup_{t_m\le t<1}|g(te^{i\theta})-g(\zeta_m)|&\le C d_m,\\
       D(g(\zeta_m),c d_m)&\subset
                          g(D(\zeta_m,2^{-m}/4)).
 \end{split}
\end{equation}
The constants in \eqref{tr:tail} are absolute.
\end{lemma}
\begin{proof}[Proof outline]
The area of $\log(g-y)$ on $t\D$ grows at most logarithmically
in $1/(1-t)$ by univalence and distortion. Integration with the
weight $\sqrt{1-|z|}$ and Cauchy--Schwarz give an integrable
radial majorant and the exponent $1/4$. We then choose maxima
of $2^{m/8}d_m$ on tails. See Appendix~\ref{app:radial} for
the proof.
\end{proof}

Let $u\colon\D\to O$ be conformal onto, put
$z_t=u(te^{i\theta})$, and write $G=F u$.

\begin{lemma}\label{tr:radial-clear}
Under \eqref{tr:gap}, for almost every $\theta$ there is
$\epsilon_\theta>0$ such that for every fixed $0\le t<1$
\begin{equation}\label{tr:radial-c}
      \wlim \min_{\substack{h_0\le l<N\\c\in\CC}}
                  \min(1,|b_{l,c}(z_t)|)\ \ge\ \epsilon_\theta .
\end{equation}
An empty minimum is taken as one.
\end{lemma}
\begin{proof}
We may assume the range $h_0\le l<N$ is eventually nonempty.
On each compact subdisk of $\D$ the maps $F_nu$ are eventually
univalent, by convergence to the univalent map $G$ on a slightly larger disk. Hence $B_{l,c}=b_{l,c}u$
are eventually univalent and omit zero and infinity there.
By \eqref{tr:past} and its extension to compact subsets of
$B^\circ$, $|B_{l,c}|\ge 2\beta_0$ on $|z|\le1/2$ for a fixed
$0<\beta_0<1/2$. For any varying $l$ in this range the logarithmic derivative
bound gives compact convergence along $\U$ to infinity if
$|B_{l,c}(0)|\to\infty$, and otherwise normality with limits
finite and nonvanishing. For each $c$ collect the distinct
nonconstant finite limits in $\mathcal P_c$. They are univalent on $\D$.

For $P\in\mathcal P_c$ and $P(z)=v$ put
$D_P(z)=P'(z)/(v u'(z))$. Suppose $P(z)=Q(w)$ for distinct
$P,Q\in\mathcal P_c$. Order their representing times $l<l'$
along $\U$, interchanging the pairs if needed. The germs
\[
 T_n=u\circ B_{l',c}^{-1}\circ B_{l,c}\circ u^{-1}
\]
near $u(z)$ exist on a fixed disk by local inversion at $w$ and
converge to a conformal germ $T$ with $T(u(z))=u(w)$.
The target disk for inversion can be fixed since $Q'(w)\ne0$.
Both points lie in regular patches of $F$. The identity
$f^l S=f^{l'}S T_n$ gives $F_{l'-l,n}=F_n T_n$ there. Thus
$F_{l'-l}=F T$ is a relation in $O$ of positive lag, with slope
$a=D_P(z)/D_Q(w)$ by \eqref{tr:affine}.

Fix $M\ge1$ and $k\in\Z$. Among occurrences of a given value with $|u(z)|\le M$
and $2^k\le |D_P(z)|<2^{k+1}$, there are boundedly many per
label, independently of the value and $k$. Indeed divide the
position disk and derivative annulus into cells of diameters
$\eta$ and $\eta 2^k$ respectively. Two distinct occurrences in
the same cells would give $|a-1|+|b'|\le(2+M)\eta$, contrary to
\eqref{tr:gap} for small $\eta$. In particular $\mathcal P_c$
is countable, since every open image contains a value with rational
real and imaginary parts and we may take $M,k$ integral.

Put
\[
 E_P=\{z\in\D: |u(z)|\le M,\ |P(z)|<\beta_0,\
                                      |P'(z)/P(z)|\ge1\}.
\]
On $E_P$, distortion for $u$ and the quarter theorem for $P$ give
\begin{equation}\label{tr:dyadic-range}
     c_u(1-|z|)^3\le |D_P(z)|\le C_u(1-|z|)^{-2}.
\end{equation}
For $k\ge0$ the upper bound gives
$\sqrt{1-|z|}\lesssim_u 2^{-k/4}$. For $k<0$ the lower bound gives
$\sqrt{1-|z|}\lesssim_u 2^{k/6}$. Thus
\[
 \sup_{v\ne0}
 \sum_{c\in\CC}\sum_{P\in\mathcal P_c}
 \sum_{\substack{z\in E_P\\P(z)=v}}\sqrt{1-|z|}
 <\infty .
\]
With $\log^+x=\max(0,\log x)$ define $H_M\ge0$ by
\[
 H_M^2=\sum_{c\in\CC}\sum_{P\in\mathcal P_c}
 \mathbf{1}_{E_P}\frac{|P'/P|^2}
                      {(1+\log^+(\beta_0/|P|))^2}.
\]
Changing variables in each summand yields
\begin{equation}\label{tr:area}
 \int_\D H_M^2\sqrt{1-|z|}\,dA
 \ \lesssim_{M,u,\sigma}\
 \int_0^{\beta_0}\frac{ds}{s(1+\log(\beta_0/s))^2}<\infty .
\end{equation}

For almost every direction, $\int_{1/2}^1 H_M(te^{i\theta})\,dt$
is finite for every positive integer $M$, by Cauchy--Schwarz
as in Lemma~\ref{tr:radial-est}. Choose such an $M$ bounding $|u|$
along the radius, possible almost everywhere by the same lemma.
Along it every $\log(1+\log^+(\beta_0/|P|))$ vanishes up to
$t=1/2$, is locally absolutely continuous and has derivative
bounded in modulus almost everywhere by $1+H_M$. This gives
the simultaneous estimate
\[
 |P(te^{i\theta})|\ge\beta_0\exp(1-\exp L_\theta),\qquad
 L_\theta=1+\int_{1/2}^1H_M(te^{i\theta})\,dt,\qquad 0\le t<1 .
\]
Constant limits already have modulus at least $2\beta_0$.

For any fixed $t<1$, choose a minimizing pair at each index and
fix its label along $\U$. The limit for these times is one of
the cases just treated, giving \eqref{tr:radial-c}. The same
bound holds at any $Z_n\to z_t$ in place of $z_t$, by compact
convergence and $u^{-1}(Z_n)\to t e^{i\theta}$. This explains
why the area estimate counts distinct limits only. A minimizing
sequence of times has one of those limits or a constant limit.
The bound is independent of $t$, but the set of indices on which
half that bound holds may depend on $t$ and on the sequence $Z_n$.
\end{proof}

\begin{lemma}[Boundary test]\label{tr:radial}
Assume \eqref{tr:gap}. Almost no direction satisfies
\begin{equation}\label{tr:bad-ray}
 \begin{split}
 z_t&\longrightarrow y_0\in\partial B\cap\C,\qquad
 F(z_t)\longrightarrow v\in\C,\\
             \liminf_{t\uparrow1} R_B(z_t)|F'(z_t)|&=0
 \end{split}
\end{equation}
with the following additional requirement in the positive case.
There must be a disk $W$ about $v$ and a lag $j_0\ge0$ such that
eventually
\begin{equation}\label{tr:shift}
           \mathcal A W\subset U_{j_0},\qquad
           f^{j_0}(\mathcal A W)\subset\mathcal A D(0,\alpha).
\end{equation}
These choices are allowed to depend on the direction.
\end{lemma}
\begin{proof}
Fix a direction satisfying Lemma~\ref{tr:radial-clear} and the
almost everywhere conclusions of Lemma~\ref{tr:radial-est} for
$u,G$. Suppose the stated boundary conditions hold. For each
fixed $t$ close to one choose $Z_n\to z_t$ with $S Z_n\in J$.
Otherwise a fixed disk about $z_t$ would miss $S^{-1}J$ on a
member of $\U$. On this disk $S^*\mu$ would vanish almost everywhere,
although its $L^1$ limit has modulus one. By the last paragraph of the proof of
Lemma~\ref{tr:radial-clear}, the minimum at $Z_n$ in
\eqref{tr:radial-c} is at least $\epsilon_\theta/2$ eventually.
We use the data limit first for each fixed $t$.

In the positive case start the history at $S Z_n$, shift the base
to $b+j_0$, keep all physical units and take the cutoffs
$(m_c-j_0)_+$, with $(\infty-j_0)_+=\infty$. If
$1\le i<(m_c-j_0)_+$ and $f^ic\in\mathcal A W$, then
$f^{i+j_0}c\in\mathcal A D(0,\alpha)$, contradicting
\eqref{tr:early-disk} even when $i+j_0>N$. The new endpoint
$f^N S Z_n$ lies in a
compact subdisk of $\mathcal A W$ in scaled coordinates. Hence
$f^N S Z_n\in U_{j_0}$ and $S Z_n\in U_{N+j_0}$. Write
$Y_n=f^N S Z_n$. Even if $v$ lies outside $D(0,\alpha)$,
the margin in $W$ and nesting give
\[
 r\lesssim_\theta\delta_{U_{j_0}}(Y_n)
 \le\delta_{U_0}(Y_n)\le\delta_{U_0}(q)+d_\#(q,Y_n)
 \lesssim_\theta r .
\]
Thus $R_{U_{j_0}}(Y_n)\asymp_\theta r$ for all fixed $t$
sufficiently close to one, with the starting index allowed to
depend on $t$. The late bounds follow from
$j_0+(m_c-j_0)_+\ge m_c$ and \eqref{tr:late}.
In the smaller scale case retain the base and the cutoffs, using
the suffix starting at $f^{h_0} S Z_n$ and of length $N-h_0$.
Its endpoint is $O(h)=o(r)$ from $y$ since $F(z_t)$ stays bounded.
Thus \eqref{tr:early-point} still gives the early inequality,
and its endpoint level radius is comparable to $r$. In both cases
the mark at backward time $i$ is $f^{N-i} S Z_n$,
$1\le i\le N-h_0$. Thus the late distance test uses forward time
$N-i$ in \eqref{tr:radial-c}, also when the level of this mark is
$U_{i+j_0}$. This proves \eqref{rb:clear} with the same constants
for all fixed $t$ sufficiently close to one.

Put $h=r$ in the positive case. For the width $w'$ of the full
new history we have
\begin{equation}\label{tr:radial-width}
                  \wlim w'/h\le C_\theta R_B(z_t)|F'(z_t)|.
\end{equation}
Before shifting levels or deleting an arrow the exact expression is
\[
 \frac{R_{U_N}(SZ_n)|(f^N)^\#(SZ_n)|}{h}
 =
 \frac{R_{U_N}(SZ_n)}{\rho}
 \frac{1+\rho^2|Z_n|^2}{1+h^2|F_n(Z_n)|^2}
 |F_n'(Z_n)|.
\]
For each fixed $t$ this tends to $R_B(z_t)|F'(z_t)|$ by
Lemma~\ref{en:kernel}. In the positive case replacing $U_N$ by
$U_{N+j_0}$ only decreases the left side. For $h_0=1$ deletion
of the first arrow divides
the width by
\[
          \frac{R_{U_N}(S Z_n)|f^\#(S Z_n)|}
                     {R_{U_{N-1}}(f S Z_n)}.
\]
This quotient is bounded below uniformly. Indeed $0\in B$ and
the boundary limit $y_0$ is finite, so $|z_t|$ is bounded above
and away from zero near the end. The distance from $S Z_n$ to
$p=x$ is at least a fixed multiple of $\rho$, and the other
critical points stay away. The radius $R_{U_N}(S Z_n)$ is
$O_\theta(\rho)$ by thickness and the triangle inequality for
boundary distances. Along a shortest arc to the boundary the
derivative norm of $f$ is at most a fixed multiple of
$|f^\#(S Z_n)|$ by the local power formula. The other endpoint
maps to $\partial U_{N-1}$. Apply thickness again, proving the
lower bound and \eqref{tr:radial-width}.

We now use the dyadic conclusion of Proposition~\ref{rb:bands}.
Write $A_0$ for its fixed width factor and $\kappa_0$ for its
disk constant. For any fixed sufficiently small $\xi>0$, among
the dyadic tops $e$ starting at the new endpoint radius and
satisfying $A_0 w'\le e$, all but at most $B(\xi)$ yield an
actual inverse of positive lag carrying the endpoint to the
corresponding earlier mark, with displacement at most $\xi e$
on the ball of radius $\kappa_0 e$. The constants are uniform for
the present histories. In particular $\kappa_0$ is independent
of $\xi$.

Apply \eqref{tr:tail} to $G$ with its constants $C,c$. Choose
$K_0$ so large that $\kappa_0 K_0>8(C+1)$ and next take $\xi$
sufficiently small, as specified below. Choose more than $B(\xi)$
indices $m$ satisfying \eqref{tr:tail}, with successive $d_m$
decreasing by factors greater than four. Require $2K_0d_m$ smaller
than a common lower bound for the new endpoint radius divided by
$h$. This is possible since $d_m\to0$ and $h\le r$.
Only after fixing this finite list take a single $t$ beyond all
these $t_m$, sufficiently far out along a sequence attaining
the liminf in \eqref{tr:bad-ray} that \eqref{tr:radial-width} gives
\[
                  A_0 w'/h<\min_m K_0d_m
\]
eventually. In particular the new history has positive length,
since for length zero its width is the endpoint radius.
Let $e_0$ be the new endpoint radius. For each listed $m$ use
\[
 k_{m,n}=\left\lfloor\log_2\frac{e_0}{hK_0d_m}\right\rfloor,\qquad
 e=2^{-k_{m,n}}e_0,\qquad K_0d_m\le e/h<2K_0d_m .
\]
At each sufficiently late data index $n$ these are distinct
complete bands of one history. Their number exceeds $B(\xi)$,
so at least one gives a returning inverse $I_j$. We now fix its
label $m$ along the ultrafilter. The lag $j$ may still vary,
and the grid index $k_{m,n}$ may even tend to infinity.
In $\mathcal A$ coordinates this inverse has displacement
$O(\xi K_0d_m)$ and derivative $1+O(\xi/\kappa_0)$ on the
inner half of its disk, by the chart length formula and Cauchy's
estimate. All chart comparisons here are on fixed bounded sets
and their length ratios after scaling tend to one.

The identity
\[
                 F_{j,n}=\mathcal A^{-1} I_j\mathcal A F_n
\]
holds near $Z_n$ by the choice of the actual branch. In both
histories, including the shortened suffix, the earlier mark of
lag $j$ is $f^{N-j} S Z_n$. The identity continues
along the short join to $z_t$ and then along
$u([t_m,t]e^{i\theta})$ by the identity theorem. Indeed
\eqref{tr:tail} and compact convergence keep the image of this
whole path inside the inner half of the inverse disk, with margin.
This puts the path and a fixed small neighborhood of its endpoint
in the same component of the preimage for each large $n$.
\par
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \begin{scope}
    \fill[linkblue!4] (0,0) circle (1.63);
    \draw[linkblue] (0,0) circle (1.63);
    \node[linkblue] at (-.77,.81) {$\D$};
    \draw[black!50] (0,0)--(1.63,0);
    \filldraw[draw=accent,fill=accent!12] (.68,0) circle (.2375);
    \draw[accent,thick] (.68,0)--(1.42,0);
    \fill[black] (0,0) circle (1.2pt) node[below] {$0$};
    \fill[accent] (.68,0) circle (1.4pt) node[below=7pt] {$\zeta_m$}
                  (1.42,0) circle (1.4pt);
    \draw[accent,<-] (1.42,.05)--(1.82,.68) node[right] {$te^{i\theta}$};
  \end{scope}
  \draw[linkblue,->] (2.38,0)--node[above] {$G=F u$} (4.65,0);
  \begin{scope}[shift={(7.2,0)}]
    \fill[linkblue!4] (0,0) circle (1.82);
    \draw[linkblue,densely dashed] (0,0) circle (1.82);
    \filldraw[draw=accent,fill=accent!12] (-.79,-.19) circle (.33);
    \draw[accent,thick] (-.79,-.19) .. controls (-.5,-.18) and (-.31,.26) .. (0,0);
    \fill[accent] (-.79,-.19) circle (1.4pt) (0,0) circle (1.4pt);
    \draw[accent] (-.79,-.19)--(-.53,-.76) node[below] {$G(\zeta_m)$};
    \draw[accent] (0,0)--(.50,.75) node[above] {$G(te^{i\theta})$};
    \draw[linkblue,<-] (1.62,-.82)--(2.04,-1.04) node[right] {$\kappa_0 e/(2h)$};
  \end{scope}
\end{tikzpicture}
\caption{The inverse sheet continues along the image of a radial tail.}\label{fig:ray}
\end{figure}
\noindent
Figure~\ref{fig:ray} shows the limiting configuration. Write
$W_m=G(\zeta_m)$ and $J_n=\mathcal A^{-1} I_j\mathcal A$.
In the target chart the path images stay within $(2C+o(1))d_m$
of $F_n(Z_n)$, whereas the inner half of the inverse disk has
radius at least $(1-o(1))\kappa_0 K_0d_m/2$. Since $m,t$ are
now fixed, a fixed disk about $W_m$ lies inside with a margin.
There the displacement bound gives a finite holomorphic limit
$J_*$ of $J_n$ along $\U$. The continued identity gives
$F_{j,n}u\to J_*G$ near $\zeta_m$, hence a finite prefix limit
throughout $B$. The smaller target disk in the figure has radius
$c d_m$. For $\xi K_0$ small enough in terms of $c$, set
$T_0=G^{-1}J_*G$ near $\zeta_m$ using the branch from
\eqref{tr:tail}. We have $F_j u=G T_0$ there, with
\[
    |T_0(\zeta_m)-\zeta_m|\lesssim K_0\xi\,2^{-m},\qquad
    |T_0'(\zeta_m)-1|\lesssim K_0\xi .
\]
For the first estimate use the inverse derivative
$2^{-m}/d_m$ at $G(\zeta_m)$ and distortion. For the second
estimate and the next change of coordinates, use the complex
derivative bound for $g=G,u$,
\[
 \left|\frac{g'(\zeta_m+\Delta)}{g'(\zeta_m)}-1\right|
 \le C2^m|\Delta|,\qquad |\Delta|\le2^{-m}/4 .
\]
This follows by normalizing on $D(\zeta_m,2^{-m})$ and applying
distortion and Cauchy's estimate on smaller disks. Apply it to
$G$ together with the derivative bound on the returning inverse.
Conjugating by $u$ gives a local relation $T=uT_0u^{-1}$ in
$O$. Its derivative differs from one by $O(K_0\xi)$ by the same
distortion bound. Its displacement at $u(\zeta_m)$ is at most
$C' K_0\xi\,2^{-m}|u'(\zeta_m)|$. The quantities
$|u(\zeta_m)|$ and $2^{-m}|u'(\zeta_m)|$ are bounded along this
direction by Lemma~\ref{tr:radial-est}. Thus \eqref{tr:affine}
gives $|a-1|+|b'|<\sigma$ if $\xi$ was chosen small enough
in terms of these bounds, $K_0$ and $\sigma$. These data preceded
the choice of the list and of $t$. This contradicts
\eqref{tr:gap} and proves the lemma.
\end{proof}

\section{Continuation and transfer to a critical point}\label{tr:continue}
\running{TRANSFER TO A CRITICAL POINT}

We return to the limit maps $F\colon B\to\C$ of
Propositions~\ref{tr:positive} and~\ref{tr:small}.
In the positive case $C$ is the component through zero over
$D(0,\alpha)$. In the smaller scale case $C=B$.
In both cases $C$ is simply connected. We use the boundary
test to continue the affine relations of \eqref{tr:affine},
first on small patches and then throughout $C$.

\subsection{Continuation of local relations}

Every local relation $F_j=F T$ with both patches in $C$ satisfies
\begin{equation}\label{tr:continuation}
                   T C\subset B,\qquad F_j=F T\text{ on }C .
\end{equation}
Indeed set $H_1=F_j T^{-1}$ on $T C$ using \eqref{tr:affine}.
If $T C$ meets $B^c$, join the image patch to $B^c$ in $T C$
avoiding the discrete critical set of $H_1$. Such an endpoint
exists since $B^c$ has no isolated finite point. Indeed, if
$D(y,r')\setminus\{y\}\subset B$ with $y\notin B$, the exponential
covering of this punctured disk gives
\[
       R_B(z)\ge2|z-y|\log(r'/|z-y|).
\]
This contradicts $R_B(z)\lesssim\dist(z,\partial B)$ from
Lemma~\ref{en:kernel} as $z\to y$. Stop at the first exit
$y_0$ from $B$. Up to this exit $F=H_1$ along the path by
the identity theorem.

In the positive case choose a neighborhood $D_*\Subset C$ of
$T^{-1}y_0$ and a fixed disk $W$ about $H_1(y_0)$. Since
$F_j'(T^{-1}y_0)\ne0$, we can take them so that $F_{j,n}$ has
inverse branches $g_n:W\to D_*$. We have $S D_*\subset U_N$ and
$F_n(D_*)\subset D(0,\alpha)$ eventually. Thus
\[
 \mathcal A W=f^{N-j}Sg_n(W)\subset U_j,\qquad
 f^j(\mathcal A W)=\mathcal A F_n g_n(W)
                       \subset\mathcal A D(0,\alpha).
\]
This gives \eqref{tr:shift} with $j_0=j$, including $j=0,N$.

Choose $V=D(y_0,a_0)$ so that $H_1$ is univalent on a larger
concentric disk in $T C$ and in the positive case
$H_1(\ov V)\Subset W$. On the component $O$ of $V\cap B$
containing the approaching tail we have $F=H_1$. This component
is simply connected. In the smaller scale case the interior of
any Jordan curve in $O$ lies in both $V$ and $B=C$ by simple
connectivity. In the positive case the $F_n$-images of the curve
lie eventually in a compact subdisk of $W$, with
$\mathcal A W\subset U_j\subset U_0$. The filling argument
after \eqref{tr:shrink} puts the interior in $B$, hence in $O$.

To prove \eqref{tr:gap} on $O$, fix a closed disk $K\Subset O$
of positive radius. For a relation $F_i=F T_1$ of positive lag
with both patches in $O$, write $T_1(Z)=aZ+b'$. If
$|a-1|+|b'|$ is sufficiently small, $H_1 T_1$ is defined
throughout $V$, whether or not $T_1 O$ lies in $B$.
Thus $F_i=H_1 T_1$ on $O$ by the identity theorem,
since $F_i$ is holomorphic on $B$. This implies
\[
       \delta_K\le\sup_K[F_i,F]
         \le\sup_K|H_1 T_1-H_1|\lesssim_{K,H_1}|a-1|+|b'|
\]
by \eqref{tr:NR}, proving separation independently of the sizes
and locations of the patches.

Choose $u\colon\D\to O$ conformal onto with $|u(0)-y_0|<a_0/8$.
By \eqref{tr:mean}, $|u^*-y_0|<a_0/2$ on a set of positive
angular measure. These limits lie in $\partial B$ since they
belong to $\partial O$ and avoid $\partial V$. Along these radii
$R_B(z_t)\to0$ and $F'=H_1'$ remains bounded. In the positive
case a subdisk of $W$ about $H_1(u^*)$ satisfies \eqref{tr:shift}.
This contradicts Lemma~\ref{tr:radial}. Hence $T C\subset B$,
and the identity theorem proves \eqref{tr:continuation}.

For lag zero, $T C$ meets $C$ and, in the positive case, maps
into $D(0,\alpha)$ under $F$. Thus $T C\subset C$ and applying
the same argument to $T^{-1}$ gives equality. For positive lags
fix any closed disk $K\Subset C$ of positive radius. By
\eqref{tr:continuation} and \eqref{tr:NR},
$\sup_K[F T,F]\ge\delta_K>0$ for every such relation in $C$.
This gives \eqref{tr:gap} throughout $C$, since $T\to\id$ in
coefficients would give $F T\to F$ uniformly on $K$.

\subsection{The group of a fiber}
As in Lemma~\ref{en:kernel}, we measure the covering radii of
$B$, $C$ and their subdomains in Euclidean length.
Let $\Gamma$ consist of the affine automorphisms $T$ of $C$ with
$F T=F$. It acts transitively on regular fibers by local inversion
and \eqref{tr:continuation}. It is discrete, since a map close to
identity must agree with identity inside a fixed disk of
univalence. The action is properly discontinuous. In fact if
$T Z=W$ then
\[
                         |T'|=R_C(W)/R_C(Z).
\]
For $Z,W$ in a given compact subset of $C$ the slope is bounded
above and away from zero and the intercept is bounded. Infinitely
many distinct such maps would have a converging subsequence with
nonzero limiting slope, whose successive quotients would violate
discreteness. For two points of any common fiber, approximate
their value by regular values, using countability of the critical
values. Choose preimages close to both points by local mapping
degree. Only finitely many elements of $\Gamma$ can take the
first preimage to the second. A constant subsequence gives an
element taking the original pair to one another. This proves
transitivity and equality of local degrees on every fiber.
A branch point is fixed by a half-turn of $\Gamma$ by the
local symmetry and continuation. Conversely a fixed point of
a half-turn is critical by differentiation.

We describe the possible groups and their boundary actions.
If some slope has modulus different from one, its integer powers
conjugate any nonzero translation to translations arbitrarily
close to identity. Thus there are no such translations. Commutators
are translations, so all elements commute and fix the same affine
center. This center lies outside $C$, by Schwarz's lemma in a disk
coordinate for $C$. No half-turn is possible, since an involution
of a disk has an interior fixed point. For example in the upper
half-plane its real determinant-one matrix has trace zero and
the fixed points are conjugate nonreal points. The logarithm of
the slope modulus now injects $\Gamma$ into $\R$ with discrete
image, by the common center and discreteness. Indeed slopes with
modulus tending to one have a subsequence tending to one or
minus one, and successive quotients tend to identity. Thus
in this case $\Gamma$ is infinite cyclic. Its generator has
no interior fixed point even if its real slope is negative,
since its only finite fixed point is the common center.

In the other case the positive-slope subgroup consists of translations
and has index at most two. A nonzero translation has no interior
fixed point. In an upper half-plane coordinate for $C$, both such
a translation and the cyclic generator in the preceding case are
conjugate to a real translation or a positive dilation. Indeed
place the unique boundary fixed point at infinity or the two
boundary fixed points at zero and infinity. The centralizer
consists respectively of real translations or positive dilations,
as one sees from the fixed points and the M\"obius formula.
Interchanging two fixed points conjugates a dilation to its inverse.
Discreteness is preserved in disk coordinates, since convergence
to identity on compacta in $C$ implies convergence of the affine
coefficients by evaluation at two points. Thus the translation
subgroup is cyclic if nontrivial.
A half-turn conjugates a translation to its inverse. In that case
the generator cannot be parabolic, since the half-turn would fix
its sole boundary fixed point. We have obtained the trivial group,
a group of order two, an infinite cyclic group or an infinite
dihedral group.

Let $\psi\colon\D\to C$ be conformal onto. Except at most two
points of $\partial\D$, each boundary point has an open arc with
an adjoining annular sector $S_0$ on which $F\psi$ is univalent.
In fact one can take $S_0$ disjoint from all its nonidentity
translates under the disk group and use transitivity on the fibers.
For a finite group use a short arc and a thin collar avoiding its
translates. For a real translation in the half-plane take a strip
of width less than the translation period about a finite boundary
point. For a dilation take an annular interval with radial ratio
less than the dilation factor, choosing the generator with factor
greater than one and avoiding zero and infinity. In the dihedral
case the extra involution has form $z\mapsto-a/z$, $a>0$.
Restrict to one sign of the real part near the chosen boundary
point. Pulling back a small sector gives the assertion.

For such a sector take a conformal map $\upsilon\colon\D\to S_0$
onto it, and put
\[
                        u=\psi\upsilon,\qquad G=F u .
\]
The inverse of $\upsilon$ extends conformally across the interior
of the outer arc. Indeed the harmonic logarithm of its modulus
near an interior point of this arc tends to zero at the arc by
properness. Extend it by odd reflection. Its normal derivative is
nonzero there since a first nonzero homogeneous harmonic term of
degree greater than one would change sign in the half disk. A
local harmonic conjugate and exponentiation give the conformal
extension. On each compact subarc the map is locally
bi-Lipschitz. Exhaustion by such subarcs transfers angular
null sets and nontangential limits in both directions. For almost every direction corresponding to it,
$z_t=u(te^{i\theta})$ tends to a finite point of $\partial C$,
by the boundary limits of $\psi$, and $G$ has a finite limit by
Lemma~\ref{tr:radial-est}. Moreover, writing $z=te^{i\theta}$,
\begin{equation}\label{tr:sector}
     R_C(z_t)|F'(z_t)|
         =\frac{1-|\upsilon(z)|^2}{|\upsilon'(z)|}\,|G'(z)|
         \lesssim_\theta (1-t)|G'(z)|.
\end{equation}
The right-hand side tends to zero on the dyadic sequence in
Lemma~\ref{tr:radial-est}.

In the smaller scale case $C=B$. The separation just proved for
relations in $C$ applies on $O=\psi(S_0)$. Formula \eqref{tr:sector}
therefore contradicts Lemma~\ref{tr:radial}. This proves
Proposition~\ref{tr:small}.

\subsection{The positive case and the possibility of an omitted value}

In the positive case put $\Delta=D(0,\alpha)$. We claim that
$F\psi/\alpha$ is inner, that is, it has boundary limits of modulus
one almost everywhere. The sectors above give nontangential limits
almost everywhere by Lemma~\ref{tr:radial-est} and a countable
covering of the arcs. If the assertion fails, some sector carries
a set of positive angular measure with limits in $\Delta$ before
division by $\alpha$.
For these directions, up to a null set, the finite limit of $z_t$
must be in $\partial B$. Indeed if it were interior to $B$, a
neighborhood of it would lie in $F^{-1}\Delta$ and meet $C$,
contrary to its membership in $\partial C$. We also have
$R_B(z_t)\lesssim_\theta R_C(z_t)$ near this endpoint.
To see this, $F$ maps $B$ into the pointed target kernel, so by
Schwarz--Pick a hyperbolic ball of fixed small radius in $B$
at $z_t$ maps into $\Delta$ when $F(z_t)$ stays in a compact
subdisk of $\Delta$. The ball is in $C$. Restrict the normalized
universal covering of $B$ at $z_t$ to a fixed smaller disk mapping
into this ball to obtain the radius comparison. Hence
\eqref{tr:sector} gives the required liminf for $R_B$.
Condition \eqref{tr:shift} holds with $j_0=0$ and a small $W$
about the interior image limit. This contradicts
Lemma~\ref{tr:radial} and proves the claim.

Suppose $a\in\Delta$ is omitted by $F$ on $C$. Take a conformal
map $M\colon\Delta\to\D$ onto with $M(a)=0$. Since $C$ is simply
connected we may form
\[
        \Phi=-\log(M F)\colon C\to\{\re w>0\},\qquad
        Q=\frac{\Phi\psi-1}{\Phi\psi+1}.
\]
Along almost every nontangential approach $M F\psi$ tends
to a point of the unit circle. A local logarithm about that
point agrees with $-\Phi\psi$ up to a fixed multiple of $2\pi i$
on the connected tail of each approach cone. All such cones share
a radial tail, so $\Phi\psi$ has a finite limit of real part zero. Thus $Q$
is inner. An inner disk map has dense image in the disk.
Otherwise a disk automorphism taking the center of an omitted disk
to zero would give a bounded negative harmonic logarithm of the
modulus with boundary values zero almost everywhere, contradicting
the mean property. It follows that $\Phi(C)$ is open dense in the
right half-plane. The homomorphism
\[
               \Gamma\longrightarrow\Z,\qquad
             T\longmapsto\frac{\Phi T-\Phi}{2\pi i}
\]
is surjective. Indeed choose two points of $\Phi(C)$ differing
by $2\pi i$, using openness and density, and use transitivity on
the corresponding fiber of $F$. Of the groups listed above only
the infinite cyclic group can map onto $\Z$, since in the dihedral
case the generator of the cyclic subgroup is conjugate to its
inverse. The displayed homomorphism is thus injective as well.
Transitivity on fibers then implies that $\Phi$ is univalent.

A univalent inner disk map is an automorphism. Postcompose to make
its constant term zero. Its coefficients satisfy
$\sum |a_k|^2=1$ by boundary means and
$\sum k|a_k|^2\le1$ by area, leaving only the linear term.
Applying this to $Q$ proves
\begin{equation}\label{tr:punctured}
         \Phi\colon C\longrightarrow\{\re w>0\}
               \text{ conformally onto},\qquad M F=e^{-\Phi}.
\end{equation}

\subsection{Successive mergers in the original map}

The puncture gives both a large fiber and a part of the source
where any fixed number of sheets are close in hyperbolic distance.
Let $T$ be the automorphism of $C$ determined by
$\Phi T=\Phi+2\pi i$. With $z_\nu=\Phi^{-1}(\nu)$ we have
\[
  F(z_\nu)\longrightarrow a,\qquad
  D_C(z_\nu,T^m z_\nu)\le 2\pi |m|/\nu\longrightarrow0
                 \qquad(\nu\to+\infty,\ m\in\Z\text{ fixed}),
\]
by the half-plane metric on the vertical segment.
Write $k=\#\CC$ and fix $z_0\in C$. All points of $C$ are
regular for $F$ by \eqref{tr:punctured}. At the distinct points
$T^m z_0$ for $0\le m\le d^k$, local inversion of $F_n$ gives
maps on a common small neighborhood of $z_0$ satisfying
\begin{equation}\label{tr:lifts}
         F_n p_{m,n}=F,\qquad
              p_{m,n}(Z)\longrightarrow T^m Z .
\end{equation}
These maps exist simultaneously by compact convergence and
finiteness of the list.

Follow the $d^k+1$ distinct physical points $S p_{m,n}(z_0)$
for $N$ steps. They have a common final image. At each step
the number of distinct images decreases by a factor of at most
$d$, since no fiber of $f$ has more than $d$ points. Consequently
at least $k+1$ different steps give a strict decrease.
Choose $k+1$ such steps and order their lags
\begin{equation}\label{tr:order}
                    1\le i_1<i_2<\cdots<i_{k+1}\le N .
\end{equation}
For each selected lag $i$ choose two labels $a_i<b_i$ whose
images are distinct at time $N-i$ and coincide at $N-i+1$.
The lags may vary with the data index. The finitely many labels
can be fixed along the ultrafilter.

For each such varying lag use the charts and pointed kernels
\[
             A_i=A(x_i,\rho_i),\qquad
                  B_i=\ker_0 A_i^{-1}U_i .
\]
The limits of the two factors satisfy
\begin{equation}\label{tr:factors}
 \begin{split}
 g_{i,n}=A_i^{-1} f^{N-i} S
          &\longrightarrow g_i\colon B\to B_i,\\
 H_{i,n}=\mathcal A^{-1}f^i A_i
          &\longrightarrow H_i\colon B_i\to\C,\qquad F=H_i g_i .
 \end{split}
\end{equation}
Indeed both families are bounded on compact subsets of their
domains by Lemmas~\ref{en:thick} and~\ref{en:kernel} and
Schwarz--Pick, using $r\asymp R_{U_0}(x_0)$ for the second.
The first limit either is identically zero or maps into $B_i$
by local degree and connectedness. Thus the factorization holds
and both limits are nonconstant.

Just before the merger the two physical values are within
$O(\rho_i)$ of $x_i$ by \eqref{tr:shrink}, and have the same
$f$-image. Since $\rho_i\to0$, their common limit $c_i=\lim x_i$
is a critical point in $J$. Fix a local power coordinate
$\phi_i$ vanishing at $c_i$ in which the local fibers of $f$
are given by multiplication by the $e_{c_i}$-th roots of unity.
The $f$-images of the two premerger germs agree on a fixed smaller
neighborhood of $z_0$. In fact the remaining iterate after the
merger is locally injective at their common value for each index,
since the final functions in \eqref{tr:lifts} have nonzero
derivative at $z_0$. Thus there is equality as germs, extending
by the identity theorem. On the fixed smaller disk both premerger
germs are in the power chart by \eqref{tr:shrink}. Consequently
\[
 \phi_i A_i g_{i,n} p_{b_i,n}
      =\xi_i\,\phi_i A_i g_{i,n} p_{a_i,n},
       \qquad \xi_i^{e_{c_i}}=1,\qquad \xi_i\ne1 .
\]
One root works throughout by analyticity, and we fix it along
the ultrafilter. At $z_0$ the two $\phi_i$ coordinates differ
by $O(\rho_i)$, so each is $O(\rho_i)$ since $\xi_i\ne1$.
It follows that
\[
           A_i^{-1}c_i\to\zeta_i\in\C,\qquad
 \frac{\phi_i A_i(Z)}{\rho_i}\longrightarrow
                  \lambda_i(Z-\zeta_i),\qquad \lambda_i\ne0
\]
on plane compacta. Passing to the limit gives
$g_i(T^{b_i} Z)-\zeta_i=\xi_i(g_i(T^{a_i} Z)-\zeta_i)$
near $z_0$. Extend this identity to $C$ and precompose with
$T^{-a_i}$. Thus, with $m_i=b_i-a_i>0$,
\begin{equation}\label{tr:root}
              g_i(T^{m_i} Z)=\zeta_i+\xi_i(g_i(Z)-\zeta_i)
                             \qquad (Z\in C).
\end{equation}

At each of these $k+1$ steps the center $\zeta_i$ is an interior
point of $B_i$. We now work entirely with the limiting maps, using
the same sequence $z_\nu$ at all steps. Put $w=g_i(z_\nu)$ and
$\delta(w)=\dist(w,\partial B_i)$. By Lemma~\ref{en:kernel} we have
$R_{B_i}\le C_B\delta$. Integrating the resulting lower bound on
the density along paths, and using \eqref{tr:root} and Schwarz--Pick,
gives
\[
 \frac{2}{C_B}\log\left(1+
   \frac{|1-\xi_i|\,|w-\zeta_i|}{\delta(w)}\right)
 \le D_{B_i}(w,g_i(T^{m_i}z_\nu))\le\frac{2\pi m_i}{\nu}.
\]
Since $\xi_i\ne1$, eventually $|w-\zeta_i|<\delta(w)$ and
$\zeta_i\in B_i$. Now $\delta(w)\le\delta(\zeta_i)+|w-\zeta_i|$
gives $w\to\zeta_i$, even when $B_i$ is unbounded.
By \eqref{tr:punctured} and \eqref{tr:factors} we obtain
$H_i(\zeta_i)=a$. Thus eventually $c_i\in U_i$ and
$\mathcal A^{-1} f^i c_i\to a\in\Delta$. In particular
$i\ge m_{c_i}$ by \eqref{tr:early-disk}. The test at $Z_*$,
\eqref{tr:shrink}, kernel convergence and \eqref{tr:late} now give
\begin{equation}\label{tr:compare}
  \gamma s_{c_i}
       \le d_\#(f^{N-i}S Z_*,c_i)
       \lesssim \rho_i\asymp R_{U_i}(c_i)\le s_{c_i}.
\end{equation}

Two indices $i<j$ from \eqref{tr:order} have the same label $c$.
The intervening maps have a limit
\[
          K=\lim A_i^{-1} f^{j-i} A_j\colon B_j\to B_i,
                            \qquad K g_j=g_i ,
\]
by the argument of \eqref{tr:factors}. Hence $K\zeta_j=\zeta_i$
by taking the limit along $z_\nu$, and $K'(\zeta_j)=0$ by the
critical derivative at the actual points $A_j^{-1}c$.
Put $P=A(c,s_c)$ and let $L_a=\lim P^{-1}A_a$ for $a=i,j$.
These are invertible affine maps with $L_a(\zeta_a)=0$ by
\eqref{tr:compare} and $A_a^{-1}c\to\zeta_a$. On a fixed
neighborhood of zero we have
\[
            P^{-1} f^{j-i} P\longrightarrow L_i K L_j^{-1}.
\]
Indeed $A_j^{-1}P$ maps a sufficiently small closed disk
into a fixed compact subset of $B_j$. The limit fixes zero
and its derivative there vanishes. A sufficiently small
fixed closed disk about zero maps strictly inside itself for
the limit and then for the actual maps. This gives a strictly
trapped disk at $c\in J$, impossible. The argument used the finite
list of critical points of $f$ itself and allowed arbitrary
coincidences among their forward images.

This excludes every omitted value and proves $F(C)=\Delta$.
By \eqref{tr:extra} all zeros are regular and $e_q=2$. If
$d_\#(x,x_*)=O(\rho)$, invert $F_n$ near a preimage in $C$ of
zero on a fixed disk about zero. The inverses $\ell_n$ converge
to a univalent local inverse $\ell$ of $F$. Then
$I=S\ell_n\mathcal A^{-1}$ is an actual inverse of $f^N$ with
\[
              r|I^\#(q)|\asymp \rho,\qquad
                    d_\#(I(q),x_*)=O(\rho).
\]
The points $\ell_n(0)$ stay in a compact subset of $B^\circ$.
The extension of \eqref{tr:past} therefore gives a common lower
bound $\gamma' s_c$ on all previous distances. Let $D(0,a)$ be
a common disk of definition of the $\ell_n$. Choose a witness
constant $B_0>\max(8,1/\gamma',2/a)$ large enough also for
\eqref{tr:witness-distance}. Since $\tan(r/B_0)<ar$ eventually,
$I$ is defined on $D_\#(q,r/B_0)$. This finishes the proof of
Proposition~\ref{tr:positive}.

\subsection{Histories ending near a critical point}

We give first the consequence for a history having nonzero
derivative at the source. In particular the physical units at the
other critical points can change with the index independently.

\begin{corollary}\label{tr:entry}
Let $q\in\CC\cap J$, $\mathcal A=A(q,r)$ and $N\ge1$.
Assume \eqref{tr:late}, \eqref{tr:target} and \eqref{tr:early-disk}.
For $x=x_N\in J\cap U_N$ with $d_\#(x,x_*)=O(\rho_N)$
suppose that for some fixed $\gamma>0$,
\[
   \lim A(q,r)^{-1}x_0\in D(0,\alpha_0),\qquad
   d_\#(x_i,c)\ge\gamma s_c\quad(1\le i\le N,\ c\in\CC).
\]
Then $w_N\asymp r$ and there is a strong witness of length $N$
at $q$ at scale $r$ in the units $s_c$.
\end{corollary}
\begin{proof}
Put $E=w_N$. The early margin and the late bounds imply \eqref{rb:clear},
with $\rho_0\asymp r$. Lemma~\ref{rb:local} gives $0<E\le\rho_0$,
as well as univalence of $f^N S$ on a fixed disk about zero.
Put $P=A(x_0,E)$.
Lemma~\ref{tr:growth} gives convergence of $P^{-1}f^N S$ on the
source kernel with derivative of modulus one at zero in the limit.
The source field has a unit constant limit by differentiation at
$x_*$. If $E\asymp r$, change to the target coordinates $A(q,r)$,
in which the limit is nondegenerate, and apply
Proposition~\ref{tr:positive} with $Z_*=0$.

If $E=o(r)$, the same data with $\mathcal A=P$, $h_0=0$,
$Z_*=0$ contradict Proposition~\ref{tr:small}. Indeed
\eqref{tr:early-disk} implies \eqref{tr:early-point} by the
fixed interior margin of the limiting landing.
\end{proof}

\subsection{A history starting with a critical value}

The next proposition allows a critical first step. We either
start at the critical point itself, or reach it along a strong
witness. In the latter case the inverse at the terminal point
will be obtained from a nearby regular source.

\begin{proposition}\label{tr:flight}
Let $p,q\in\CC\cap J$, possibly equal. Keep \eqref{tr:late},
\eqref{tr:target} and \eqref{tr:early-disk} with $\mathcal A=A(q,r)$.
Take $M\ge1$ and put
\[
 \begin{gathered}
      v=f(p),\qquad y=f^M p,\qquad
      \varpi=\lim A(q,r)^{-1}y\in D(0,\alpha_0),\\
      s=R_{U_M}(p),\quad t=R_{U_{M-1}}(v),\quad
      w=t |(f^{M-1})^\#(v)|.
 \end{gathered}
\]
Assume, for some fixed $\gamma>0$,
\begin{equation}\label{tr:flight-clear}
 d_\#(f^i p,c)\ge\gamma s_c
                 \qquad (1\le i<M,\ c\in\CC).
\end{equation}
Suppose either
\begin{enumerate}[label=\textup{(\roman*)}]
\item $A(p,s)^*\mu$ tends to a unit constant on plane compacta, or
\item there is a strong witness at $p$ at scale $s$ in the
units $s_c$, and $s_p=O(s)$.
\end{enumerate}
Then $w\asymp r$ and the field in $A(q,r)$ coordinates has an
angular singularity at $\varpi$. In particular $\varpi\ne0$.
In case \textup{(ii)} there is a strong witness at $q$ at scale $r$
in the same units $s_c$.

In case \textup{(i)} one may use zero cutoffs and bounded
positive units $s_c\ge R_{U_0}(c)$ whenever
\eqref{tr:flight-clear} holds for these units. In particular,
at a label of positive ordinary radius one may use that radius
if the corresponding distance bound has been checked. If
$R_{U_0}(c)=0$, one may take
\[
 s_c=\min\bigl(\{1\}\cup
       \{d_\#(f^l p,c):1\le l<M\}\bigr)>0,
\]
since $f^l p\in U_{M-l}\subset U_0$ for these $l$.
Case \textup{(i)} includes $p=q$ and $s=o(R_{U_0}(p))$.
Neither case requires a lower bound for $s_q/r$.
\end{proposition}

\begin{proof}
The landing and \eqref{tr:target} give $y\in U_0$ eventually,
hence $s,t>0$. In both cases we have \eqref{tr:regular} at
$p$ and $e_p=2$ by \eqref{tr:rotation} and
Lemma~\ref{tr:witness}. We have $t\asymp s^2$ by
\eqref{en:level-critical}. Only the local version of that estimate
is needed here. A nearest point of $U_M^c$ maps to $U_{M-1}^c$,
and a nearest point of $U_{M-1}^c$ to $v$ lifts by the local
power at $p$, giving the comparison by thickness as both radii
shrink. Thus $A(v,t)^*\mu$ has an angular singularity at zero.

Since $|\varpi|<\alpha_0$, the disk exclusion \eqref{tr:early-disk}
implies for some fixed $\eta>0$ that
\begin{equation}\label{tr:flight-early}
 d_\#(f^ic,y)\ge\eta r
                 \qquad (1\le i<m_c,\ c\in\CC).
\end{equation}
Indeed, fix $|\varpi|<\beta<\alpha_0$. For all the indicated
labels and times the reverse triangle inequality gives
\[
 d_\#(f^ic,y)\ge \arctan(\alpha_0 r)-\arctan(\beta r)
        \ge \frac{(\alpha_0-\beta)r}{1+\alpha_0^2r^2}.
\]
This estimate also covers times beyond the length $M$ of the
critical segment, as will be needed when a witness is prepended.
Apply \eqref{rb:clear} to the history from $v$ to $y$, using
\eqref{tr:late}, \eqref{tr:flight-clear} and
\eqref{tr:flight-early}, with $R_{U_0}(y)\asymp r$. We have
$0<w\lesssim r$ and the maps
\[
               T_n=A(y,w)^{-1} f^{M-1} A(v,t)
\]
converge to a univalent map near zero fixing zero with derivative
of modulus one. This follows by Lemma~\ref{rb:local} and
distortion on its common disk, or directly for $M=1$. Their
actual local inverses transfer the angular singularity to zero
in the $A(y,w)$ chart by Lemma~\ref{tr:angular}.

In case (i) put $L=0$, $x=p$, $h_0=1$. In case (ii) write $L,I$
for the time and inverse of the witness, put $x=I(p)$, and take
$h_0=0$. In both cases $N=L+M$, $x\in J\cap U_N$,
$\rho=R_{U_N}(x)$ and $S=A(x,\rho)$. In case (i), $\rho=s$.
In case (ii), let $B_0$ be the witness constant and choose
$0<a<1/B_0$ small enough that $A(p,as)(\D)\subset U_M$.
Then $I A(p,as)(\D)\subset f^{-L}U_M=U_N$. Applying Schwarz--Pick
to this disk map and to $f^L\colon U_N\to U_M$ gives
\[
                  as|I^\#(p)|\le\rho\le s|I^\#(p)|.
\]
These bounds use only the levels of the present history. The
witness may have been constructed using a different system.
Thus in case (ii), $d_\#(x,x_*)=O(\rho)$ by
\eqref{tr:witness-distance}.
The source field $S^*\mu$ has a unit constant limit on plane
compacta in both cases.

With the target $A(y,w)$ consider the factorization
\begin{equation}\label{tr:flight-factors}
 \begin{split}
 A(y,w)^{-1}f^N S &= T_n K_n G_n ,\\
 K_n&=A(v,t)^{-1} f A(p,s),\\
 G_n&=A(p,s)^{-1} f^L S .
 \end{split}
\end{equation}
Here $G_n$ has a univalent limit near zero fixing zero. In
case (i) it is the identity. In case (ii) Schwarz--Pick for
$f^L\colon U_N\to U_M$ and thickness give boundedness of $G_n$
on a fixed small disk, and
\[
                    |G_n'(0)|=\rho/(s|I^\#(p)|)\asymp1 .
\]
The limit and then the actual maps are univalent near zero.
The middle factor tends to a nonzero quadratic monomial. Thus the
full limit has local degree two at zero. It exists throughout the
source kernel $B$. In fact $f^{L+1} S$ takes compact subsets
there to points at bounded hyperbolic distance from $v$ in
$U_{M-1}$ by Schwarz--Pick. Lemma~\ref{tr:growth} on the suffix
of length $M-1$ bounds the full product on these compact sets,
also when $w=o(r)$. For the empty suffix use thickness directly.

For \eqref{tr:past} take a sufficiently small fixed $Z_*\ne0$
where the product limit is regular. In case (ii), up to but
excluding time $L$ use \eqref{tr:witness-clearance} and
\eqref{tr:logder} on the univalence disk of $G_n$ about zero.
At time $L$ the distance to $p$ is comparable to $s$ since the
limit of $G_n(Z_*)$ is nonzero. This suffices by $s_p=O(s)$.
The other critical points stay at positive distance and the
units are bounded. In case (i) this initial step is omitted
from the clearance test. For both cases, take $Z_*$ so small
that $K_nG_n(Z_*)$ is in the inner half of the univalence
disk of $T_n$. At the times $L+1,\ldots,N-1$, use
\eqref{tr:flight-clear} at the center $v$ and the logarithmic
derivative bound for strict prefixes on this last disk. In either
factor, on its disk of univalence the strict physical prefixes
omit every critical point. Integrating \eqref{tr:logder} along
a radius to the inner half disk changes the logarithm of the
modulus by at most $4\log 2$, independently of the prefix length.
When $M=1$ the last range is empty. This proves \eqref{tr:past}
with a single positive constant.

If $w=o(r)$, the data of \eqref{tr:flight-factors} contradict
Proposition~\ref{tr:small}, since \eqref{tr:flight-early} implies
\eqref{tr:early-point} for the whole history, including any
prefix furnished by the witness.
Hence $w\asymp r$. The nondegenerate affine limit of the change
from $A(y,w)$ to $A(q,r)$ gives the angular singularity at
$\varpi$, excluding $\varpi=0$ by Lemma~\ref{tr:angular}.
In particular a critical coincidence $f^M p=q$ is impossible,
including the direct case $M=1$. Finally in case (ii)
the same change of chart in \eqref{tr:flight-factors} gives
the nonconstant limit of Proposition~\ref{tr:positive}.
The test \eqref{tr:past} just verified has $h_0=0$. We obtain
a strong witness at $q$ of length $L+M$, with all prescribed
units, as claimed.
\end{proof}

\section{Two first-entry tests give an open set of regularity}\label{ind:section}
\running{FIRST ENTRIES AND REGULARITY}

Let $\mu$ be a nonzero Julia field normalized as in
Section~\ref{base:sec}. To prove the existence of a regular
open set we shall assume, until the last subsection, that
$\mu$ is regular on no nonempty open subset of the sphere.
We make no recurrence assumption on the critical orbits. In the argument of
Section~\ref{tr:continue}, an inverse branch must survive
a change of scale at a critical point. Compare the univalent
rescalings in~\cite[\S\S3.5, 5.6]{McM} and the conical case
in~\cite{MR}.

\subsection{Access to the critical set}

\begin{lemma}\label{ind:access}
Suppose that $\mu$ is regular on no nonempty open set.
Let $z\in J$. If for every sequence $t\to0^+$ the charts
$A(z,t)$ have a regular patch in every disk about zero
after passage to a subsequence, then
\[
                   \inf_{j\ge0}d_\#(f^j z,\CC)=0.
\]
\end{lemma}
\begin{proof}
In this lemma we use ordinary subsequences. A limit along
$\U$ on a disk gives an ordinary subsequence by diagonal
selection on compact subdisks, before choosing the regular patch.
Suppose the infimum is positive. Choose $N\to\infty$ such that
$x_0=f^N z$ converges. Apply Lemma~\ref{en:repellers} with empty
invariant set and with this limit as the only point of the finite
list. Use $U_i=V_i^H$ and $x_i=f^{N-i}z$.
The separation from $H$ at the terminal mark ensures that the
history is in the indicated levels. Use zero cutoffs and a common
upper bound on the radii as the units in \eqref{rb:clear}.
We have
\[
             \rho_N\to0,\qquad 0<w_N\le \rho_0\asymp1.
\]
By Lemma~\ref{rb:local} we have, on a fixed disk about zero,
\[
             A(x_0,w_N)^{-1} f^N A(z,\rho_N)\longrightarrow T
\]
after extraction, where $T$ is univalent, $T(0)=0$ and
$|T'(0)|=1$. Indeed the maps are univalent on a larger fixed
disk, and the distortion estimate bounds the physical image
distance from $x_0$ by $C w_N|Z|$ on the smaller disk.

If $w_N$ has a positive limit, the target charts have a
nondegenerate limit. Take a regular patch in the source disk
and transfer the field by the actual inverse branches. This gives
regularity on an open set of the physical sphere, by
Lemma~\ref{base:transport} applied also to the limiting chart.
If $w_N\to0$, Corollary~\ref{rb:separated} with $s=w_N$ gives
positive iterates tending to the identity on a fixed disk about
zero in the target charts. Choose the source patch sufficiently
near zero for its $T$-image to be in that disk. The actual
inverses give a regular patch there, contradicting
Theorem~\ref{term:noidentity}.
\end{proof}

Fix a Lebesgue point $x_*\in J$ of unit modulus for $\mu$ outside
the countable union of all preimages of $\CC$ and of the periodic
points. Put
\[
   K=\omega(x_*)=\bigcap_{l\ge0}\ov{\{f^j x_*:j\ge l\}},\qquad
   \mathcal P=K\cap\CC,\qquad \mathcal F=\CC\setminus\mathcal P .
\]
By Lemma~\ref{ind:access} we have $\mathcal P\ne\varnothing$.
We will call the points of $\mathcal P$ active in this proof.
The entire orbit of $x_*$ stays a positive distance from
$\mathcal F$. So do all the orbits from $\mathcal P$, since
$fK\subset K$. Here $K$ is allowed to be all of $J$.

\subsection{Two systems of levels}

Choose disjoint sets $H_1,H_2$ as in Lemma~\ref{en:repellers}
missing the forward orbits of $\CC\cup\{x_*\}$. In the second
application take the first set as the compact invariant set
to be avoided. Write
\[
  V_j^i=\sph\setminus f^{-j}H_i,\qquad R_j^i=R_{V_j^i},\qquad
  r_j(z)=\max_{i=1,2}R_j^i(z).
\]
In this section $r_j$ always denotes this maximum. It is positive,
nonincreasing in $j$, uniformly bounded above and tends uniformly
to zero on $J$. Choose $\sigma>0$ such that for every $z,j$ some
$i$ satisfies $d_\#(f^j z,H_i)\ge 2\sigma$. For $c\in\CC$ put
\[
                d_c(y)=|E_c^{-1}(y)|=\tan d_\#(y,c),
\]
with value $+\infty$ at the antipode of $c$.

\begin{lemma}\label{ind:two}
Uniformly in $z$ and $j$,
\begin{align}
 d_\#(f^j z,H_i)\ge\sigma &\quad\Longrightarrow\quad
                      R_j^i(z)\asymp r_j(z),\label{ind:comparable}\\
                  r_{j+1}(z)&\ge c_0 r_j(z)\label{ind:step}
\end{align}
for some $c_0>0$. There is a fixed $a_*>0$ with the following
property. If $d_\#(f^j z,H_i)\ge2\sigma$, the disk
\[
                  A(z,r_j(z))\ov D(0,4a_*)
\]
lies in $V_j^i$, with $R_j^i\asymp r_j(z)$ throughout, and all
points of the disk have $j$-th image at distance at least $\sigma$
from $H_i$.
\end{lemma}
\begin{proof}
Let $\pi$ be a normalized universal cover giving the maximum
at $z$. The map $f^j\pi$ goes to the corresponding member of
the two level-zero domains. By Schwarz--Pick and uniform
thickness its values on $D(0,u)$ have distance $O(u)$ from $f^jz$
for $u$ small. The same assertion holds at time $j+1$ by the
Lipschitz bound for $f$. Thus for fixed small $u$, under the
hypothesis of \eqref{ind:comparable} the image $\pi D(0,u)$
lies in $V_j^i$. Evaluating the radius gives
$R_j^i(z)\ge u r_j(z)$. Choosing a separated system at time
$j+1$ gives \eqref{ind:step} in exactly the same way. Finally,
in the separated system at time $j$ use
Lemma~\ref{en:thick} and Schwarz--Pick on a small coordinate
disk. This gives the disk assertion on decreasing $a_*$ once.
\end{proof}

For any landing $f^M x$ in the indicated disk we can therefore
use $U_k=V_{j+k}^i$ throughout that history, with
\begin{equation}\label{ind:source}
                 R_{U_M}(x)\asymp r_{j+M}(x).
\end{equation}
The choice of $i$ is made at the target and kept for every
suffix. Units defined by maxima dominate the corresponding
radii in either system.

\subsection{Inverse branches at all critical scales}

We use weak and strong witnesses in the sense of
Definition~\ref{tr:def-witness}, always from $x_*$. The distinction
is important. A weak witness supplies a regular field at its target.
A strong witness retains the distances from all critical points
at the earlier marks of the chosen inverse branch. It can therefore
be used before a new segment of the critical orbit.

\begin{proposition}\label{ind:all}
Suppose that $\mu$ is regular on no nonempty open set. There
is a constant $B_0$ such that, for every sufficiently large
integer $b$ and every $p\in\mathcal P$, there is a weak witness
at $p$ at scale $r_b(p)$ with constant $B_0$.
\end{proposition}
\begin{proof}
Take an arbitrary sequence $b\to\infty$ and use the same free
ultrafilter for all choices below. Write $r_c=r_b(c)$.
Partition $\mathcal P$ as $\G\sqcup\mathcal B$, putting $c$ in
$\G$ when it admits a weak witness at $r_c$ with a fixed constant
eventually. We prove $\mathcal B=\varnothing$.

Suppose $\mathcal B\ne\varnothing$. For $c\in\G$, choose $0<t_c\le1$
so that the regular limit supplied by Lemma~\ref{tr:witness} in
$A(c,r_c)$ coordinates is defined on a neighborhood of
$\ov D(0,a_* t_c)$. Put $t_c=1$ for $c\in\mathcal B$.
Consider test radii
\begin{equation}\label{ind:test}
              a_*/2<\lambda<3a_*/4 .
\end{equation}
Discard every $\lambda$ such that for some $c\in\mathcal P$
there is an angular singularity on $|Z|=\lambda t_c$ in the
charts $A(c,r_c)$. By Lemma~\ref{tr:angular} only countably many
values are discarded. All these limits are taken in the original
charts, independently of $\lambda$.

\sub{The first visits}
Fix $0<a<a_*/4$. Take $Q$ to be the first time $j\ge0$ with
\[
                     d_q(f^j x_*)\le a r_q
                            \quad(q\in\mathcal B)
\]
for at least one such $q$. This time exists since
$\mathcal B\subset K$. In fact $Q\to\infty$, since the orbit of
$x_*$ never hits $\CC$ and all the target radii shrink.
At each index choose an integer $D\ge1$ so large that
\begin{equation}\label{ind:cut}
          r_{b+D}(p)<\min_{0\le j\le Q}d_p(f^j x_*)
                              \qquad(p\in\G).
\end{equation}
This is possible by the choice of $x_*$. For any retained
$\lambda$ and each $p\in\G$ put
\[
 \begin{split}
 J_p&=\min\{j\ge1:\ d_c(f^j p)\le\lambda t_c r_c
                                      \text{ for some }c\in\mathcal P\},\\
 m_p&=\min(J_p,D),\qquad s_p=r_{b+m_p}(p).
 \end{split}
\]
An empty minimum in the first line is $+\infty$. For
$c\in\mathcal B$ put $m_c=0$, $s_c=r_c$. For $c\in\mathcal F$
always take $m_c=0$ and a common fixed upper bound on all the
covering radii as $s_c$. In particular
\begin{equation}\label{ind:avoid}
       d_c(f^j z)>\lambda t_c r_c
         \qquad(z\in\CC,\ 1\le j<m_z,\ c\in\mathcal P).
\end{equation}
Fix $0<\delta<\min(1,a,\min_{\mathcal P}a_*t_c/8)$.

There must be a time $L<Q$ and a $p\in\G$ such that
\begin{equation}\label{ind:visit}
                       d_p(f^L x_*)\le\delta s_p .
\end{equation}
Indeed otherwise apply Corollary~\ref{tr:entry} to the history
of length $Q$ from $x_*$, with target $q\in\mathcal B$ selected
by the first visit. Use the separated system of
Lemma~\ref{ind:two} at $(q,b)$, $r=r_q$ and $a<\alpha_0<a_*/2$.
The units and cutoffs give \eqref{tr:late}. The exclusion
\eqref{ind:avoid} gives \eqref{tr:early-disk} since $t_q=1$.
All earlier distances are bounded below by fixed multiples
of $s_c$, by the supposed absence of \eqref{ind:visit}, by
minimality of $Q$ and by the separation from $\mathcal F$.
Here we have used $\arctan u\asymp u$ on bounded intervals.
The resulting strong witness would put $q$ in $\G$. This also
rules out $\G=\varnothing$.

Choose the first such $L$ over all $p\in\G$ and fix the
label $p$ along the ultrafilter. Then $L\ge1$ eventually and
\eqref{ind:cut} forces $m_p=J_p<D$. Thus there is a landing
\[
       M=m_p\ge1,\qquad y=f^M p,\qquad
       \varpi=\lim A(q,r_q)^{-1}y,\qquad |\varpi|\le\lambda t_q
                    \quad\text{for some }q\in\mathcal P .
\]
In this notation $q$ denotes the target of the critical orbit.
For $1\le j<M$ all its distances to $c\in\mathcal P$ are bounded
below by fixed multiples of $r_c$. This stronger assertion with
the ordinary units $r_c$ will be used twice.

\sub{All intermediate scales at the selected point}
For $0\le h\le M$ let $L_h$ be the first visit from $x_*$ to
$d_p\le\delta r_{b+h}(p)$. It satisfies $1\le L_h\le L$ eventually.
Apply Corollary~\ref{tr:entry} at $(p,b+h)$ with
\[
 r=r_{b+h}(p),\qquad \delta<\alpha_0<a_*t_p/2 .
\]
Keep every cutoff $m_z$, including $m_p=M$. Change only the
unit at $p$, setting $u_p=r$ and $u_z=s_z$ for $z\ne p$. For
the chosen system $i$ the late inequalities follow from
\[
             R^i_{b+h+m_z}(z)\le R^i_{b+m_z}(z)\le s_z\le u_z .
\]
For the early exclusion at $p$, formula \eqref{ind:avoid} applies
to every $z$, including $p$ itself, and
$\alpha_0r<\lambda t_p r_p$.
The earlier distances from $p$ are controlled by the definition
of $L_h$. For the other labels use $L_h\le L<Q$ and the first
visit properties at $L,Q$. These inequalities are uniform in
the choice of $h$.

We obtain strong witnesses at $p$ at every such scale with
a common constant. Indeed the argument works for every sequence
of $h$ in the finite ranges. If there were no uniform constant
one could choose at each index the $h$ with largest least
admissible integer constant, using $+\infty$ if none exists.
This choice would give a contradiction. At $h=M$ the units are
precisely the original $s_z$. Moreover all real scales between
$s_p$ and $r_p$ have weak witnesses with a common constant, by
\eqref{ind:step} and restriction of the inverse disks.
More explicitly, a witness at scale $u$ with constant $B$
is a witness at a comparable scale $v$ with constant
$B'=B\max\{u/v,v/u\}$ after restriction. Indeed $v/B'\le u/B$
and $B'v\ge Bu$. A strong witness retains its clearance with
the same physical units. For the interpolation above each
scale between successive levels is within a factor $1/c_0$
of either endpoint by \eqref{ind:step}.
If $s_p=o(r_p)$, Lemmas~\ref{tr:witness} and~\ref{tr:glue}
give a unit constant limit on plane compacta at scale $s_p$.
For any $s\asymp s_p$, the chart change $Z\mapsto(s/s_p)Z$ has
bounded dilation and bounded inverse dilation. The same conclusion
therefore holds at scale $s$.

\sub{A landing strictly inside the test disk}
Suppose $|\varpi|<\lambda t_q$. Use the separated system at
$(q,b)$, take $r=r_q$ and choose
$|\varpi|<\alpha_0<\lambda t_q$. In
Proposition~\ref{tr:flight} we have
\[
                  s=R_{b+M}^i(p)\asymp s_p
\]
by \eqref{ind:source}. The strong witness at $h=M$ gives
hypothesis \textup{(ii)}. The clearance along the critical
orbit holds even in ordinary units, and \eqref{ind:avoid}
gives both the early disk exclusion and the margin from $y$.
The proposition gives an angular singularity at $\varpi$ and
a strong witness at $q$ at scale $r_q$. If $q\in\mathcal B$,
the witness contradicts the definition of $\mathcal B$. If $q\in\G$,
the angular singularity contradicts regularity of the limit on
the test disk. Thus for every retained $\lambda$
the selected landing satisfies
\begin{equation}\label{ind:edge}
                       |\varpi|=\lambda t_q .
\end{equation}

\sub{Landings on a test circle}
Take $|\G|+1$ distinct retained values. Two of them, say
$\lambda_-<\lambda_+$, have the same selected point $p$.
Use superscripts $-,+$ for the two sets of data. The level sequence,
the ultrafilter, all $t_c$ and $D$ are common to the tests. The
target labels $q^-,q^+$ may differ. Both first
visits of $p$ are finite by \eqref{ind:cut} and \eqref{ind:visit}.
For the other $z\in\G$ we still allow $J_z^\pm=\infty$.
Increasing the test radii can only shorten the first hitting times, so
\[
         M^+\le M^-,\qquad s_p^-\le s_p^+\le r_p .
\]
Keep the landing $y^-=f^{M^-}p$ at $q=q^-$, its separated
system at $(q,b)$ and $r=r_q$. Choose
$\lambda_-t_q<\alpha_0<\lambda_+t_q$ and put
$s=R^i_{b+M^-}(p)\asymp s_p^-$.

If $s_p^-=o(r_p)$, the intermediate scale argument gives
a unit constant limit at $s$ on plane compacta. Use
Proposition~\ref{tr:flight}\textup{(i)} with zero cutoffs
and the ordinary units $r_c$ on $\mathcal P$. The orbit to
$y^-$ has precisely the required clearance. Hence $\varpi^-$
is an angular singularity, contrary to the choice of $\lambda_-$
and \eqref{ind:edge}.

Otherwise $s_p^-\asymp r_p$, so $s_p^+\asymp s$. Use the strong
witness at $s_p^+$, the units $s_z^+$ and the cutoffs $m_z^+$
for the same orbit of length $M^-$ to $y^-$.
Here $i$ is still the system selected at $(q^-,b)$.
For every active label $z$ we have
\[
 R^i_{b+m_z^+}(z)\le r_{b+m_z^+}(z)=s_z^+\le r_z .
\]
At inactive labels we retain the common upper bound. Thus
\eqref{tr:late} holds in this system. On the actual segment
of length $M^-$, for $1\le l<M^-$ the distances to each
active $z$ are bounded below by a fixed multiple of $r_z$,
by the first visit for $\lambda_-$. This verifies
\eqref{tr:flight-clear} for the $+$ units. Finally
$s_p^-\le s_p^+\le r_p\asymp s_p^-\asymp s$ verifies the
source unit bound in case \textup{(ii)} and permits the use
of the strong witness at scale $s$.
For every $1\le j<m_z^+$ we have
\[
       d_q(f^j z)>\lambda_+ t_q r_q,\qquad
       d_q(y^-)\le\lambda_- t_q r_q .
\]
\par
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \fill[linkblue!7] (0,0) circle (1.31);
  \draw[linkblue,thick] (0,0) circle (1.31);
  \draw[black!75] (0,0) circle (.83);
  \draw[black!75,densely dashed] (0,0) circle (1.83);
  \fill[black] (0,0) circle (1.4pt) node[below] {$q$};

  \draw[black!60] (0,0)--(.83,0)--(1.31,0)--(1.83,0);
  \draw[black!75] (-.56,.613)--(-1.63,1.40)--(-2.16,1.40)
     node[left] {$\lambda_-t_q$};
  \draw[linkblue] (-1.31,0)--(-2.16,0) node[left] {$\alpha_0$};
  \draw[black!75] (-1.294,-1.294)--(-2.16,-1.294)
     node[left] {$\lambda_+t_q$};
  \fill[accent] (.498,.664) circle (1.65pt);
  \draw[accent] (.498,.664)--(1.46,1.41)--(2.12,1.41)
    node[right] {$y^-=f^{M^-}p$};
  \fill[accent] (2.02,-.75) circle (1.65pt);
  \node[accent,right] at (2.07,-.75) {$f^jz,\quad 1\le j<m_z^+$};
\end{tikzpicture}
\caption{The disk of radius $\alpha_0$ separates the landing from earlier visits.}\label{fig:radii}
\end{figure}
\noindent
As in Figure~\ref{fig:radii}, the landing is inside the middle
disk, while the earlier critical images lie outside the largest
one. Thus \eqref{tr:early-disk} holds for $\alpha_0$. The gap
gives spherical separation by a fixed multiple of $r_q$, as in
\eqref{tr:flight-early}. Proposition~\ref{tr:flight}\textup{(ii)}
again gives a forbidden angular singularity at $\varpi^-$.

This proves $\mathcal B=\varnothing$. If the assertion of
the proposition failed, one could choose $b\to\infty$ and a
fixed label with least admissible integer constant tending
to infinity. That label would belong to $\mathcal B$ for the
chosen sequence, which finishes the proof.
\end{proof}

\subsection{The last critical segment}

\begin{theorem}\label{ind:regular}
A nonzero normalized Julia field of a rational map is regular
on a nonempty open subset of the sphere.
\end{theorem}
\begin{proof}
Suppose, to the contrary, that $\mu$ is regular on no nonempty
open set. By Proposition~\ref{ind:all} and \eqref{ind:step},
weak witnesses at each $p\in\mathcal P$ exist at every sufficiently
small real scale with a uniform constant. By Lemma~\ref{tr:witness},
$e_p=2$ at each such $p$. Fix one of them.

Fix a free ultrafilter for the limits that follow. For every
sequence $s\to0^+$ the field in the $A(p,s)$ charts tends to a
unit constant on plane compacta, by Lemma~\ref{tr:glue} on
$[s,\sqrt{s}]$. The phase may depend on the sequence. At $v=f(p)$,
given any sequence of shrinking scales, take their square roots as
the scales at $p$. Lemma~\ref{tr:angular} gives an angular singularity
at zero in the limit at $v$. Let $D(0,\theta)$ be a disk on which
this angular limit holds. Exhaust
$D(0,\theta)\setminus\{0\}$ by increasing compact annuli $K_j$.
Choose strictly increasing ordinary indices $n_j$ for which
the $L^1(K_j)$ error is less than $1/j$. Each choice is possible
because the set of admissible indices belongs to the free
ultrafilter. Along this one subsequence the limit is regular
on the punctured disk. Every disk about zero contains a regular
patch, so Lemma~\ref{ind:access} applies to $v$.
It follows that the positive orbit from $p$ meets or accumulates
on a point of $\mathcal P$, since it is contained in $K$.

Now let $b\to\infty$. Take the least $M\ge1$ for which
\[
          d_q(f^M p)\le (a_*/2)r_b(q)
                     \qquad\text{for some } q\in\mathcal P.
\]
Such an $M$ exists at each index. Fix the target $q$ and a
separated system $i$ at $(q,b)$ by finite selection. With
$r=r_b(q)$ the landing coordinates have a limit of modulus
at most $a_*/2$. Take $\alpha_0=3a_*/4$, zero cutoffs and units
$r_b(c)$ on $\mathcal P$. First entry gives \eqref{tr:flight-clear}
for these labels. On $\mathcal F$ use a fixed upper bound on the
radii as unit and the separation from $K$. The distance condition
is empty if $M=1$. At $s=R_{b+M}^i(p)$ we have the
unit constant limit on the plane since $s\to0$. Hence
Proposition~\ref{tr:flight}\textup{(i)} gives an angular singularity
in the target charts. But at $q$ these same charts have a constant
limit on plane compacta. This is the required contradiction.
\end{proof}

\topic{Classification and density}
\section{Four singularities and the flexible Lattès classification}\label{cl:sec}
\running{FOUR SINGULARITIES AND THE DOUBLE COVER}

We finish the proof of Theorem~\ref{main:rigidity}.
For the classification starting from a holomorphic line field
on an open set, see~\cite[Lemma~3.16]{McM}. Here we start with a
continuous, nowhere vanishing representative on a nonempty open
set. The winding calculation below determines the branch values
of the torus quotient described in~\cite{MilL}.

\subsection{Propagation and winding}

By Theorem~\ref{ind:regular} a nonzero normalized Julia field $\mu$
is regular on a nonempty open set $U$. Shrink $U$ to a coordinate
disk and use the continuous unit representative there. Necessarily
$U\subset J$, since any nonempty intersection with $F$ would
have positive area.
If $F$ were nonempty, the iterates on $U$ would omit three of its
points, contradicting Montel's theorem. Thus $J=\sph$. For every
nonempty open set $V$,
\begin{equation}\label{cl:onto}
                 \bigcup_{n\ge0}f^n V=\sph .
\end{equation}
Indeed the complement has at most two points by Montel's theorem.
It contains its entire inverse image, so, if nonempty, surjectivity
makes it a finite completely invariant set contained in $F$.

Given $y$, write $y=f^n x$ with $x\in U$ and choose local coordinates
$u,t$ centered at $x,y$ in which $t=u^e$. If the source field in
these coordinates is $\nu(u)$, then almost everywhere
\[
             \nu(u)=\mu(u^e)(\bar u/u)^{e-1}.
\]
It follows that $\nu(\xi u)=\xi^2\nu(u)$ for every $\xi^e=1$,
first almost everywhere and then everywhere by continuity.
At zero this forces $e\le2$. If $e=1$ there is a
continuous representative at $y$. If $e=2$, in the target coordinate
\[
             \mu(t)=\frac{t}{|t|}\,\tau(t),\qquad
             \tau(u^2)=\nu(u)
                   \quad(0<|t|<\epsilon).
\]
The evenness of $\nu$ gives a continuous nonzero extension of
$\tau$ across zero.

As in Figure~\ref{fig:fold}, the winding numbers are zero and one, respectively,
on a sufficiently small positively oriented circle. The winding
is independent of the coordinate, since a coordinate change has
nonvanishing derivative on the whole disk. It is also independent
of the chosen preimage, by uniqueness of a continuous representative
on the punctured disk. Write $k(y)$ for the winding and let
$S=\{y:k(y)=1\}$. Each point has a neighborhood containing no
point of $S$ other than possibly itself, so $S$ is finite.
Off $S$ the local continuous representatives agree pointwise
on overlaps. They define a representative there, as is seen by
taking a countable subcover. In the invariance equation on a
small punctured disk about $x$, the derivative quotient contributes
$-2(e_x-1)$ turns, whence
\begin{equation}\label{cl:index}
     k(x)=e_x k(fx)-2(e_x-1),\qquad
     r(fx)=e_xr(x),\qquad r(x)=\frac{2}{2-k(x)}\in\{1,2\}.
\end{equation}
Thus every critical point is simple,
$fS\subset S$ and $f^{-1}S=S\sqcup\CC$. Counting multiplicities
and using the total ramification in Section~\ref{param:basics}
gives
\[
                       d|S|=|S|+2(2d-2),\qquad |S|=4 .
\]
These are the four branch values of the double cover constructed
below. The inclusion $f(\CC)\subset S$ can be strict.
In \eqref{main:torus} with $m=2$ the four points of order dividing
two all map to $\beta$ on the torus. Their projections are regular
for $f$ by local degree and exhaust the fiber of $\pi(\beta)$.
The local degree formula for $f\pi=\pi T$, with $T(u)=2u+\beta$,
gives degree two above each of the other three branch values of
$\pi$ and degree one elsewhere.

\subsection{Determination of the multiplier}

Choose a coordinate with $\infty\notin S$. Put
\[
              Q(z)=\prod_{s\in S}(z-s),\qquad q=\frac{dz^2}{Q(z)} .
\]
The quadratic differential $q$ has four simple poles and no other
zeros or poles. Equation \eqref{cl:index} gives the same divisor
for $f^*q$. Thus $f^*q=a q$ for some nonzero constant $a$.
Integrating the finite positive area $|q|$ and counting sheets gives
$|a|=d$. In a coordinate with $q=\phi\,dz^2$ let
$\nu_q=\ov\phi/|\phi|$. It transforms as a line field. At a simple
pole it has the same angular factor as $\mu$, so $H=\mu/\nu_q$
extends to a continuous nonvanishing function everywhere. We have
\[
        f^*\nu_q=\frac{\ov a}{|a|}\nu_q,\qquad
        H=\frac{\ov a}{|a|}\,H\circ f .
\]
The second equality holds everywhere by continuity. Evaluating at
a fixed point gives $a=d$. Now $H$ is constant by \eqref{cl:onto},
since a sufficiently small open set could otherwise omit one of
its values throughout its forward orbit.

\subsection{A torus and its involution}

Let $X$ be the compact double cover $w^2=Q(z)$, with projection
$\pi$ to the $z$-sphere. At infinity use $t=1/z$ and $v=w/z^2$,
adding two points $v=\pm1$ at $t=0$. At a simple root, $w$ is a
coordinate and the sheets are interchanged around the root. Thus
$X$ is smooth and connected. The form $\omega=dz/w$ is holomorphic
and nowhere zero, with $\omega^2=\pi^*q$. The identity $f^*q=dq$
lifts $f$ to the map
\[
              T(z,w)=\left(f(z),\,f'(z)w/\sqrt d\right).
\]
The second coordinate $B=f'(z)w/\sqrt d$ is meromorphic on
$X$ and satisfies $B^2=Q(f(z))$. Wherever $f(z)$ is finite,
$B$ therefore has no pole, including at the two points over
source infinity if $f(\infty)$ is finite. At a pole of $f$ the
target coordinate $B/f(z)^2$ has square
$\prod_{s\in S}(1-s/f(z))$, which is holomorphic and nonzero
there. This proves that $T$ extends holomorphically everywhere.
On the open set where the displayed formula is regular we
obtain $T^*\omega=\sqrt d\,\omega$ by cancellation, hence on
all of $X$ by continuation.

Use local primitives of $\omega$ as translation coordinates. The
constant vectors $1,i$ in them give two commuting real vector fields,
complete by compactness. Their flows define a holomorphic action of
$\C$ with open orbits, hence a transitive action. With a branch
point as origin the orbit map pulls $\omega$ back to $du$. Its
stabilizer $\Lambda$ is discrete and identifies $X$ with
$\C/\Lambda$. Compactness makes $\Lambda$ a lattice. Indeed its
real span must be the plane, and the parallelogram of two independent
vectors of $\Lambda$ contains only finitely many elements of this
discrete subgroup.

The deck involution fixes the origin and negates $\omega$, so is
$u\mapsto-u$. The map $T$ commutes with it and has constant
derivative $\sqrt d$. Consequently
\[
        T(u)=\sqrt d\,u+\beta,\qquad 2\beta=0\pmod{\Lambda},
                       \qquad \sqrt d\,\Lambda\subset\Lambda .
\]
In a lattice basis the scalar real multiplication is represented by
an integer matrix, so $\sqrt d=m$ is an integer. We obtain
\eqref{main:torus}.

\subsection{The converse and the full space of fields}

Conversely, let $T(u)=mu+\beta$ on the torus in
\eqref{main:torus}. Every nonempty open subset of the sphere lifts
to a set containing a disk. Its successive affine images cover the
torus for all sufficiently large times, since the radii on the
universal cover grow by $m$ at each step. Thus every sufficiently
large iterate sends the original open set onto the sphere.
Local normality would give a subsequence converging on a small
closed disk and hence mapping some smaller disk into a proper
spherical ball, a contradiction. This proves $J=\sph$.

Every constant coefficient on the flat torus is preserved both by
the involution and by $T$. It therefore descends off the four
branch values to an invariant Julia field. Conversely, the lift
$h$ of any bounded invariant coefficient satisfies
$h(u)=h(mu+\beta)$ almost everywhere. In real lattice coordinates
the Fourier support of $h\circ T^n$ is contained in $m^n\Z^2$,
by approximation by trigonometric polynomials and preservation of
normalized area. Intersecting these subgroups leaves only zero.
Thus $h$ is constant almost everywhere. Pullback by $\pi$ is
injective on almost everywhere classes by local inversion off the
finite branch set. Since this argument applies before normalization,
it proves the assertion about all coefficients and completes
Theorem~\ref{main:rigidity}.

\section{Density of hyperbolicity in the full parameter space}\label{en:parameter}
\running{DENSITY OF HYPERBOLICITY}

We seek an infinitesimal conjugacy whose Beltrami derivative
is nonzero and supported on the Julia set. We give the argument
in the setting of \cite{MSS,Ly83} and \cite[\S9]{MS}. Theorem~\ref{ind:regular}
and the winding calculation in Section~\ref{cl:sec} will then
suffice for density.

\begin{theorem}\label{en:reduction}
If a nonempty open subset of $\Rat_d$ contains no hyperbolic map,
it contains a map $f$ with no critical orbit relations, meaning
that the points $f^n(c)$, $c\in\CC$, $n\ge0$, are pairwise distinct
as indexed by $(c,n)$, and with a nonzero bounded invariant
Beltrami differential supported on $J(f)$.
\end{theorem}

We shall first fix the attracting cycles on a parameter ball in
the sense that they persist and no new ones appear. We then
exclude each other possible type of Fatou component and construct
a holomorphic disk of maps on which the multipliers and the
positions of the attracted critical orbits in linearizing
coordinates are constant. The tangent to this disk will give
the required differential.

\begin{proposition}\label{en:expansion}
The maps for which every critical point tends to an attracting cycle
form an open subset of $\Rat_d$. For every such map there are
$C>0$ and $\Lambda>1$ such that
$|(f^n)^\#(z)|\ge C\Lambda^n$ on $J$ for $n\ge0$.
\end{proposition}
\begin{proof}
Around the points of each attracting cycle choose small disks whose
closures map strictly inside the next disks. The product of the moduli
of the derivatives around the cycle is less than one, so the radii can
be chosen with strict inequalities and then decreased proportionally.
Each critical point enters one of the disks in finite time. Both
properties persist under small perturbation, since critical points
vary continuously as a multiset. The disk returns are strictly
contracting in the hyperbolic metric by Schwarz--Pick applied in a
smaller concentric target disk. This proves openness.

Enlarge the union of these disks by adding sufficiently small disks
along the finitely many initial segments of critical value orbits, in
reverse order. The resulting open set $W$ contains the critical values,
has closure in $F$, and satisfies $f(\ov W)\subset W$. Put
$V=\sph\setminus\ov W$ and $V'=f^{-1}V$. Then
$J\subset V'\Subset V$, and $f\colon V'\to V$ is a covering.
Choose infinity in $W$. For an open set $D\subset V$ let $r_D(z)$ be
the supremum of $|g'(0)|$ over holomorphic maps $g\colon\D\to D$
with $g(0)=z$. Covering and lifting give
$r_V(fz)=|f'(z)|r_{V'}(z)$. There is an $\eta>0$ such that
$z+(1+\eta)(g-z)$ takes values in $V$ for every such disk in $V'$,
by boundedness and compact containment. Hence
$r_V(z)\ge(1+\eta)r_{V'}(z)$. Multiply along the orbit, using the
positive lower and finite upper bounds for $r_V$ on $J$ and the
equivalence of the two metrics there.
\end{proof}

\subsection{Choice of parameters}

The complement of the resultant hypersurface in $\mathbb P^{2d+1}$
is $\Rat_d$. It is connected, as one sees by using projective lines.
Its parameter topology agrees with the topology in the introduction.
Indeed, a convergent sequence of coefficient pairs with nondegenerate
limit gives uniform convergence of the maps. Conversely, if the
maps converge uniformly to a map of degree $d$, every projective
accumulation point of the pairs represents that map off the common
zeros. There can be no common factor, by the degree of the limit.
This specifies a unique projective limit.

\begin{lemma}\label{param:generic}
The maps with simple critical points and no critical orbit relations
form a dense $G_\delta$ in $\Rat_d$.
\end{lemma}
\begin{proof}
For each finite bound on the times involved these are open
conditions. To exhibit one example, choose distinct real
$a_1,\ldots,a_{d-1}$ and set
\[
       g(z)=z+\sum_{j=1}^{d-1}\frac{\eps^2}{z-a_j},
             \qquad f_C(z)=g(z)+C .
\]
For small positive $\eps$, the critical points near $a_j$ are
$a_j\pm\eps+O(\eps^3)$ and simple, as follows by putting
$z=a_j+\eps u$ in $g'=0$. Their $g$-values are
$a_j\pm2\eps+O(\eps^2)$, pairwise distinct. For each fixed $n>0$,
$f_C^n(c)=nC+g(c)+O(1/C)$ as $C\to+\infty$. This separates all the
prescribed indices.

For homogeneous forms $A,B$ representing the map, Euler's identity
shows that $A_X B_Y-A_Y B_X$ cuts out its critical divisor,
including at infinity. Thus the simple critical point locus is
the complement of a proper discriminant within $\Rat_d$. It is
connected by the projective line argument and dense. On a ball
in it one can label the critical points holomorphically.
If the exceptional set for a
finite time bound contained a ball, one of the finitely many
equalities between labels of orbit points would hold identically
on a subball. Continue the two critical labels along a path
to the example just constructed. The identity would persist,
a contradiction. Now apply the Baire theorem.
\end{proof}

Call a map in the dense set of Lemma~\ref{param:generic} \emph{generic}.
In the open set of Theorem~\ref{en:reduction} take a ball on which
the critical points are simple and labeled holomorphically. Maximize
the number $k$ of labels attracted to attracting cycles within this
ball. Shrink around a parameter attaining the maximum. The $k$ labels
retain their attracting cycles, which continue holomorphically, by
the strict trapping disks above. Each remaining label stays
unattracted. Every attracting cycle must receive a label, so the
continued list accounts for all attracting cycles throughout the
smaller ball. We have
\begin{equation}\label{param:count}
                         k<2d-2 .
\end{equation}

\subsection{Periodic points over one parameter ball}

Denote the smaller ball by $\mathcal B$ and its maps by $f_t$.
A holomorphic motion of a set $E\subset\sph$ based at $t_0$ is
a family of injections $h_t:E\to\sph$ such that $h_{t_0}=\id$ on
$E$ and each $t\mapsto h_t(x)$ is holomorphic.

\begin{lemma}\label{param:closure}
Every holomorphic motion over a ball of a set with at least three
points extends uniquely to its closure. The extension is jointly
continuous and has image $\ov{h_t(E)}$ at each parameter.
\end{lemma}
\begin{proof}
Normalize three moving points to $0,1,\infty$ by a holomorphic
family of M\"obius maps. The other parameter functions omit these
values. Thus the original family has compact closure $\mathcal H$
in the compact-open topology by Montel's theorem. For a ball of
dimension greater than one, apply the one-variable theorem on
complex lines in all unit directions, using disks of common radius
on each smaller ball to obtain equicontinuity.

Distinct elements of $\mathcal H$ never meet, by Hurwitz's theorem.
Indeed approximate them by two sequences of labels, eventually
distinct since the limits differ somewhere. On the complex line
joining a point of disagreement to a putative point of contact
apply Hurwitz's theorem to the difference in a local chart.
Thus every evaluation map on $\mathcal H$ is a homeomorphism
onto its image, which is exactly $\ov{h_t(E)}$. Composing evaluation
at $t$ with the inverse of evaluation at $t_0$ gives the asserted
extension. Joint continuity follows from continuity of evaluation
in the two variables together. If another extension is given,
apply the same compactness and separation argument with the new
labels included. Evaluation at the base point is still injective
and $\mathcal H$ already accounts for the entire closure.
\end{proof}

\begin{lemma}\label{param:earlymotion}
There are no neutral periodic points at any parameter in
$\mathcal B$. Based at any one of its parameters, the Julia sets
move holomorphically over $\mathcal B$ by conjugacies. In particular
\begin{equation}\label{param:hausdorff}
              J(f_t)\longrightarrow J(f_{t_0})
             \quad\text{in Hausdorff distance as }t\to t_0 .
\end{equation}
\end{lemma}
\begin{proof}
Suppose $G_t=f_t^m$ has at $t_*$ a fixed point with multiplier
$\lambda$ of modulus one. Take a small closed coordinate disk
$\ov D$ isolating this fixed point, disjoint from the continued
attracting cycles. Near $t_*$ arrange that $G_t$ is holomorphic
there with nonzero derivative, no fixed point on the boundary
and $N$ fixed points in $D$ counted with multiplicity. The function
\[
           A(t)=\frac1{2\pi iN}\oint_{\partial D}
                    \frac{G_t'(z)-1}{G_t'(z)(G_t(z)-z)}\,dz
\]
is holomorphic. By the logarithmic derivative formula it is the mean
of the reciprocal multipliers of these $N$ points, including
multiplicities. All the reciprocals have modulus at most one,
since the attracting cycles are already accounted for.
As $A(t_*)=1/\lambda$, the maximum principle and equality in the
triangle inequality force every multiplier in this disk to be
$\lambda$ throughout a neighborhood.

The parameters where $f_t^m(z)=z$ has a multiple root lie on a
proper algebraic set in $\Rat_d$. For $z^d$ all roots are simple,
with multipliers zero or $d^m$. Outside the discriminant the
roots form a finite covering, by local continuation and compactness
of the sphere. Starting at a simple-root parameter in the preceding
neighborhood, continue one of the roots in $D$ along a path in
this connected complement to $z^d$. The multiplier would still
be $\lambda$ there, a contradiction.

For every $m$ the periodic point equation now has simple roots
throughout $\mathcal B$. Simple connectivity gives global labels.
Compare labels of different periods in the equation for the least
common multiple of those periods. Uniqueness of continuation
preserves both distinctness and the action of the map on the
labels. Repelling labels stay repelling and exhaust the repelling
periodic points at every parameter. Lemmas~\ref{base:repelling}
and~\ref{param:closure} give the motion of the Julia sets and
\eqref{param:hausdorff}.
\end{proof}

\subsection{Parameter tangents and the Fatou components}

Fix any $f$ in the ball. A parameter tangent $\dot f$ is a
holomorphic section along $f$, with $\dot f(z)\in T_{f(z)}\sph$.
Division by $Df$ identifies such sections with meromorphic vector
fields with poles confined to $\CC$ and of order at most $e_c-1$
at $c$. In a coordinate in which
infinity is regular for $f$ in the source, these vector fields have
coefficients given by a polynomial of degree at most two plus the
allowed principal parts. Thus the space of sections has dimension
$3+\sum_{c\in\CC}(e_c-1)=2d+1$. Every section occurs as a parameter
tangent. Indeed differentiation of $A/B$ gives
$(\dot A B-A\dot B)/B^2$ in the finite target coordinate. The kernel
on pairs of forms consists precisely of common scalar multiples of
$(A,B)$ by relative primality.

The next lemma gives the case of Sullivan's no wandering
domains theorem~\cite{Sul} needed on this ball. We include the
dimension argument to exhibit the role of parameter tangents.

\begin{lemma}\label{param:wandering}
A map $f\in\mathcal B$ has no wandering Fatou component.
\end{lemma}
\par\noindent\textit{Proof outline.}\enspace After finitely many steps the wandering orbit would consist of
unbranched coverings. Filling the shrinking images of an essential
loop forces simple connectivity. One can then transport arbitrary
Beltrami data from a disk along the orbit. Testing the resulting
infinitesimal deformation against monomials would inject a space
of dimension $2d+2$ into the parameter tangent space of dimension
$2d+1$. See Appendix~\ref{extra:param:wandering} for the details.\par

\subsection{Periodic components}

\begin{lemma}\label{param:periodic}
For each $f\in\mathcal B$, every periodic component of $F(f)$
either belongs to a cycle of
immediate attracting basins or is conformally a round annulus
$\{r<|\zeta|<R\}$, $0\le r<R<\infty$, on which its first return
is conjugate to an irrational rotation.
\end{lemma}
\par\noindent\textit{Proof outline.}\enspace In the absence of attraction the restrictions on periodic
multipliers on our parameter ball exclude escape to the boundary.
Recurrence gives an automorphism with powers tending to the identity.
The deck group on the universal cover must be cyclic, leaving
the annulus and punctured disk alternatives. See Appendix~\ref{extra:param:periodic} for the details.\par

\subsection{Variation of the rotation on an annulus}

Suppose a periodic component $U$ of least period $m$ is a
rotation annulus. We will vary $f$ in the full parameter space.
Put $G=f^m$ and choose a conformal isomorphism
$\phi_0\colon\{r<|\zeta|<R\}\to U$ with
$G\phi_0(\zeta)=\phi_0(\lambda\zeta)$, where $\lambda$ is an
irrational rotation. The $m$ components $f^j U$, $0\le j<m$,
are pairwise disjoint. Each intermediate map is a conformal
isomorphism onto the next component. Write
\[
       \phi_j=f^j\phi_0,\qquad \psi_j=\phi_j^{-1},\qquad
       Q_j=(d\psi_j/\psi_j)^2 \qquad(0\le j<m).
\]
Choose $s\in(r,R)$ so that the oriented circles
$\gamma_j=\phi_j(s\T)$ avoid all critical values. They already
avoid the critical points, and $f$ takes each circle to the next
with degree one and the indicated orientation, cyclically. In
particular $f^*Q_{j+1}=Q_j$ near $\gamma_j$, with indices read
modulo $m$.

For a quadratic differential $q=q(z)\,dz^2$, let $|q|$ denote
the measure $|q(z)|\,dA(z)$. Both this measure and the one-form
$qX=q(z)X(z)\,dz$ obtained by contraction with a vector field are
intrinsic.

\begin{claim}\label{param:drift}
The following linear functional on parameter tangents is nonzero.
\[
       I(\dot f)=\frac{1}{2\pi i}\sum_{j=0}^{m-1}
                      \oint_{\gamma_j}Q_j\,\frac{\dot f}{Df}.
\]
\end{claim}
\begin{proof}
Suppose the functional vanishes. Choose infinity off the curves and
the critical set. With $Q_j(w)$ denoting the coefficient, set
\[
               q(z)=\frac{1}{2\pi i}\sum_{j=0}^{m-1}
                        \oint_{\gamma_j}\frac{Q_j(w)}{w-z}\,dw .
\]
The vector fields with coefficients $1,z,z^2$ all occur as
$\dot f/Df$. The first three moments thus vanish, so $q(z)=O(z^{-4})$
at infinity. The coefficient $1/(z-c)$ is also allowed, giving
$q(c)=0$ at each critical point. Now $q\,dz^2$ is a quadratic
differential holomorphic off the curves, including at infinity.
The two germs on opposite sides of each $\gamma_j$ extend through
the curve and their difference, left minus right, is $Q_j$. Indeed
one can move the contour in the annular coordinate to either side
and apply the residue theorem. We continue to write $q$ for the
differential.

In regular coordinates the pushforward is given by
\[
                 (f_*q)(z)=\sum_{f(w)=z}\frac{q(w)}{f'(w)^2}.
\]
All critical points are simple by the choice of $\mathcal B$.
At each one separately use coordinates with $f(u)=u^2$. The sum for
the two branches is $(q(u)+q(-u))/(4u^2)$ in these coordinates.
Since $q(0)=0$, the result is holomorphic at the critical value.
For the inverse branch $g$ carrying a small arc of
$\gamma_{j+1}$ back to $\gamma_j$, the jump in the pushforward
is $g^*Q_j=Q_{j+1}$. The map preserves the two oriented sides
locally. No other branch contributes a jump, since on the union of
the circles $f$ is bijective. Consequently $f_*q-q$ is holomorphic on the sphere and
vanishes.

The two holomorphic extensions at each circle are locally bounded,
and the circles have zero area. On regular sheets, change of
variables and the triangle inequality therefore give
$f_*|q|\ge |f_*q|=|q|$ as finite measures. Equality follows by
total mass. Take the union $W$ of the images of a common relatively
compact concentric subannulus under the $\phi_j$. Since
$f(W)=W$ we have
\[
         |q|\left(\left(\bigcup_{n\ge0} f^{-n}W\right)
                           \setminus W\right)=0 .
\]
Consider a component of $\sph\setminus\bigcup_j\gamma_j$ that
meets $J$. It contains an open disk meeting $J$ and disjoint
from $\ov W$.
Some positive iterate maps an open part of that disk into $W$ by
Montel's theorem. Thus $q$ vanishes identically in this component.
Both sides of each $\gamma_j$ are
adjacent to such components. Indeed, in the annular parametrization
follow a radius towards each end. Any accumulation point at the end
is on the boundary of the Fatou component and lies on none of the
curves. It therefore belongs to the same complementary component
as the radial segment leading to that end. This proves that all
jumps vanish, contrary to $Q_j\ne0$.
\end{proof}

\begin{proposition}\label{param:attract}
For every $f\in\mathcal B$, all points of $F(f)$ tend to
attracting cycles.
\end{proposition}
\begin{proof}
Suppose a rotation annulus exists. By Claim~\ref{param:drift}
choose a holomorphic disk $\tau\mapsto g_\tau$ in the full ball
$\mathcal B$ with $g_0=f$ and $I(\dot g)\ne0$, where
$\dot g=\partial_\tau g_\tau|_{\tau=0}$. Put $Y=\dot g/Df$.
On $\gamma_0$ the chain rule gives
\[
        \frac{\left.\partial_\tau g_\tau^{mN}\right|_{\tau=0}}{Df^{mN}}
                        =\sum_{j=0}^{mN-1}(f^j)^*Y.
\]
Contract with $Q_0$ and integrate. Since $f^j$ takes
$\gamma_0$ bijectively to $\gamma_{j\bmod m}$ preserving
orientation and $(f^j)^*Q_{j\bmod m}=Q_0$, we obtain
\[
     \frac1{2\pi i}\oint_{\gamma_0}
            Q_0\,\frac{\left.\partial_\tau g_\tau^{mN}\right|_{\tau=0}}
                           {Df^{mN}}
                      =N I(\dot g).
\]
The integral on the left stays bounded. Let $a,b$ be the minimum
and maximum of the derivative norm of $\phi_0$ on $s\T$, from
plane to spherical length. Then $0<a\le b<\infty$ and
$|(f^{mN})^\#|\ge a/b$ on $\gamma_0$ by conjugacy to rotations.
The positive distance from $\gamma_0$ to $J(f)$ and
\eqref{param:hausdorff} give one parameter disk on which
$\tau\mapsto g_\tau^{mN}(z)$, for all $z\in\gamma_0$ and $N\ge1$,
omit the same three moving Julia labels by complete invariance.
Normalize these labels to $0,1,\infty$ by moving M\"obius maps.
Montel's theorem bounds the spherical parameter derivatives at zero
uniformly, and undoing the normalization preserves a uniform bound
by smoothness on the compact sphere. Since $\gamma_0$ and $Q_0$
are fixed, this proves the asserted bound on the integral, contrary
to $I(\dot g)\ne0$ as $N\to\infty$.
Lemmas~\ref{param:wandering} and~\ref{param:periodic}
give the conclusion.
\end{proof}

\subsection{The data in the attracting basins}

Write $b$ for the parameter in $\mathcal B$ and $b_*$ for a
generic point. No multiplier at $b_*$ vanishes, since no critical
point is periodic. For each attracting cycle of period $p$ let
$a_j(b)$, $0\le j<p$, be its points in cyclic order. Its multiplier
$\lambda_b$ satisfies $0<|\lambda_b|<1$ near $b_*$. Choose linearizing
coordinates $L_{j,b}$, holomorphic also in $b$, so that
\[
       L_{j+1,b} f_b=L_{j,b}\quad(0\le j<p-1),\qquad
       L_{0,b} f_b=\lambda_b L_{p-1,b}
\]
near the respective points. In a coordinate centered at $a_0(b)$,
the return $G_b$ has the form $\lambda_b z+O(z^2)$. The functions
$\lambda_b^{-n}G_b^n(z)$ converge on a uniform small disk. Indeed
shrink the ball about $b_*$ so that, for each cycle, we can take
$\sup_b|\lambda_b|<\kappa<1$ with $\kappa^2<\inf_b|\lambda_b|$.
Then $|G_b(z)|\le\kappa|z|$ near zero, so successive differences
are bounded by $C|\lambda_b|^{-n-1}\kappa^{2n}|z|^2$. The limit
has derivative one at the center and gives $L_{0,b}$. The remaining
coordinates follow by the regular local inverses along the cycle.

On the sphere take disks about the cycle points, of common
small radius in the $L_{j,b_*}$ coordinates of each cycle.
Choose their closures disjoint, in the domain of the coordinate
identities and away from critical points. Avoid the countably
many radii that would put a critical orbit point on the boundary.
Their union $X_{b_*}$ is forward invariant. For each attracted critical
label $c_i$ let $n_i\ge1$ be its first entry time and $j_i$
its phase on entry. Record
\[
                 \ell_i(b)=L_{j_i,b}(f_b^{n_i} c_i(b)).
\]
The records are nonzero at $b_*$ since a critical orbit landing
on a cycle would repeat. They remain nonzero nearby. For one label
$i_0$ per attracting cycle multiply all the coordinates of that
cycle by $\ell_{i_0}(b_*)/\ell_{i_0}(b)$, fixing its record.
Keep the notation $L_{j,b}$ and $\ell_i(b)$ for the rescaled data.
Use the same disk radii in these coordinates and denote the union
by $X_b$. All first entry times and phases persist on a common ball.
One need only check finitely many points up to first entry,
since $X_b$ is forward invariant and only attracted labels can enter.

The remaining records and the cycle multipliers give a list
$\mathcal P$ of exactly $k$ holomorphic functions, as every
attracting cycle has at least one label. If there are no such
cycles, $X_b$ and the list are empty.

\subsection{A deformation with constant basin data}

In that neighborhood choose an open subball on which $D\mathcal P$
has maximal rank $r$, and in it choose a generic parameter $b_0$.
The first parameter $b_*$ fixed the radii and normalization.
Choosing $b_0$ now avoids any genericity requirement on a prescribed
level set. Keep the coordinates, labels and records defined near
$b_*$ and put $f=f_{b_0}$. By the constant rank theorem the local level set
$\{\mathcal P(b)=\mathcal P(b_0)\}$ is a complex manifold of dimension
\begin{equation}\label{param:fibre}
                    2d+1-r\ \ge\ 2d+1-k>3
\end{equation}
by \eqref{param:count}. Indeed $r$ independent components can be
taken as part of a coordinate system, and the remaining ones are
constant on their local fibers. The sections $Z\circ f-Df\,Z$
with $Z$ a holomorphic vector field on the sphere span a space of
dimension at most three. Choose a holomorphic disk $b(t)$ in the
level set with $b(0)=b_0$ such that the tangent $\dot f$ to
$f_{b(t)}$ is outside this space. From now on write $f_t,X_t,L_{j,t}$
and $c_i(t)$ for the data restricted to this disk.

\begin{proposition}\label{en:motion}
After restriction to a smaller disk there is a holomorphic motion
$h_t$ of the sphere by homeomorphisms, based at zero, satisfying
$h_t f=f_t h_t$. Its velocity $X=\partial_t h_t|_{t=0}$ is
continuous with $\dbar X\in L^\infty$ on the sphere, and is
holomorphic on $F$.
\end{proposition}
\begin{proof}
In each disk of $X_0$ define $h_t^0=L_{j,t}^{-1} L_{j,0}$.
Since the multipliers are fixed this conjugates $f$ on $X_0$ to
$f_t$ on $X_t$. The constancy of the records matches the critical
orbits at first entry. For every $j\ge n_i$ it follows by iteration
that $h_t^0(f^j c_i)=f_t^j c_i(t)$. Before $n_i$ the corresponding
points lie outside the disks on both sides. Unattracted labels never
enter. Hence on the same parameter disk, for every integer $l\ge1$,
\begin{equation}\label{param:orbitlabels}
 h_t^0\left(X_0\cap\bigcup_{j=1}^{l} f^j\CC\right)
       =X_t\cap\bigcup_{j=1}^{l} f_t^j\Crit(f_t).
\end{equation}
In fact for $w\in X_0$ and $1\le j\le l$, we have
$h_t^0(w)=f_t^j c_i(t)$ if and only if $w=f^j c_i$.
To recover equality at the base point use injectivity of $h_t^0$
for labels already inside the disks.

\sub{Lifting to a dense invariant set}
Suppose $F$ is nonempty and put
\[
                  E=F\setminus\bigcup_{a,b\ge0}f^{-b}(f^a\CC).
\]
This set is forward invariant and dense in the sphere, since $F$
is open and dense and the deleted set is countable.
For each $z\in E$ take $l$ large enough that $f^l z\in X_0$.
The equation
\[
                    f_t^l(y)=h_t^0(f^l z)
\]
has only simple roots throughout the parameter disk by
\eqref{param:orbitlabels}. Indeed the critical values of $f_t^l$
are exactly $\bigcup_{j=1}^l f_t^j\Crit(f_t)$ by the chain rule
and surjectivity. The chosen target avoids this entire set.
The graph of the roots projects properly to the parameter disk
by compactness of the sphere. Thus it is a finite covering, trivial
by simple connectivity. Take the section $h_t(z)$ starting at $z$.
The same disk works for every $z,l$, without any uniform separation
of roots. Applying $f_t$ to the equation gives the equation at
time $l+1$ for the same section, by the conjugacy on $X_0$.
Consequently $f_t h_t(z)$ solves the equation at time $l$ for
$fz$ and starts at $fz$. By uniqueness it equals $h_t(fz)$.
On $E\cap X_0$ the section agrees with $h_t^0$ by the same argument.
At a common late time two distinct points either have distinct targets for all
parameters or lie on distinct sections of the same covering. Thus
the motion is injective. If $F$ is empty use the Julia motion of
Lemma~\ref{param:earlymotion} on the parameter disk.

\sub{Extension and differentiation}
Lemma~\ref{param:closure} extends the motion injectively to the
sphere. Continuity extends the conjugacy equation. By homotopy to the
identity each $h_t$ has degree one and is thus a homeomorphism
onto the sphere. It agrees with $h_t^0$ on $X_0$ by continuity.

The extension also respects the labels deleted in the lifting
argument. A conjugacy by a homeomorphism preserves local degree.
Thus $h_t(c_i)$ is a critical point of $f_t$, and it equals
$c_i(t)$ by continuity and the distinctness of the critical
labels on the connected parameter disk. Consequently
\[
 f^b x=f^a c_i\quad\Longrightarrow\quad
 f_t^b h_t(x)=f_t^a c_i(t) \qquad(a,b\ge0).
\]
Even at a multiple root of this equation the trajectory $h_t(x)$
is holomorphic by Lemma~\ref{param:closure}.

The velocity $X$ is a continuous vector field, by joint continuity
and the Cauchy integral formula on small parameter circles in local
charts. Differentiating the conjugacy gives
\begin{equation}\label{param:infconj}
                     X\circ f-Df\,X=\dot f .
\end{equation}
Here the parameter derivative is taken at each fixed source point.
In particular $X(c_i)=c_i'(0)$ and $X(f c_i)=\dot f(c_i)$.
Equation~\eqref{param:infconj} holds at precritical points by the
same differentiation of the conjugacy.

We bound the distributional derivative $\dbar X$ directly.
In a plane coordinate, postcompose the motion with the unique
M\"obius map taking the moving labels of $0,1,\infty$ back to their
base positions. This map depends holomorphically on $t$ and adds a
holomorphic vector field to the velocity. Denote the new motion by
$H_t$ and its velocity by $V$. For distinct finite $x,y,z$,
\[
             Q(t)=\frac{H_t(y)-H_t(x)}{H_t(z)-H_t(x)}
\]
is holomorphic and omits $0,1,\infty$. When $1/4\le|Q(0)|\le4$ its
derivative at zero is uniformly bounded. Indeed Montel's theorem
bounds the spherical derivatives there, and $|Q(0)|\le4$ converts
this to the Euclidean bound. Differentiating and
dividing by $Q(0)$ gives
\[
       \left|\frac{V(y)-V(x)}{y-x}
                -\frac{V(z)-V(x)}{z-x}\right|\le C .
\]
Take $y=x+s$, $z=x+is$ for real $s>0$. The estimate is preserved
under convolution with a smooth probability density of small support
by translating the three arguments together. For the smoothed
field $V_\epsilon$ the difference of the two quotients tends as
$s\downarrow0$ to $\partial_1 V_\epsilon+i\partial_2 V_\epsilon
=2\dbar V_\epsilon$. Thus for every compactly supported smooth
test function $\chi$, passage to the limit gives
$|\langle\dbar V,\chi\rangle|\le (C/2)\|\chi\|_1$ and hence
$\dbar V\in L^\infty$.
Working in a second plane chart gives it on the sphere.

Finally $X$ is holomorphic on $X_0$ by the formula for $h_t^0$.
By \eqref{param:infconj} it is holomorphic on each successive
preimage away from critical points, and continuity makes these
points removable. These preimages exhaust $F$ by
Proposition~\ref{param:attract}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{en:reduction}]
Use Proposition~\ref{en:motion} with the disk chosen by
\eqref{param:fibre}.
The differential $\nu=\dbar X$ vanishes on $F$. It is nonzero,
since $\dbar X=0$ would make $X$ holomorphic on the sphere, contrary
to \eqref{param:infconj} and the choice of $\dot f$.
Take $\dbar$ in \eqref{param:infconj} on a small regular disk
on which $f$ is injective with inverse Jacobian bounded by $C$.
Indeed, for local smoothings of $X$ on the target, we have
\[
 \int_D |(\dbar X_\epsilon-\nu)\circ f|\,dA
             \le C\int_{fD}|\dbar X_\epsilon-\nu|\,dA\to0
\]
on each smaller disk $D$, and $\dbar f=0$. Thus
$(\nu\circ f)\ov{f'}=f'\nu$ in distributions on the regular set
and hence almost everywhere on the sphere.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{en:main}]
Openness and expansion are given by Proposition~\ref{en:expansion}.
If density failed, take the map in Theorem~\ref{en:reduction}.
Normalize the nonzero Julia field. By Theorem~\ref{ind:regular}
it is regular on an open set. The finite singular set and the
count following \eqref{cl:index} put all critical values and
their forward images in a set of four points. Thus every critical
orbit repeats, contrary to the choice of the map.
\end{proof}

\clearpage
\topic{Supplementary proofs}
\appendix
\section{Two forms of the Beltrami equation}\label{app:qc}
\running{THE BELTRAMI EQUATION}
\subsection{Proof of \texorpdfstring{\hyperref[qc:integration]{Proposition~\ref*{qc:integration}}}{the integration theorem}}\label{app:integration}
\begin{proof}
First let $\beta$ be smooth of compact support in $\C$. Let
$\mathfrak C u$ denote the Cauchy transform, with kernel
$1/(\pi z)$, and let $S=\partial\mathfrak C$. For smooth, compactly
supported $u$, the transform $\mathfrak C u$ is smooth,
$\dbar\mathfrak C u=u$ by the Cauchy integral formula, and
$S u=O(|z|^{-2})$ near infinity. Thus $S u\in L^2$. Taking
Fourier transforms in $\dbar(Su)=\partial u$ shows that off
frequency zero the multiplier of $S$ is the ratio of the
multipliers of $\partial$ and $\dbar$, of modulus one. No
$L^2$ term can be supported at frequency zero. By Plancherel
and density $S$ extends isometrically to $L^2(\C)$. For
compactly supported $L^2$ data the identities for $\mathfrak C$
pass to distributions by approximation with common compact
support and local integrability of the kernel.
For each smooth compactly supported $b$ solve
\[
                u=b+\beta S u
\]
in $L^2$ by contraction. The solution is supported in
$\supp b\cup\supp\beta$ and is smooth. In detail, subtract
the equation from its translate and divide by the translation
length. The difference quotient of $u$ satisfies the same
equation with a uniformly bounded $L^2$ right side, by boundedness
of the difference quotients of $b,\beta$ and translation
invariance of $S$. Weak compactness gives the first derivatives.
Differentiating and repeating proves all Sobolev bounds and hence
smoothness.

Taking $b=\beta$ gives
$H(z)=z+\mathfrak C u(z)$ solving the desired equation. Taking
$b=\partial\beta$ gives $w=\mathfrak C u$ solving
$(\dbar-\beta\partial)w=\partial\beta$. Both $\partial H$
and $e^w$ solve
$(\dbar-\beta\partial)v=(\partial\beta)v$. Thus
$Q=e^{-w}\partial H-1$ solves the homogeneous Beltrami equation
and is holomorphic near infinity with $Q=O(1/z)$. We have
$\|\partial Q\|_2=\|\dbar Q\|_2$, by applying Plancherel to
smooth cutoffs at radius $R$ with derivatives $O(1/R)$ and
letting $R\to\infty$. Since $k<1$, both derivatives vanish.
Consequently $\partial H=e^w$ has no zeros and $H$ is a local
orientation-preserving diffeomorphism. It extends near infinity
by $H(z)=z+O(1/z)$, hence is a diffeomorphism of the sphere by
the covering property. A M\"obius postcomposition gives any
required normalization.

\sub{Compactness and passage to measurable data}
For these diffeomorphisms the ratio of the singular values of
the derivative is at most $(1+k)/(1-k)$. Thus both the maps
and their inverses have uniformly bounded Dirichlet integral on
the sphere by the area formula. This gives equicontinuity in the
presence of the normalization. Indeed, take concentric circles of
radii $r<t<r_0$ in a rotation chart, with $r_0$ so small that
the closed outer disk contains at most one normalized point.
For the spherical length $\ell(t)$ of the image circle,
Cauchy--Schwarz gives
\[
               \int_r^{r_0}\ell(t)^2\,\frac{dt}{t}
                       \le C\int_{\sph}|DH|^2\,dA_\#\le C_k.
\]
Some image circle has length $O_k(1/\sqrt{\log(r_0/r)})$.
The image of the inner disk lies on its small side, since the
opposite side contains at least two of the prescribed images
and their separation is fixed. Indeed the complement of a
sufficiently small ball containing the curve is connected and
can belong only to that opposite side. The same proof applies
to the inverses. Hence simultaneous uniform limits are mutually
inverse homeomorphisms.

Approximate the measurable coefficient almost everywhere by smooth
compactly supported coefficients $\beta_j$ with the same bound,
using cutoffs and convolution in the plane. Take a uniform limit
$H$ of the normalized solutions $H_j$ with inverses. On smaller
coordinate disks with all images in a compact subset of one chart,
local weak $W^{1,2}$ compactness follows from the energy bound.
The equation passes to the limit since the coefficients converge
strongly in $L^2$ there. The limits are orientation preserving,
for instance by invariance of degree under uniform approximation.

\sub{Conformal transitions}
We verify this point without assuming a chain rule for two weak
solutions. Let $g$ be as in the statement. On compact coordinate
subdisks of the image of $H$, use smooth changes of variable by
$H_j^{-1}$. For large $j$ the corresponding inverse images lie
in a common compact subset $K$ of the original chart. On smaller
disks where $g$ has values in a bounded plane chart we obtain
\[
 \int |\dbar(gH_j^{-1})|^2\,dA
       \le \frac{1}{1-k^2}
          \int_K |\partial g|^2\,|\beta-\beta_j|^2\,dA
       \longrightarrow 0 .
\]
Indeed the inverse derivative formula gives
$(g_{\bar z}-\beta_jg_z)(H_j)_z/\Jac H_j$ before the change
of variables. The formula for smooth diffeomorphisms with a
Sobolev outer function follows by smooth approximation on compact
sets. Uniform convergence and the distributional Cauchy--Riemann
equations now make $gH^{-1}$ holomorphic. This proves uniqueness
by the normalization, since a holomorphic homeomorphism of the
sphere is M\"obius. The same compactness and weak passage apply
to the solutions for varying measurable coefficients with a
common bound. Indeed the modulus of continuity and the energy
bounds pass from the approximations, the latter by weak lower
semicontinuity in local charts. Uniqueness identifies every
subsequential limit when the coefficients converge in measure.
\end{proof}

\subsection{Proof of \texorpdfstring{\hyperref[op:straight]{Lemma~\ref*{op:straight}}}{the rectangle lemma}}\label{app:straight}

The notation $R_s$ is that of Section~\ref{op:sec}. In particular
the horizontal step $d$ can be arbitrarily small compared with
the margin $r$.
\begin{proof}
The assertion is immediate if $\epsilon=0$. Take a smooth
nonnegative cutoff $\chi$ supported in $(-X/3,X/3)$, equal to one
on $[-X/4,X/4]$, with bounded first derivative. For $z\in R_r$
and $m\in\Z$ with $|\re z+md|\le X/2$ we can use $P^m$ on
$D(z,r/4)$. Negative steps use the unique inverse within
$2\epsilon|d|$ of $w-d$ at $w$, given by Rouch\'e's theorem
with the available margin. Indeed the ideal centers from $z$ to
$z+md$ have margin at least $r$, and the sum of the step errors
is at most $2\epsilon|md|=O(\epsilon)$. Thus the errors in the
values and derivatives at $z$ relative to the translations by
$md$ are respectively $O(\epsilon)$ and $O(\epsilon/r)$.
Define
\[
     \Theta(z)=
     \frac{\sum_m\chi(\re P^m z)\,(P^m z-md)}
          {\sum_m\chi(\re P^m z)} .
\]

Here the sums run over the indicated range of indices. Terms
near its endpoints vanish on neighborhoods, so $\Theta$ is
smooth. The denominator is $\gtrsim1/|d|$ and there are
$O(1/|d|)$ terms. Differentiating the formula for $\Theta-\id$
gives
\[
           |\Theta-\id|\le C\epsilon,\qquad
           \|D\Theta-I\|\le C\epsilon/r .
\]
By convexity and the boundary margin this is a diffeomorphism
onto an image containing $R_{2r}$. On $R_{2r}$ reindexing gives
$\Theta(Pz)=\Theta(z)+d$ exactly, since the local inverse used
on the overlap is unique.

Let $\beta$ be the complex dilatation of $\Theta^{-1}$ on
$R_{2r}$. It has norm $O(\epsilon/r)$ and is periodic with
period $d$ on $R_{9r/4}$, by the holomorphic postcomposition
in $\Theta^{-1}(w+d)=P(\Theta^{-1}w)$ there. Extend it from
a centered period cell to all horizontal lines at
$|\im w|<Y-9r/4$ by periodicity, use zero elsewhere up to
heights $\pm M/2$ with fixed $M>2Y$, and then extend with
period $iM$. This agrees with the original coefficient on
$R_{5r/2}$ by translating one period at a time.

For uniform estimates on the resulting thin torus, take
normalized area in the $L^2$ norm. Given $w\in L^2$ with
mean $w_0$, solve $\dbar u=w-w_0$ with mean zero by Fourier
series and put
\[
        H(z)=z+w_0(\bar z-z)+u(z),\qquad
        S w=-w_0+\partial u.
\]
Then $H(z+d)=H(z)+d$ almost everywhere, and in the weak sense
$\dbar H=w$ and $\partial H=1+Sw$.
The operator $S$ is isometric, by the unit modulus of the
ratio of the two derivative multipliers on each nonconstant
mode. Also $\|u\|_2+\|\nabla u\|_2\lesssim\|w\|_2$ uniformly,
since the shortest nonzero dual frequency is at least $1/M$
in the convention with exponent $2\pi i$. Solve
$w=\beta(1+S w)$ by contraction. We get
$\|w\|_2\le 2\|\beta\|_\infty$. A fixed bounded rectangle in the
plane meets at most $C/|d|$ cells. The ordinary area integral of
$|u|^2$ on each cell is $|d|M\|u\|_2^2$, and $|w_0|\le\|w\|_2$.
Thus $\|H-\id\|_{L^2}=O(\epsilon/r)$ on this rectangle, for
ordinary area.

On $R_{3r}$ put $\Psi=H\circ\Theta$. On $\Theta(R_{3r})\subset R_{5r/2}$
the maps $H$ and $T=\Theta^{-1}$ solve the same equation. Hence
\[
     (\dbar\Psi)\circ T
         =\frac{H_{\bar w}T_w-H_wT_{\bar w}}{\Jac T}=0
                   \qquad\text{almost everywhere}.
\]
The chain rule follows by smooth approximation in $W^{1,2}$ on
compact sets, since $T$ is a smooth diffeomorphism. Thus $\Psi$
has a holomorphic representative. On $R_{5r}$ we have
$Pz\in R_{4r}$. Both the nonconstant holomorphic map $P$ and
the diffeomorphism $\Theta$ pull null sets back to null sets.
Hence the translation law for $H$ and the identity for $\Theta$
give \eqref{op:straightid} first almost everywhere, then everywhere.
The $L^2$ norm of $\Psi-\id$ on $R_{3r}$ is $O(\epsilon/r)$
by change of variables. The mean
value and Cauchy estimates on disks of radii comparable to $r$
give \eqref{op:straightbound}. Convexity gives univalence and
the boundary margin gives the asserted image containment.
\end{proof}

\section{Green functions and boundary limits}\label{app:green}
\running{GREEN FUNCTIONS AND BOUNDARY LIMITS}
\subsection{Proof of \texorpdfstring{\hyperref[en:green]{Lemma~\ref*{en:green}}}{the Green function estimates}}\label{app:potential}

We first derive a local mass estimate from uniform perfectness.
\begin{lemma}\label{en:power}
For each $a\in U^c$ in a uniformly thick family and each sufficiently
small $r>0$, the set $U^c\cap\ov{D_\#(a,r)}$ supports a probability
measure $\mu$ satisfying
\[
              \mu(D_\#(z,t))\le C(t/r)^\alpha,\qquad t>0,
\]
with uniform $0<\alpha<1$ and $C$.
\end{lemma}
\begin{proof}
Take the center and another complementary point supplied by uniform
perfectness at scale $r/2$. About each put a closed ball of radius
$\tau r$, with $\tau=\theta/16$ and $\theta<1$.
The balls lie in the parent and have mutual distance at least
$\tau r$. Repeat and split mass equally. At level $j$ the balls
have separation at least $\tau^j r$ and mass $2^{-j}$ each.
A ball of radius at most $\tau^j r$ meets boundedly many of them,
by area comparison. This proves the claim with
$\alpha=\log 2/\log(1/\tau)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{en:green}]
Write $r=\delta_U(x)$ and $d=d_\#(z,x)$. Fix $r_0>0$ small
enough for Lemma~\ref{en:power}. At a nearest point of
$U^c$ take the measure from Lemma~\ref{en:power} at scale
$\min(r,r_0/2)\asymp r$. It is supported within distance $2r$
of $x$. Writing $\log^+ s=\max(\log s,0)$ and using $[z,w]\ge (2/\pi)d_\#(z,w)$, we have uniformly in $z$
\[
 \int\log^+\frac r{[z,w]}\,d\mu(w)
 =\int_0^\infty\mu\{w:[z,w]<re^{-t}\}\,dt\le C.
\]
The function
\[
 B(z)=C_0+\int\log\frac{[z,w]}{[z,x]}\,d\mu(w)
\]
is harmonic off $x$ in $U$, with the prescribed logarithmic
part. Indeed in a plane chart the nonharmonic terms of the two
chordal logarithms cancel. If $[z,x]\le4r$ the integral estimate
gives $B\ge C_0-C-\log4$. Otherwise $[z,w]\ge [z,x]/2$ on the
support. Take $C_0$ large enough. The covering construction now
gives
\[
  G_U(x,z)\le B(z)\le C_0+\log(1+2r/[z,x]).
\]
These are the two upper estimates. For $0<d<r$ the inscribed
spherical disk gives $G_U(x,z)\ge\log(\tan r/\tan d)$, proving
the local lower estimate.

For the decay assertion take $b\in U^c$ with antipode $b'$,
$0<t<t_0$, and let $\nu$ be the measure of Lemma~\ref{en:power}
on $\ov D_\#(b,t)\cap U^c$. For sufficiently small $t_0$ the function
\[
          v(z)=M^{-1}\int\log\frac{4t[z,b']}{[z,w]}\,d\nu(w)
\]
is harmonic on $U\cap D_\#(b,12t)$ and satisfies
\[
       v\le1,\qquad v\ge c_0>0\ \text{on } D_\#(b,t),
            \qquad v\le0\ \text{on }\partial D_\#(b,12t).
\]
Choose $M$ sufficiently large using the integral bound above.
On the inner disk the denominator is at most $2t$ on the
support. On the outer circle it is at least $\sin(11t)$.
Let $\pi$ cover the component containing $x$.
Suppose $12t<d_\#(b,x)$ and set
$S=\sup_{D_\#(b,12t)}G_U(x,\cdot)$, finite by the upper bound.
On $\pi^{-1}(D_\#(b,12t))$ compare any finite subsum of the
covering series with $S(1-v\circ\pi)$. Both are harmonic there.
At boundary points in $\D$ the subsum is at most $S$ and
$v\circ\pi\le0$. At the unit circle the subsum tends to zero
while the majorant is nonnegative. The maximum principle and
passage to the full series give
\[
 \sup_{D_\#(b,t)}G_U(x,\cdot)
       \le (1-c_0)\sup_{D_\#(b,12t)}G_U(x,\cdot).
\]

Take $b$ nearest to $y$, and suppose $d=d_\#(x,y)\ge4\delta_U(y)$.
Starting at $t=2\delta_U(y)$, iterate as long as $12t\le c_1 d$,
where $c_1<1/4$ is fixed sufficiently small in terms of $t_0$.
On the largest disk used above the distance to $x$ is at least
$d/2$ and $\delta_U(x)\le d+\delta_U(y)$. Thus
\eqref{en:green-far} bounds the last supremum. If no iteration
is possible, use the same bound directly at $y$. By symmetry
we obtain for some $\nu_0>0$
\[
   G_U(x,y)\le C
       \left(\frac{\min(\delta_U(x),\delta_U(y))}{d}\right)^{\nu_0}
       \qquad \big(d\ge4\min(\delta_U(x),\delta_U(y))\big).
\]
This proves the boundary limit and \eqref{en:green-decay}.
\end{proof}

\subsection{Proof of \texorpdfstring{\hyperref[tr:radial-est]{Lemma~\ref*{tr:radial-est}}}{the radial estimates}}\label{app:radial}

\begin{proof}[Proof of Lemma~\ref{tr:radial-est}]
Fix a finite $y\notin g(\D)$, which exists by Liouville's theorem
applied to the inverse. Any branch of the logarithm $L=\log(g-y)$ is univalent
and its image is disjoint from all its nonzero $2\pi i\Z$
translates. Its area in a vertical strip of width $H$ is thus at
most $2\pi H$. By growth, distortion and the quarter theorem,
\[
 c_g(1-|z|)^2\le (1-|z|^2)|g'(z)|/4
               \le |g(z)-y|\le C_{g,y}(1-|z|)^{-2}.
\]
Consequently $\Area(L(t\D))=O(1+\log(1/(1-t)))$ and
\[
 \int_\D |L'|^2\sqrt{1-|z|}\,dA
       =\frac12\int_0^1\frac{\Area(L(t\D))}{\sqrt{1-t}}\,dt
       <\infty .
\]
For $1/2\le t<1$, Cauchy--Schwarz gives
\[
 \int_t^1 |L'(s e^{i\theta})|\,ds
 \le \sqrt{2}(1-t)^{1/4}
      \left(\int_{1/2}^1 |L'(s e^{i\theta})|^2\sqrt{1-s}\,ds
      \right)^{1/2}.
\]
The last factor belongs to $L^2(d\theta)$. Thus $L$ has finite
radial limits almost everywhere and converges to them in $L^1$.
Exponentiation gives the radial limits of $g$. Taking real means
of $L$ gives \eqref{tr:mean}. Continuity of the inverse
excludes interior limits.

On each such radius $g-y$ is bounded, so $|g'|=|g-y|\,|L'|$
has tail integral $O_\theta((1-t)^{1/4})$. Distortion on the
segment from $t$ to $(1+t)/2$ along this radius gives
$(1-t)|g'(te^{i\theta})|=O_\theta((1-t)^{1/4})$. The limit is
nontangential since points of modulus $t$ in a fixed approach
cone are at bounded hyperbolic distance from $te^{i\theta}$,
with image displacement $O((1-t)|g'(te^{i\theta})|)$ by distortion.

Now $2^{m/8}d_m\to0$, so infinitely many $m$ maximize this
quantity over their own tails. At each such $m$,
$d_k\le 2^{-(k-m)/8}d_m$ for $k\ge m$. Distortion bounds each
radial image length from $t_k$ to $t_{k+1}$ by an absolute
multiple of $d_k$. Summation and the quarter theorem prove
\eqref{tr:tail}.
\end{proof}

\section{Covering disks, inverse branches and energy pairings}\label{ap:disks}
\running{COVERING DISKS AND ENERGY PAIRINGS}

\subsection{Uniform thickness and covering disks}\label{extra:en:thick}
\begin{proof}[Proof of {\hyperref[en:thick]{Lemma~\ref*{en:thick}}}]
The inscribed ball gives $R_U\gtrsim\delta_U$. Suppose the
complements are uniformly perfect and write $r=\delta_U(x)$.
For small $r$ take a nearest complementary point, and two more about
that point at scales $r/4$ and $\theta r/16$. In $A(x,r)$ coordinates
the three points are bounded and separated. The normalized covers
in these coordinates have uniformly bounded derivatives at zero
by Montel's theorem after passing to convergent triples.
For $r$ bounded below, apply the same argument on the sphere with
the given triples. This proves $R_U\lesssim r$.

Conversely, failure of uniform perfectness would give, in rotated
coordinates centered at complementary points, round annuli
$a<|z|<b$ in $U$ with $b<1$ and $b/a\to\infty$.
At $|z|=\sqrt{ab}$ the boundary distance is comparable to $|z|$,
whereas the hyperbolic density of the annulus is
$O(1/(|z|\log(b/a)))$, by the logarithm covering.
Monotonicity contradicts \eqref{en:thickness}.
Passing to a component leaves the boundary distance unchanged at
its points. For an intersection, take the minimum of the boundary
distances and use monotonicity of $R_U$.

Along a path of spherical length $s$ from $x$,
the boundary distance is at most $\delta_U(x)+s$. Integration gives
(i), and integration on radial segments gives the small diameter in
(ii). By (i), the image of a fixed sufficiently small disk under
$\pi$ lies in the simply connected ball
$D_\#(x,\delta_U(x)/2)$. Each component of the inverse image of
this ball maps conformally onto it. This proves the asserted
univalence and the area bound.
\end{proof}

\subsection{An invariant set of zero length}\label{extra:en:repellers}
\begin{proof}[Proof of {\hyperref[en:repellers]{Lemma~\ref*{en:repellers}}}]
Enlarge $E$ by adding all critical points and one point of $J$.
For each $z\in E$ put one accumulation point of the sequence
$(f^jz)_{j\ge0}$ into a finite set $E'$, using the periodic tail
if the orbit is eventually periodic. A closed forward invariant
set missing $E'$ misses all the required orbits.
By Lemma~\ref{base:repelling} choose a point $a\in J\setminus K$
on a repelling cycle disjoint from the forward orbits starting
in $E'\cup\CC$. The whole cycle misses $K$. Take $T=f^k$
fixing $a$ and a small closed disk $\ov D$ about $a$ such
that $f^j\ov D$ misses $K\cup E'$
for $0\le j<k$. Choose $D$ so small that the inverse branch $g$
of $T$ fixing $a$ is strictly contracting and sends $\ov D$ into $D$.
The backward orbit of $a$ under $T$ is dense in $J$ by
Section~\ref{param:basics}. Take $y\ne a$ in this backward orbit in
$D$ and an inverse branch $u$ of $T^l$ taking $a$ to $y$. It exists
since the forward critical orbits avoid $a$. For large $m$ the maps
\[
                        g^{m+l},\qquad u g^m
\]
are inverse branches of $f^N$, $N=k(m+l)$, on a neighborhood of
$\ov D$. Their images of $\ov D$ are disjoint and compactly
contained in $D$. Their derivatives on $\ov D$ have modulus less
than $1/4$ in the disk coordinate.
Every intermediate image by $f^j$, $0\le j<N$, of either small
disk misses $K\cup E'$. For the part along $g$ this follows from the
choice of $D$. For the first $kl$ steps starting in $ug^m\ov D$
the images tend to the respective points $f^j y$ as $m\to\infty$.
None of these is in $K\cup E'$, since $f^{kl}y=a$.

Denote the branches by $g_0,g_1$. For each infinite word
$i_1i_2\ldots$ with letters in $\{0,1\}$ the nested disks
$g_{i_1}\cdots g_{i_l}(\ov D)$ shrink to a point. These points
form a compact set $K_0$ with $f^N K_0=K_0$, since $f^N$ deletes the
first letter. The sum of the diameters at depth $l$ is
$O(2^l4^{-l})$. Hence $K_0$ has zero one-dimensional Hausdorff
measure, which we call zero length. The periodic codes
give a dense set of repelling periodic points, so $K_0\subset J$.
Put $H=\bigcup_{0\le j<N} f^j K_0$. It remains to check uniform
perfectness. For each finite word the diameters of both children
of its coded compact set are at least a fixed fraction of the
parent diameter, by two-point distortion on a compact subset of
$D$ for the composed univalent inverse. Take the first nested
set at a given point of $K_0$ of diameter less than $r$. It
contains another point at distance at least half that diameter
from the given point. This proves uniform perfectness for $K_0$.
It passes to $H$ since the finitely many maps $f^j$, $j<N$, are
locally bi-Lipschitz near $K_0$. This last assertion follows from
univalence of $f^N$ on each of the two first-level disks. The
finite union $H$ is perfect and still has zero length. Every
nontrivial continuum has positive length, by projecting by the
distance from one of its points. Thus $H$ is totally disconnected.
\end{proof}

\subsection{One boundary measure for several domains}\label{extra:en:flux}
\begin{proof}[Proof of {\hyperref[en:flux]{Lemma~\ref*{en:flux}}}]
Suppose the family is nonempty and put $V=\bigcup_i V_i$.
This domain omits a disk by the condition on $\varphi_i(\rho\D)$,
so $G_V$ exists. For small $\epsilon>0$ let $W$ be the component
of $\{d_\#(\cdot,V^c)>\epsilon\}$ containing $c$. These domains
exhaust $V$ as $\epsilon\downarrow0$, by compact paths.
The complement before taking the component is a union of closed
balls of radius $\epsilon$ and is uniformly perfect for this fixed
$\epsilon$. By Lemmas~\ref{en:thick} and~\ref{en:green},
$G_W(c,\cdot)$ extends continuously by zero off $W$, away from the
pole. Call the extension $G$. It is subharmonic off $c$ by the
submean inequality at its zero boundary values. Hence
\[
                  \Delta_\#G=2\pi(\omega-\delta_c),
\]
where $\omega$ is a positive measure on $\partial W$ of mass one,
by testing against the constant one on the sphere. Thus
$u_i=G\circ\varphi_i$ is nonnegative subharmonic with
$\Delta u_i=2\pi\varphi_i^*\omega$ and vanishes on $\rho\D$.
For $t=(1+r)/2$, Poisson comparison and Jensen's formula give
\[
 \sup_{r\D}u_i\le \frac{t+r}{t-r}\frac1{2\pi}
          \int_0^{2\pi}u_i(te^{i\theta})\,d\theta
  \le \frac{t+r}{t-r}\log(1/\rho)\,\|\varphi_i^*\omega\|.
\]
Here the pullback of $\omega$ counts all local inverse branches.
In particular,
\[
    \sum_i\|\varphi_i^*\omega\|
       =\int\Big(\sum_i\#\varphi_i^{-1}(z)\Big)\,d\omega(z)
       \le M .
\]
Pass to the exhaustion limit and use monotonicity for $V_i$.
\end{proof}

\subsection{Uniform disks for inverse branches}\label{extra:rb:local}
\begin{proof}[Proof of {\hyperref[rb:local]{Lemma~\ref*{rb:local}}}]
If $d_\#(x_i,c)/\rho_i\to0$ for some critical point, then $c$ lies
in the same component of $U_i$ as $x_i$ and their hyperbolic
distance tends to zero by Lemma~\ref{en:thick}. In the early case
Schwarz--Pick for $f^i$ and the same lemma at $U_0$ contradict
\eqref{rb:clear}. In the late case $R_i(c)\asymp\rho_i$, again
contradicting \eqref{rb:clear}. Thus all the indicated derivatives
are nonzero.

Along a shortest arc from $x_i$ to $\partial U_i$, of length
$O(\rho_i)$, the derivative norm of $f$ is at most
$C |f^\#(x_i)|$. Indeed near a critical point of degree $e$ this norm
is comparable to the $(e-1)$-st power of the distance to the point,
and we have just bounded that distance from below at $x_i$.
Away from all critical points the assertion follows by compactness.
The far endpoint maps to $\partial U_{i-1}$ by $U_i=f^{-1}U_{i-1}$
and continuity. Thickness and \eqref{geom:SP} give
\[
           \beta\le
            \frac{\rho_i |f^\#(x_i)|}{\rho_{i-1}}\le 1
\]
for a fixed $\beta>0$, proving \eqref{rb:ratios}.

Use normalized universal covers of the marked components at each
step. The lifts of the arrows fixing zero are self-maps of $\D$
with derivative of modulus at least $\beta$ at zero. On a fixed
small disk they are univalent by Cauchy's estimates and preserve
that disk by Schwarz's lemma. The covering maps are univalent on
the same disk after restriction, by Lemma~\ref{en:thick}.
Thus all compositions are univalent there in the cover coordinates.
Applying the quarter theorem and distortion on smaller disks,
or Lemma~\ref{geom:distortion} to the physical charts, gives the
assertions on the spherical disks, with radii reduced by uniform
factors so the forward and inverse estimates both hold.
For example the chart at $x_i$ from the fixed small disk has
derivative norm $\rho_i$ at zero and its composition with $f^{i-j}$
has derivative norm $\rho_i |(f^{i-j})^\#(x_i)|$. The latter
composition still omits the separated triple outside $U_j$.

The actual inverse relations follow by uniqueness of the germ and
the identity theorem, since $w_{i-j}\ge w_i$. Finally the image of
$B(x_0,\kappa w_i/2)$ under $I_i$ contains $B(x_i,c_1\rho_i)$ for
some fixed $c_1>0$. If $(d_i+w_i)/\rho_i$ were arbitrarily small,
a closed ball about $x_0$ of radius $c_2\rho_i$, with $c_2$ a
sufficiently small fixed positive constant, would be mapped strictly
inside itself by $f^i$. Here $i>0$ and we can make the ball
proper using the uniform upper bound on the radii. This proves
\eqref{rb:actual}.
\end{proof}

\subsection{Pairing Green functions with boundary charges}\label{extra:rb:pair}
\begin{proof}[Proof of {\hyperref[rb:pair]{Lemma~\ref*{rb:pair}}}]
Write $G=G_X(z,\cdot)$. For $t>0$ the domains $\{G>t\}$ are
relatively compact, connected by the maximum principle, and
smooth at regular heights. Their Green functions extended by
zero are $(G-t)_+$. At regular heights Green's formula gives
\[
       -\Delta (G-t)_+/(2\pi)=\delta_z-\omega_{\{G>t\},z}.
\]
As regular $t$ decrease to $M\ge0$, the functions converge in
$L^1$. The identity determines a unique weak limit of the probability
measures. We take this limit as the definition of harmonic measure
for the limiting domain, using the component of $X$ at $z$ when
$M=0$. It is supported on the boundary, since compact subsets of
the domain eventually lie inside the exhausting domains. For a
function continuous on the closure and subharmonic in the domain,
the submean inequality on the regular domains passes to the limit.
Thus its integral is at least its value at the pole, with equality
for harmonic functions by changing sign.
Subtraction gives both charge identities.

If a continuous $u$ has $-\Delta u/(2\pi)=\nu$ a finite signed
measure, it has finite energy and $\langle u,v\rangle=\int v\,d\nu$
for continuous $v$ of finite energy. Indeed average $u$ over
rotations with a smooth probability density supported near the
identity. The averages converge uniformly and their charges are
the same averages of $\nu$, bounded in total variation. By
integration by parts the energy of a difference of averages is
bounded by its supremum norm times twice the variation of $\nu$.
Hence convergence holds in energy as well. Test first with smooth
$v$ and then approximate $v$ by rotation averages, which converge
uniformly and in $W^{1,2}$ by strong continuity of rotations.
Taking each function itself as test gives the two energy formulas.
For \eqref{rb:chargesdiff} use harmonicity of $u$ on $Y$ after
filling in the singularity, and vanishing on $\partial X$.
\end{proof}

\section{Fatou components on the parameter ball}\label{ap:components}
\running{FATOU COMPONENTS ON THE PARAMETER BALL}
Throughout this appendix we work on the ball $\mathcal B$ of
Section~\ref{en:parameter} and use its restrictions on periodic points.

\subsection{Infinitesimal deformations on a wandering orbit}\label{extra:param:wandering}
\begin{proof}[Proof of {\hyperref[param:wandering]{Lemma~\ref*{param:wandering}}}]
Suppose $U_n=f^n U_0$ are pairwise disjoint components. After
discarding a finite initial segment, none contains a critical point,
so the successive maps are finite coverings. We first prove that all
these components are simply connected. If a loop in one component
were essential, its successive images would remain essential
by covering space lifting. Take a compact connected neighborhood
$E$ of the loop in that component. The spherical diameters of
$E_n=f^n E$ tend to zero. Otherwise normality on the starting
component would give a nonconstant subsequential limit. By local
inversion the images of the component along this subsequence
would eventually contain the same open set, contrary to
disjointness.

By Lemma~\ref{en:fill} we have $f(\widehat E_n)\subset
\widehat E_{n+1}$ for large $n$. Fix such an $n$. The spherical
diameter of $f^j(\widehat E_n)$ is at most $2\diam_\# E_{n+j}$
and tends to zero. Thus every sequence with $j\to\infty$ has
a subsequence converging uniformly to a constant on $\widehat E_n$.
Its interior belongs to the Fatou set, as does its boundary in $E_n$.
By connectedness the entire filled set lies in the current
Fatou component. By openness the image loop lies in a component
of the interior of the filled set. Each such component is simply
connected by the filling criterion of Section~\ref{en:geometry},
so the loop contracts, a contradiction.
The successive coverings are therefore conformal isomorphisms.

\sub{An infinitesimal deformation on a wandering orbit}
Choose infinity in $U_1$, so $U_0$ is bounded, and a conformal
isomorphism $g\colon\D\to U_0$. For each bounded Beltrami
differential $\omega$ on $\D$, transport it by $g$ and the
successive isomorphisms to the disjoint components $U_n$.
On every orbit that enters their union pull back the prescribed
field from its first entry, and set the field to zero elsewhere.
This gives a bounded measurable invariant differential $\nu$,
depending linearly on $\omega$. Values on the countable set of
precritical points do not affect this construction.

We use a linear solution $V$ of $\dbar V=\nu$ on the sphere.
Use a fixed smooth partition of unity to split $\nu$ into two terms
supported in compact subsets of plane charts. For each term,
written $\nu_1$ in its chart, take the
vector field with coefficient
\[
              V_1(z)=\frac1\pi\int_{\C}
                             \frac{\nu_1(w)}{z-w}\,dA(w).
\]
It is holomorphic near infinity and $O(1/z)$ there, so extends as a
vector field. The distributional identity
$\dbar(1/(\pi z))=\delta_0$ gives the equation after the two fields
are added. On compact subsets of every chart $V$ has modulus of
continuity $O(r(1+|\log r|))$. For the integral, use local
integrability within distance $2r$ of either point and integrate
$Cr/|z-w|^2$ on the rest of the bounded support.

The section
\[
                        V\circ f-Df\,V
\]
is holomorphic. On regular neighborhoods its distributional
$\dbar$ is $(\nu\circ f)\ov{f'}-f'\nu=0$. For the chain rule
smooth the fields locally by convolution. The smoothings converge
uniformly on compacta and their $\dbar$ derivatives converge in
local $L^1$. The latter convergence holds also after composition
with $f$, by change of variables on disks with bounded inverse
Jacobian. This proves the identity in distributions. A continuous
coefficient with zero distributional $\dbar$ is holomorphic, by
local uniform convergence of its holomorphic smoothings. Across
the critical points use continuity and removability. We have
obtained a linear map from the $\omega$'s to a space of dimension
$2d+1$.

\sub{The kernel and its moments}
If the section vanishes, then
$V\circ f^n=Df^n\,V$. At each point where $V\ne0$, the spherical
derivatives of all iterates are locally uniformly bounded by this
identity, so that point belongs to $F$. In particular $V=0$ on
$\partial U_0$. On the unit disk put $T=(V\circ g)/g'$. Then
$\dbar T=\omega$. By the quarter and distortion theorems, for
$\tau=1-|\zeta|$ we have
\[
 \dist(g(\zeta),\partial U_0)\asymp \tau|g'(\zeta)|
                                   \gtrsim_g \tau^2 .
\]
By the modulus of continuity above,
$|T(\zeta)|\lesssim_g \|\omega\|_\infty\tau(1+|\log\tau|)$.
Test its equation against $\zeta^j$ times a smooth cutoff equal to one on
$|\zeta|\le1-2s$, zero on $|\zeta|\ge1-s$, with gradient
$O(1/s)$. The boundary term tends to zero as $s\downarrow0$.
Thus
\[
                  \int_\D\omega(\zeta)\zeta^j\,dA(\zeta)=0
                     \qquad(j\ge0).
\]
On the span of $1,\bar\zeta,\ldots,\bar\zeta^{2d+1}$ these equations
force $\omega=0$. This would inject a space of dimension $2d+2$
into a space of dimension $2d+1$.
\end{proof}

\subsection{The return map on a periodic component}\label{extra:param:periodic}
\begin{proof}[Proof of {\hyperref[param:periodic]{Lemma~\ref*{param:periodic}}}]
Let $U$ be a Fatou component of least period $m$. Write $G=f^m$,
using the same symbol for the restriction to $U$. If $U$
contains an attracting periodic point, all its points tend
to that cycle by Section~\ref{param:basics}. Two phases of
the cycle cannot lie in $U$, since the iterates of its full
period tend to one constant on $U$. This is the first alternative.

Suppose now that $U$ contains no attracting periodic point. If $G^n x$ leaves every
compact subset of $U$, the successive spherical distances tend to
zero. Indeed the hyperbolic distances are bounded by Schwarz--Pick.
Universal covering maps of $U$ centered at $G^n x$ omit three fixed
Julia points. Every subsequential limit is constant, since a
nonconstant limit would cover a neighborhood of the limiting
boundary point by images of an interior disk. Thus the spherical
diameters of the fixed-radius hyperbolic balls in question tend to
zero. All accumulation points of the orbit are now fixed by $G$.
There are only finitely many such points and the successive distances
tend to zero, so the orbit converges to one of them. It is in $J$
and therefore repelling, since there are no neutral cycles. An orbit
in $U$ cannot converge to such a point.

Take $G^{n_j}x\to a\in U$ and put $l_j=n_{j+1}-n_j>0$.
Hyperbolic contraction gives $G^{l_j}a\to a$. Pass to a limit $H$
of these powers on $U$. It fixes $a$ and takes values in $U$, by
openness and local convergence if it is nonconstant. If $|H'(a)|<1$,
a small closed disk around $a$ is mapped strictly into its interior
by some $G^{l_j}$, giving an attracting periodic point. Thus
$|H'(a)|=1$ by Schwarz--Pick. For the universal cover
$\pi\colon\D\to U$ with $\pi(0)=a$, lift $H\pi$ through zero.
The lift is a rotation. Some positive powers of the rotation
tend to the identity, so $H^{p_s}\to\id$ on compact subsets
of $U$ for the same exponents $p_s$, by local inversion of $\pi$.
Take a compact exhaustion $K_s$ of $U$. For each fixed $p_s$,
composition gives $G^{p_s l_j}\to H^{p_s}$ on $K_s$ as $j\to\infty$.
Choose $j(s)$ with spherical error below $1/s$ there. These
positive powers of $G$ converge locally to the identity and hence
$G$ is injective. It is proper and onto, so it is an automorphism.

Let $\Gamma$ be the group of deck transformations of $\pi$.
The powers of $G$ just obtained lift to automorphisms tending to
the identity in $\Aut(\D)$. Choose the lift at zero near zero
and use the local inverse there to see convergence of the
derivatives as well. These lifts normalize the discrete torsion-free
group $\Gamma$, and hence eventually commute with each fixed member.
Each nonidentity member is hyperbolic or parabolic. Its centralizer
in $\Aut(\D)$ is, in upper half-plane coordinates, respectively the
group of positive dilations or the group of real translations.
This follows by fixing its boundary fixed points and solving the
commutation equation. In particular two noncommuting members have
trivial common centralizer. Their existence would force some
positive power of $G$ to be the identity on $U$, impossible by
the degree of $f$. Thus $\Gamma$ is abelian.

If $\Gamma$ is trivial, $G$ is a disk automorphism with positive
powers tending to the identity. A hyperbolic or parabolic
automorphism has no such sequence, and an elliptic one gives a
neutral periodic point. Otherwise $\Gamma$ is a discrete subgroup
of one of the two centralizers above and therefore cyclic. The
translation quotient is a punctured disk by exponentiation.
In upper half-plane coordinates the normalizer of the translation
group generated by $z\mapsto z+1$ fixes infinity. It has the form
$z\mapsto az+b$, $a>0$, $b\in\R$, with $a=1$ since conjugation
takes the generator to a generator. Thus it acts by rotations on
the quotient. The dilation quotient is a finite annulus, as seen
by taking logarithms in the upper half-plane. The normalizer
preserves or interchanges the two endpoints of the axis, giving
rotations or involutions on the annulus. Finite order is excluded
by degree.
\end{proof}

\clearpage
\running{FORMAL VERIFICATION, USE OF AI AND REFERENCES}
\newcommand{\disclosureheading}[1]{%
  \let\disclosuretoc\addcontentsline
  \renewcommand{\addcontentsline}[3]{\disclosuretoc{toc}{section}{#1}}%
  \subsection*{#1}%
}
\begingroup
\disclosureheading{Formal verification}

Xuanxuan Zhao formalized Theorems~\ref{main:rigidity} and~\ref{en:main} in Lean~4
with AI assistance. Both proofs were successfully verified
by the Lean kernel using only its standard axioms.
The formalization of Part~II underwent five separate
reviews for mathematical fidelity using GPT-6.3 Astra
with the reasoning effort set to Ultra.
All five reviews concluded that the formal statements
faithfully capture the hypotheses, quantifiers, and
conclusions of the corresponding mathematical theorems.
The complete formalizations are publicly available as part of the
\href{https://github.com/Xuanxuan-Zhao/MathGenome/releases/tag/v0.50.1}{MathGenome library}.
\par\endgroup

\begingroup
\disclosureheading{Use of AI}

After completing Part I \cite{Exp} on exponential maps, we conjectured that the energy method developed there could be adapted to rational maps. We began with quadratic polynomials. Once we had a draft proof in the quadratic case, an AI tool drew our attention to a collection of nine preprints that Manvir Jaswal had posted on Zenodo \cite{J1,J2,J3,J4,J5,J6,J7,J8,J9}. In this collection, totaling 812 pages, Jaswal announced a proof of the local connectivity of the Mandelbrot set (MLC).\par\endgroup

We used OpenAI's \mbox{GPT-6.3 Astra} and Codex in this research. Generative AI subsequently supplied us with a proposed proof of the No Invariant Line Fields Conjecture for rational maps, with the usual exception of flexible Lattès maps. It developed energy estimates with separate cutoffs for each critical point, area estimates for first entries into critical neighborhoods, and an induction on the critical points. Subsequent checks by generative AI identified no remaining gaps. We do not yet claim to understand the new techniques introduced in this part. We are continuing to verify the argument, revise the exposition, and seek simplifications.

Learning of Jaswal's announcement prompted us to circulate this manuscript, together with our Part I on exponential maps, sooner than we had planned. We have not verified his proposed proof of MLC. Our argument uses neither the methods nor the results of these preprints.
\par
\end{document}